%% file: erdos_borwein_lambert_digits.tex
\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage[a4paper,margin=27mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,enumitem,booktabs,longtable}
\usepackage{microtype,tikz,url}
\usetikzlibrary{arrows.meta,positioning,calc}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={The Erd\H{o}s--Borwein constant and the digits of Lambert series},pdfauthor={Stefan Ringer},pdfcreator={}}
\pdftrailerid{}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{maintheorem}{Theorem}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\Z}{\mathbb Z}
\newcommand{\E}{\mathbb E}
\renewcommand{\P}{\mathbb P}
\newcommand{\cD}{\mathcal D}
\newcommand{\cR}{\mathcal R}
\newcommand{\cG}{\mathcal G}
\newcommand{\ind}{\mathbf 1}
\newcommand{\gp}{\mathfrak d}

\DeclareMathOperator{\TV}{TV}
\DeclareMathOperator{\lcm}{lcm}
\DeclareMathOperator{\Var}{Var}
\begin{document}
\title[The Erd\H{o}s--Borwein constant and the digits of Lambert series]{The Erd\H{o}s--Borwein constant\\
and the digits of Lambert series}
\author[Stefan Ringer]{Stefan Ringer}
\thanks{This paper was prepared with substantial assistance from the AI systems Claude Fable 5.2 (Anthropic), GPT 6.2 Astra (OpenAI) and Gemini 4 Neon (Google DeepMind), which drafted most of the text and proofs and the Lean formalization under the author's direction. The author takes full responsibility for the content. The proofs are accompanied by a Lean formalization; see Appendix~\ref{app:formalization}.\nopunct}
\date{}
\begin{abstract}
The Erd\H{o}s--Borwein constant $E(2)$ is not simply normal in
base two. Every binary word has positive natural frequency, but
zero has frequency in
$[0.50754291,0.50754579]$, disproving the equidistribution assertion
in Bailey--Crandall's Conjecture~5.3. Yet $\sum_p(2^p-1)^{-1}$ is
normal in base two. For every Pisot base $\beta>1$, $E(\beta)=\sum_{n\ge1}(\beta^n-1)^{-1}$ is normal
in base $\beta$ exactly when $\beta$ is not a power of two.
Thus $E(10)$ is normal in base ten. In the golden base $\phi=(1+\sqrt5)/2$,
the Fibonacci and Lucas sums
$\sum_{n\ge1}1/F_n$, $\sum_p1/F_p$ and $\sum_p1/L_p$ are normal.
The latter two lie outside $\mathbb Q(\sqrt5)$.

For nonnegative integer-valued additive $w$ with $w(p)=1$ at every
prime, the number of representations $m=n+w(n)$ has a Poisson$(1)$
limit for $m$ uniform on $\{1,\ldots,X\}$. For $n+\omega(n)$ we prove
the linear repeated-value asymptotics conjectured by
Erd\H{o}s--Pomerance--S\'ark\"ozy and determine their constants.
For every fixed integer $b\ge1$, as $x\to\infty$ through all real values,
$\#\{n\le x:\omega(n)=\omega(n+b)\}\sim x/(2\sqrt{\pi\log\log x})$.

Most proofs model counts of intermediate prime divisors at nearby
integers by independent Poisson variables. Carrying gives the explicit
digit law of $E(2)$, and related counts without carries give the
representation law. Both also use a quantitative two-point estimate.
Sufficient scatter in the coefficients gives normality.
For integers $a,B\ge2$ and $G:\mathbb Z_{\ge0}\to\mathbb Z_{\ge0}$
with $G(0)=1$, $G(1)=a$ and $G(v)\le K^v$ for fixed $K\ge2$,
$\sum_{n\ge1}B^{-n}\prod_pG(v_p(n))$ is normal in base $B$ exactly
when $a$ and $B$ are multiplicatively independent.
We classify ideal Lambert series over number fields and locate a
normality threshold for prime-factor profiles at scale $\sqrt{\log\log n}$.
All theorems, propositions and corollaries in the main text are
formally verified in Lean~4.
\end{abstract}
\maketitle
\setcounter{tocdepth}{1}
\tableofcontents
\input{sections/introduction}
\input{sections/arithmetic_framework}

\input{sections/counting_example}

\input{sections/binary_digit_laws}
\input{sections/representations}

\input{sections/independent_bases}

\input{sections/resonance}
\input{sections/pisot_bases}
\input{sections/profile_criterion}
\input{sections/applications}
\clearpage
\appendix
\input{sections/auxiliary_estimates}
\input{sections/counting_proofs}

\input{sections/correlation}

\input{sections/carry_certificates}

\input{sections/two_point_estimate}
\input{sections/normality_proofs}
\input{sections/partial_primes_and_ideals}

\input{sections/formalization}
\input{sections/references}
\end{document}

%% file: sections/introduction.tex
\section{Introduction}

The Erd\H{o}s--Borwein constant $E(2)$ is not simply normal in base two,
whereas the reciprocal Fibonacci constant $\sum_{n\ge1}1/F_n$ is normal
in the golden base $\phi=(1+\sqrt5)/2$
(Theorem~\ref{thm:main-binary} and Corollary~\ref{cor:golden}).
Both proofs use a common model for prime-factor counts.
For the Lambert family
\[
 E(\beta)=\sum_{n\ge1}\frac1{\beta^n-1}\qquad(\beta>1),
\]
we show that for every Pisot base $\beta$, including integers,
$E(\beta)$ is normal in base $\beta$ exactly when $\beta$ is not a power of two
(Corollary~\ref{cor:pisot-lambert-complete}). Thus $E(10)$ is normal
in base ten. Restricting the sum for $E(2)$ to primes gives
$\sum_p(2^p-1)^{-1}$, which is normal in base two
(Theorem~\ref{thm:addpisot}).
The Fibonacci and Lucas sums $\sum_p1/F_p$ and $\sum_p1/L_p$ over
prime indices are normal in base $\phi$ and hence irrational
(Corollary~\ref{cor:prime-index}).

For $E(2)$ we determine more than failure of normality: every binary
word has positive natural frequency under an explicit carry law,
and the zero-digit frequency is greater than one half. This refutes
the equidistribution assertion in Bailey--Crandall's Conjecture~5.3
\cite{BC}. Theorems~\ref{thm:main-binary},
\ref{thm:main-multiplicative} and~\ref{thm:main-pisot} treat binary,
larger integer and nonintegral bases with arithmetic coefficients.

Related counts without carries give a Poisson$(1)$ limit for the
number of representations of $m$ as $n+\omega(n)$
(Theorem~\ref{thm:main-missing}).
Counting equal-value pairs as well, we prove the linear repeated-value
asymptotics conjectured by
Erd\H{o}s--Pomerance--S\'ark\"ozy \cite{EPS85I} and determine their
constants (Corollary~\ref{cor:eps-almost-all}). For every fixed integer
$b\ge1$, Corollary~\ref{cor:single-gap} gives, as $x\to\infty$ through
all real values,
\[
 \#\{n\le x:\omega(n)=\omega(n+b)\}\sim\frac{x}{2\sqrt{\pi\log\log x}}.
\]
These exact laws use a quantitative two-point correlation estimate.

For an integer-valued arithmetic function $u$ of polynomial growth, put
$\alpha_B(u)=\sum_{n\ge1}u(n)B^{-n}$, $B\ge2$ an integer.
Its coefficients are not its digits: carries connect nearby summands.
The familiar identities
\begin{equation}\label{intro:lambert}
 \sum_{n\ge1}\frac1{B^n-1}=\alpha_B(\tau),\qquad
 \sum_p\frac1{B^p-1}=\alpha_B(\omega)
\end{equation}
illustrate the distinction. Here $\omega$ counts distinct prime factors,
$\Omega$ counts them with multiplicity, and $d_k(n)$ counts ordered
factorizations into $k$ positive factors; $\tau=d_2$.
For negative series values we use the digits of the absolute value;
Lemma~\ref{lem:res-digit-reflection} states the corresponding reflection
of the signed circle law.

Two regimes organize the results (Table~\ref{tab:results},
Figure~\ref{fig:regimes}). The summand $a^{\omega(n)}B^{-n}$ has
height $n-\omega(n)\log_Ba$. When $a$ and $B$ are multiplicatively
dependent, the heights lie on a lattice: the coefficients are
\emph{resonant}, and carrying their Poisson limiting counts gives
an explicit nonnormal digit law
(Theorems~\ref{thm:main-binary} and~\ref{thm:main-multiplicative}).
When mantissas \emph{scatter}, or coefficients vary sufficiently with
the prime-factor count, entropy gives normality
(Theorems~\ref{thm:main-multiplicative}, \ref{thm:main-pisot}
and~\ref{thm:main-profile}). For the multiplicative class below,
Theorem~\ref{thm:main-multiplicative} separates the regimes exactly,
paralleling rigidity for $\times a,\times b$ on the circle
\cite{Rud90,John92,Host95} (Section~\ref{ssec:further-questions}).
Theorem~\ref{thm:main-profile} determines how much scatter suffices.

\begin{table}[htbp]
\centering\small
\caption{The two regimes and the main theorems. The coefficient
function and base are fixed before each limit.}\label{tab:results}
\begin{tabular}{@{}p{.25\textwidth}p{.29\textwidth}p{.32\textwidth}p{.05\textwidth}@{}}
\toprule
Regime and mechanism & Coefficients, base & Conclusion & Thm.\\
\midrule
Resonant: Poisson counts at lattice heights, then carries
& $\tau$ in base two & Positive natural word
frequencies; not normal & A\\[3pt]
The same counts without carries
& $n+w(n)$; $w\ge0$ integer-valued additive, $w(p)=1$ & \raggedright Nonvalues have
natural density $e^{-1}$; representation counts have a Poisson$(1)$ limit & B\\[3pt]
Resonant: intervals of heights without summands; the carry law
& $g\in\mathcal M_a$, integer $B$ dependent on $a$ & Not normal;
positive natural word frequencies & C\\
\midrule
Scattered mantissas: exchange of size classes
& $g\in\mathcal M_a$, integer $B$ independent of $a$ & Normal & C\\[3pt]
The same on a Pisot torus
& $g\in\mathcal M_a$, nonintegral Pisot $\beta$ & Normal & D\\[3pt]
Scattered values: separated prime counts
& Integer-valued additive $f$, $|f(p^j)|\le Cj$, any Pisot $\beta$ & Normal iff
$\sum_{p:f(p)\ne0}1/p=\infty$ & D\\[3pt]
Scattered values: one central prime count
& $\lfloor\varphi(f(n))\rfloor$, $f=\omega,\Omega$, integer $B$,
$\varphi$ regular & Normal iff $\varphi'(v)\sqrt v\to\infty$ & E\\
\bottomrule
\end{tabular}
\end{table}

\subsection{The digit law and its arithmetic source}
A word's natural frequency is its proportion of starting positions
among the first $X$ fractional digits, in the limit $X\to\infty$.

\begin{maintheorem}[The binary digit law of $E(2)$]
\label{thm:main-binary}
The Erd\H{o}s--Borwein constant is not simply normal in base two.
Every fixed binary word has a positive natural frequency,
equal to its cylinder probability under the atomless
compound-Poisson law of Corollary~\ref{cor:bindigits}.
For the digit zero this probability $p_0$ satisfies
\[
 0.50754291\le p_0\le0.50754579.
\]
The same conclusions hold for $\alpha_2(2^\omega)$ with its
unmarked Poisson law, whose zero-digit frequency lies in
$[0.5140071734829,0.5140071734830]$.
The corresponding frequencies on $(Y,2Y]$ have the same limits
as $Y\to\infty$ through all real scales.
\end{maintheorem}

The complete carry law is stated in Corollary~\ref{cor:bindigits};
its rational certificates are in Appendix~\ref{app:certificates}.
Bailey and Crandall's Theorem~5.5 makes the equidistribution
assertion of their Conjecture~5.3 equivalent to binary normality of
$E(2)$ \cite{BC}; Corollary~\ref{cor:bailey-crandall} identifies the
limiting measure and a half-length interval whose frequency is not
one half.

Without carries, the same mechanism counts
$H_w(m)=\#\{n\ge1:n+w(n)=m\}$; put $H_+=H_\omega$.
These are sources landing at $m$, just as the binary columns of
$\alpha_2(2^\omega)$ count sources at height $n-\omega(n)$
(Figure~\ref{fig:proof}).

\begin{maintheorem}[Missing values and representations]
\label{thm:main-missing}
Let $w$ be a nonnegative integer-valued additive function with
$w(p)=1$ for every prime $p$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item For every $Y\to\infty$,
\[
 \#\{Y<m\le2Y:H_w(m)=0\}\ge(e^{-1}-o(1))Y.
\]
Consequently the nonvalues of $n+w(n)$ have lower natural density
at least $e^{-1}$. For some $c=c(w)>0$ and every sufficiently large
$x$, at least $cx$ integers $m\le x$ have two or more
representations. The proof of these assertions does not use the
two-point correlation estimate (Theorem~\ref{thm:AS}).
\item For every fixed integer $k\ge0$,
\[
 \lim_{X\to\infty}\frac1X
  \#\{1\le m\le X:H_w(m)=k\}
       =\frac{e^{-1}}{k!}.
\]
The same limits hold on every dyadic scale. In particular the natural
densities for no representation,
one representation, and at least two representations are
$e^{-1}$, $e^{-1}$, and $1-2e^{-1}$, respectively. The proof of this
part uses the two-point correlation estimate, which is proved in
Appendix~\ref{app:AS}.
\end{enumerate}
The error terms and thresholds may depend on $w$.
\end{maintheorem}

Theorem~\ref{thm:additive-shift} proves these assertions and the joint
Poisson law at every fixed finite set of targets. The lower bounds
use a stopped change of measure; the exact laws use an upper bound
for collisions, which follows from the two-point estimate.
Without that upper bound, at least $(e^{-1}-o(1))x$ sources share
their value with a smaller source, and at least $(1/2-o(1))x$
unordered source pairs collide (Corollary~\ref{cor:additive-shift-pairs}).
For $w=\omega$ the pair count is asymptotic to $x/2$.
No upper pair bound for unrestricted higher-prime-power values is
inferred from weak convergence of the representation counts.

\subsection{Normal bases and resonance}
For an integer $a\ge2$, let $\mathcal M_a$ consist of
\[
 g(n)=\prod_pG(v_p(n)),\qquad G(0)=1,\quad G(1)=a,\quad
 0\le G(v)\le K_*^v
\]
with integer $G(v)$ and fixed $K_*\ge2$.
This includes $a^\omega,a^\Omega,d_a$.
Integers $a,B\ge2$ are multiplicatively independent if
$a^r\ne B^t$ for all positive integers $r,t$.
Schmidt's theorem makes normality constant on multiplicative
dependence classes of integer bases, with neither implication
between independent bases \cite[Theorem~1]{Schmidt60}; our criteria
have the same form, comparing the base with the values of $g$.
They do not determine normality of $E(q)$ in a base independent of $q$.

\begin{maintheorem}[Multiplicative coefficients and resonance]
\label{thm:main-multiplicative}\label{thm:main-multiplicative-summary}
Let $g\in\mathcal M_a$ and let $B\ge2$ be an integer.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item If $a$ and $B$ are multiplicatively independent, then
$\alpha_B(g)$ is normal in base $B$.
\item If $a$ and $B$ are multiplicatively dependent, the support of $g$
has a natural density $\delta(g)>0$, and for every $\epsilon>0$ and
every sufficiently large integer $L$,
\[
 \liminf_{N\to\infty}\frac1N
 \#\{N<n\le2N:\{B^n\alpha_B(g)\}<B^{-L}\}
 \ge e^{-(\delta(g)+\epsilon)L}.
\]
Consequently $\alpha_B(g)$ is not normal when $\delta(g)<\log B$,
in particular whenever $B\ge3$.
\end{enumerate}
Thus, for every $B\ge2$, $\alpha_B(g)$ is normal exactly when
$a$ and $B$ are multiplicatively independent. For the resonant
case $B=2$ not already covered by (ii), this conclusion follows from
Theorem~\ref{thm:res-general}, whose proof uses the two-point estimate.
In every dependent base the phase-conditioned and unrestricted
word frequencies exist naturally, are given by that theorem, and are
positive for every word.
\end{maintheorem}

For $E(2)=\alpha_2(\tau)$, with $\tau=d_2\in\mathcal M_2$, the
zero blocks in part~(ii) do not exclude normality because
$\delta(\tau)=1>\log2$. Theorem~\ref{thm:main-binary} instead uses
the two-point estimate and the complete carry law. In dependent
bases $B\ge3$, part~(ii) suffices.

Theorems~\ref{thm:I} and~\ref{thm:zero} treat
$\mathcal M^\sharp(a_1,\ldots,a_r)$ (Section~\ref{sec:frame}):
outside finitely many signed local factors, first prime values are
$a_i$ on disjoint active classes and $1$ elsewhere. Normality holds
if the classes independent of $B$ carry a positive lower proportion
of the active reciprocal mass. If all $a_i,B$ are powers of one
integer, the zero-block bound holds, using $\|B^n\alpha_B(g)\|$
for signed coefficients. In the one-value class $\mathcal M_a^*$,
for independent $a,B$, Theorem~\ref{thm:rate} gives word-frequency
errors $O(\nu^{-\gamma}(\log\nu)^{1/3})$, uniformly in word length,
where $\nu=\log A(Y)$ and
$\gamma=\delta_F/[3(1+\delta_F)]=0.02641672\ldots$;
Theorem~\ref{thm:rate-pisot} gives a Pisot-base rate.
Positive Mertens density gives $\nu=\log\log\log Y+O(1)$.

For every number field $K$, $E_K(B)=\sum_n r_K(n)/(B^n-1)$ is
normal exactly when an unramified prime value $1+\#X^\sigma>1$
is independent of $B$ (Theorem~\ref{thm:fields}), including the
non-Galois binary case with only powers of two. Every $E_K(\beta)$
is Parry-generic in nonintegral Pisot bases.
For one-value coefficients with arbitrary local factors, the full
resonant word law holds when all but finitely many primes are active.
For partially active pure factors, Theorem~\ref{thm:res-partial}
assumes positive Mertens density and, at density one half, a further
distance condition. Appendix~\ref{app:partial-ideal} proves this
and the ideal and non-Galois binary extensions.

A Pisot number is a real algebraic integer $\beta>1$ all of whose
other conjugates have modulus less than one; integer bases are
included. Normality in base $\beta$ means that the full greedy
expansion is generic for the Parry measure $\mu_\beta$.

\begin{maintheorem}[Pisot bases]\label{thm:main-pisot}
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item Let $\beta>1$ be a nonintegral Pisot number and let
$g\in\mathcal M_a$. Then $\sum_{n\ge1}g(n)\beta^{-n}$ is normal in
base $\beta$. In particular this holds for $g=a^\omega$, $g=a^\Omega$, $g=d_k$,
and the Lambert series $\sum_{n\ge1}(\beta^n-1)^{-1}$.
\item Let $\beta>1$ be any Pisot number and let $f$ be an
integer-valued additive function with $|f(p^j)|\le Cj$ for all
primes $p$ and $j\ge1$. Then
\[
 \sum_{n\ge1}f(n)\beta^{-n}\text{ is normal in base }\beta
 \quad\Longleftrightarrow\quad
 \sum_{p:f(p)\ne0}\frac1p=\infty.
\]
\end{enumerate}
\end{maintheorem}

Theorems~\ref{thm:J} and~\ref{thm:addpisot} prove these statements
also for nonunit bases; part~(i) completes the classification of
$E(\beta)$. At $q=1/B$, this is the $q$-zeta value
$\zeta_q(1)=\sum_{n\ge1}q^n/(1-q^n)$ \cite[Section~1]{KRZ06},
and $\sum_{n\ge1}(B^n+1)^{-1}$ is the corresponding analogue of
$\log2$ \cite{Bor91,MVZ06,Z16}. We describe their digits in base
$B=1/q$. Section~\ref{sec:applications} also treats support filters
and ideal Lambert series (Theorem~\ref{thm:fields}); quadratic fields
have active-prime density one half and natural laws in powers of
three (Corollary~\ref{cor:galois-ternary}).
In the golden base $\phi=(1+\sqrt5)/2$, $\sum_{n\ge1}1/F_n$ is normal
(Corollary~\ref{cor:golden}); Andr\'e-Jeannin proved its irrationality
\cite{AJ89}. The prime sums $\sum_p1/F_p$ and $\sum_p1/L_p$ even
lie outside $\mathbb Q(\sqrt5)$ (Corollary~\ref{cor:prime-index}).
The preprint of \cite{DST20} recorded their irrationality as unknown.

Additive functions can also enter through a profile. Since $\omega(n)$
fluctuates on the scale $\sqrt{\log\log n}$, the variation of the profile
on this scale decides normality.

\begin{maintheorem}[Profile criterion]\label{thm:main-profile}
Let $f=\omega$ or $f=\Omega$, and let $B\ge2$ be an integer.
Suppose that $\varphi$ is differentiable for all sufficiently large
$x$, with $\varphi'(x)>0$, and that for some constants $a>0$ and $G\ge1$,
\[
 \varphi'(x')\le G\varphi'(x)
 \quad\text{whenever }x,x'\text{ are sufficiently large and }
 |x-x'|\le a\sqrt{x}.
\]
Assign arbitrary integer values to $\lfloor\varphi\rfloor$ at any
remaining nonnegative integer arguments. Then
\[
 \sum_{n\ge1}\frac{\lfloor\varphi(f(n))\rfloor}{B^n}
 \text{ is normal in base }B
 \quad\Longleftrightarrow\quad
 \varphi'(v)\sqrt v\longrightarrow\infty.
\]
In particular, for $C>0$ the series with coefficient
$\lfloor Cf(n)^c\rfloor$ is normal in its base $B$ exactly when
$c>1/2$. Every nonconstant integer-valued polynomial in $f(n)$ gives
a normal series in each integer base $B\ge2$.
\end{maintheorem}

Thus $\lfloor\sqrt{\omega(n)}\rfloor$ is nonnormal, whereas
$\lfloor\sqrt{\omega(n)}\log\log(e^e+\omega(n))\rfloor$ is normal.
Theorem~\ref{thm:K}, Lemma~\ref{lem:floors} and Corollary~\ref{cor:sqrt}
give this formulation, including nonpositive powers and negative
leading coefficients. Varying the base also varies the series value.

Erd\H{o}s Problem~257 asks whether
$X_A=\sum_{a\in A}(2^a-1)^{-1}$ is irrational for every infinite
$A\subseteq\mathbb N$. Rationality forces both $\sum_{a\in A}1/a$
and $\sum_{n\notin A}1/n$ to diverge (Remark~\ref{rem:erdos257}).
Erd\H{o}s stated the first half \cite{E68}; Cook gives a complete
proof \cite{Cook26}. The second follows from the binary law
(Corollary~\ref{cor:cothin}). Every infinite $A$ also gives
irrationality if each prime $p$ divides at most $K_p$ elements
and $\sum_pK_p/p^2<\infty$, in particular for pairwise coprime $A$.
Theorem~\ref{thm:pisot-large-divisors} and Corollary~\ref{cor:thin}
give the corresponding exclusion from the base field in every Pisot base.
More generally, under a vanishing large-divisor moment the Lambert
sum belongs to the base field exactly when its support is finite,
and is nonnormal. Every shifted-prime sum
$\sum_{p+s\ge1}(\beta^{p+s}-1)^{-1}$ lies outside $\mathbb Q(\beta)$
and is normal exactly when $s=0$
(Corollary~\ref{cor:pisot-prime-shifts}).
Remark~\ref{rem:erdos257-values} describes the subsum sets: they
contain intervals for $1<\beta<2$ and are Cantor sets for $\beta\ge2$.
Problem~257 itself remains open.

\subsection{Prior work and precise scope}\label{intro:literature}
Erd\H{o}s proved irrationality of $E(B)$ for every integer
$B\ge2$ \cite{E48}; Borwein obtained further irrationality
results for reciprocal geometric series \cite{Bor91,Bor92}.
For $E(2)$, Campbell proves infinitely many occurrences of $11$
\cite[Theorem~1]{Ca26}; the public manuscript \cite[Theorem~1]{CS26}
gives $N_w(N)\ge N\exp\{-C_w(\log\log N)^3\}$ for every fixed
nonempty word $w$ and all sufficiently large $N$. This proves
$2$-density, left open in \cite[\S5, p.~540]{BC}.
Here $N_w(N)=p_wN+o(N)$ with explicit $p_w>0$ in every dependent
base for the class of Theorem~\ref{thm:main-multiplicative}, including
the certified binary bias. We obtain no effective first-occurrence
bound or convergence rate for these resonant laws; the rate above
concerns independent bases. The refuted Conjecture~5.3 is distinct
from the general dynamical Hypothesis~3.1 in \cite{BC}.

Kucheriaviy's nonvalue bound $\gg x/\log\log x$ and positive-density
conjecture concern the class of Theorem~\ref{thm:main-missing}
\cite[Theorem~1 and Conjecture~1]{Kuch23}; \cite[\S1]{GIL24} also
asks this for $n+\omega(n)$. Our dyadic lower bound $e^{-1}$ uses
no two-point estimate; that estimate gives the exact natural
density. Multiple representations use the linear pair bound
\cite[Theorem~3.1]{EPS87III}. Corollary~\ref{cor:eps-almost-all}
proves the asymptotics conjectured in \cite{EPS85I}: $1-e^{-1}$ for
sources sharing a value, $1/2$ for unordered distinct pairs, and
$2$ for ordered pairs including the diagonal. Unbounded
multiplicity was known \cite[Theorem~1]{EPS97IV}. Pair limits are
proved by counting pairs and boundary crossings, without inferring
moments from weak convergence.

Tao and Ter\"av\"ainen give equal-value asymptotics for consecutive
$\omega,\Omega,\tau$ on scales of logarithmic density one
\cite[Theorem~1.7]{TT} and irrationality of $\sum_n\omega(n)2^{-n}$
\cite[Theorem~1.3 and \S5.1]{TT}, building on Pilatte \cite{Pilatte26}.
For fixed $1$-bounded multiplicative functions, one satisfying the
nonpretentiousness condition \cite[(1.2)]{OAI007}, natural two-point correlations at every scale
and fixed distinct shifts and progressions are proved without a
rate in \cite[Theorem~1.2 and Proposition~18.4]{OAI007}.
Theorem~\ref{thm:AS} adds the rate $\exp(-a\sqrt\lambda)$,
$\lambda=\log\log X$, uniformly when the first factor takes a
scale-dependent value $e^{2\pi i\vartheta}$, with distance from an
integer at least $\lambda^{-1/4}/2$, on a prime set of Mertens
density $\kappa\ne1/2$, and one at other large primes. The second
factor and remaining prime and prime-power values are arbitrary
subject to $1$-boundedness; moduli and distinct shifts may reach
$\exp(a\sqrt\lambda)$. Proposition~\ref{prop:AS-distance} adds a
distance criterion. The proof adapts the graph argument of Part~I
of OpenAI's unrefereed manuscript \cite{OAI007};
Appendix~\ref{app:AS} specifies all changes and external inputs,
and uses no result from Parts~II or~III.

Wang and Yi already obtain an exponential square-root-loglog rate
for fully active $\Omega$-phases at fixed gap and modulus
\cite[Proposition~3.3]{WY26}. Thus the scope just listed, rather
than the rate alone, distinguishes the estimate needed here.
Lichtman proves a stronger logarithmic saving for fixed-gap
M\"obius and Liouville correlations \cite[Theorem~1.1]{Lic26}.
Related logarithmic independence results for consecutive
prime-factor counts appear in \cite{CR24}.
Corollary~\ref{cor:single-gap} gives fixed-gap equality asymptotics
for $\omega,\Omega$ and fixed positive rational ratios of consecutive
divisor values at every scale. The divisor-ratio constants are
those of \cite[Definition~1.5, (1.13) and Remarks~4.2]{TT}, whose
formula holds on scales of logarithmic density one; we include the
local calculation. Weaker equalities were conjectured for $\omega$
in \cite[p.~251]{EPS87II} and for $\tau$ in \cite{Hild87}.
Eberhard proved infinite occurrence of every positive rational
ratio \cite{Ebe25}. Andreevski's uniform joint local limit theorem
for all four consecutive pairs from $\omega,\Omega$
\cite[Theorem~1.1]{And26} holds on scales of logarithmic density one;
here the one-dimensional equality or prescribed-difference count
holds at every scale.

The normality proof uses independent prime counts, a remainder
entropy budget and local separation; we prove its arithmetic model
and transfers. Jha's integer-base
rationality--periodicity criterion covers integer-valued additive
functions with bounded prime values and summable higher-prime-power
increments \cite[Theorem~1.1 and Corollary~1.2]{Jha26}.
Our additive theorem classifies normality also in nonintegral Pisot
bases. Its integer-base convergent direction also follows from
\cite[Theorem~3]{TwinDigits26}; we treat the divergent direction
and the nonintegral bases.
For fixed $j$, the irrationality of $\sum_{p\in\mathcal A}(b^{jp}-1)^{-1}$
follows here in base $b^j$ from Theorem~\ref{thm:addpisot} or
Proposition~\ref{prop:badic}(ii). For every infinite set $\mathcal A$ of
primes and integer $b\ge2$, these numbers, $j\ge1$, together with $1$
are even linearly independent over $\mathbb Q$
\cite[Theorem~1 and Corollary~2]{TwinPowers26}.
For the Lambert series at a Pisot base $\beta$, Tachiya had already
proved exclusion from $\mathbb Q(\beta)$ \cite[Theorem~2]{Tac04};
the result here gives genericity for the Parry measure.
The facts about Pisot expansions and their Parry measure are used
in the precise forms collected in Appendix~\ref{app:imports}.
The methods apply to the full greedy expansion and do not require
$\beta$ to be a unit.

For profiles, \cite[Theorem~1]{TwinLambert26} proves irrationality
of $\sum_nP(\omega(n))B^{-n}$ for every nonconstant rational
polynomial $P$. Theorem~\ref{thm:main-profile} implies this after
clearing denominators and adds normality, $\Omega$, and nonpolynomial
profiles up to the $\sqrt{\log\log n}$ threshold.
Vandehey's one-half threshold concerns concatenated final digits
of almost constant additive functions \cite{V13,PV15}; our
coefficients interact through carries, but both use prime-count
fluctuations. De Koninck and K\'atai construct further normal
numbers from prime factorizations \cite{DKK26}.

\subsection{The mechanism and the route through the paper}
A resonant coefficient $g(n)=c^{\varkappa(n)}U(n)$, in base $B=c^{\mathsf r}$,
lands at the integral height
$\mathsf h(n)=n-\lfloor \varkappa(n)/\mathsf r\rfloor$, carrying the mark
$U(n)c^{\varkappa(n)\bmod\mathsf r}$. Thus digits are obtained by carrying
a field of counts of sources at integer heights
(Figure~\ref{fig:regimes}, left). This moves the
arithmetic problem to a finite incidence array.

\begin{figure}[htbp]
\centering
\input{figures/regimes}
\caption{The summands $2^{\omega(n)}B^{-n}$, $n=N+1,\dots,N+12$,
$N=2^{20}$, in bases $2$ and $3$; the box marks position $n$. In base
two each summand is the digit $1$ at position $n-\omega(n)$, and a
column sum counts the sources at that height; in base three each is
a digit string.}
\label{fig:regimes}
\end{figure}

For a slowly growing $D$, sample one integer $n\in(DY,2DY]$ and
read short windows at $m_d=\lceil n/d\rceil$, $D/2<d\le D$.
Given small-prime
residues, intermediate prime counts approximate independent Poisson
variables; the remaining information has small entropy on the sites
read. The common counting theorem (Theorem~\ref{thm:inc-array})
controls predictable intensities by this budget and the co-degree
(the number of cells hit by two prescribed site values). It bounds
collisions and voids from below without an upper correlation bound.
The matching pair upper bound, supplied at every scale by the
two-point estimate, gives independent Poisson windows through a
stopped-product identity. Weighted tails and atomlessness transfer
them to digits; bounded-test dyadic summation gives natural frequencies.

For normality, exchanging size classes at unshared sites separates
mantissas when multiplier and base are independent. In resonance,
a relative-error sieve supplies empty landing intervals and hence
excess constant blocks. The expanding line of a Pisot torus gives
the nonintegral-base argument. A profile $\psi(f(n))$ retains one
central prime count, reaching the digits exactly when $\psi$ varies
on the scale $\sqrt{\log\log n}$.

\input{sections/proof_dependencies}

After the coefficient classes and entropy frame
(Section~\ref{sec:frame}), Sections~\ref{sec:binary}--\ref{sec:additive}
prove the main theorems; Section~\ref{sec:pisot} includes thin
perturbations and periodic factors. Section~\ref{sec:applications}
gives the applications, including Problem~257 and quadratic
recurrences. Appendices~\ref{app:imports}--\ref{app:normality}
contain the tools, counting and correlation proofs, certificates
and longer normality proofs. The partially active and ideal digit
laws in Appendix~\ref{app:partial-ideal} are not used by the main
theorems. Appendix~\ref{app:formalization} records Lean coverage.

\subsection{Notation}
All unsubscripted logarithms are natural. Entropies in the normality
frame are in bits; the counting appendix explicitly uses nats.
Coefficient data, finite windows and mark resolutions are held fixed
before a scale limit; no uniformity over arbitrary changing datasets
is implicit.

\begin{center}\small
\begin{tabular}{@{}lp{.72\textwidth}@{}}
\toprule
Symbol & Meaning\\
\midrule
$\omega,\Omega,\tau,d_k$ & Distinct and total prime factors; divisor functions\\
$\alpha_B(u)$ & $\sum_{n\ge1}u(n)B^{-n}$; $\alpha_\beta(u)$ in a Pisot base\\
$\mathcal M_a,\mathcal M_a^*,\mathcal M^\sharp$ & Multiplicative classes with one or several active prime values\\
$B=c^{\mathsf r},a=c^{\mathsf t}$ & Resonant base and multiplier\\
$g_0,\mathsf r',\mathsf t'$ & $\gcd(\mathsf r,\mathsf t)$ and the two quotients\\
$\varkappa,U,\rho,\mathsf h$ & Exponent, unit mark, subcell and landing height\\
$\pi_{\gamma,\phi},\pi^\infty_{u,\phi}$ & Densities of local marks and source phases\\
$\delta,\lambda_{\rho,\gamma},\Gamma_\gamma$ & Support density, target intensity and unordered collision constant\\
$C_\gamma,\operatorname{Ex}_R$ & Source-interval pair count and dilation excess\\
$\mu_\psi,\widetilde\mu_\psi$ & Pure and general phase-conditioned circle laws\\
$\mathcal P_0,\kappa_0,\Delta_A$ & Active primes, their Mertens density and distance from real-character minus sets\\
$H_w(m)$ & Number of representations $m=n+w(n)$\\
$\lambda,\nu$ & Usually $\log\log X$ and $\log\lambda$; target intensities carry indices\\
$\mu,\mu_N,\mu_\beta$ & Poisson mean, arithmetic sampling law and Parry measure\\
$\rho_{\rm div},\varrho,\rho_\Phi$ & Divisor-interval density, avoidance probability and contraction rate\\
\bottomrule
\end{tabular}
\end{center}

%% file: figures/regimes.tex
% Generated by figures/plot_regimes.py; edit the script, not this file.
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,
 regimedigit/.style={font=\scriptsize\ttfamily\bfseries,text=hitdark,inner sep=0pt}]
\definecolor{hitdark}{RGB}{38,91,119}
\node[anchor=south] at (2.160,5.150) {base $2$ (resonant): $2^{\omega(n)}$ has one nonzero digit};
\node[anchor=south,black!60] at (2.160,4.650) {\scriptsize digit positions $\rightarrow$};
\node[anchor=south,black!60] at (4.940,4.650) {\scriptsize$\omega(n)$};
\node[anchor=east] at (-0.300,4.320) {\scriptsize$N{+}1$};
\draw[black!35,line width=.3pt] (1.225,4.160) rectangle (1.475,4.480);
\node[regimedigit] at (0.810,4.320) {1};
\node[black!60] at (4.940,4.320) {\scriptsize2};
\node[anchor=east] at (-0.300,3.960) {\scriptsize$N{+}2$};
\draw[black!35,line width=.3pt] (1.495,3.800) rectangle (1.745,4.120);
\node[regimedigit] at (0.810,3.960) {1};
\node[black!60] at (4.940,3.960) {\scriptsize3};
\node[anchor=east] at (-0.300,3.600) {\scriptsize$N{+}3$};
\draw[black!35,line width=.3pt] (1.765,3.440) rectangle (2.015,3.760);
\node[regimedigit] at (1.080,3.600) {1};
\node[black!60] at (4.940,3.600) {\scriptsize3};
\node[anchor=east] at (-0.300,3.240) {\scriptsize$N{+}4$};
\draw[black!35,line width=.3pt] (2.035,3.080) rectangle (2.285,3.400);
\node[regimedigit] at (0.810,3.240) {1};
\node[black!60] at (4.940,3.240) {\scriptsize5};
\node[anchor=east] at (-0.300,2.880) {\scriptsize$N{+}5$};
\draw[black!35,line width=.3pt] (2.305,2.720) rectangle (2.555,3.040);
\node[regimedigit] at (1.620,2.880) {1};
\node[black!60] at (4.940,2.880) {\scriptsize3};
\node[anchor=east] at (-0.300,2.520) {\scriptsize$N{+}6$};
\draw[black!35,line width=.3pt] (2.575,2.360) rectangle (2.825,2.680);
\node[regimedigit] at (1.620,2.520) {1};
\node[black!60] at (4.940,2.520) {\scriptsize4};
\node[anchor=east] at (-0.300,2.160) {\scriptsize$N{+}7$};
\draw[black!35,line width=.3pt] (2.845,2.000) rectangle (3.095,2.320);
\node[regimedigit] at (2.700,2.160) {1};
\node[black!60] at (4.940,2.160) {\scriptsize1};
\node[anchor=east] at (-0.300,1.800) {\scriptsize$N{+}8$};
\draw[black!35,line width=.3pt] (3.115,1.640) rectangle (3.365,1.960);
\node[regimedigit] at (2.430,1.800) {1};
\node[black!60] at (4.940,1.800) {\scriptsize3};
\node[anchor=east] at (-0.300,1.440) {\scriptsize$N{+}9$};
\draw[black!35,line width=.3pt] (3.385,1.280) rectangle (3.635,1.600);
\node[regimedigit] at (2.970,1.440) {1};
\node[black!60] at (4.940,1.440) {\scriptsize2};
\node[anchor=east] at (-0.300,1.080) {\scriptsize$N{+}10$};
\draw[black!35,line width=.3pt] (3.655,0.920) rectangle (3.905,1.240);
\node[regimedigit] at (2.700,1.080) {1};
\node[black!60] at (4.940,1.080) {\scriptsize4};
\node[anchor=east] at (-0.300,0.720) {\scriptsize$N{+}11$};
\draw[black!35,line width=.3pt] (3.925,0.560) rectangle (4.175,0.880);
\node[regimedigit] at (3.510,0.720) {1};
\node[black!60] at (4.940,0.720) {\scriptsize2};
\node[anchor=east] at (-0.300,0.360) {\scriptsize$N{+}12$};
\draw[black!35,line width=.3pt] (4.195,0.200) rectangle (4.445,0.520);
\node[regimedigit] at (3.780,0.360) {1};
\node[black!60] at (4.940,0.360) {\scriptsize2};
\draw[line width=.4pt] (-0.135,0.151) -- (4.455,0.151);
\node[anchor=east] at (-0.300,-0.054) {\scriptsize column sum};
\node at (0.000,-0.054) {\scriptsize\ttfamily 0};
\node at (0.270,-0.054) {\scriptsize\ttfamily 0};
\node at (0.540,-0.054) {\scriptsize\ttfamily 0};
\node at (0.810,-0.054) {\scriptsize\ttfamily 3};
\node at (1.080,-0.054) {\scriptsize\ttfamily 1};
\node at (1.350,-0.054) {\scriptsize\ttfamily 0};
\node at (1.620,-0.054) {\scriptsize\ttfamily 2};
\node at (1.890,-0.054) {\scriptsize\ttfamily 0};
\node at (2.160,-0.054) {\scriptsize\ttfamily 0};
\node at (2.430,-0.054) {\scriptsize\ttfamily 1};
\node at (2.700,-0.054) {\scriptsize\ttfamily 2};
\node at (2.970,-0.054) {\scriptsize\ttfamily 1};
\node at (3.240,-0.054) {\scriptsize\ttfamily 0};
\node at (3.510,-0.054) {\scriptsize\ttfamily 1};
\node at (3.780,-0.054) {\scriptsize\ttfamily 1};
\node at (4.050,-0.054) {\scriptsize\ttfamily 0};
\node at (4.320,-0.054) {\scriptsize\ttfamily 0};
\node[anchor=south] at (9.760,5.150) {base $3$ (scattered): $2^{\omega(n)}$ is a digit string};
\node[anchor=south,black!60] at (9.760,4.650) {\scriptsize digit positions $\rightarrow$};
\node[anchor=south,black!60] at (12.540,4.650) {\scriptsize$\omega(n)$};
\node[anchor=east] at (7.300,4.320) {\scriptsize$N{+}1$};
\draw[black!35,line width=.3pt] (8.825,4.160) rectangle (9.075,4.480);
\node[regimedigit] at (8.680,4.320) {1};
\node[regimedigit] at (8.950,4.320) {1};
\node[black!60] at (12.540,4.320) {\scriptsize2};
\node[anchor=east] at (7.300,3.960) {\scriptsize$N{+}2$};
\draw[black!35,line width=.3pt] (9.095,3.800) rectangle (9.345,4.120);
\node[regimedigit] at (8.950,3.960) {2};
\node[regimedigit] at (9.220,3.960) {2};
\node[black!60] at (12.540,3.960) {\scriptsize3};
\node[anchor=east] at (7.300,3.600) {\scriptsize$N{+}3$};
\draw[black!35,line width=.3pt] (9.365,3.440) rectangle (9.615,3.760);
\node[regimedigit] at (9.220,3.600) {2};
\node[regimedigit] at (9.490,3.600) {2};
\node[black!60] at (12.540,3.600) {\scriptsize3};
\node[anchor=east] at (7.300,3.240) {\scriptsize$N{+}4$};
\draw[black!35,line width=.3pt] (9.635,3.080) rectangle (9.885,3.400);
\node[regimedigit] at (8.950,3.240) {1};
\node[regimedigit] at (9.220,3.240) {0};
\node[regimedigit] at (9.490,3.240) {1};
\node[regimedigit] at (9.760,3.240) {2};
\node[black!60] at (12.540,3.240) {\scriptsize5};
\node[anchor=east] at (7.300,2.880) {\scriptsize$N{+}5$};
\draw[black!35,line width=.3pt] (9.905,2.720) rectangle (10.155,3.040);
\node[regimedigit] at (9.760,2.880) {2};
\node[regimedigit] at (10.030,2.880) {2};
\node[black!60] at (12.540,2.880) {\scriptsize3};
\node[anchor=east] at (7.300,2.520) {\scriptsize$N{+}6$};
\draw[black!35,line width=.3pt] (10.175,2.360) rectangle (10.425,2.680);
\node[regimedigit] at (9.760,2.520) {1};
\node[regimedigit] at (10.030,2.520) {2};
\node[regimedigit] at (10.300,2.520) {1};
\node[black!60] at (12.540,2.520) {\scriptsize4};
\node[anchor=east] at (7.300,2.160) {\scriptsize$N{+}7$};
\draw[black!35,line width=.3pt] (10.445,2.000) rectangle (10.695,2.320);
\node[regimedigit] at (10.570,2.160) {2};
\node[black!60] at (12.540,2.160) {\scriptsize1};
\node[anchor=east] at (7.300,1.800) {\scriptsize$N{+}8$};
\draw[black!35,line width=.3pt] (10.715,1.640) rectangle (10.965,1.960);
\node[regimedigit] at (10.570,1.800) {2};
\node[regimedigit] at (10.840,1.800) {2};
\node[black!60] at (12.540,1.800) {\scriptsize3};
\node[anchor=east] at (7.300,1.440) {\scriptsize$N{+}9$};
\draw[black!35,line width=.3pt] (10.985,1.280) rectangle (11.235,1.600);
\node[regimedigit] at (10.840,1.440) {1};
\node[regimedigit] at (11.110,1.440) {1};
\node[black!60] at (12.540,1.440) {\scriptsize2};
\node[anchor=east] at (7.300,1.080) {\scriptsize$N{+}10$};
\draw[black!35,line width=.3pt] (11.255,0.920) rectangle (11.505,1.240);
\node[regimedigit] at (10.840,1.080) {1};
\node[regimedigit] at (11.110,1.080) {2};
\node[regimedigit] at (11.380,1.080) {1};
\node[black!60] at (12.540,1.080) {\scriptsize4};
\node[anchor=east] at (7.300,0.720) {\scriptsize$N{+}11$};
\draw[black!35,line width=.3pt] (11.525,0.560) rectangle (11.775,0.880);
\node[regimedigit] at (11.380,0.720) {1};
\node[regimedigit] at (11.650,0.720) {1};
\node[black!60] at (12.540,0.720) {\scriptsize2};
\node[anchor=east] at (7.300,0.360) {\scriptsize$N{+}12$};
\draw[black!35,line width=.3pt] (11.795,0.200) rectangle (12.045,0.520);
\node[regimedigit] at (11.650,0.360) {1};
\node[regimedigit] at (11.920,0.360) {1};
\node[black!60] at (12.540,0.360) {\scriptsize2};
\draw[line width=.4pt] (7.465,0.151) -- (12.055,0.151);
\node[anchor=east] at (7.300,-0.054) {\scriptsize column sum};
\node at (7.600,-0.054) {\scriptsize\ttfamily 0};
\node at (7.870,-0.054) {\scriptsize\ttfamily 0};
\node at (8.140,-0.054) {\scriptsize\ttfamily 0};
\node at (8.410,-0.054) {\scriptsize\ttfamily 0};
\node at (8.680,-0.054) {\scriptsize\ttfamily 1};
\node at (8.950,-0.054) {\scriptsize\ttfamily 4};
\node at (9.220,-0.054) {\scriptsize\ttfamily 4};
\node at (9.490,-0.054) {\scriptsize\ttfamily 3};
\node at (9.760,-0.054) {\scriptsize\ttfamily 5};
\node at (10.030,-0.054) {\scriptsize\ttfamily 4};
\node at (10.300,-0.054) {\scriptsize\ttfamily 1};
\node at (10.570,-0.054) {\scriptsize\ttfamily 4};
\node at (10.840,-0.054) {\scriptsize\ttfamily 4};
\node at (11.110,-0.054) {\scriptsize\ttfamily 3};
\node at (11.380,-0.054) {\scriptsize\ttfamily 2};
\node at (11.650,-0.054) {\scriptsize\ttfamily 2};
\node at (11.920,-0.054) {\scriptsize\ttfamily 1};
\end{tikzpicture}

%% file: sections/proof_dependencies.tex
\begin{figure}[t]
\centering
\begin{tikzpicture}[
 box/.style={draw,rounded corners=2pt,align=center,inner sep=5pt,
 text width=43mm,font=\footnotesize},
 link/.style={-{Stealth[length=2mm]},thick}]
\node[box] (sieve) at (0,0) {Sieve with relative error\\Lemma~\ref{lem:sieve}};
\node[box] (model) at (5.2,0) {Prime model and remainder\\Lemma~\ref{lem:model}};
\node[box] (as) at (10.4,0) {Correlations and distance\\Theorem~\ref{thm:AS}, Proposition~\ref{prop:half-import}};
\node[box] (zero) at (0,-1.9) {Zero blocks, Theorem~\ref{thm:zero}\\\textbf{C}(ii)};
\node[box] (count) at (5.2,-1.9) {Counting theorem\\Theorem~\ref{thm:inc-array}};
\node[box] (pairs) at (10.4,-1.9) {Matching upper pair count\\Proposition~\ref{prop:res-collision-upper}};
\node[box] (norm) at (0,-4.1) {Entropy frame\\Proposition~\ref{prop:frame},\\Theorems~\ref{thm:I}, \ref{thm:J}, \ref{thm:addpisot}, \ref{thm:K}\\\textbf{C}(i), \textbf{D}, \textbf{E}};
\node[box] (lower) at (5.2,-4.1) {Void and collision bounds\\Proposition~\ref{prop:arith-interface}(i),(iii)\\\textbf{B}(i)};
\node[box] (law) at (10.4,-4.1) {Poisson heights, carry laws\\Theorems~\ref{thm:res-digits}, \ref{thm:res-general}, \ref{thm:additive-shift}\\\textbf{A}, \textbf{B}(ii), \textbf{C}};
\draw[link] (sieve)--(model);
\draw[link] (sieve)--(zero);
\draw[link] (model.south west)--(norm.north east);
\draw[link] (model)--(count);
\draw[link] (as)--(pairs);
\draw[link] (model.east)--(pairs.north west);
\draw[link] (count)--(lower);
\draw[link] (count.east)--(law.north west);
\draw[link] (pairs)--(law);
\end{tikzpicture}
\caption{The dependencies of the main theorems (bold letters). The
lower bounds use the middle column alone. The upper pair estimate
gives the finite Poisson laws, which pass to natural word frequencies
after the carry transfer. The normality proofs use the same prime
model in the entropy frame; the zero blocks need only the sieve.}
\label{fig:proof}\label{fig:resonant-dependencies}
\end{figure}

%% file: sections/arithmetic_framework.tex
\section{Coefficients and the entropy method}\label{sec:frame}

The common entropy criterion for
Theorems~\ref{thm:main-multiplicative}, \ref{thm:main-pisot}
and~\ref{thm:main-profile} treats digit words and torus itineraries;
later sections supply the local atom bounds. Throughout, $B\ge2$
is an integer, $u:\mathbb N\to\mathbb Z$ satisfies $|u(n)|=O(n^C)$,
unsubscripted logarithms are natural, and entropies are in bits.

\subsection{Words and deficits}
Put $\alpha=\sum_{n\ge1}u(n)B^{-n}$ and
$X_m=\sum_{j\ge1}u(m+j)B^{-j}$, so that $B^m\alpha\equiv X_m\pmod1$. The
circle word of length $\ell$ after position $m$ is
$\Xi_\ell(m)=\lfloor B^\ell\{X_m\}\rfloor\in\{0,\dots,B^\ell-1\}$.
This is the digit word for $\alpha\ge0$; for $\alpha<0$, reflection
$x\mapsto-x$ gives the digits of $|\alpha|$. It preserves Lebesgue
measure and hence normality; Lemma~\ref{lem:res-digit-reflection}
transfers atomless word laws. For real $Y\ge1$ put
$P_Y=\Z\cap(Y,2Y]$, let $H_r(Y)$ be the entropy of $\Xi_r(m)$
for uniform $m\in P_Y$, and
\[
 \delta_r(Y)=1-\frac{H_r(Y)}{r\log_2B}\ \ge0 .
\]
By Lemma~\ref{lem:deficit}, $\alpha$ is normal in base $B$ if and only if
$\delta_r(Y)\to0$ as $Y\to\infty$ for every fixed $r$. We use
(Lemma~\ref{lem:entropytools}):
\begin{enumerate}[label=\textup{(E\arabic*)},leftmargin=*]
\item an integer variable $V$ with $\E|V-c|\le m$ for some integer $c$ has
$H(V)\le\log_2(1+m)+3$;
\item two laws at total variation distance at most $\epsilon\le1/2$ on an
alphabet of size $A$ have entropies differing by at most
$h_2(\epsilon)+\epsilon\log_2A\le1+\epsilon\log_2A$, where $h_2$ is the
binary entropy function.
\end{enumerate}

\subsection{Coefficient classes}
We use the following coefficient classes.
\begin{itemize}[leftmargin=*]
\item $\mathcal M_a$, for an integer $a\ge2$: $g(n)=\prod_pG(v_p(n))$ with
$G:\Z_{\ge0}\to\Z_{\ge0}$, $G(0)=1$, $G(1)=a$ and
$G(v)\le K_*^v$ for every $v\ge0$ and some fixed $K_*\ge2$. Examples: $a^{\omega(n)}$ and
$a^{\Omega(n)}$; $\tau(n)$ ($a=2$); $d_k(n)$ ($a=k$); $\tau(n^2)$ ($a=3$);
$\mu_{\rm Mob}^2(n)a^{\omega(n)}$.
\item $\mathcal M^\sharp(a_1,\ldots,a_r)$, for fixed integers
$a_i\ge2$: fix a finite set of primes $S_0$ and disjoint prime sets
$\mathcal P_i$ outside $S_0$. Their union $\mathcal P_0$ is the set of
\emph{active} primes. For $p\notin S_0$ let
$G_p:\Z_{\ge0}\to\Z_{\ge0}$ satisfy $G_p(0)=1$,
$G_p(1)=a_i$ on $\mathcal P_i$, and $G_p(1)=1$ off $\mathcal P_0$.
For $p\in S_0$ let $H_p:\Z_{\ge0}\to\Z$ with $H_p(0)\ne0$.
Require fixed $K_*\ge\max_i a_i$ and $C_p\ge1$ such that
\[
 G_p(v)\le K_*^v\quad(p\notin S_0),\qquad
 |H_p(v)|\le C_pK_*^v\quad(p\in S_0),\qquad v\ge0.
\]
Put
\[
 g(n)=\prod_{p\in S_0}H_p(v_p(n))\prod_{p\notin S_0}G_p(v_p(n)),\qquad
 A_i(x)=\sum_{\substack{p\le x\\p\in\mathcal P_i}}\frac1p,\quad
 A(x)=2+\sum_i A_i(x),
\]
and require $A(x)\to\infty$.
Write $\mathcal M^\sharp$ when the values are understood, and
$\mathcal M_a^*=\mathcal M^\sharp(a)$ for one value.
Put $C_*=\prod_{p\in S_0}H_p(0)\ne0$ and $C_0=\prod_{p\in S_0}C_p$;
empty products are $1$. These local products need not be normalized
at $n=1$. The class $\mathcal M_a$ is the special case
$S_0=\varnothing$, all primes active, and $G_p=G$.
For the one-value class, Section~\ref{subsec:res-partial} uses the
stronger hypothesis
\begin{equation}\label{class:active-mertens}
 \sum_{\substack{p\le x\\p\in\mathcal P_0}}\frac1p
 =\kappa_0\log\log x+O(1)\qquad(x\ge3),\qquad \kappa_0>0.
\end{equation}
\item $\mathcal A$: $u(n)=\psi(f(n))$ with $f=\omega$ or $f=\Omega$ and
$\psi:\Z_{\ge0}\to\Z$, $|\psi(x)|\le C_\psi2^{x}$.
\end{itemize}
For $\mathcal M^\sharp$ use its fixed $K_*$ and put $C_u=C_0$
(so $C_u=1$ for $\mathcal M_a$); for $\mathcal A$ put $K_*=2$
and $C_u=C_\psi$. In either case
$|u(n)|\le C_uK_*^{\Omega(n)}$. The tail exponent is
$\eta_0=\log(3/2)/\log K_*$ for $\mathcal M^\sharp$ and $\eta_0=1$ for $\mathcal A$.
Thus $0<\eta_0\le1$ and
\begin{equation}\label{tail:eta}
 |u(n)|^{\eta_0}\le C_u^{\eta_0}\,2^{\Omega(n)},\qquad |u(n)|\le C_un^{C} .
\end{equation}

\subsection{One sample, many words}
For slowly growing $D$, sample $n\in(DY,2DY]$ and read words after
$m_d=\lceil n/d\rceil$, $D/2<d\le D$. Their coefficient at $j$
depends on the prime factors of $n+t_d+dj$, where $0\le t_d<d$ and
$d\mid n+t_d$. Small-prime residues fix $t_d$ and the small local
factors; middle-prime counts couple to independent Poisson variables;
the other factors form a common remainder $W$.

The multiplication-table estimate makes the useful offsets sparse,
so $H(W)$ is small relative to total word length. Many sites belong
to only one dilation. There an additive coefficient retains uncertainty
in a prime count, and a multiplicative coefficient in a size-class
location. Lemma~\ref{lem:cross} converts a model atom bound $2^{-G}$
into actual entropy at least $\E G-H(W)$, without assuming $W$
independent. Proposition~\ref{prop:frame} transfers this almost full
entropy to every fixed word length at the original scale, also for
Pisot torus itineraries. Appendix~\ref{app:normality-frame} proves
the common sampling, tail, remainder and transfer estimates.

%% file: sections/counting_example.tex
\subsection{A model example}\label{sec:example}
For $\alpha_2(\omega)$, the word after position $m$ is read from
$\sum_{j\ge1}\omega(m+j)2^{-j}$ modulo one. A single prime-factor
count has fluctuations of order $\sqrt{\log\log m}$, but this alone
does not control a word: neighboring coefficients and carries are
coupled. The useful sample reads many words at once, at
$m_d=\lceil n/d\rceil$. Writing
$n+t_d+dj=d(m_d+j)$, with $t_d=dm_d-n$, identifies the shared
source offsets. Once the small-prime residue is fixed, the central
prime-factor counts at these offsets have the independent model of
Lemma~\ref{lem:model}. The omitted prime information is retained,
with its entropy charged only at offsets actually read.

A site belonging to only one dilation can then reveal many possible
values without disturbing the other words. Lemma~\ref{lem:tower}
turns separated possible contributions into a small word atom, and
Proposition~\ref{prop:frame} subtracts the entropy cost of the
remainder. Truncation pays for the carries. The resulting word
entropy approaches its maximum; Lemma~\ref{lem:deficit} turns this
into normality. The same separation is achieved by exchanges of
size classes for multiplicative coefficients.

%% file: sections/binary_digit_laws.tex
\section{Resonant heights and digit laws}\label{sec:binary}
\label{sec:resonant-law}

A law of resonant arithmetic heights, carried to digits, proves
Theorem~\ref{thm:main-binary} (Corollary~\ref{cor:bindigits}) and
the dependent-base laws of Theorem~\ref{thm:main-multiplicative}
(Theorem~\ref{thm:res-general}). Lemmas~\ref{lem:model}
and~\ref{lem:erdos} verify one counting interface with lower bounds
at every scale; Theorem~\ref{thm:AS} supplies the matching pair
upper bound. Integer marks come first, then finite auxiliary marks
encoding arbitrary local values.

\subsection{Heights, local data and collision counts}
\label{subsec:res-setting}

Fix integers $c\ge2$ and $\mathsf r,\mathsf t\ge1$, and put
\[
 B=c^{\mathsf r},\qquad a=c^{\mathsf t},\qquad
 g_0=\gcd(\mathsf r,\mathsf t),\qquad
 \mathsf r'=\mathsf r/g_0,\quad \mathsf t'=\mathsf t/g_0.
\]
The integers $\mathsf r,\mathsf t$ are fixed throughout every scale
limit.  The letter $t$, without the sans-serif font, will also denote
a source offset in the arithmetic construction.

\begin{definition}[Pure local factors]\label{def:res-pure}
Let $S_0$ be a finite set of primes.  Consider the integer coefficients
\[
 g(n)=\prod_{p\in S_0}H_p(v_p(n))
          \prod_{p\notin S_0}G_p(v_p(n)),
 \qquad G_p(0)=1,\quad G_p(1)=a,\quad H_p(0)\ne0 .
\]
They are called $c$-pure here if every nonzero local value has a
factorization
\[
 G_p(v)=c^{e_p(v)}u_p(v)\quad\hbox{or}\quad
 H_p(v)=c^{e_p(v)}u_p(v),
 \quad e_p(v)\in\mathbb Z_{\ge0},\quad u_p(v)\in\mathbb Z,\quad (u_p(v),c)=1,
\]
and, for one fixed $C\ge1$,
\[
 e_p(v)\le Cv\ (p\notin S_0),\qquad
 e_p(v)\le e_p(0)+Cv\ (p\in S_0),\qquad
 |u_p(v)|\le C(1+v)^C .
\]
At a zero local value set $e_p(v)=u_p(v)=0$.  Outside $S_0$ set
$e_p(0)=0,u_p(0)=1$; in particular
$e_p(1)=\mathsf t,u_p(1)=1$ there.
\end{definition}

Keep the notation of Definition~\ref{def:res-pure}. Let
$\mathcal P_0$ be a set of primes outside $S_0$ satisfying
\eqref{class:active-mertens} with $\kappa_0>0$.
For \emph{partially active pure data} change only the first
values at the non-exceptional primes in that definition to
\begin{equation}\label{eq:partial-data}
 G_p(1)=a^{\ind_{\{p\in\mathcal P_0\}}}\qquad(p\notin S_0).
\end{equation}

Higher-prime-power signs and zeros are allowed. Finite auxiliary
marks later handle arbitrary local factors in $\mathcal M_a^*$
when every prime outside $S_0$ is active;
Section~\ref{subsec:res-partial} treats partially active pure data.
Nonresonant bases retain the hypotheses of $\mathcal M_a^*$
(Section~\ref{sec:frame}).

Put
\[
 A_0=\sum_{p\in S_0}e_p(0).
\]
Define
\begin{align*}
 \varkappa(n)&=\sum_{p\in S_0}e_p(v_p(n))
           +\sum_{\substack{p\notin S_0\\p\mid n}}e_p(v_p(n)),
 \\
 U(n)&=\prod_{p\in S_0}u_p(v_p(n))
           \prod_{\substack{p\notin S_0\\p\mid n}}u_p(v_p(n)).
\end{align*}
These definitions are global, including local zeros.  They give
\[
 g(n)=c^{\varkappa(n)}U(n),\qquad 0\le \varkappa(n)\le A_0+C\Omega(n).
\]
The support is $\{n:U(n)\ne0\}$, and $U$ is coprime to $c$ on it.
The function $\varkappa-\varkappa(1)$ is additive and $U/U(1)$ is multiplicative
on coprime arguments; $U(1)\ne0$.  Keeping these constant factors
is necessary when some $H_p(0)\ne1$.

For a source $n$ in the support define its height and subcell by
\[
 \mathsf h(n)=n-\left\lfloor\frac{\varkappa(n)}{\mathsf r}\right\rfloor,
 \qquad
 \rho(n)=\varkappa(n)-\mathsf r
              \left\lfloor\frac{\varkappa(n)}{\mathsf r}\right\rfloor
          \in\{0,\ldots,\mathsf r-1\},
 \qquad W(n)=U(n)c^{\rho(n)}.
\]
The identity
\begin{equation}\label{eq:res-normalform}
 \alpha_B(g)=\sum_{n\ge1}g(n)B^{-n}
       =\sum_{n:\,U(n)\ne0}W(n)B^{-\mathsf h(n)}
\end{equation}
is exact.  All series here converge absolutely, because the local
growth assumptions imply $|g(n)|\le C_g n^{C_g}$ for some $C_g$.

The source phase is
\begin{equation}\label{eq:res-phase}
 \phi(n)=(\varkappa(n)-\mathsf r n)\bmod\mathsf t .
\end{equation}
Two sources have the same height and subcell precisely when
\[
 \varkappa(n')-\varkappa(n)=\mathsf r(n'-n).
\]
Every source in a subcell $(h,\rho)$ therefore has phase
$(\rho-\mathsf r h)\bmod\mathsf t$.  The dependence on $h$ has
period $\mathsf t'$, not necessarily $\mathsf t$.

Fix an integer $R\ge1$.  For a unit
$\gamma\in(\mathbb Z/B^R\mathbb Z)^\times$ and
$\phi\in\mathbb Z/\mathsf t\mathbb Z$, let
\[
 \pi_{\gamma,\phi}
 =d\{n:U(n)\ne0,\ U(n)\equiv\gamma\pmod{B^R},\
                         \phi(n)=\phi\}.
\]
Here $d$ is the elementary natural density of local-data sets;
height-count and digit laws are proved later.
For a nonzero integer $u$ coprime to $c$ also put
\[
 \pi^\infty_{u,\phi}
 =d\{n:U(n)=u,\ \phi(n)=\phi\},\qquad
 \delta=d\{n:U(n)\ne0\}.
\]

\begin{lemma}[Densities and the mark moment]\label{lem:res-local-densities}
All these densities exist,
\[
 \pi_{\gamma,\phi}
   =\sum_{\substack{u\ne0,\ (u,c)=1\\u\equiv\gamma\ (B^R)}}
                     \pi^\infty_{u,\phi},\qquad
 \sum_{u,\phi}\pi^\infty_{u,\phi}=\delta>0,
 \qquad
 \sum_{u,\phi}|u|\pi^\infty_{u,\phi}<\infty.
\]
Moreover, for all $x\ge1$,
\[
 \sum_{n\le x}|U(n)|\le C_U x
\]
with a constant depending only on the fixed local data.
\end{lemma}
\begin{proof}
Outside $S_0$, a prime of valuation one contributes zero to $\varkappa$
modulo $\mathsf t$ and one to $U$.  Fix a prime cutoff $P_1$ containing
$S_0$ and cap its valuations at a fixed integer $k$.  After excluding
a square of a prime above $P_1$ and a valuation above $k$ below
$P_1$, the support, mark, and phase are periodic functions of $n$.
A period can be chosen divisible by $\mathsf t$ and by
$\prod_{p\le P_1}p^{k+1}$.  For every $x$ the excluded set has
cardinality at most
\[
 x\left(\sum_{p>P_1}p^{-2}
                 +\sum_{p\le P_1}p^{-k-1}\right).
\]
Let $x\to\infty$ at fixed cutoffs, then $P_1\to\infty$, then
$k\to\infty$. This gives all finite local-test densities.
The excluded-set bound also makes exact marks tight, proving the
displayed decomposition and total mass. Squarefree integers avoiding
$S_0$ have positive density and lie in the support, so $\delta>0$.

For the uniform moment bound, outside $S_0$ majorize
$|u_p(v)|$ by
\[
 A_p(v)=\max_{0\le j\le v}|u_p(j)|.
\]
Then $A_p(0)=A_p(1)=1$, the increments
$b(p^v)=A_p(v)-A_p(v-1)$ are nonnegative for $v\ge1$, and
$b(p)=0$.  At the finitely many exceptional primes use the same
construction after division by the positive value $A_p(0)$.
The product of the resulting monotone majorants is
$C_1\sum_{d\mid n}b(d)$ with $b$ nonnegative and multiplicative.
The polynomial local bound gives
\[
 \sum_{d\ge1}\frac{b(d)}d
 =\prod_p\left(1+\sum_{v\ge1}\frac{b(p^v)}{p^v}\right)<\infty;
\]
outside $S_0$ each nonconstant local contribution is $O_C(p^{-2})$,
and each exceptional local series converges.  Counting multiples
of $d$ proves the prefix bound.  Applying it to finitely many
exact mark classes and taking their density limits gives the
finite first moment of the density distribution.
\end{proof}

The subcell intensities and the unordered collision constants are
\begin{equation}\label{eq:res-intensity}
 \lambda_{\rho,\gamma}(h)
    =\frac{\mathsf t}{\mathsf r}
       \pi_{\gamma,\,(\rho-\mathsf r h)\bmod\mathsf t},
 \qquad
 \Gamma_\gamma=\frac{\mathsf t}{2\mathsf r}
                        \sum_{\phi\bmod\mathsf t}\pi_{\gamma,\phi}^2 .
\end{equation}
The average total intensity of a height is $\delta$:
\[
 \frac1{\mathsf t'}\sum_{h\bmod\mathsf t'}
       \sum_{\rho=0}^{\mathsf r-1}\sum_\gamma
                   \lambda_{\rho,\gamma}(h)=\delta.
\]
Indeed, for each $\rho$, as $h$ traverses one period the phase
traverses the residues congruent to $\rho$ modulo $g_0$ once.
Each such congruence class occurs $\mathsf r'$ times among the
$\rho$'s.  The resulting factor
$(\mathsf t/\mathsf r)(\mathsf r'/\mathsf t')$ is one.

For $u>1$ define
\begin{equation}\label{eq:res-collision}
 C_\gamma(u)=\frac1u\#\left\{
 \begin{array}{l}
 u<n<n'\le2u:\ U(n),U(n')\ne0,\\
 U(n)\equiv U(n')\equiv\gamma\pmod{B^R},\\
 \varkappa(n')-\varkappa(n)=\mathsf r(n'-n)
 \end{array}\right\}.
\end{equation}
This counts unordered pairs by their sources. Let $N_{2,\gamma}(x)$
count the same pairs with $1\le n<n'\le x$. For $u>1$,
\[
 N_{2,\gamma}(2u)-N_{2,\gamma}(u)=uC_\gamma(u)+O_g(\log^2(2u)).
\]
The error counts pairs with $n\le u<n'\le2u$. Their gap is at most
$\varkappa(n')/\mathsf r\ll_g\log(2u)$.
With
\[
 D(Y)=\left\lfloor
      \exp\sqrt{\log\log\log Y}\right\rfloor,\qquad
 M=\#\{d:D/2<d\le D\},
\]
the relevant positive excess at an output scale $Y$ is
\begin{equation}\label{eq:res-excess}
 \operatorname{Ex}_R(Y)=
 \frac1M\sum_{D/2<d\le D}\ \sum_\gamma
             \bigl(C_\gamma(DY/d)-\Gamma_\gamma\bigr)_+ .
\end{equation}
The locations $DY/d$ in this definition are part of the hypothesis
of the counting theorem. For convergence through all scales, equivalent
criteria are given in Corollary~\ref{cor:res-natural-conditional}.

Finally, for integer $m$ and $j\ge1$ put
\[
 N_{j,\rho,\gamma}(m)=
 \#\{n\ge1:U(n)\ne0,\ \mathsf h(n)=m+j,\
                  \rho(n)=\rho,\ U(n)\equiv\gamma\pmod{B^R}\}.
\]
The arithmetic interface below gives their joint laws, conditionally
on $m\bmod\mathsf t'$.  For $\omega$ and the two maps
$n\pm\omega(n)$, the unmarked intensity is one.  For
$n-v_2(\tau(n))$ the marks are the odd parts of $\tau(n)$, and
the intensities are their densities.  These are three separate
laws; we do not consider the joint law of the three maps.

\subsection{The counting mechanism}
In Theorem~\ref{thm:inc-array} (Appendix~\ref{sec:inc-array}), cells
are target heights with optional subcells and marks; each source
hits at most one cell of a finite window. Arithmetic source labels
determine the intensities, which need not equal the product-reference
means. Small entropy, conditional hit probabilities and co-degree
give collision and void lower bounds. A matching pair upper bound
gives independent Poisson windows, with an absolute conditional
characteristic-function error stable under bounded sampling changes.
Voids use a stopped change of measure without a pair upper bound.

\subsection{The arithmetic interface}
\label{subsec:arith-interface}

Fix the data of Definition~\ref{def:res-pure} and
\eqref{eq:res-intensity}--\eqref{eq:res-excess} before the scale
limit; in particular $\varkappa(n)\le A_0+C\Omega(n)$ even if
$H_p(0)\ne1$. Constants may depend on these data; a subscript $R$
also permits dependence on mark modulus and window size.
The proof uses Lemmas~\ref{lem:model}, \ref{lem:erdos}
and~\ref{lem:res-local-densities}, elementary Poisson bounds, and
Theorem~\ref{thm:inc-array}, including part~(ii). The larger modulus
is checked against the model hypotheses below;
Lemma~\ref{lem:rest} is used only with its stated modulus.

For the two unmarked maps put, separately for each
$\sigma\in\{-1,1\}$,
\[
 h^\omega_\sigma(n)=n+\sigma\omega(n),\qquad
 C^\omega_\sigma(u)=\frac1u
   \#\{u<n<n'\le2u:h^\omega_\sigma(n)=h^\omega_\sigma(n')\},
\]
and
\[
 \operatorname{Ex}^\omega_\sigma(Y)
 =\frac1M\sum_{D/2<d\le D}
              \bigl(C^\omega_\sigma(DY/d)-\tfrac12\bigr)_+.
\]
Their single target intensity is one. Write $N^\omega_{2,\sigma}(x)$
for the corresponding count of pairs $1\le n<n'\le x$. The minus case is also the
specialization $\mathsf r=\mathsf t=1$, $\varkappa=\omega$, $U=1$ of the
resonant construction.  The plus case will be checked with its own
sign; we do not consider the joint law of different maps.

\begin{proposition}[The arithmetic counting interface]
\label{prop:arith-interface}\label{thm:res-local}\label{cor:omega-void-local}
Fix fully or partially active pure data with $\kappa_0>0$.
The following statements hold.
\begin{enumerate}
\item[\textup{(i)}]
For every fixed $R$ and unit class $\gamma\bmod B^R$, as $Y\to\infty$
through all real scales,
\begin{equation}\label{eq:arith-collision-lower}
 \frac1M\sum_{D/2<d\le D}C_\gamma(DY/d)
       \ge\Gamma_\gamma-o_R(1).
\end{equation}
For each unmarked map, replace $C_\gamma$ by $C^\omega_\sigma$
and $\Gamma_\gamma$ by $1/2$ in this inequality.
These bounds also hold for the mean over $(1-\eta)D<d\le D$,
with error $o_{R,\eta}(1)$ for each fixed $0<\eta<1/4$. Moreover,
\[
 \liminf_{x\to\infty} N_{2,\gamma}(x)/x\ge\Gamma_\gamma,\qquad
 \liminf_{x\to\infty} N^\omega_{2,\sigma}(x)/x\ge\tfrac12
 \quad(\sigma=\pm1).
\]

\item[\textup{(ii)}]
Fix $R$.  Along any scales $Y\to\infty$ for which
$\operatorname{Ex}_R(Y)\to0$, and for each
$b\in\mathbb Z/\mathsf t'\mathbb Z$, choose $m$ uniformly from
$(Y,2Y]\cap(b+\mathsf t'\mathbb Z)$.
Then
\[
 (N_{j,\rho,\gamma}(m))_{
   1\le j\le R,\ 0\le\rho<\mathsf r,\ \gamma\bmod B^R}
\]
converges jointly to independent Poisson variables with means
$\lambda_{\rho,\gamma}(b+j)$, with $\gamma$ running over the unit
classes.
Without conditioning on $m\bmod\mathsf t'$, the limit is the equal
mixture of these $\mathsf t'$ laws.
If the excess hypothesis holds for every fixed $R$ on the same set
of scales, the conclusion holds there for all fixed windows.

For either fixed $\sigma$, the condition
$\operatorname{Ex}^\omega_\sigma(Y)\to0$ gives independent
$\operatorname{Pois}(1)$ limits for the numbers of preimages of
$m+1,\ldots,m+R$ under $h^\omega_\sigma$, with $m$ uniform in
$(Y,2Y]$.
The scale hypotheses are used separately for the maps.
In each case it suffices that the corresponding mean excess,
with the positive parts omitted, have limsup at most zero along
the chosen scales.

\item[\textup{(iii)}]
Let
\[
 Z_g(Y)=\frac1Y\#\{Y<m\le2Y:
       \mathsf h(n)\ne m\text{ for every }n\text{ with }U(n)\ne0\}.
\]
Then, through all real scales,
\begin{equation}\label{eq:arith-merged-void}
 Z_g(Y)\ge e^{-\delta}-o(1).
\end{equation}
The corresponding set of empty heights has lower natural density
at least $e^{-\delta}$.
For each of the two unmarked maps $h^\omega_\sigma$, the same
assertions hold with $\delta=1$.
\end{enumerate}
The unmarked conclusions also hold for
$h^f_\sigma(n)=n+\sigma f(n)$, $\sigma=\pm1$, whenever $f$ is a
nonnegative integer-valued additive function with $f(p)=1$ and
$f(p^v)\le Cv$ for one fixed $C$. Its collision and excess counts
are defined by replacing $\omega$ by $f$ above. The two signs are
separate laws. Parts \textup{(i)} and \textup{(iii)} use no upper
pair bound or two-point correlation theorem.
\end{proposition}

The proof is given in Appendix~\ref{app:proof-arithmetic-counting}.

\subsection{Two-point correlations}
\label{subsec:res-correlation-input}
Write $e(v)=\exp(2\pi i v)$ and
\[
 M(g;Z,Q)=\inf_{\substack{|t|\le Z,\ q\le Q\\\chi\ ({\rm mod}\ q)}}
 \sum_{p\le Z}\frac{1-\operatorname{Re}(g(p)\overline{\chi(p)}p^{-it})}{p}.
\]
Appendix~\ref{app:AS} proves Theorem~\ref{thm:AS} for natural
averages, including progressions and partial activity, using the
prime-distance bounds of Appendix~\ref{app:proof-prime-distance} and
Proposition~\ref{prop:partial-import}.

Theorem~\ref{thm:AS} gives an error $C e^{-a\sqrt\lambda}$,
$\lambda=\log\log X$, uniformly for an arbitrary $1$-bounded
multiplicative second factor, first factors with $g_1(p)=e(\vartheta)$
on $\lambda^A<p\le X^2$ ($A\ge1$ fixed) and
$\|\vartheta\|\ge\lambda^{-1/4}/2$, other
local values in the closed unit disk, and moduli and distinct shifts
up to $e^{a\sqrt\lambda}$.
It holds on prefixes and dyadic intervals for every
$\sqrt X\le u\le X$. The fully active case has absolute constants.
The collision proof uses modulus one; fixed-gap asymptotics also
use growing progressions. The hypothesis at half activity is given
separately by Proposition~\ref{prop:half-import}.

\paragraph{A sufficient correlation hypothesis.}
\label{par:log-correlation-contract}
For the one-frequency collision calculation and its pure digit
laws, including each fixed finite encoding, the following weaker
prefix estimate is sufficient. Fix $A\ge1$ and a prime set
$\mathcal P_0$ satisfying \eqref{class:active-mertens} with
$\kappa_0>0$. Put $\lambda_Z=\log\log Z$.
Uniformly for $1\le h\le\lceil2\lambda_Z^2\rceil$, for
$\|\vartheta\|\ge\tfrac12\lambda_Z^{-1/4}$, and for $1$-bounded
multiplicative functions with
\[
 g_1(p)=e(\vartheta\ind_{p\in\mathcal P_0}),\qquad
 g_2(p)=e(-\vartheta\ind_{p\in\mathcal P_0})
 \quad(\lambda_Z^A<p\le2Z),
\]
require the following estimate:
\begingroup\renewcommand*{\theHequation}{unique-H-natural-correlation}
\begin{equation}\tag{$\mathsf H_{\rm nat}$}\label{hyp:log-correlation}
 \frac1Z\left|\sum_{1\le n\le Z}g_1(n+h)g_2(n)\right|
       =o(\lambda_Z^{-2}).
\end{equation}\endgroup
The values at the remaining primes and at higher prime powers are
arbitrary in the closed unit disk, including zero. The uniform
threshold depends only on $A,\kappa_0$, the error bound in
\eqref{class:active-mertens}, and the prescribed accuracy; at half
density it also depends on the onset of the distance hypothesis.
For $\kappa_0\ne1/2$ this follows from Theorem~\ref{thm:AS};
for $\kappa_0=1/2$ it follows under the distance hypothesis of
Proposition~\ref{prop:half-import}(i). Both results in fact allow
an arbitrary second factor. Extending the first prime prescription
above $2Z$ leaves this prefix unchanged. The one-frequency
reduction is given in
\hyperref[app:log-correlation-contract]{Appendix~\ref*{app:correlations}}.
The two-frequency nonlinear shift argument uses the stronger
arbitrary-second-factor form of Theorem~\ref{thm:AS}.

\subsection{The collision asymptotic at every scale}
\label{subsec:res-collision-upper}

We first bound the source-interval count \eqref{eq:res-collision},
then the dilation average \eqref{eq:res-excess} required by the interface.

\begin{proposition}[The collision asymptotic at every scale]
\label{prop:res-collision-upper}
Fix fully or partially active pure data and $R\ge1$. Assume either
$\kappa_0\ne1/2$, or the distance hypothesis in
Proposition~\ref{prop:half-import}(i). With the constants in
\eqref{eq:res-intensity},
\begin{equation}\label{eq:res-collision-integrated}
 G_R(u):=\sum_{\gamma\in(\mathbb Z/B^R\mathbb Z)^\times}
             |C_\gamma(u)-\Gamma_\gamma|\longrightarrow0
 \qquad(u\to\infty\hbox{ through all real values}).
\end{equation}
For every fixed dataset and every fixed resolution one may therefore
use the full set of output scales
\begin{equation}\label{eq:res-good-scale-measure}
 \mathcal Y=[2,\infty).
\end{equation}
At those scales the full dilation mean satisfies
\begin{equation}\label{eq:res-absolute-excess}
 \frac1M\sum_{D/2<d\le D}\sum_\gamma
       |C_\gamma(DY/d)-\Gamma_\gamma|\longrightarrow0
       \qquad(Y\to\infty\hbox{ through all real values}).
\end{equation}
In particular, $\operatorname{Ex}_R(Y)\to0$ through all scales.
The same assertion, with limit $1/2$, holds for each $n\pm f(n)$
in the unmarked class of Proposition~\ref{prop:arith-interface}.
Every fixed auxiliary truncation
is covered; the estimate is for fixed data and a fixed resolution,
without uniformity in either.
\end{proposition}

The proof is given in Appendix~\ref{app:proof-collisions}.

\subsection{The circle law and its digit frequencies}
\label{subsec:res-digits}

Fix the pure data of Definition~\ref{def:res-pure}.  For each phase
$\psi\in\mathbb Z/\mathsf t'\mathbb Z$, let
\[
 P_{j,\rho,u}^{(\psi)}
 \sim\operatorname{Pois}\left(
       \frac{\mathsf t}{\mathsf r}
       \pi^\infty_{u,\,(\rho-\mathsf r(\psi+j))\bmod\mathsf t}
                         \right)
 \quad(j\ge1,\ 0\le\rho<\mathsf r,\ (u,c)=1,\ u\ne0)
\]
be independent.  Define
\begin{equation}\label{eq:res-circle-model}
 S_j^{(\psi)}=\sum_{\rho,u}uc^\rho P_{j,\rho,u}^{(\psi)},
 \qquad
 T_\psi=\sum_{j\ge1}S_j^{(\psi)}B^{-j},\qquad
 \mu_\psi=\mathcal L(\{T_\psi\}).
\end{equation}
Each column has finite total Poisson intensity.  The mark moment in
Lemma~\ref{lem:res-local-densities} makes the series absolutely
convergent almost surely and in $L^1$.  This defines the carry model used below.

\begin{lemma}[Signs and word cylinders]\label{lem:res-digit-reflection}
For $\alpha\in\mathbb R$ let $\mathcal R_\alpha\nu=\nu$ if
$\alpha\ge0$, and $\mathcal R_\alpha\nu=\iota_*\nu$ otherwise,
where $\iota(x)=-x$ on $\mathbb R/\mathbb Z$.
Any weak empirical circle limit $\nu_\psi$ for $\{B^m\alpha\}$,
on specified scales and a fixed position phase, becomes
$\mathcal R_\alpha\nu_\psi$ for $\{B^m|\alpha|\}$ with the same
normalization. This also holds for natural empirical limits.
If $\nu_\psi$ is atomless, the frequency of a word $w$ is
$(\mathcal R_\alpha\nu_\psi)(I_w)$. For $\alpha<0$ this equals
$\nu_\psi(I_{w^\complement})$, where each digit $d$ is replaced by
$B-1-d$. Reflection preserves atomlessness and Lebesgue measure, and
$\widehat{\iota_*\nu}(h)=\widehat\nu(-h)=\overline{\widehat\nu(h)}$.
\end{lemma}
\begin{proof}
For negative $\alpha$, the finite empirical measures satisfy the
pushforward identity exactly. Reflection is continuous on the circle.
The preimage of $I_w=[aB^{-r},(a+1)B^{-r})$ differs from
$I_{w^\complement}$ only at its endpoints, which have zero mass.
The Fourier identity is a change of variables.
\end{proof}

The circle laws in \eqref{eq:res-circle-model} retain the sign of
the original series.  For the declared digits of its absolute
value, put
\[
 \nu_\psi^{\rm dig}:=\mathcal R_{\alpha_B(g)}\mu_\psi.
\]

\begin{theorem}[Resonant digit law]\label{thm:res-digits}
The following conclusions hold as the scale tends to infinity
through all real values.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item For every phase $\psi$, the law of $\{B^m\alpha_B(g)\}$,
with $m$ uniform in $(Y,2Y]$ and $m\equiv\psi\pmod{\mathsf t'}$,
converges weakly to $\mu_\psi$ as $Y\to\infty$.
All fixed windows and mark resolutions are covered.
\item Each $\mu_\psi$ is atomless and has a nonzero first Fourier
coefficient. In particular, $\alpha_B(g)$ is not normal in base $B$.
\item If $w$ is any fixed base-$B$ word and $I_w$ is its half-open
cylinder interval, its natural frequency in the digits of
$|\alpha_B(g)|$ satisfies
\[
 \lim_{X\to\infty}
 \frac{\mathsf t'}X
 \sum_{\substack{1\le m\le X\\m\equiv\psi\ (\mathsf t')}}
       \ind_{\{\{B^m|\alpha_B(g)|\}\in I_w\}}
       =\nu_\psi^{\rm dig}(I_w).
\]
Consequently its unrestricted natural frequency is
$\mathsf t'^{-1}\sum_\psi\nu_\psi^{\rm dig}(I_w)$.
\end{enumerate}
The two-point estimate enters through
Proposition~\ref{prop:res-collision-upper}. No effective rate of
convergence is proved.
\end{theorem}

\begin{proof}
For every fixed $R$, the collision proposition gives
$\operatorname{Ex}_R(Y)\to0$ at every scale; the interface gives
joint Poisson limits for the marked subcells.
Terms with $\mathsf h(n)\le m$ are integral; those with
$1\le\mathsf h(n)-m\le R$ are determined modulo one by $\rho(n)$
and $U(n)\bmod B^R$. Thus the finite-height sums converge to
\eqref{eq:res-circle-model} with the same mark residues.

We justify the removal of the height cutoff by an averaged
weighted estimate.  The inequality
$\mathsf h(n)\ge n-(A_0+C\log_2n)/\mathsf r$ implies
$n\le2\mathsf h(n)+C_2$ for all sources of sufficiently large
positive height, with a fixed $C_2$.
For $j>R$ the sources with
$Y+j<\mathsf h(n)\le2Y+j$ therefore lie below
$4Y+2j+C_2$.  By Lemma~\ref{lem:res-local-densities},
\begin{align}
 &\frac1Y\sum_{Y<m\le2Y}
       \sum_{\mathsf h(n)>m+R}|W(n)|B^{m-\mathsf h(n)}
       \notag\\
 &\qquad\le C_3\sum_{j>R}B^{-j}(1+j/Y)
 \ll_g B^{-R}\left(1+\frac{R+1}{Y}\right).
 \label{eq:res-weighted-tail}
\end{align}
A fixed phase costs at most $\mathsf t'$; the model tail is
$O_g(B^{-R})$. This is an average over starting positions, not a
uniform distant-column bound. Apply Lipschitz tests, let $Y\to\infty$
at fixed $R$, then $R\to\infty$, proving (i).

For an integer $k$, independence gives
\begin{equation}\label{eq:res-fourier}
 \widehat\mu_\psi(k)=
 \exp\left(
 \sum_{j\ge1}\sum_{\rho,u}
 \frac{\mathsf t}{\mathsf r}
 \pi^\infty_{u,\,(\rho-\mathsf r(\psi+j))\bmod\mathsf t}
      \bigl(e(kuc^\rho B^{-j})-1\bigr)\right).
\end{equation}
The exponent is absolutely convergent, since
$|e(v)-1|\le2\pi|v|$ and the mark moment is finite.
Its exponential at $k=1$ is nonzero.

For atomlessness choose a mark and phase with
$\pi^\infty_{u,\phi}>0$, possible since their countable sum is
$\delta>0$. Choose $0\le\rho<\mathsf r$ with $\rho\equiv\phi\pmod{g_0}$
and a positive $j_0$ solving
$\rho-\mathsf r(\psi+j_0)\equiv\phi\pmod{\mathsf t}$.
The columns $j_0+k\mathsf t'$ contain an independent component
that is a nonzero real multiple of $\sum_{k\ge1}P_kb^{-k}$,
where $b=B^{\mathsf t'}$ and the $P_k$ are independent Poisson
variables of a fixed positive mean. Put
$q=\max_{r\bmod b}\P(P_k\equiv r\pmod b)<1$.
For $\sum_{k=1}^LP_kb^{L-k}$ every point mass is at most $q^L$:
reduce modulo $b$, condition on the last $P_k$, and induct.
Conditioning on the infinite tail proves atomlessness as
$L\to\infty$. Nonzero scaling, reduction modulo one, and convolution
with the independent remaining contribution preserve it. This
argument applies to signed marks as well.

By reflection and the base-power transfer
(Lemmas~\ref{lem:res-digit-reflection} and~\ref{lem:normal-transfers}(b)),
normality would make $\{B^m\alpha_B(g)\}$ equidistributed on each
progression $m\equiv\psi\pmod{\mathsf t'}$, after a fixed initial
digit deletion. Its dyadic first Fourier mean would vanish,
contradicting (i) and $\widehat\mu_\psi(1)\ne0$.

Atomlessness makes word intervals continuity sets, so reflection
in (i) gives dyadic frequencies $\nu_\psi^{\rm dig}$.
The phase normalization costs $O(1/Y)$ because
$\mathsf t'\#\{Y<m\le2Y:m\equiv\psi\pmod{\mathsf t'}\}/Y
=1+O(1/Y)$. Apply Corollary~\ref{cor:inc-logfrequency} to the bounded
word indicator times $\mathsf t'$ and the phase indicator to get
(iii) at every prefix endpoint.
\end{proof}

\begin{lemma}[Full support and positive word frequencies]
\label{lem:res-full-support}
Let $(P_x)_{x\in\mathcal X}$ be independent Poisson variables on a
countable set, with means $\lambda_x\ge0$, and let $v_x\in\mathbb R$
satisfy $\sum_x\lambda_x\|v_x\|_{\mathbb R/\mathbb Z}<\infty$. Let
$\mu$ be the law of $\Theta=\sum_xP_xv_x\in\mathbb R/\mathbb Z$.
If $I$ is an open arc of length $|I|$ and $x_0$ satisfies
$\lambda_{x_0}>0$ and $0<|v_{x_0}|<|I|$, then
\[
 \mu(I)\ge\min_{0\le k\le K}
        e^{-\lambda_{x_0}}\frac{\lambda_{x_0}^k}{k!}>0,
 \qquad K=\lceil1/|v_{x_0}|\rceil .
\]
Consequently every $\mu_\psi$ in \eqref{eq:res-circle-model} charges
every open arc, and $\nu_\psi^{\rm dig}(I_w)>0$ for every base-$B$
word $w$ and every phase $\psi$. All conditional and unrestricted
natural word frequencies in
Theorem~\ref{thm:res-digits}\textup{(iii)} are therefore positive.
\end{lemma}

\begin{proof}
The series for $\Theta$ converges almost surely on the circle, since
$\E\sum_xP_x\|v_x\|_{\mathbb R/\mathbb Z}
=\sum_x\lambda_x\|v_x\|_{\mathbb R/\mathbb Z}<\infty$.
Put $v=v_{x_0}$ and $P=P_{x_0}$. Then $\Theta=vP+\Theta'$, where
$\Theta'$ is a function of the remaining variables and hence
independent of $P$. Replacing $(\Theta',v,I)$ by $(-\Theta',-v,-I)$
if necessary, let $v>0$, and let $I$ be the image of $(s,s+L)$ with
$v<L\le1$. Given $\theta\in\mathbb R/\mathbb Z$, take its
representative $y\in(s-1,s]$ and the least integer $k\ge0$ with
$y+kv>s$. Then $k\ge1$, $y+kv\le s+v<s+L$ and $(k-1)v\le s-y<1$,
so that $\theta+kv\in I$ and $k\le K$. Hence the events
$\{\Theta'+kv\in I\}$, $0\le k\le K$, cover the sample space, and
\[
 \mu(I)=\sum_{k\ge0}\P(P=k)\,\P(\Theta'+kv\in I)
 \ge\min_{0\le k\le K}\P(P=k)\sum_{k=0}^{K}\P(\Theta'+kv\in I)
 \ge\min_{0\le k\le K}\P(P=k).
\]
In \eqref{eq:res-circle-model} the index set consists of the cells
$(j,\rho,u)$, with $v_x=uc^\rho B^{-j}$; the summability follows from
the mark moment in Lemma~\ref{lem:res-local-densities}. Choose
$u,\phi,\rho$ and $j_0$ as in the proof of atomlessness in
Theorem~\ref{thm:res-digits}. The cells
$(j_0+k\mathsf t',\rho,u)$, $k\ge0$, have the common mean
$(\mathsf t/\mathsf r)\pi^\infty_{u,\phi}>0$ and the nonzero jumps
$uc^\rho B^{-j_0-k\mathsf t'}\to0$. Thus $\mu_\psi(I)>0$ for every
open arc $I$. Both $I_w$ and $-I_w$ contain an open arc, so
Lemma~\ref{lem:res-digit-reflection} gives
$\nu_\psi^{\rm dig}(I_w)>0$. For partially active pure data the
same cells exist, because Lemma~\ref{lem:res-local-densities} holds
by Theorem~\ref{thm:res-partial}\textup{(i)}.
\end{proof}

\begin{theorem}[The three binary hitting laws]\label{thm:binhit}
Fix one of the following maps:
\[
 h_+(n)=n+\omega(n),\qquad h_-(n)=n-\omega(n),\qquad
 h_\tau(n)=n-v_2(\tau(n)).
\]
For that map, as $Y\to\infty$ through all real scales,
the preimage counts of any fixed finite collection of distinct
heights $m+r$, with $m$ uniform in $(Y,2Y]$, converge jointly to
independent Poisson variables.  For $h_+$ and $h_-$ each mean is one.
For $h_\tau$, fix $R$ and distinguish the marks
\[
 U(n)=\frac{\tau(n)}{2^{v_2(\tau(n))}}\pmod{2^R}.
\]
The counts at the distinct heights and odd mark classes converge
jointly to independent Poisson variables of means
\[
 \pi_\gamma=d\{n:U(n)\equiv\gamma\pmod{2^R}\}.
\]
The same joint limit holds when the starting position is sampled
uniformly from $1\le m\le X$ and $X\to\infty$. Every fixed
window and mark modulus of the chosen map is covered. The three
maps are treated separately; the joint law of different maps is not
determined here.
\end{theorem}
\begin{proof}
For $h_-$ use $c=2,\mathsf r=\mathsf t=1,\varkappa=\omega,U=1$;
for $h_\tau$ use $\varkappa=v_2(\tau)$ and the odd mark.
The collision bound and Proposition~\ref{prop:arith-interface}(ii)
apply, including the plus sign through its reversed scalar calculation.
Fixed negative target offsets translate the dyadic interval at cost
$O(1/Y)$. Corollary~\ref{cor:inc-logfrequency}, applied to bounded
count-vector tests, gives the prefix law.
\end{proof}

\begin{corollary}[Binary digits of the two Lambert series]
\label{cor:bindigits}
The numbers
\[
 E(2)=\sum_{n\ge1}\tau(n)2^{-n},\qquad
 Q_2=\sum_{n\ge1}2^{\omega(n)}2^{-n}
\]
are not normal in base $2$. Every fixed binary word has a positive
natural frequency, equal to its cylinder probability under
\[
 \mu=\mathcal L\left(\left\{\sum_{j\ge1}S_j2^{-j}\right\}\right).
\]
For $Q_2$, the $S_j$ are independent $\operatorname{Pois}(1)$
variables.  For $E(2)$, they are independent copies of
\[
 S=\sum_{\substack{u\ge1\\u\ {\rm odd}}}uP_u,\qquad
 P_u\sim\operatorname{Pois}(\pi^\infty_u)
 \quad\hbox{independently},
 \qquad
 \pi^\infty_u=d\{n:\operatorname{odd}(\tau(n))=u\}.
\]
Both laws are atomless. If $p_0$ denotes the natural frequency
of the digit zero, rigorous interval enclosures are
\[
 \begin{array}{ll}
 E(2):&0.50754291\le p_0\le0.50754579,\\
 Q_2:&0.5140071734829\le p_0\le0.5140071734830.
 \end{array}
\]
These are probabilities of the first fractional digit of the circle
model, equivalently frequencies of the digit following position
$m$ in the natural average. The corollary gives no effective
convergence rate and no effective starting position.
\end{corollary}
\begin{proof}
The distributional statement is Theorem~\ref{thm:res-digits} with
$\mathsf r=\mathsf t=1$.  The exact integer mark distribution can
also be constructed from independent valuations $V_p$ with
$\mathbb P(V_p=v)=(1-1/p)p^{-v}$:
\[
 U=\prod_p\operatorname{odd}(V_p+1).
\]
Only finitely many factors differ from one almost surely, since
$\sum_p\mathbb P(V_p\ge2)<\infty$.
Lemma~\ref{lem:res-local-densities} identifies this distribution
with the natural densities above.

For either binary model the total Poisson intensity in a column
is one and all marks are odd.  Hence
$\mathbb E(-1)^{S_j}=e^{-2}$.
If
\[
 p=(1-e^{-2})/2,\qquad q=(1+e^{-2})/2,
\]
then, after any fixed right carry, either parity has probability
between $p$ and $q$.  Successively integrating the independent
columns gives
\[
 p^{|w|}\le\mu(I_w)\le q^{|w|}
\]
for every binary word $w$.  In particular every word occurs
infinitely often.  This supplies neither an effective starting
position nor a convergence rate.

Proposition~\ref{prop:zero-digit-certificates} proves the interval
bounds by exact rational carry recurrences, with explicit bounds
for every discarded prime, valuation, Poisson count and carry tail.
Its 60-column certificate gives the stated interval for the
unmarked law.
\end{proof}

\begin{corollary}[Collision criteria for natural frequencies]
\label{cor:res-natural-conditional}
Fix pure coefficients.  Suppose that for every fixed $R$,
\[
 \operatorname{Ex}_R(Y)\longrightarrow0
 \qquad\hbox{as }Y\longrightarrow\infty
 \quad\hbox{through all scales}.
\]
Then the phase-conditioned hitting laws and circle laws above hold
on every dyadic scale.  The digit laws of $|\alpha_B(g)|$ are
$\nu_\psi^{\rm dig}$, including the reflection in
Lemma~\ref{lem:res-digit-reflection}.  The corresponding word frequencies are
natural frequencies, conditionally on the position phase and
after averaging the phases.  For either map $n\pm\omega(n)$,
the analogous hypothesis on its unmarked collision excess gives
natural frequencies of the preimage counts.

For fixed $R$, vanishing of $\operatorname{Ex}_R$ through all scales
is equivalent to
\[
 \limsup_{x\to\infty}x^{-1}\sum_\gamma N_{2,\gamma}(x)
       \le\sum_\gamma\Gamma_\gamma .
\]
It is also equivalent to $N_{2,\gamma}(x)/x\to\Gamma_\gamma$
for every $\gamma$, or to $C_\gamma(u)\to\Gamma_\gamma$ for every
$\gamma$. For either unmarked map the cumulative upper bound is
$\limsup_{x\to\infty}N^\omega_{2,\sigma}(x)/x\le1/2$.
\end{corollary}
\begin{proof}
The interface and circle-cutoff argument apply at every scale.
Atomlessness gives dyadic word frequencies; bounded-test dyadic
summation, with the number of blocks increasing after $x\to\infty$,
gives natural frequencies, since the omitted prefix has arbitrarily
small relative length.

Write $N=\sum_\gamma N_{2,\gamma}$, $C=\sum_\gamma C_\gamma$
and $\Gamma=\sum_\gamma\Gamma_\gamma$. Under the cumulative upper
bound, subtract the lower bounds of Proposition~\ref{prop:arith-interface}(i)
for all other marks to get $N_{2,\gamma}(x)/x\to\Gamma_\gamma$.
The crossing-pair estimate following \eqref{eq:res-collision} now gives
$C_\gamma(u)\to\Gamma_\gamma$ for every mark. Since $DY/d\ge Y$,
this implies $\operatorname{Ex}_R(Y)\to0$.

Conversely fix $\varepsilon>0$, $0<\eta<1/4$ and put
$\rho=(2-2\eta)^{-1}$. At $Y=x/2$ the excess is eventually less
than $\eta\varepsilon$. Fewer than $\eta M$ dilations then have
$C(DY/d)>\Gamma+\varepsilon$, whereas at least $\eta D$ have
$d>(1-\eta)D$. Thus some $u=DY/d\in[x/2,\rho x]$ satisfies
$C(u)\le\Gamma+\varepsilon$. For all sufficiently large $x$,
the crossing-pair estimate gives
\[
 N(x)\le N(2u)\le N(u)+(\Gamma+2\varepsilon)u .
\]
Iterate to a fixed threshold. The successive arguments sum to at
most $x\rho/(1-\rho)$, so $\limsup N(x)/x\le
(\Gamma+2\varepsilon)/(1-2\eta)$. Let $\varepsilon,\eta\downarrow0$.
The proof for a single unmarked class is the same.
\end{proof}

For the pure data of Proposition~\ref{prop:res-collision-upper},
these equivalent conditions are satisfied for every fixed
resolution. The criteria retain their conditional meaning for
data outside the scope of the two-point estimate.

\subsection{General local coefficients by finite marks}
\label{subsec:res-impure}

For composite $c$, pure factorization can fail: $d_6(p^2)=21$ is
not a power of $6$ times an integer coprime to $6$. Exponential local growth need not
give polynomial marks either. Finite encoding removes both
restrictions without a correlation theorem for the original values.

Suppose now that
\begin{equation}\label{eq:res-general-local}
 g(n)=\prod_{p\in S_0}H_p(v_p(n))
             \prod_{p\notin S_0}G_p(v_p(n)),
 \quad G_p(0)=1,\quad G_p(1)=a=c^{\mathsf t},\quad H_p(0)\ne0,
\end{equation}
where the values are integers and, for fixed constants,
\[
 |G_p(v)|\le K^v,\qquad |H_p(v)|\le C_pK^v.
\]
Every prime outside the finite set $S_0$ is active.
The resonant argument below permits signs also at higher powers
outside $S_0$.  For the classification using
Theorem~\ref{thm:I} we retain its class $\mathcal M_a^*$, where
these latter factors are nonnegative.

Define the proxy height and subcell
\[
 h_0(n)=n-\left\lfloor\frac{\mathsf t\omega(n)}{\mathsf r}\right\rfloor,
 \qquad
 \rho_0(n)=\mathsf t\omega(n)\bmod\mathsf r
\]
and the rational weight
\begin{equation}\label{eq:res-proxy-weight}
 W_0(n)=
 \prod_{p\in S_0}\frac{H_p(v_p(n))}{a^{\ind_{\{p\mid n\}}}}
 \prod_{\substack{p\notin S_0\\v_p(n)\ge2}}
                       \frac{G_p(v_p(n))}{a}.
\end{equation}
Then $W_0(n)\in\mathbb Z[1/B]$ and
\begin{equation}\label{eq:res-proxy-identity}
 g(n)B^{-n}=c^{\rho_0(n)}W_0(n)B^{-h_0(n)}.
\end{equation}
This identity is exact, including zeros and signs.

A \emph{type} $T$ records all valuations at $S_0$, the finite list
of prime powers $p^v$ with $p\notin S_0,v\ge2$ that divide $n$
exactly, and the residue $\xi(T)=n\bmod\mathsf t'$.
The types form a countable partition, with natural densities
$\pi_T$ summing to one. Indeed, prescribe finitely many valuations
and a residue by the Chinese remainder theorem, then exclude
large prime squares, at upper-density cost $\sum_{p>P}p^{-2}$.
This bound and capped valuations give tightness. These are local-data
densities, not individual-source Poisson laws.

Write $W(T)$ for the weight in \eqref{eq:res-proxy-weight}.
For every $\psi\bmod\mathsf t'$, every integer column $j$,
$0\le\rho<\mathsf r$, and every type $T$, introduce independent
Poisson variables of means
\begin{equation}\label{eq:res-proxy-rates}
 \lambda_{j,\rho,T}^{(\psi)}
 =\frac{\mathsf t}{\mathsf r}\pi_T\,
 \ind_{\{\rho-\mathsf r(\psi+j)
                    \equiv-\mathsf r\xi(T)\pmod{\mathsf t}\}} .
\end{equation}
The residue is included in the type for bookkeeping; at a fixed
subcell it is already specified by the phase condition.
The corresponding jump on the circle is
$c^\rho W(T)B^{-j}$.  Zero weights give zero jumps.
The total density of types with a specified residue $\xi$ is
$1/\mathsf t'$.  Exactly $\mathsf r'$ values of $\rho$ admit
that phase congruence as $\xi$ varies.  Hence, before removing
zero jumps, the total intensity of each proxy column is
$(\mathsf t/\mathsf r)(\mathsf r'/\mathsf t')=1$.

\begin{theorem}[Resonance with general local factors]
\label{thm:res-general}
Under \eqref{eq:res-general-local}, the Poisson jumps
\eqref{eq:res-proxy-rates} define a probability law
$\widetilde\mu_\psi$ on the circle.  It is atomless and its first
Fourier coefficient is nonzero. For uniform
$m\in(Y,2Y]$ of fixed phase $\psi$, the law of
$\{B^m\alpha_B(g)\}$ converges to $\widetilde\mu_\psi$ as
$Y\to\infty$ through all real scales.
Consequently $\alpha_B(g)$ is not normal in base $B$.  Set
\[
 \widetilde\nu_\psi^{\rm dig}
       :=\mathcal R_{\alpha_B(g)}\widetilde\mu_\psi.
\]
Every fixed word in the digits of $|\alpha_B(g)|$ has natural
frequency given by $\widetilde\nu_\psi^{\rm dig}$, with the phase
normalization of Theorem~\ref{thm:res-digits}. Its unrestricted
frequency is the equal average over the position phases.
All these frequencies are positive.
For pure local data the circle law is exactly $\mu_\psi$ of
\eqref{eq:res-circle-model}, and hence
$\widetilde\nu_\psi^{\rm dig}=\nu_\psi^{\rm dig}$.
\end{theorem}

The proof is given in Appendix~\ref{app:proof-finite-marks}.

\begin{corollary}[A natural-frequency criterion for general local factors]
\label{cor:res-general-natural-conditional}
Fix coefficients satisfying \eqref{eq:res-general-local}.
For each fixed pair $P,k$ in the finite-encoding construction of
Appendix~\ref{app:counting} (proof of Theorem~\ref{thm:res-general}),
fix its unit mark $U^*_{P,k}$ and consider the pure auxiliary coefficients
\[
 g^*_{P,k}(n)=a^{\omega(n)}U^*_{P,k}(n).
\]
For these coefficients let
$C^{P,k,R'}_\gamma$, $\Gamma^{P,k,R'}_\gamma$ and
$\operatorname{Ex}^{P,k}_{R'}$ be the quantities in
\eqref{eq:res-collision} and \eqref{eq:res-excess}.
Suppose that, for every fixed $P,k$ and every fixed $R'\ge1$,
\begin{equation}\label{eq:res-general-all-scale-excess}
 \operatorname{Ex}^{P,k}_{R'}(Y)
 =\frac1{M(Y)}\sum_{D(Y)/2<d\le D(Y)}\sum_\gamma
 \bigl(C^{P,k,R'}_\gamma(D(Y)Y/d)
                  -\Gamma^{P,k,R'}_\gamma\bigr)_+
 \longrightarrow0
\end{equation}
as $Y\to\infty$ through all real scales.

Then, for every phase $\psi\bmod\mathsf t'$, the law of
$\{B^m\alpha_B(g)\}$ with $m$ uniform in
$(Y,2Y]\cap(\psi+\mathsf t'\mathbb Z)$ converges to
$\widetilde\mu_\psi$ through all scales.  In particular, every
fixed base-$B$ word $w$ in the digits of $|\alpha_B(g)|$
has the conditional natural frequency
\[
 \lim_{X\to\infty}\frac{\mathsf t'}X
 \sum_{\substack{1\le m\le X\\m\equiv\psi\;(\mathsf t')}}
       \ind_{\{\{B^m|\alpha_B(g)|\}\in I_w\}}
       =\widetilde\nu_\psi^{\rm dig}(I_w).
\]
Its unrestricted natural frequency is
$\mathsf t'^{-1}\sum_\psi\widetilde\nu_\psi^{\rm dig}(I_w)$.
The hypothesis concerns the auxiliary encodings and their full
dilation means. Equivalently, for every fixed $P,k,R'$ the pure
coefficients $g^*_{P,k}$ satisfy the cumulative upper bound of
Corollary~\ref{cor:res-natural-conditional}. Under the stated
fully active hypotheses, Proposition~\ref{prop:res-collision-upper}
verifies this condition for every fixed $P,k,R'$.
\end{corollary}

\begin{proof}
In Appendix~\ref{app:proof-finite-marks}, replace the sole use
of the two-point estimate, for fixed-encoding Poisson laws, by
\eqref{eq:res-general-all-scale-excess} and the arithmetic interface.
The translations, truncation bounds and limit order remain valid.
Atomlessness and Corollary~\ref{cor:inc-logfrequency} give natural
word frequencies; Corollary~\ref{cor:res-natural-conditional}
gives the cumulative criterion for each fixed encoding.
\end{proof}

\begin{corollary}[Phase diagram for all active primes]
\label{cor:res-phase-diagram}
Let $a\ge2$, let $g\in\mathcal M_a^*$, and suppose that
every prime outside its finite exceptional set is active.
Write $a=c^{\mathsf t}$ with $c\ge2$ not a perfect power.
For every integer base $B\ge2$,
\[
 \alpha_B(g)\text{ is normal in base }B
       \quad\Longleftrightarrow\quad
 B\notin\{c^{\mathsf r}:\mathsf r\ge1\}.
\]
For each excluded base the natural word laws are the digit
measures $\widetilde\nu_\psi^{\rm dig}$ of
Theorem~\ref{thm:res-general}, with reflection when the total
series value is negative.
\end{corollary}

\begin{proof}
The prime exponents of $c$ have gcd one, so unique factorization
makes dependence equivalent to $B=c^{\mathsf r}$, $\mathsf r\ge1$.
Apply Theorem~\ref{thm:I} in independent bases and
Theorem~\ref{thm:zero}, using $\delta(g)\le1<\log B$, in dependent
bases $B\ge3$ without the two-point estimate.
Theorem~\ref{thm:res-general} supplies the binary case and all
dependent-base word laws.
\end{proof}

\subsection{Examples and the scope of the classification}
\label{subsec:res-examples}

After $E(2)$ and its certified bias (Corollary~\ref{cor:bindigits}),
the following examples vary the local data in the same circle model.

\begin{corollary}[Powers of the prime-factor counts]
\label{cor:res-omega-powers}
For every integer $t\ge1$, the two numbers
\[
 \sum_{n\ge1}2^{t\omega(n)}2^{-n},\qquad
 \sum_{n\ge1}2^{t\Omega(n)}2^{-n}
\]
have, in base two, the same natural word probabilities as
$\{\sum_{j\ge1}P_j2^{-j}\}$ with independent
$P_j\sim\operatorname{Pois}(1)$.
Every binary word has positive natural frequency.
Both numbers are nonnormal, and their zero-digit frequency
lies in
$[0.5140071734829,\,0.5140071734830]$.
\end{corollary}
\begin{proof}
Use $c=2$, $\mathsf r=1$, $\mathsf t=t$, unit mark one and exponent
$t\omega$ or $t\Omega$. Each source phase $-n\bmod t$ has density
$1/t$, giving column intensity one in every starting phase.
The limiting circle and carry laws coincide; apply
Corollary~\ref{cor:bindigits}. This asserts equality of limiting
laws, not finite-height digits.
\end{proof}

\begin{corollary}[The plus Lambert series]
\label{cor:res-plus-lambert}
The number
\[
 L_+(2):=\sum_{n\ge1}\frac1{2^n+1}
\]
is not normal in base two.  Every binary word has a positive
natural frequency given by an atomless signed compound
Poisson circle law.
\end{corollary}
The proof is given in Appendix~\ref{app:proof-plus-lambert}.

\paragraph{Genuine phase dependence.}
For $d_4$ in base two, write
$\binom{v+3}{3}=2^{e(v)}u(v)$ with $u(v)$ odd.
Here $\mathsf r=1$, $\mathsf t=2$, and the source phase is
$v_2(d_4(n))-n\bmod2$.
The two circle laws $\mu_0$ and $\mu_1$ are different, including
after all carries. Proposition~\ref{prop:carry-phase-d4} proves
\[
 \frac1{2^{20}}\sum_{k=0}^{2^{20}-1}(-1)^k
     \log\frac{|\widehat\mu_0(k)|}{|\widehat\mu_1(k)|}
       >\frac15.
\]
Thus at least one finite word has different probabilities in
the two phases.  This statement specifies neither a particular
word nor a difference already in the one-digit marginal.
In contrast, Corollary~\ref{cor:res-omega-powers} with $t=2$ shows
exact phase independence for $4^\omega$ and $4^\Omega$.

\paragraph{Impure local values.}
For $d_6$ in base six, $d_6(p)=6$ and $d_6(p^2)=21$.
Theorem~\ref{thm:res-general} uses $\omega(n)$ for heights, encodes
prime-power data by a finite unit mark, then inserts the rational
weight after decoding. It gives nonnormality and natural word laws
without treating $21$ as a base-six unit, throughout the all-active
part of $\mathcal M_a^*$, including $\mathcal M_a$.

\subsection{Global consequences}
\label{subsec:res-global-corollaries}

\begin{corollary}[The Lambert series in every Pisot base]
\label{cor:pisot-lambert-complete}
For every Pisot number $\beta>1$, put
\[
 E(\beta)=\sum_{n\ge1}\frac1{\beta^n-1}.
\]
Then
\[
 E(\beta)\text{ is normal in base }\beta
 \quad\Longleftrightarrow\quad
 \beta\notin\{2^j:j\in\mathbb Z_{\ge1}\}.
\]
For a nonintegral Pisot base, normality means genericity of the
full greedy expansion for the Parry measure, as in
Lemma~\ref{lem:mme}(ii).  For an integer base this is normality
in the usual sense.  The only branch of this classification that
uses the two-point estimate is $\beta=2$.
\end{corollary}

The proof is given in Appendix~\ref{app:proof-pisot-lambert}.

\begin{remark}[Positive natural frequency and word occurrences]
\label{rem:log-positive-occurrence}
If a set of positions $A$ has positive natural density $p$, then
\[
 \#(A\cap[1,X])=pX+o(X)\longrightarrow\infty.
\]
Thus every cylinder with positive probability in the digit laws
occurs infinitely often. In particular this applies to every binary
word for both numbers in Corollary~\ref{cor:bindigits}.
This deduction supplies no effective bound for the first
occurrence and no effective rate of convergence of the word
frequencies. By Lemma~\ref{lem:res-full-support} and
Theorems~\ref{thm:res-general} and~\ref{thm:res-partial}\textup{(ii)}
it applies to every word in every resonant digit law of this section.

At scale $x$ the number of sources
landing in a column is a sum of indicators with probabilities
$\mathbb P(v_2(\tau(n))=e)$, the largest of which should be of order
$(\log\log x)^{-1/2}$; it is Poisson only in the limit. Numerically,
the frequency of the digit $0$ of $E(2)$ on $(Y,2Y]$ is $0.5063$ for
$Y=2^{22},2^{23},2^{24}$, and $0.4983$ on $(9\,126\,805\,504,2^{34}]$.
A finite simulation on $2^{24}$ columns, with the empirical odd parts
of $\tau(n)$ as marks, gives $0.4957$, $0.5041$, $0.5068$ for exponents
$1+\operatorname{Pois}(\lambda)$ with $\lambda=3.16,100,2000$, and
$0.5074$ for exponents uniform on $\{0,\ldots,4095\}$. Independently of
these experiments, Corollary~\ref{cor:bindigits} certifies
$p_0\in[0.50754291,0.50754579]$. Computations of this size therefore
do not reveal the sign of $p_0-1/2$.
\end{remark}

\begin{corollary}[The Bailey--Crandall sequence]
\label{cor:bailey-crandall}
Put
\[
 x_d=\left\{\sum_{k=1}^{d}\frac{2^d-1}{2^k-1}\right\},\qquad d\ge1.
\]
This sequence is not equidistributed with respect to Lebesgue measure.
Its empirical limiting distribution is the rotation by
$-E(2)$ of the law in Corollary~\ref{cor:bindigits}. In particular,
\[
 \lim_{X\to\infty}\frac1X
 \sum_{1\le d\le X}\mathbf1_{[2-E(2),\,5/2-E(2))}(x_d)
       =p_0\in[0.50754291,0.50754579].
\]
This disproves Conjecture~5.3 of Bailey--Crandall \cite{BC}.
\end{corollary}
The proof is given in Appendix~\ref{app:proof-bailey-crandall}.

This makes no assertion about the finite-attractor alternative
in Bailey--Crandall's separate Hypothesis~3.1. Positive cylinder
probabilities make $(x_d)$ dense though not equidistributed:
$E(2)$ is $2$-dense in the terminology of \cite[Definition~2.1]{BC},
as already proved in \cite{CS26} (Section~\ref{intro:literature}).

\subsection{Partially active primes}\label{subsec:res-partial}

\begin{theorem}[The active-prime alternatives]\label{thm:res-partial}
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item For partially active pure data with $\kappa_0>0$,
Lemma~\ref{lem:res-local-densities}, Proposition~\ref{prop:arith-interface}
and Corollary~\ref{cor:res-natural-conditional} hold, including
\eqref{eq:arith-collision-lower} and the every-scale void bound
\eqref{eq:arith-merged-void}.
\item Suppose either $\kappa_0\ne1/2$, or $\kappa_0=1/2$ and
$\Delta_A(X)\ge C_{\rm AS}\log\log\log X$ for all sufficiently
large $X$ at one fixed $A\ge1$, as in
Proposition~\ref{prop:half-import}.
Then Proposition~\ref{prop:res-collision-upper} and
Theorem~\ref{thm:res-digits} hold through all real scales, with
natural conditional and unrestricted frequencies.
\end{enumerate}
\end{theorem}

Appendix~\ref{app:partial-proof} checks the inputs to counting and
collisions, which already include the active set. Lower bounds hold
at every positive density; the full digit law holds away from one
half, and there when the active set stays far from every real
character's minus set.

\begin{remark}[Scope of partially active data]
Theorem~\ref{thm:res-partial} gives the phase-conditioned
circle laws of Theorem~\ref{thm:res-digits} when $\kappa_0\ne1/2$, and at density one half under
$\Delta_A(X)\ge C_{\rm AS}\log\log\log X$ eventually.
Its lower bounds and conditional conclusions always apply at
half density. A general digit law in the character case of
Definition~\ref{def:half-character-case} remains open here.
The modulo-four example in Remark~\ref{rem:res-partial-scope}
has $\liminf\operatorname{Ex}_1(Y)>0$.
Outside the character case the method leaves open data for which
the distance bound fails at arbitrarily large scales.
A digit law for general partially active impure data remains open here.
In every resonant Poisson digit law proved here, every word has
positive natural frequency in every position phase, by
Lemma~\ref{lem:res-full-support}.
Theorem~\ref{thm:zero} still gives nonnormality when
$\delta(g)<\log B$, and the collision criteria in
Corollaries~\ref{cor:res-natural-conditional} and
\ref{cor:res-general-natural-conditional} retain their stated scope.
We do not prove a rate of convergence of the arithmetic frequencies.
\end{remark}

The model case is the Lambert series over the ideals of a Galois
number field, whose active primes are the completely split ones
(Corollary~\ref{cor:galois}). Appendix~\ref{app:partial-ideal} gives
its binary laws at density below one half, the laws for quadratic
fields in powers of three at density one half, and the character
example of Remark~\ref{rem:res-partial-scope}, in which the upper
pair bound fails.

%% file: sections/representations.tex
\section{Representations and equal values}\label{sec:representations}
\label{subsec:additive-shifts}

Before digit transfer, the counting theorem gives Poisson statistics
for $n+w(n)$ (Theorem~\ref{thm:main-missing}, proved below).
Truncation allows arbitrary nonnegative higher-prime-power values;
pair asymptotics also require the upper-collision calculation.

For a function $w$ on the positive integers put
$H_w(m)=\#\{n\ge1:n+w(n)=m\}$; thus $H_\omega=H_+$, and put $V(x)=\#\{m\le x:H_+(m)=0\}$.

\begin{theorem}[Nonvalues and representations of $n+w(n)$]
\label{thm:additive-shift}\label{thm:omega-unconditional}
\label{cor:omega-densities}
Let $w:\mathbb N\to\mathbb Z_{\ge0}$ be additive with $w(p)=1$ for
every prime $p$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item As $Y\to\infty$ through all real scales,
\begin{equation}\label{eq:additive-shift-void}
 \frac1Y\#\{Y<m\le2Y:H_w(m)=0\}\ge e^{-1}-o(1).
\end{equation}
Consequently the nonvalues of $n+w(n)$ have lower natural density at
least $e^{-1}$.  There is $c=c(w)>0$ such that
$\#\{m\le x:H_w(m)\ge2\}\ge cx$ for every sufficiently large $x$.
The proof of these assertions does not use the two-point estimate.
\item For every fixed integer $k\ge0$,
\begin{equation}\label{eq:additive-shift-log-density}
 \lim_{X\to\infty}\frac1X
 \#\{1\le m\le X:H_w(m)=k\}=\frac{e^{-1}}{k!}.
\end{equation}
The same probabilities hold for uniform sampling on $(Y,2Y]$
through every real scale. More generally, for any fixed distinct
integer offsets the corresponding multiplicities converge jointly
to independent $\operatorname{Pois}(1)$ variables, both in dyadic
intervals and under natural prefix sampling. The proof of this part
uses the two-point estimate (Theorem~\ref{thm:AS}).
\end{enumerate}
The error terms and thresholds may depend on $w$.
In particular the natural densities for zero, one and at least two
representations are $e^{-1}$, $e^{-1}$ and $1-2e^{-1}$;
the represented heights have density $1-e^{-1}$.
The case $w=\omega$ has all these conclusions.
\end{theorem}

Figure~\ref{fig:representation-histogram} counts every source of each
sampled target exactly; no convergence rate for these histograms is proved.
\begin{figure}[htbp]
\centering
\input{figures/hits}
\caption{The distribution of $H_\omega(m)$ for $N<m\le2N$, compared
with its $\operatorname{Pois}(1)$ limit. The last bin includes all
multiplicities at least six. Integer counts, plotting data and the
sieve that reproduces them are supplied in \texttt{figures/plot\_hits.py}
and \texttt{figures/hits.csv}.}
\label{fig:representation-histogram}
\end{figure}

\begin{lemma}[Truncation at higher prime powers]
\label{lem:additive-shift-truncation}
Let $w$ be as in Theorem~\ref{thm:additive-shift}, let $P_1\ge2$ and
$k_1\ge1$ be integers, and let $w^\flat$ be the additive function
with $w^\flat(p^v)=w(p^{\min(v,k_1)})$ for $p\le P_1$ and
$w^\flat(p^v)=1$ for $p>P_1$.  Then $w^\flat(p)=1$ at all primes and
$0\le w^\flat(p^v)\le C$, where
$C=\max\{1,w(p^j):p\le P_1,\ j\le k_1\}$.  Moreover, with
$\Delta=\sum_{p>P_1}p^{-2}+\sum_{p\le P_1}p^{-k_1-1}$ and for all
real $Y,x\ge1$,
\begin{align}
 \#\{Y<m\le2Y:H_w(m)=0\}
 &\ge\#\{Y<m\le2Y:H_{w^\flat}(m)=0\}-2Y\Delta,
 \label{eq:additive-shift-truncation}\\
 \#\{m\le x:H_w(m)\ne H_{w^\flat}(m)\}&\le2x\Delta.
 \label{eq:additive-shift-counts}
\end{align}
\end{lemma}

\begin{proof}
Call $n$ \emph{wild} if $p^2\mid n$ for some $p>P_1$ or
$p^{k_1+1}\mid n$ for some $p\le P_1$; at most $x\Delta$ sources
up to $x$ are wild. The maps agree elsewhere, and each source is
at most its image. A void lost in $(Y,2Y]$ uses a distinct wild
source up to $2Y$; each wild source up to $x$ changes at most two
target counts. This gives both inequalities.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:additive-shift}]\label{app:proof-additive-shifts}
To handle unbounded higher-prime-power values, truncate at fixed
cutoffs, transfer bounded count tests, then remove the cutoffs.
A positive-density source subset gives multiple representations
without a second-moment assumption on the full $w$.

\emph{Bounded local values.}
For nonnegative additive $f$ with $f(p)=1$ and $f(p^v)\le Cv$,
Proposition~\ref{prop:arith-interface}(iii) gives the void bound;
the fully active pair limit $1/2$ from
Proposition~\ref{prop:res-collision-upper} gives all finite Poisson
windows by part (ii). Appendix~\ref{app:counting} verifies the model
$x_{dj}=j+Y_t+f(A_t/d)$, central-source first moment, co-degree
$2\lceil CB_1\rceil+1$ and exterior-source bound.
Corollary~\ref{cor:inc-logfrequency} gives prefix laws.

\emph{Truncation and the void bound.}
Apply this result to $w^\flat$ and \eqref{eq:additive-shift-truncation},
the lower limit of the left side of \eqref{eq:additive-shift-void}
is at least $e^{-1}-2\Delta$ for all cutoffs.  Let $P_1\to\infty$
and then $k_1\to\infty$.  Dyadic summation gives the lower natural density, as in
Corollary~\ref{cor:inc-logfrequency}.

\emph{Multiple representations.}
Let $T$ consist of the squarefree integers and of the integers $4r$
with $r$ odd and squarefree.  These disjoint sets have densities
$6/\pi^2$ and $1/\pi^2$.  On the first $w=\omega$, and on the second
$w=\omega+a$ with $a=w(4)-1\ge-1$.  Let $H_T(m)$ count the sources of
$m$ in $T$.  Then $H_T(m)\le H_+(m)+H_+(m-a)$, where $H_+$ vanishes at
nonpositive arguments.  Every source of a target $m\le y$ is at most $y$.
Thus \cite[Theorem~3.1]{EPS87III} gives
$\sum_{m\le y}H_+(m)^2\le y+2\#\{n<n'\le y:n+\omega(n)=n'+\omega(n')\}=O(y)$,
and therefore
$\sum_{m\le x}H_T(m)^2=O(x)$.  As $w(n)\le\log_2n+|a|$ on $T$, we
have $\sum_{m\le x}H_T(m)=(7/\pi^2+o(1))x$, while at most
$(1-e^{-1}+o(1))x$ integers $m\le x$ are represented at all, by the void bound.  Hence
$\sum_{m\le x}(H_T(m)-1)_+\ge(7/\pi^2-1+e^{-1}-o(1))x$, and
$7/\pi^2>1-e^{-1}$.  Cauchy--Schwarz and the second moment give
$\#\{m\le x:H_T(m)\ge2\}\gg x$, and $H_w\ge H_T$.

\emph{The full count law.}
For fixed finite $F\subset\mathbb Z$, \eqref{eq:additive-shift-counts}
bounds mismatches $H_w(m+r)\ne H_{w^\flat}(m+r)$, $1\le m\le X$,
by $2(X+\max_{r\in F}|r|)\Delta+O_F(1)$ for each $r\in F$;
nonpositive targets cost $O_F(1)$. A union bound gives limiting
mismatch probability $O_F(\Delta)$ for prefix or dyadic sampling.
Bounded count-vector tests therefore differ by $O_F(\Delta)$ times
their supremum norm. Apply the fixed-cutoff result, then let
$\Delta\to0$. This gives the joint laws and multiplicity densities,
without a second-moment assertion for unrestricted prime-power values.
\end{proof}

\begin{remark}[Scope]\label{rem:additive-shift-scope}
The constant $e^{-1}$ in
\eqref{eq:additive-shift-void} cannot be improved, by
\eqref{eq:additive-shift-log-density} with $k=0$.  The conclusion
fails without any control of negative values: if $p_i$ is the $i$th
prime and $w$ is the additive function with $w(p_i^2)=i-p_i^2$ and
$w(p^v)=1$ at all other prime powers, then every positive integer
$i=p_i^2+w(p_i^2)$ is a value of $n+w(n)$.

The normalization $w(p)=1$ is also necessary for the Poisson law
\eqref{eq:additive-shift-log-density}. Let
$M=2^2\cdot3^2\cdot5^2\cdot7^2=44100$ and
\[
 c_2=11025,\qquad c_3=34300,\qquad c_5=15876,\qquad c_7=27000.
\]
Define a nonnegative additive function by $w(q^v)=c_q$ for
$q\in\{2,3,5,7\}$, $v\ge2$, and $w(p^v)=M$ at all other prime powers;
in particular $w(p)=M$ for every prime. Directly,
$c_r\equiv\ind_{\{q=r\}}\pmod{q^2}$ for $q,r\in\{2,3,5,7\}$,
so $w(n)\equiv\ind_{\{q^2\mid n\}}\pmod{q^2}$.
Consequently $q^2\nmid n+w(n)$ for every $n$ and each of these four
primes. By the Chinese remainder theorem the periodic union of the
multiples of $4,9,25,49$ lies in $\{m:H_w(m)=0\}$ and has density
\[
 1-\frac34\frac89\frac{24}{25}\frac{48}{49}
 =\frac{457}{1225}>\frac{60}{163}>e^{-1},
\]
where $e>\sum_{k=0}^51/k!=163/60$ and
$457\cdot163=74491>73500=60\cdot1225$.
This contradicts \eqref{eq:additive-shift-log-density} at $k=0$,
but does not contradict the lower bound
\eqref{eq:additive-shift-void}.
\end{remark}

\begin{corollary}[Repeated values]\label{cor:additive-shift-pairs}
Let $w$ be as in Theorem~\ref{thm:additive-shift}.  Then
\begin{equation}\label{eq:additive-shift-collisions}
 \#\{n\le x:\ n'+w(n')=n+w(n)\text{ for some }n'<n\}
 \ge(e^{-1}-o(1))x .
\end{equation}
The number $G_w(N)$ of ordered pairs of distinct sources
$n,n'\le N$ with $n+w(n)=n'+w(n')$ satisfies
$G_w(N)\ge(1-o(1))N$. Both lower bounds are independent of the
two-point estimate and of the Erd\H{o}s--Pomerance--S\'ark\"ozy
pair upper bound.
By the two-point estimate, the number in
\eqref{eq:additive-shift-collisions} is in fact
$(e^{-1}+o(1))x$ through all real values of $x$.
\end{corollary}

\begin{proof}
Keep the notation of Lemma~\ref{lem:additive-shift-truncation} and
its proof.  A source $n\le x$ that is not wild has
$w(n)=w^\flat(n)\le CP_1+\log_2x$.  Hence at most
$CP_1+\log_2x+1+x\Delta$ sources $n\le x$ have $n+w(n)>x$, and since
the cutoffs are arbitrary, $\sum_{m\le x}H_w(m)=x-o(x)$.  Among the
sources of a represented $m\le x$ exactly one is the least.  If
$R(x)$ is the number of represented $m\le x$, the others number
$\sum_{m\le x}H_w(m)-R(x)=\lfloor x\rfloor-R(x)-o(x)$.  This is at
least $(e^{-1}-o(1))x$ by
Theorem~\ref{thm:additive-shift}\textup{(i)}, and each of them is
counted in \eqref{eq:additive-shift-collisions}.

Fix the cutoffs of Lemma~\ref{lem:additive-shift-truncation}
and use the cell, modulus and list notation from Appendix~\ref{app:counting}.
In the construction of Proposition~\ref{prop:arith-interface} for the
map $n\mapsto n+f(n)$ with $f=w^\flat$, discard each list entry $(d,j)$
for which $A_t/d$ is wild. This is decided by $s$. For large scales
the forbidden powers at primes $p\le P$ divide $Q/d$, so their
divisibility tests on $A_t/d$ agree with those on $m_d+j$.
Uniformity modulo $Q/d$ gives a discarded probability at most
$\Delta$ per position. Shortening lists preserves the geometry,
entropy and small-atom bounds.

Use the restricted words above, with $I_\eta=M_\eta L'$ and
$J_\eta=M_\eta(\ell-x_0)\sim I_\eta$. By the central-source estimate in its arithmetic verification, boundaries, deletions, empty-list classes
and Poisson tails cost $o(I_\eta)$ for fixed $\eta$. Hence
$\sum_a\mathbb E N_a\ge(1-\Delta-o(1))I_\eta$.
Equation~\eqref{eq:inc-collision-lower} gives at least
$((1-\Delta)^2-o(1))I_\eta$ expected ordered model pairs.
On the full comparison event used in \eqref{eq:arith-pair-coupling-error},
their sources are tame and collide for $n+w(n)$ since $w=f$ there.
The wordwise transfer uses the partner bound $O_C(\log u)$ for $f$
in the same verification. Thus the restricted mean of the unordered tame-pair
counts per unit source length is at least $(1-\Delta)^2/2-o(1)$.
The same block summation and then $\eta\downarrow0$ give
$\liminf G_w(N)/N\ge(1-\Delta)^2$. Let $\Delta\to0$.

For the equality, fix $f=w^\flat$ and let $R_f^*(x)$ count distinct
images of $n\le x$. The bound $0\le f(n)\ll_{P_1,k_1}\log(2n)$
and the void law give $R_f^*(x)=(1-e^{-1}+o(1))x$, since only
$O_{P_1,k_1}(\log(2x))$ sources cross $x$. Replacing one image
changes the distinct-image count by at most one, so
$|R_w^*(x)-R_f^*(x)|\le\Delta x$.
Let $x\to\infty$, then $\Delta\to0$. Each image has exactly one
least source; the count in \eqref{eq:additive-shift-collisions}
is therefore $\lfloor x\rfloor-R_w^*(x)=(e^{-1}+o(1))x$.
\end{proof}

\begin{corollary}[Bounded prime values, nonlinear shifts, and nonvalue patterns]
\label{cor:additive-shift-extensions}
Write $H_w(m)=\#\{n\ge1:n+w(n)=m\}$ and let $G_w(N)$ count
ordered pairs of distinct sources $n,n'\le N$ with equal images.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item Let $w:\mathbb N\to\mathbb Z_{\ge0}$ be additive, with
$0\le w(p)\le C$ for a fixed integer $C\ge1$, and suppose
$\psi(Y):=\sum_{p\le Y,\,w(p)\ne0}p^{-1}\to\infty$. Put
\[
 g=\gcd\{b\in\{1,\ldots,C\}:\sum_{p:\,w(p)=b}p^{-1}=\infty\}.
\]
The densities $\pi_b=d\{n:n+w(n)\equiv b\pmod g\}$ exist and
sum to one. For each $b\bmod g$, through all real scales,
\[
 \frac gY\#\{Y<m\le2Y:m\equiv b\pmod g,\ H_w(m)=0\}
       \ge e^{-g\pi_b}-o(1).
\]
Thus nonvalues have lower natural density at least
$g^{-1}\sum_b e^{-g\pi_b}\ge e^{-1}$, the number of sources
$n\le x$ sharing their image with a smaller source is at least
$(g^{-1}\sum_b e^{-g\pi_b}-o(1))x$, and
$\liminf G_w(N)/N\ge g\sum_b\pi_b^2\ge1$.
If $w(p)=c\ge2$ for every prime, then $g=c$ and, with
Theorem~\ref{thm:AS}, for every fixed $k\ge0$,
\[
 \lim_{X\to\infty}\frac cX
 \#\{1\le m\le X:m\equiv b\ (c),\ H_w(m)=k\}
       =\frac{(c\pi_b)^k e^{-c\pi_b}}{k!}.
\]
The unrestricted natural law is the equal mixture of these
$c$ Poisson laws. The same laws hold on every dyadic scale.

\item Fix $1/2<\alpha<3$ and put
$w_\alpha(n)=\lfloor\omega(n)^\alpha\rfloor$. Through all real
scales,
\[
 \frac1Y\#\{Y<m\le2Y:H_{w_\alpha}(m)=0\}\ge e^{-1}-o(1).
\]
The nonvalues and repeated sources have the same lower-density
bounds $e^{-1}$ as in part~\textup{(i)}, and
$\liminf G_{w_\alpha}(N)/N\ge1$.
With Theorem~\ref{thm:AS}, through all real scales
and for each fixed $R$, the vector
$(H_{w_\alpha}(m+1),\ldots,H_{w_\alpha}(m+R))$, for uniform
$m\in(Y,2Y]$, tends to $\operatorname{Pois}(1)^{\otimes R}$.
The same joint law holds under natural prefix sampling.
Consequently the natural frequency of $H_{w_\alpha}(m)=k$
is $e^{-1}/k!$ for every fixed $k\ge0$.

\item Let $w$ satisfy the hypotheses of
Theorem~\ref{thm:additive-shift}, and let
$F\subset\mathbb Z_{\ge0}$ be a fixed nonempty finite set. Then
\[
 \frac1Y\#\{Y<m\le2Y:H_w(m+f)=0\ \hbox{for all }f\in F\}
       \ge e^{-|F|}-o(1)
\]
through all real scales, and the same lower bound holds for the
lower natural density. By the two-point estimate, the
displayed proportion tends to $e^{-|F|}$ on every dyadic scale,
and the corresponding set has natural density $e^{-|F|}$.
The lower bounds in all three parts are independent of the
two-point estimate and of \cite{EPS87III}.
\end{enumerate}
\end{corollary}

\begin{proof}
For \textup{(i)}, retain the prime values in the truncation of
Lemma~\ref{lem:additive-shift-truncation}. The primes with
$g\nmid w(p)$ have convergent reciprocal sum, giving the
periodic approximations for $\pi_b$. Apply the coloured model at
scale $\xi=\psi(Y)$ to the cells in each residue class modulo $g$;
their limiting rates are $g\pi_b$. The void and collision
inequalities, restricted-dilation summation and removal of the
truncation give the lower bounds. For constant prime value $c$,
Theorem~\ref{thm:AS} and Poisson summation on the
$c$ frequency arcs give the phase-conditioned Poisson laws.

For \textup{(ii)}, use
$x_0=\lceil(12\lambda)^\alpha\rceil$ and
$\ell=\lfloor\lambda^{(3+\alpha)/2}\rfloor$ with
$\lambda=\log\log Y$. A landing cell has reference mass
$O_\alpha(\lambda^{-\min(1/2,\alpha-1/2)})=o(1)$,
so the counting interface gives the lower bounds. A
two-dimensional Fourier expansion gives the ordered collision
constant one and hence the Poisson laws. This last step uses
the arbitrary second function in
Theorem~\ref{thm:AS}, beyond
\eqref{hyp:log-correlation}.

For \textup{(iii)}, group cells into disjoint translates of $F$
after adjoining a uniform residue shift modulo $1+\max F$.
The averaged group intensity is at most $|F|+o(1)$;
Theorem~\ref{thm:inc-array}(ii) applies. Each wild source affects
at most $|F|$ patterns. For the equality,
use the joint Poisson law in Theorem~\ref{thm:additive-shift}(ii)
on the fixed offsets in $F$; its all-zero probability is $e^{-|F|}$.
The parameter, boundary and kernel estimates for these three steps are given in
\hyperref[app:additive-shift-extensions]{Appendix~\ref*{app:counting}}.
\end{proof}

For $G_w(N)$, Kucheriaviy \cite[Theorem~3]{Kuch23} gives a lower
bound of the order of the number of nonvalues up to $N$ when
$w(n)\ll n^\varepsilon$ for a fixed $0<\varepsilon<1$.

Let $N_1(x)$ count sources $n\le x$ sharing their $h_+$-value with
another positive integer, and $N_2(x)$ pairs $n<m\le x$ with equal
$h_+$-values. Erd\H{o}s, S\'ark\"ozy and Pomerance conjectured linear
asymptotics \cite[p.~332]{EPS85I}; their ordered count is
$\lfloor x\rfloor+2N_2(x)$. Part~III states the conjecture for
$N_2(x)$ and notes that represented heights of upper density below
one imply $N_2(x)\gg x$ \cite[p.~5]{EPS87III}.
Theorem~\ref{thm:additive-shift}(i) gives that density bound;
Proposition~\ref{prop:arith-interface}(i) directly gives
$\liminf N_2(x)/x\ge1/2$.

\begin{corollary}[The Erd\H{o}s--S\'ark\"ozy--Pomerance asymptotics]
\label{cor:eps-almost-all}
Without the two-point estimate, $N_1(x)\ge(e^{-1}-o(1))x$ and
$(\tfrac12-o(1))x\le N_2(x)\ll x$ as $x\to\infty$.
By the two-point estimate, as $x\to\infty$ through
all real values,
\[
 N_1(x)=(1-e^{-1}+o(1))x,\qquad
 N_2(x)=\bigl(\tfrac12+o(1)\bigr)x,
\]
and $\#\{m\le x:H_+(m)=k\}=(e^{-1}/k!+o(1))x$ for every fixed
integer $k\ge0$. The bound $\limsup_{x\to\infty}N_2(x)/x\le1/2$
alone also suffices for these three asymptotics.
\end{corollary}

\begin{proof}
Equation~\eqref{eq:additive-shift-collisions} gives the bound for
$N_1$. For $N_2$ the lower bound follows from
Proposition~\ref{prop:arith-interface}(i) with the plus sign,
and the upper bound without the two-point estimate is
\cite[Theorem~3.1]{EPS87III}.

By the two-point estimate, Proposition~\ref{prop:res-collision-upper}
gives $C_+(u)=1/2+o(1)$ at every scale. A crossing pair
$n\le u<m\le2u$ satisfies
$m-n=\omega(n)-\omega(m)\le\log u/\log2$.
There are $O(\log^2(2u))$ such pairs, and therefore
\[
 N_2(2u)-N_2(u)=uC_+(u)+O(\log^2(2u)).
\]
Summing over $u=x/2^j$ down to a fixed scale gives $N_2(x)=O(x)$,
with crossing error $O(\log^3(2x))$. The final $J$ blocks have total
length $x(1-2^{-J})$; the remaining prefix costs $O(x2^{-J})$.
Divide by $x$, let $x\to\infty$, then $J\to\infty$, to obtain
$N_2(x)\sim x/2$ without taking a moment of a weak limit.

The fixed multiplicity counts follow from Theorem~\ref{thm:binhit}
and Corollary~\ref{cor:inc-logfrequency}. Every height at most $x$
has all its sources at most $x$, and only $O(\log x)$ sources
$n\le x$ have height above $x$. Consequently
\[
 N_1(x)=\lfloor x\rfloor-\#\{m\le x:H_+(m)=1\}+O(\log x),
\]
which gives the stated constant. The number of represented
heights has the same constant $1-e^{-1}$ by the void probability,
but it is a different count.

Under the cumulative upper criterion alone,
$N_2(x)\sim x/2$ follows from
Proposition~\ref{prop:arith-interface}(i).
Corollary~\ref{cor:res-natural-conditional} gives the natural
preimage frequencies, and the preceding identity gives the
asymptotic for $N_1$.
\end{proof}

By the two-point estimate, the ordered pair constants
through all scales are $1$ for distinct sources and $2$ with the
diagonal included.

Independently of the two-point estimate, the boundary estimate above gives
$N_1(x)=V(x)+\#\{m\le x:H_+(m)\ge2\}+O(\log x)$.
Thus Theorem~\ref{thm:omega-unconditional} gives
$N_1(x)\ge(e^{-1}+c-o(1))x$ for some $c>0$, using
\cite[Theorem~3.1]{EPS87III} for the multiple heights.

\paragraph{A single gap on every scale.}
For this corollary we use the fully active case of
Theorem~\ref{thm:AS}, proved in Appendix~\ref{app:AS}.
We record the specialization needed below. Fix an
integer $b\ge1$ and put $\lambda=\log\log u$. Let $g_1,g_2$ be
$1$-bounded multiplicative functions with
$g_1(p)=e(\vartheta)$ for $\lambda<p\le u^2$ and
$\|\vartheta\|_{\mathbb R/\mathbb Z}\ge\lambda^{-1/4}$.
There are absolute constants $a,C>0$ such that, for all sufficiently
large $u$ (depending on $b$), all integers $1\le W\le\lambda^{25}$
and every residue $s\bmod W$,
\[
 \left|\frac Wu\sum_{\substack{u<n\le2u\\n\equiv s\pmod W}}
           g_1(n+b)g_2(n)\right|\le C e^{-a\sqrt\lambda}.
\]
Indeed, in Theorem~\ref{thm:AS} take $X=u$, all primes active and $A=1$.
Both $W$ and $b$ are eventually in its allowed range.
The two-site model from the proof of
Proposition~\ref{prop:res-collision-upper} will be used at this fixed gap.

\begin{corollary}[Equal values at a fixed gap on every scale]
\label{cor:single-gap}
Fix $c$-pure data as in Definition~\ref{def:res-pure}, with exponent
$\varkappa$ and mark $U$, an integer $b\ge1$, an integer $m$ and a set
$\mathcal S\subset\Z^2$. The density
\[
 \kappa=d\{n:\ (U(n),U(n+b))\in\mathcal S,\
          \varkappa(n+b)\equiv \varkappa(n)+m \pmod{\mathsf t}\}
\]
exists. As $x\to\infty$ through all real values,
\begin{equation}\label{eq:single-gap}
 \#\{n\le x:\ (U(n),U(n+b))\in\mathcal S,\ \varkappa(n+b)-\varkappa(n)=m\}
 =\frac{\kappa+o(1)}{2\sqrt{\pi\log\log x}}\,x .
\end{equation}
In particular, for every fixed $b\ge1$,
\[
 \#\{n\le x:\omega(n)=\omega(n+b)\}\sim
 \#\{n\le x:\Omega(n)=\Omega(n+b)\}\sim
 \frac{x}{2\sqrt{\pi\log\log x}},
\]
with relative error $O\bigl((\log\log\log x)^2(\log\log x)^{-1/4}\bigr)$
in both cases, and
\[
 \#\{n\le x:\tau(n)=\tau(n+1)\}\sim\frac{c_\tau\,x}{2\sqrt{\pi\log\log x}},
\]
where $U_\tau(n)$ is the odd part of $\tau(n)$ and
$c_\tau=d\{n:U_\tau(n+1)=U_\tau(n)\}>0$.
More generally, let $r=2^k a/a'$ with $k\in\Z$ and coprime odd
integers $a,a'\ge1$.
Then
\[
 \#\{n\le x:\tau(n+1)=r\,\tau(n)\}
 \sim\frac{c_{\tau,a/a'}\,x}{2\sqrt{\pi\log\log x}},
 \qquad
 c_{\tau,a/a'}=d\{n:a'U_\tau(n+1)=aU_\tau(n)\}>0 .
\]
This constant depends only on the odd part $a/a'$ of $r$, with
$c_{\tau,1}=c_\tau$.
\end{corollary}

Appendix~\ref{app:proof-single-gap} uses Fourier inversion:
Theorem~\ref{thm:AS} controls high frequencies in progressions of
modulus at most $(\log\log u)^{25}$; Lemma~\ref{lem:model} and the
local law for two Poisson variables' difference give the low-frequency
main term. Prime and valuation cutoffs for exact marks are fixed
while $u\to\infty$, then removed.

%% file: figures/hits.tex
% Generated by figures/plot_hits.py; edit the script, not this file.
\begin{tikzpicture}[x=1.45cm,y=7.2cm,font=\small]
\definecolor{hitlight}{RGB}{151,190,209}
\definecolor{hitdark}{RGB}{38,91,119}
\draw[black!15] (-.5,0.1) -- (6.5,0.1);
\node[anchor=east] at (-.55,0.1) {0.1};
\draw[black!15] (-.5,0.2) -- (6.5,0.2);
\node[anchor=east] at (-.55,0.2) {0.2};
\draw[black!15] (-.5,0.3) -- (6.5,0.3);
\node[anchor=east] at (-.55,0.3) {0.3};
\draw[black!15] (-.5,0.4) -- (6.5,0.4);
\node[anchor=east] at (-.55,0.4) {0.4};
\draw[black!15] (-.5,0.5) -- (6.5,0.5);
\node[anchor=east] at (-.55,0.5) {0.5};
\filldraw[fill=hitlight,draw=black,line width=.25pt] (-0.310,0) rectangle (-0.130,0.2907000000);
\filldraw[fill=hitdark,draw=black,line width=.25pt] (-0.100,0) rectangle (0.080,0.3012670000);
\filldraw[fill=white,draw=black,line width=.25pt] (0.110,0) rectangle (0.290,0.3678794412);
\node[anchor=north] at (0,-.012) {0};
\filldraw[fill=hitlight,draw=black,line width=.25pt] (0.690,0) rectangle (0.870,0.4487000000);
\filldraw[fill=hitdark,draw=black,line width=.25pt] (0.900,0) rectangle (1.080,0.4431210000);
\filldraw[fill=white,draw=black,line width=.25pt] (1.110,0) rectangle (1.290,0.3678794412);
\node[anchor=north] at (1,-.012) {1};
\filldraw[fill=hitlight,draw=black,line width=.25pt] (1.690,0) rectangle (1.870,0.2324000000);
\filldraw[fill=hitdark,draw=black,line width=.25pt] (1.900,0) rectangle (2.080,0.2120020000);
\filldraw[fill=white,draw=black,line width=.25pt] (2.110,0) rectangle (2.290,0.1839397206);
\node[anchor=north] at (2,-.012) {2};
\filldraw[fill=hitlight,draw=black,line width=.25pt] (2.690,0) rectangle (2.870,0.0264000000);
\filldraw[fill=hitdark,draw=black,line width=.25pt] (2.900,0) rectangle (3.080,0.0415800000);
\filldraw[fill=white,draw=black,line width=.25pt] (3.110,0) rectangle (3.290,0.0613132402);
\node[anchor=north] at (3,-.012) {3};
\filldraw[fill=hitlight,draw=black,line width=.25pt] (3.690,0) rectangle (3.870,0.0018000000);
\filldraw[fill=hitdark,draw=black,line width=.25pt] (3.900,0) rectangle (4.080,0.0020150000);
\filldraw[fill=white,draw=black,line width=.25pt] (4.110,0) rectangle (4.290,0.0153283100);
\node[anchor=north] at (4,-.012) {4};
\filldraw[fill=hitlight,draw=black,line width=.25pt] (4.690,0) rectangle (4.870,0.0000000000);
\filldraw[fill=hitdark,draw=black,line width=.25pt] (4.900,0) rectangle (5.080,0.0000150000);
\filldraw[fill=white,draw=black,line width=.25pt] (5.110,0) rectangle (5.290,0.0030656620);
\node[anchor=north] at (5,-.012) {5};
\filldraw[fill=hitlight,draw=black,line width=.25pt] (5.690,0) rectangle (5.870,0.0000000000);
\filldraw[fill=hitdark,draw=black,line width=.25pt] (5.900,0) rectangle (6.080,0.0000000000);
\filldraw[fill=white,draw=black,line width=.25pt] (6.110,0) rectangle (6.290,0.0005941848);
\node[anchor=north] at (6,-.012) {$\ge6$};
\draw (-.5,0) -- (6.5,0);
\node[anchor=south] at (-.1,.515) {frequency};
\node[anchor=north] at (3,-.057) {number of representations};
\filldraw[fill=hitlight,draw=black,line width=.25pt] (2.10,.512) rectangle (2.26,.533);
\node[anchor=west] at (2.30,.5225) {$N=10^4$};
\filldraw[fill=hitdark,draw=black,line width=.25pt] (3.55,.512) rectangle (3.71,.533);
\node[anchor=west] at (3.75,.5225) {$N=10^6$};
\filldraw[fill=white,draw=black,line width=.25pt] (5.00,.512) rectangle (5.16,.533);
\node[anchor=west] at (5.20,.5225) {$\operatorname{Pois}(1)$};
\end{tikzpicture}

%% file: sections/independent_bases.tex
\section{Multiplicative coefficients}\label{sec:exchange}
For part~(i) of Theorem~\ref{thm:main-multiplicative}, independence
of an active value $a_i$ and $B$ spreads the mantissas of $a_i^zB^{-j}$
through long cells. Weighted transpositions quantify the uncertainty
in locations after sizes are fixed; separated size classes supply
almost full digit entropy. The same construction treats the expanding
direction of a Pisot torus, with a real algebraic base.

\subsection{Normality}

\begin{theorem}[Exponential regime]\label{thm:I}
Let $g\in\mathcal M^\sharp(a_1,\ldots,a_r)$ and let $B\ge2$ be an integer.
Let $\mathcal I$ consist of the indices $i$ for which $a_i$ and $B$
are multiplicatively independent. If
\begin{equation}\label{eq:independent-mass}
 \liminf_{x\to\infty}\frac{\sum_{i\in\mathcal I}A_i(x)}{A(x)}>0,
\end{equation}
then $\sum_{n\ge1}g(n)B^{-n}$ is normal in base $B$.
In particular one independent value carrying a positive lower proportion
of the active reciprocal mass suffices.
\end{theorem}

\begin{proof}
The exchange bound and the common frame give the digit entropy.
At each scale choose an independent class of largest window mass;
\eqref{eq:independent-mass} gives \eqref{eq:pivot-mass}. Relabel it as
$1$, put $a=a_1$, $\beta=B$ and $\alpha_0=\log_aB$.
This irrational number satisfies \eqref{X:type}; the finitely many
possible pivots have uniform constants. We verify the hypotheses of
Proposition~\ref{prop:frame} for all large $Y$, with the tail exponent
$\eta_0$ from \eqref{tail:eta}. By \eqref{F:structure} the function
$U_d(\zeta;w)$ of the frame is \eqref{X:U}. By \eqref{top:target} the event
$\operatorname{top}_d=c_d$ is $U_d\in\mathcal T_{c_d}$, a target set with
$\iota=B^{-\ell}$ and $\gp=1/2$. So \eqref{X:atom} is condition (i), with
$\eta$ the cell multisets of cards, $P_d$ the number of selected cards and
$\vartheta$ as in \eqref{X:atom}. Since $\log_Bx=\log_ax/\alpha_0$, \eqref{X:gain}
and Lemma~\ref{lem:coverage} give
\[
 \frac1{L^*}\sum_s\E_{N,s}\sum_{d}P_d(\eta^*)\log_B\frac1\vartheta
 \ge(1-o(1))M\ell ,
\]
which is condition (ii).
\end{proof}

\begin{remark}\label{rem:classM}
The uniform local growth bounds defining $\mathcal M^\sharp$ provide the
same fractional moment for the digit tail in Lemma~\ref{lem:tail}
and the Pisot truncation in Lemma~\ref{lem:truncation}; they also
control the heights in Section~\ref{sec:resonance}.
For $a^{\Omega(n)}$ every coefficient is a power of $a$, so condition
(Q) of Lemma~\ref{lem:Q} is not needed for this function.
\end{remark}

%% file: sections/resonance.tex
\section{Resonance}\label{sec:resonance}
For part~(ii) of Theorem~\ref{thm:main-multiplicative}, write
$a_i=c^{\mathsf t_i}$, $B=c^{\mathsf r}$ with integer $c\ge2$;
prime factorization gives this form for dependent integers. The terms
$\prod_i a_i^{Z_i}B^{-j}=c^{\sum_i\mathsf t_iZ_i-\mathsf rj}$ have
integral heights. Our constant-block lower bound gives nonnormality
for $B\ge3$, and for $B=2$ with sufficiently sparse support, also
for signed local factors.

\subsection{Blocks of zeros and support density}

Use the class $\mathcal M^\sharp$ of Section~\ref{sec:frame}. Write $F_p=H_p$
on $S_0$ and $F_p=G_p$ otherwise, so $g(n)=\prod_pF_p(v_p(n))$;
the exceptional factors are included also at valuation zero.

\begin{lemma}[Support density]\label{lem:zero:support}
For $g\in\mathcal M^\sharp$ the support has natural density
\[
 \delta(g)=\prod_p\left((1-1/p)
       \sum_{\substack{v\ge0\\F_p(v)\ne0}}p^{-v}\right),
 \qquad 0<\delta(g)\le1.
\]
Let $w\ge2$ be an integer with every prime in $S_0$ at most $w$;
let $e_q$ be least with $q^{e_q}>w^2$, and put
$Q=\prod_{q\le w}q^{e_q}$ and
$v'_q(b)=\sum_{1\le v<e_q}\ind_{q^v\mid b}$. For uniform $b\bmod Q$, set
\[
 D_w=\P_b\bigl(F_q(v'_q(b))\ne0\text{ for all }q\le w\bigr).
\]
Then $|D_w-\delta(g)|\le2/w$.
\end{lemma}

The proof is included in Appendix~\ref{app:zero-blocks}.

\begin{theorem}[Resonant blocks and support density]\label{thm:zero}
Let $c\ge2$, $\mathsf r\ge1$ and $\mathsf t_i\ge1$ be integers, with
$B=c^{\mathsf r}$ and $a_i=c^{\mathsf t_i}$.
Let $g\in\mathcal M^\sharp(a_1,\ldots,a_r)$ and put
$\alpha=\sum_{n\ge1}g(n)B^{-n}$.
For every $\epsilon>0$ there is $L_\epsilon$ such that for every integer
$L\ge L_\epsilon$,
\[
 \liminf_{N\to\infty}\frac1N
 \#\{N<n\le2N:\ \|B^n\alpha\|<B^{-L}\}
 \ge e^{-(\delta(g)+\epsilon)L},
\]
where $\|x\|=\min_{m\in\Z}|x-m|$. If all coefficients $g(n)$ are
nonnegative, the same bound holds with $\{B^n\alpha\}<B^{-L}$ in place
of $\|B^n\alpha\|<B^{-L}$.
Consequently $\alpha$ is not normal in base $B$ whenever
$\delta(g)<\log B$, in particular for every resonant $B\ge3$.
\end{theorem}

Indeed a normal number has frequency $2B^{-L}$ in the two intervals
$[0,B^{-L})$ and $(1-B^{-L},1)$, whereas for
$0<\epsilon<\log B-\delta(g)$ the displayed lower bound exceeds
$2B^{-L}$ for all large $L$. For nonnegative coefficients just the first
interval suffices.

\begin{corollary}[The dichotomy for $B\ge3$]\label{cor:dichotomy}
Let $B\ge3$ and $g\in\mathcal M^\sharp(a_1,\ldots,a_r)$, with
$\liminf_x A_i(x)/A(x)>0$ for every $i$.
Then $\sum_ng(n)B^{-n}$ is normal in base $B$ if and only if
some $a_i$ is multiplicatively independent of $B$.
\end{corollary}

\begin{proof}
Apply Theorem~\ref{thm:I} if some value is independent. Otherwise write
$B=c^{\mathsf r}$ with $c$ not a perfect power. Comparison of prime
exponents shows that every dependent integer $a_i$ is a positive
integral power of $c$. Theorem~\ref{thm:zero} applies, since
$\delta(g)\le1<\log B$.
\end{proof}

\begin{remark}[Base $2$]\label{rem:boundary}
For a resonant coefficient sequence with $\delta(g)<\log2$, the theorem
does give nonnormality in base $2$. It does not settle the full-support
case $\delta(g)=1$: the lower bound $e^{-(1+\epsilon)L}$
is below $2^{-L}$.
For all-active coefficients and for the partially active pure data
covered by Theorem~\ref{thm:res-partial}(ii), the circle law of
Section~\ref{sec:binary} gives binary nonnormality. At density
$1/2$ this requires the quantitative mismatch condition of
Proposition~\ref{prop:half-import}(i). The zero-block bound above
uses only the relative sieve.
\end{remark}

\subsection{The idea}
Write $g(m)=\upsilon(m)c^{\sum_i\mathsf t_i\omega_i^*(m)}$,
where $\omega_i^*(m)$ counts the class-$i$ primes with $v_p(m)=1$ and
\[
 \upsilon(m)=\prod_{p\in S_0}H_p(v_p(m))
      \prod_{\substack{p\notin S_0\\v_p(m)\ge2}}G_p(v_p(m)).
\]
The term of the site $j$ in $B^n\alpha\equiv\sum_{j\ge1}g(n+j)B^{-j}$ is
\[
 \upsilon(n+j)c^{-x},\qquad x=\mathsf rj-\sum_i\mathsf t_i\omega_i^*(n+j).
\]
A site with $x\le0$ contributes an integer, also when its sign is negative.
A site of large height contributes little in absolute value. A fixed
nonzero coefficient can disturb about $L$ shifted positions; retaining
its support indicator in the residue-class average gives the leading
bound $\delta(g)L$ for the mean number of disturbing sites. We bound
the event of no disturbing site from below without assuming a Poisson
limit for the arithmetic coefficients.

The small empty-window probability needs a relative lower bound.
Lemma~\ref{lem:model} leaves active primes above its cutoff, each
moving the height by at most $\max_i\mathsf t_i$, and its additive
error accumulates over site tuples. Instead use Lemma~\ref{lem:sieve}
at a fixed level $u$, with boundedly many offsets, a fixed-width
buffer for primes above $N^{1/u}$ and fixed-order Bonferroni
inequalities. Appendix~\ref{app:zero-blocks} proves that the omitted
primes, large sieve cores and geometric tail each cost less than the
empty-window probability for sufficiently large block length.

%% file: sections/pisot_bases.tex
\section{Pisot bases}\label{sec:pisot}

A Pisot base has one expanding real direction. Forward coefficients act
along this line. Past coefficients are weighted by an exponentially
decaying kernel on the stable subspace. We prove the two parts of
Theorem~\ref{thm:main-pisot}, the multiplicative theorem and the
additive criterion, by applying the frame to torus itineraries.

\subsection{Setting}
Let $\Phi$ be an integer $q\times q$ matrix with irreducible
characteristic polynomial, one eigenvalue $\beta>1$, and all other
eigenvalues of modulus less than one. It is nonsingular: otherwise
irreducibility would make its characteristic polynomial $x$, contrary
to $\beta>1$. Write $P_u,P_s$ for the expanding
and contracting projections. Fix $v\in\Z^q\setminus\{0\}$ and $e_u=P_uv$.
Then $e_u\ne0$, since the rational span of the iterates of $v$ is the whole
space by irreducibility. For $q>1$ let $\rho_\Phi$ be the largest modulus of a contracting
eigenvalue; for $q=1$ put $\rho_\Phi=1/2$. The characteristic polynomial
is separable, so $\Phi$ is diagonalizable over $\mathbb C$ and
$\|\Phi^jP_s\|\ll_\Phi\rho_\Phi^j$ for $j\ge0$.
Write $T_\Phi x=\Phi x\bmod\Z^q$, $h=\log_2\beta$, and
$x_u=\sum_{n\ge1}u(n)\beta^{-n}e_u$.
For the companion matrix and the integral trace vector,
$e_u=(1,\beta,\ldots,\beta^{q-1})^T$. Uniform distribution of its
power orbit is equivalent to normality of the full greedy expansion
(Lemma~\ref{lem:mme}(ii)); this is the bridge from arithmetic
coefficients to Pisot digits. The Pisot property enters twice: the
other conjugates contract, so each coefficient affects the orbit only
near its own position, and Lemma~\ref{lem:mme}(ii) is a statement about
Pisot bases. With a further conjugate of modulus at least one, the
whole past stays in the orbit. The finite partitions and target
intervals used in the proof are specified in
Appendix~\ref{app:pisot-verification}.

\subsection{Euler-product coefficients in Pisot bases}

\begin{theorem}\label{thm:J}
In the setting above, let $q\ge2$ and $u\in\mathcal M^\sharp(a_1,\ldots,a_r)$.
Then the orbit of
\[
 x_u=\sum_{n\ge1}u(n)\beta^{-n}P_uv
\]
under $T_\Phi$ is uniformly distributed on $\mathbb T^q$.
No assumption that $\Phi$ is unimodular is required.
\end{theorem}

\begin{proof}[Proof idea]
The bilateral identity expresses the past through a contracting
kernel. After truncation it is a fixed outer shift, while the forward
terms use exactly the exchange construction of
Appendix~\ref{app:exchange-construction}. At each scale choose a class of largest active mass. A nontrivial
conjugate shows that $\log_{a_i}\beta$ is irrational for every $i$; the target intervals along
the expanding direction have length $O(\beta^{-\ell})$.
The full verification is in Appendix~\ref{app:pisot-verification}.
\end{proof}

\begin{corollary}[Scalar coefficient and Lambert series]\label{cor:pisot-lambert}
Let $\beta>1$ be a Pisot number of degree at least two, and let
$u\in\mathcal M^\sharp(a_1,\ldots,a_r)$.
Then the full greedy base-$\beta$ expansion of
$\alpha=\sum_{n\ge1}u(n)\beta^{-n}$ is generic for the Parry measure.
In particular this holds for
\[
 \sum_{n\ge1}\frac1{\beta^n-1}
 =\sum_{n\ge1}\tau(n)\beta^{-n}.
\]
\end{corollary}

\begin{proof}
Take the companion matrix of the minimal polynomial, with
$w(z)=(1,z,\ldots,z^{q-1})^T$ and $\Phi w(z)=zw(z)$.
The integral trace vector $v=\sum_z w(z)$ satisfies
$P_uv=w(\beta)$; hence $x_u=\alpha w(\beta)$.
Theorem~\ref{thm:J} gives uniform distribution of
$(\beta^m\alpha,\ldots,\beta^{m+q-1}\alpha)$, and
Lemma~\ref{lem:mme}(ii) gives the assertion, with the stated sign
convention if $\alpha<0$.
For $\tau$, take $a=2$, no exceptional primes, and
$G_p(v)=v+1\le2^v$. The displayed Lambert identity follows by
absolutely convergent geometric summation.
\end{proof}

For $g\in\mathcal M_a^*$ the Parry word frequencies satisfy the rate
of Theorem~\ref{thm:rate} up to a factor $(\log\nu)^{1/3}$
(Theorem~\ref{thm:rate-pisot}). Its proof compares digits with torus
itineraries directly, without Lemma~\ref{lem:mme}.

\paragraph{Necessity of the active-prime condition.}\label{par:active-prime-sharpness}
Retain the local conditions defining $\mathcal M^\sharp$ but suppose
$\sum_{p\in\mathcal P_0}1/p<\infty$. Then the conclusions of
Theorems~\ref{thm:I}, \ref{thm:J}, and
Corollary~\ref{cor:pisot-lambert} fail. Thus divergence is necessary in every base considered here, and is
the exact normality threshold for nonintegral Pisot bases, as in
Theorem~\ref{thm:addpisot}. This is not an individual converse to
the zero-block bound of Theorem~\ref{thm:zero}.

The proof uses periodic coefficient approximations and is given in
Appendix~\ref{app:active-prime-converse}.

\subsection{Additive coefficients in every Pisot base}\label{ssec:addpisot}

\begin{theorem}\label{thm:addpisot}
Let $\beta>1$ be a Pisot number of degree $q$, and let $f$ be an
integer-valued additive function with $|f(p^a)|\le Ca$ for every prime
$p$ and $a\ge1$. Put $\alpha=\sum_{n\ge1}f(n)\beta^{-n}$. The following
are equivalent:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item $\sum_{p:f(p)\ne0}1/p=\infty$;
\item $(\beta^m\alpha,\ldots,\beta^{m+q-1}\alpha)_{m\ge0}$ is uniformly
distributed modulo $\Z^q$;
\item the full greedy base-$\beta$ expansion of $\alpha$ is generic for the
Parry measure.
\end{enumerate}
Under these conditions $\alpha\notin\mathbb Q(\beta)$.
In particular, for any set of primes $\mathcal A$ the number
$\sum_{p\in\mathcal A}(\beta^p-1)^{-1}$ is normal in base $\beta$ exactly
when $\sum_{p\in\mathcal A}1/p$ diverges.
\end{theorem}

\begin{proof}[Proof idea]
Prime-power increments are periodic in mean and do not change Haar
genericity. If the reciprocal sum converges, they approximate the whole
orbit and exclude normality. If it diverges, retain primes with one
fixed nonzero value of $f(p)$, scale by their reciprocal sum, and use
separated Poisson pivots in the common entropy frame.
Appendix~\ref{app:additive-pisot} gives the complete argument, including
arbitrarily slow divergence and the exclusion of $\mathbb Q(\beta)$.
\end{proof}

\subsection{Thin perturbations and periodic factors}\label{ssec:thin}

The additive criterion is stable under two changes of the coefficients
that occur in the applications: changes of the Lambert coefficients
with convergent weighted sum, and periodic factors. Both are needed for
the reciprocal quadratic sums in Section~\ref{ssec:quadratic-proof};
the first also enters the remark on Erd\H{o}s Problem~257 in
Section~\ref{ssec:erdos257}.

Call an integer sequence $(c_a)_{a\ge1}$ \emph{thin} if
$\sum_a|c_a|/a<\infty$, and put
\[
 e(n)=\sum_{a\mid n}c_a,\qquad
 \eta_H=\sum_{a>H}\frac{|c_a|}{a}.
\]
A set $C\subset\mathbb N$ is thin if $\ind_C$ is.

\begin{corollary}[Thin perturbations]\label{cor:thin}
Let $\beta$ and $f$ be as in Theorem~\ref{thm:addpisot}, and let
$(c_a)$ be thin. Then $\sum_{n\ge1}(f(n)+e(n))\beta^{-n}$ is normal in
base $\beta$ if and only if $\sum_{p:f(p)\ne0}1/p=\infty$, and in that
case it does not lie in $\mathbb Q(\beta)$.
In particular, if $\mathcal A$ is a set of primes and
$A\subset\mathbb N$ is such that $A\triangle\mathcal A$ is thin, then
$\sum_{a\in A}(\beta^a-1)^{-1}$ is normal in base $\beta$ exactly when
$\sum_{p\in\mathcal A}1/p$ diverges.
\end{corollary}

\begin{proof}
The truncations $e_Q(n)=\sum_{a\mid n,\,a\le Q}c_a$ are integer-valued
and periodic, and
$X^{-1}\sum_{n\le X}|e(n)-e_Q(n)|\le\eta_Q\to0$.
Lemma~\ref{transfer:periodic-approximation}, in the torus of the proof
of Theorem~\ref{thm:addpisot}, shows that the orbit of $x_f+x_e$ is
Haar-generic if and only if that of $x_f$ is; no additivity of $f+e$
is required. Theorem~\ref{thm:addpisot} therefore gives the asserted
normality criterion, and its trace argument applies unchanged to
$\alpha=\sum_{n\ge1}(f(n)+e(n))\beta^{-n}$ and gives
$\alpha\notin\mathbb Q(\beta)$ in the normal case.
For the second assertion take $f(n)=\#\{p\in\mathcal A:p\mid n\}$ and
$c_a=\ind_A(a)-\ind_{\mathcal A}(a)$.
\end{proof}

For example, the primes together with the squares give normal numbers
in every Pisot base, since $\sum_{m\ge1}m^{-2}<\infty$.
Theorem~\ref{thm:pisot-large-divisors} extends this transfer to vanishing
fractional moments of the absolute divisor tails and decides membership
in the base field in the nonnormal case.
More generally, Lemma~\ref{transfer:periodic-approximation} shows that
adding $\sum_{n\ge1}e(n)\beta^{-n}$ with thin $(c_a)$ preserves
normality and its failure in every Pisot base, integers included.
Theorems~\ref{thm:main-multiplicative}, \ref{thm:main-pisot}
and~\ref{thm:fields} therefore decide normality also after such a
change of the coefficients; digit frequencies, and the bound in
Theorem~\ref{thm:main-multiplicative}(ii), may change.

Periodic factors arise when a Lambert series carries alternating signs
or is restricted to a residue class of exponents.

\begin{theorem}[Periodic factors]\label{thm:addpisot-twist}
Let $\beta$ and $f$ be as in Theorem~\ref{thm:addpisot}, let $(c_a)$
be thin with $e(n)=\sum_{a\mid n}c_a$, and let $\chi,\pi:\Z\to\Z$ be
periodic with a common period $k_0$. Suppose that $\chi(r)\ne0$
whenever $\gcd(r,k_0)=1$, and put
\[
 \alpha=\sum_{n\ge1}\bigl(\chi(n)f(n)+e(n)+\pi(n)\bigr)\beta^{-n}.
\]
Then conditions \textup{(i)}--\textup{(iii)} of
Theorem~\ref{thm:addpisot} are equivalent for this $\alpha$, and
under them $\alpha\notin\mathbb Q(\beta)$. If \textup{(i)} fails,
then \textup{(ii)} fails for every periodic $\chi$.
\end{theorem}

\begin{proof}[Proof idea]
Periodic approximation removes the thin part and the periodic summand,
as in Corollary~\ref{cor:thin}. For sufficiency the proof of
Theorem~\ref{thm:addpisot} runs with the coefficient $\chi F$, where
$F(n)=\sum_{p\mid n}f(p)$. The residue of the read position modulo
$k_0$ becomes part of the remainder, at a cost of $\log_2k_0$ bits.
At an unshared pivot the argument of $\chi$ has no prime factor at
most $D$, so the factor is a nonzero bounded integer there and only
rescales the retained Poisson count. Appendix~\ref{app:addpisot-twist}
gives the details.
\end{proof}

%% file: sections/profile_criterion.tex
\section{The profile criterion}\label{sec:additive}

For Theorem~\ref{thm:main-profile} use $u(n)=\psi(f(n))$, with
$f=\omega,\Omega$ and integer profile $\psi$. The growth bound in
Appendix~\ref{app:profile-comparison} places the regular profiles
below in $\mathcal A$. On a dyadic block, $f$ has bulk width about
$\sqrt{\log\log n}$ around $\log\log n$. Normality holds exactly
when the profile's absolute variation over that width tends to
infinity (Figure~\ref{fig:profile-threshold}).
We write $e(x)=e^{2\pi ix}$ and
$\Delta\psi(v,w)=|\psi(w)-\psi(v)|$.

\subsection{The criterion}

\begin{theorem}[Profile criterion]\label{thm:K}
Let $f=\omega$ or $f=\Omega$, and let $\psi:\Z_{\ge0}\to\Z$ be monotone on
$[x_\psi,\infty)$. Suppose there are constants $c>0$ and $\Gamma\ge1$
and, for every integer $v\ge x_\psi$, a number $s_v\ge0$ such that
\begin{equation}\label{K:slope}
 \frac{s_v}\Gamma\,(w'-v')-1\le\Delta\psi(v',w')\le\Gamma\,s_v\,(w'-v')+1
 \qquad\text{for all integers }v\le v'<w'\le v+c\sqrt v.
\end{equation}
Then for every integer $B\ge2$ the number $\sum_{n\ge1}\psi(f(n))B^{-n}$ is
normal in base $B$ if and only if
\[
 s_v\sqrt v\longrightarrow\infty\quad(v\to\infty),\qquad\text{equivalently}\qquad
 \bigl|\psi(v+\lfloor\sqrt v\rfloor)-\psi(v)\bigr|\longrightarrow\infty .
\]
Thus, for a fixed profile $\psi$, the family
$\alpha_B=\sum_{n\ge1}\psi(f(n))B^{-n}$ is normal in its respective
bases either for every integer $B\ge2$ or for none.
\end{theorem}

Condition \eqref{K:slope} makes the profile linear on
$[v,v+c\sqrt v]$, up to $\Gamma$ and rounding, without a positive
lower slope bound. Its lower inequality prevents concentration;
large total increase alone does not, as $2^x$ illustrates.
Comparing overlapping windows in Appendix~\ref{app:profile-comparison}
propagates the bounds across boundedly many windows when
$s_v\sqrt v\to\infty$, proves the equivalence in Theorem~\ref{thm:K},
and gives $|\psi(n)|\le C_\psi2^n$, hence $\psi\circ f\in\mathcal A$.

\begin{lemma}[Floors of smooth profiles]\label{lem:floors}
Let $\varphi:[x_\varphi,\infty)\to\mathbb R$ be differentiable with
$\varphi'>0$, and suppose that for some constants $c>0$ and
$G\ge1$: $\varphi'(x')\le G\varphi'(x)$ for all $x,x'\ge x_\varphi$ with
$|x-x'|\le c\sqrt x$. Define $\psi(k)=\lfloor\varphi(k)\rfloor$ for integers
$k\ge x_\varphi$, and assign arbitrary integer values at the finitely
many remaining nonnegative integers. Then $\psi$ satisfies the
hypotheses of Theorem~\ref{thm:K} with $\Gamma=G$ and $s_v=\varphi'(v)$.
Thus $\sum_n\psi(f(n))B^{-n}$ is normal in base $B$ if and
only if $\varphi'(v)\sqrt v\to\infty$.
\end{lemma}

\begin{proof}
The profile is eventually non-decreasing. For
$v\le v'<w'\le v+c\sqrt v$, the mean value theorem gives
$\varphi(w')-\varphi(v')=(w'-v')\varphi'(\xi)$, with
$\xi\in[v,v+c\sqrt v]$. Since $|\xi-v|\le c\sqrt v\le c\sqrt\xi$,
both comparisons apply:
$\varphi'(v)/G\le\varphi'(\xi)\le G\varphi'(v)$.
The floor-error difference has modulus less than $1$, proving
\eqref{K:slope}. Appendix~\ref{app:profile-comparison} supplies the
$\mathcal A$ growth bound, also after arbitrary initial values.
For $v=\lfloor x\rfloor$, similarly
$G^{-1}\varphi'(v)\le\varphi'(x)\le G\varphi'(v)$; since
$\sqrt{x}/\sqrt v\to1$, the integer and real divergence criteria agree.
\end{proof}

\begin{corollary}[Examples]\label{cor:sqrt}
Let $f=\omega$ or $f=\Omega$. Any unspecified value of the profile at
$0$ is assigned an arbitrary integer.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=*]
\item $\sum_n\psi(f(n))B^{-n}$ is normal in every base $B\ge2$ for every
nonconstant integer-valued polynomial $\psi$ and for
$\psi=\lfloor\varphi\rfloor$ with $\varphi(x)=cx$ ($c>0$ real),
$x\log x$, $Cx^{c}$ ($c>1/2$, $C>0$), $\sqrt x\,\log(2+x)$ and
$\sqrt x\,\log\log(e^{e}+x)$.
\item It is not normal in any base $B\ge2$ for
$\psi=\lfloor\varphi\rfloor$ with $\varphi(x)=Cx^{c}$ ($c\le1/2$,
$C>0$) and with $\varphi(x)=\log(1+x)$.
\end{enumerate}
\end{corollary}

\begin{proof}
For the increasing smooth profiles, $\varphi'$ varies by a factor at
most $2$ over windows of
length $x^{2/3}$ for large $x$, hence also over $\sqrt x$-windows,
so Lemma~\ref{lem:floors} applies with $c=1$, $G=2$, and $\varphi'(v)\sqrt v$ tends to infinity in (a) and stays bounded
for the positive powers and the logarithm in (b). For $c\le0$ the integer
profile on positive integers is eventually constant, so
Theorem~\ref{thm:K} applies directly with $s_v=0$. A polynomial $P$ of degree $k\ge1$ with positive leading
coefficient is its own $\varphi$ on the integers. If the leading
coefficient is negative, apply this to $-P$; the hypotheses and the
conclusion of Theorem~\ref{thm:K} do not change under $\psi\mapsto-\psi$.
\end{proof}

For $\lfloor C\sqrt x\rfloor$ with large $C$ no single value of the
coefficient is dominant on the bulk, and the number is still not normal.
The last example of (a) has only about $\log\log\log\log n$ values on the
bulk.

\begin{figure}[t]
\centering
\input{figures/profile_threshold}
\caption{The threshold of Theorem~\ref{thm:K}, schematically, at
$\lambda=400$. On a dyadic block the values of $\omega(n)$ fill a window
of width about $\sqrt\lambda$ around $\lambda=\log\log n$ (shaded). The
profile $\lfloor v^{3/4}\rfloor$ rises by about $\lambda^{1/4}$ across one
standard deviation and gives a normal number; $\lfloor v^{1/2}\rfloor$
takes boundedly many values on the bulk and does not. Both profiles
are shifted to vanish at $v=\lambda$.}\label{fig:profile-threshold}
\end{figure}

\begin{remark}\label{rem:additive}
\emph{(i)} For $\psi(x)=x$ this is the normality of
$\sum_n\omega(n)B^{-n}$ and $\sum_n\Omega(n)B^{-n}$ in base $B$,
also obtained, with its additive prime-set extension, from
Theorem~\ref{thm:addpisot}.
\emph{(ii)} Not covered are profiles that violate \eqref{K:slope}:
irregular profiles, profiles that are not eventually monotone, and signed profiles
such as $(-1)^xx$.
\end{remark}

\emph{Plan of the proof.} For spread tending to infinity, one central Poisson
count per pivot gives the atom bound of the frame. Only the encoding of
the remainder changes: at small slope its correction after applying
$\psi$ has entropy $o(1)$ per coefficient; at larger slope the original
arithmetic remainder is cheap after averaging the read offsets
(Appendix~\ref{ssec:positive}). For the converse, a rational diagonal
limit of the profiles and a shift of the scale give a nonzero Weyl
average (Appendix~\ref{ssec:bounded}).

%% file: figures/profile_threshold.tex
% Generated by figures/plot_profile_threshold.py; edit the script, not this file.
\begin{tikzpicture}[font=\small]
\definecolor{bulk}{RGB}{214,228,236}
\definecolor{steep}{RGB}{38,91,119}
\definecolor{flat}{RGB}{176,92,48}
\fill[bulk] (0.000,-3.6) -- (0.000,-3.576) -- (0.092,-3.572) -- (0.183,-3.567) -- (0.275,-3.562) -- (0.367,-3.556) -- (0.458,-3.550) -- (0.550,-3.543) -- (0.642,-3.534) -- (0.733,-3.525) -- (0.825,-3.515) -- (0.917,-3.503) -- (1.008,-3.491) -- (1.100,-3.477) -- (1.192,-3.461) -- (1.283,-3.444) -- (1.375,-3.425) -- (1.467,-3.404) -- (1.558,-3.382) -- (1.650,-3.357) -- (1.742,-3.331) -- (1.833,-3.302) -- (1.925,-3.271) -- (2.017,-3.238) -- (2.108,-3.203) -- (2.200,-3.165) -- (2.292,-3.124) -- (2.383,-3.081) -- (2.475,-3.036) -- (2.567,-2.988) -- (2.658,-2.938) -- (2.750,-2.886) -- (2.842,-2.831) -- (2.933,-2.774) -- (3.025,-2.716) -- (3.117,-2.655) -- (3.208,-2.593) -- (3.300,-2.529) -- (3.392,-2.464) -- (3.483,-2.399) -- (3.575,-2.332) -- (3.667,-2.266) -- (3.758,-2.199) -- (3.850,-2.133) -- (3.942,-2.067) -- (4.033,-2.002) -- (4.125,-1.939) -- (4.217,-1.878) -- (4.308,-1.819) -- (4.400,-1.762) -- (4.492,-1.709) -- (4.583,-1.659) -- (4.675,-1.612) -- (4.767,-1.569) -- (4.858,-1.531) -- (4.950,-1.497) -- (5.042,-1.468) -- (5.133,-1.444) -- (5.225,-1.425) -- (5.317,-1.411) -- (5.408,-1.403) -- (5.500,-1.400) -- (5.592,-1.403) -- (5.683,-1.411) -- (5.775,-1.425) -- (5.867,-1.444) -- (5.958,-1.468) -- (6.050,-1.497) -- (6.142,-1.531) -- (6.233,-1.569) -- (6.325,-1.612) -- (6.417,-1.659) -- (6.508,-1.709) -- (6.600,-1.762) -- (6.692,-1.819) -- (6.783,-1.878) -- (6.875,-1.939) -- (6.967,-2.002) -- (7.058,-2.067) -- (7.150,-2.133) -- (7.242,-2.199) -- (7.333,-2.266) -- (7.425,-2.332) -- (7.517,-2.399) -- (7.608,-2.464) -- (7.700,-2.529) -- (7.792,-2.593) -- (7.883,-2.655) -- (7.975,-2.716) -- (8.067,-2.774) -- (8.158,-2.831) -- (8.250,-2.886) -- (8.342,-2.938) -- (8.433,-2.988) -- (8.525,-3.036) -- (8.617,-3.081) -- (8.708,-3.124) -- (8.800,-3.165) -- (8.892,-3.203) -- (8.983,-3.238) -- (9.075,-3.271) -- (9.167,-3.302) -- (9.258,-3.331) -- (9.350,-3.357) -- (9.442,-3.382) -- (9.533,-3.404) -- (9.625,-3.425) -- (9.717,-3.444) -- (9.808,-3.461) -- (9.900,-3.477) -- (9.992,-3.491) -- (10.083,-3.503) -- (10.175,-3.515) -- (10.267,-3.525) -- (10.358,-3.534) -- (10.450,-3.543) -- (10.542,-3.550) -- (10.633,-3.556) -- (10.725,-3.562) -- (10.817,-3.567) -- (10.908,-3.572) -- (11.000,-3.576) -- (11.000,-3.6) -- cycle;
\draw[black!60] (0.000,-3.6) -- (11.000,-3.6);
\draw[black!60] (0.000,-3.6) -- (0.000,-3.7) node[below] {$\lambda-3\sqrt\lambda$};
\draw[black!60] (1.833,-3.6) -- (1.833,-3.7) node[below] {$\lambda-2\sqrt\lambda$};
\draw[black!60] (3.667,-3.6) -- (3.667,-3.7) node[below] {$\lambda-\sqrt\lambda$};
\draw[black!60] (5.500,-3.6) -- (5.500,-3.7) node[below] {$\lambda$};
\draw[black!60] (7.333,-3.6) -- (7.333,-3.7) node[below] {$\lambda+\sqrt\lambda$};
\draw[black!60] (9.167,-3.6) -- (9.167,-3.7) node[below] {$\lambda+2\sqrt\lambda$};
\draw[black!60] (11.000,-3.6) -- (11.000,-3.7) node[below] {$\lambda+3\sqrt\lambda$};
\node[anchor=west,align=left] at (11.150,-3.0) {values of $\omega(n)$,\\ $Y<n\le2Y$};
\draw[black!25] (0.000,0) -- (11.000,0);
\draw[black!25] (5.500,-1.9) -- (5.500,1.9);
\draw[steep,thick] (0.000,-1.600) -- (0.092,-1.600) -- (0.183,-1.600) -- (0.275,-1.600) -- (0.367,-1.600) -- (0.458,-1.600) -- (0.458,-1.440) -- (0.550,-1.440) -- (0.642,-1.440) -- (0.733,-1.440) -- (0.825,-1.440) -- (0.917,-1.440) -- (1.008,-1.440) -- (1.008,-1.280) -- (1.100,-1.280) -- (1.192,-1.280) -- (1.283,-1.280) -- (1.375,-1.280) -- (1.467,-1.280) -- (1.558,-1.280) -- (1.558,-1.120) -- (1.650,-1.120) -- (1.742,-1.120) -- (1.833,-1.120) -- (1.925,-1.120) -- (2.017,-1.120) -- (2.108,-1.120) -- (2.108,-0.960) -- (2.200,-0.960) -- (2.292,-0.960) -- (2.383,-0.960) -- (2.475,-0.960) -- (2.567,-0.960) -- (2.567,-0.800) -- (2.658,-0.800) -- (2.750,-0.800) -- (2.842,-0.800) -- (2.933,-0.800) -- (3.025,-0.800) -- (3.117,-0.800) -- (3.117,-0.640) -- (3.208,-0.640) -- (3.300,-0.640) -- (3.392,-0.640) -- (3.483,-0.640) -- (3.575,-0.640) -- (3.667,-0.640) -- (3.667,-0.480) -- (3.758,-0.480) -- (3.850,-0.480) -- (3.942,-0.480) -- (4.033,-0.480) -- (4.125,-0.480) -- (4.217,-0.480) -- (4.217,-0.320) -- (4.308,-0.320) -- (4.400,-0.320) -- (4.492,-0.320) -- (4.583,-0.320) -- (4.675,-0.320) -- (4.767,-0.320) -- (4.767,-0.160) -- (4.858,-0.160) -- (4.950,-0.160) -- (5.042,-0.160) -- (5.133,-0.160) -- (5.225,-0.160) -- (5.317,-0.160) -- (5.317,0.000) -- (5.408,0.000) -- (5.500,0.000) -- (5.592,0.000) -- (5.683,0.000) -- (5.775,0.000) -- (5.867,0.000) -- (5.867,0.160) -- (5.958,0.160) -- (6.050,0.160) -- (6.142,0.160) -- (6.233,0.160) -- (6.325,0.160) -- (6.417,0.160) -- (6.417,0.320) -- (6.508,0.320) -- (6.600,0.320) -- (6.692,0.320) -- (6.783,0.320) -- (6.875,0.320) -- (6.967,0.320) -- (6.967,0.480) -- (7.058,0.480) -- (7.150,0.480) -- (7.242,0.480) -- (7.333,0.480) -- (7.425,0.480) -- (7.517,0.480) -- (7.517,0.640) -- (7.608,0.640) -- (7.700,0.640) -- (7.792,0.640) -- (7.883,0.640) -- (7.975,0.640) -- (8.067,0.640) -- (8.067,0.800) -- (8.158,0.800) -- (8.250,0.800) -- (8.342,0.800) -- (8.433,0.800) -- (8.525,0.800) -- (8.617,0.800) -- (8.617,0.960) -- (8.708,0.960) -- (8.800,0.960) -- (8.892,0.960) -- (8.983,0.960) -- (9.075,0.960) -- (9.167,0.960) -- (9.167,1.120) -- (9.258,1.120) -- (9.350,1.120) -- (9.442,1.120) -- (9.533,1.120) -- (9.625,1.120) -- (9.717,1.120) -- (9.717,1.280) -- (9.808,1.280) -- (9.900,1.280) -- (9.992,1.280) -- (10.083,1.280) -- (10.175,1.280) -- (10.267,1.280) -- (10.267,1.440) -- (10.358,1.440) -- (10.450,1.440) -- (10.542,1.440) -- (10.633,1.440) -- (10.725,1.440) -- (10.817,1.440) -- (10.817,1.600) -- (10.908,1.600) -- (11.000,1.600);
\node[anchor=west,text=steep] at (11.150,1.600) {$\lfloor v^{3/4}\rfloor\text{: normal}$};
\draw[flat,thick] (0.000,-0.320) -- (0.092,-0.320) -- (0.183,-0.320) -- (0.275,-0.320) -- (0.367,-0.320) -- (0.458,-0.320) -- (0.550,-0.320) -- (0.642,-0.320) -- (0.733,-0.320) -- (0.825,-0.320) -- (0.917,-0.320) -- (1.008,-0.320) -- (1.100,-0.320) -- (1.192,-0.320) -- (1.283,-0.320) -- (1.375,-0.320) -- (1.467,-0.320) -- (1.558,-0.320) -- (1.650,-0.320) -- (1.742,-0.320) -- (1.833,-0.320) -- (1.925,-0.320) -- (1.925,-0.160) -- (2.017,-0.160) -- (2.108,-0.160) -- (2.200,-0.160) -- (2.292,-0.160) -- (2.383,-0.160) -- (2.475,-0.160) -- (2.567,-0.160) -- (2.658,-0.160) -- (2.750,-0.160) -- (2.842,-0.160) -- (2.933,-0.160) -- (3.025,-0.160) -- (3.117,-0.160) -- (3.208,-0.160) -- (3.300,-0.160) -- (3.392,-0.160) -- (3.483,-0.160) -- (3.575,-0.160) -- (3.667,-0.160) -- (3.758,-0.160) -- (3.850,-0.160) -- (3.942,-0.160) -- (4.033,-0.160) -- (4.125,-0.160) -- (4.217,-0.160) -- (4.308,-0.160) -- (4.400,-0.160) -- (4.492,-0.160) -- (4.583,-0.160) -- (4.675,-0.160) -- (4.767,-0.160) -- (4.858,-0.160) -- (4.950,-0.160) -- (5.042,-0.160) -- (5.133,-0.160) -- (5.225,-0.160) -- (5.317,-0.160) -- (5.408,-0.160) -- (5.500,-0.160) -- (5.500,0.000) -- (5.592,0.000) -- (5.683,0.000) -- (5.775,0.000) -- (5.867,0.000) -- (5.958,0.000) -- (6.050,0.000) -- (6.142,0.000) -- (6.233,0.000) -- (6.325,0.000) -- (6.417,0.000) -- (6.508,0.000) -- (6.600,0.000) -- (6.692,0.000) -- (6.783,0.000) -- (6.875,0.000) -- (6.967,0.000) -- (7.058,0.000) -- (7.150,0.000) -- (7.242,0.000) -- (7.333,0.000) -- (7.425,0.000) -- (7.517,0.000) -- (7.608,0.000) -- (7.700,0.000) -- (7.792,0.000) -- (7.883,0.000) -- (7.975,0.000) -- (8.067,0.000) -- (8.158,0.000) -- (8.250,0.000) -- (8.342,0.000) -- (8.433,0.000) -- (8.525,0.000) -- (8.617,0.000) -- (8.708,0.000) -- (8.800,0.000) -- (8.892,0.000) -- (8.983,0.000) -- (9.075,0.000) -- (9.167,0.000) -- (9.258,0.000) -- (9.258,0.160) -- (9.350,0.160) -- (9.442,0.160) -- (9.533,0.160) -- (9.625,0.160) -- (9.717,0.160) -- (9.808,0.160) -- (9.900,0.160) -- (9.992,0.160) -- (10.083,0.160) -- (10.175,0.160) -- (10.267,0.160) -- (10.358,0.160) -- (10.450,0.160) -- (10.542,0.160) -- (10.633,0.160) -- (10.725,0.160) -- (10.817,0.160) -- (10.908,0.160) -- (11.000,0.160);
\node[anchor=west,text=flat] at (11.150,0.160) {$\lfloor v^{1/2}\rfloor\text{: not normal}$};
\end{tikzpicture}

%% file: sections/applications.tex
\section{Applications}\label{sec:applications}
Each application identifies a coefficient function and then applies a
main theorem. Theorem~\ref{thm:main-multiplicative}, with
Theorem~\ref{thm:main-pisot} in Pisot bases, classifies the
Lambert-type series of the first three subsections and the ideal
series; the binary law of Theorem~\ref{thm:main-binary} enters
Erd\H{o}s Problem~257 (Section~\ref{ssec:erdos257}); and
Theorem~\ref{thm:main-pisot} decides the reciprocal sums of quadratic
recurrences (Section~\ref{ssec:quadratic-proof}).
The signed and active-prime examples use the
class $\mathcal M_a^*$ of Section~\ref{sec:frame}; the local factors
needed in each case are given explicitly.

\subsection{\texorpdfstring{The Lambert series $E(B)$}{The Lambert series E(B)}}
\begin{corollary}\label{cor:EB}
For every integer $B\ge2$, the number
\[
 E(B)=\sum_{n\ge1}\frac1{B^n-1}
\]
is normal in base $B$ exactly when $B$ is not a power of $2$.
The same classification holds for
$\sum_n2^{\omega(n)}B^{-n}$ and $\sum_n2^{\Omega(n)}B^{-n}$.
More generally, for every integer $k\ge2$, $\sum_nd_k(n)B^{-n}$ is
normal exactly when $k$ and
$B$ are multiplicatively independent, and
$\sum_n\tau(n^2)B^{-n}$ exactly when $B$ is not a power of $3$.
\end{corollary}

\begin{proof}
The identities in \eqref{intro:lambert} follow by absolute geometric
summation. The local factors are $v+1$ for $\tau$, $2$ for
$2^\omega$ at $v\ge1$, $2^v$ for $2^\Omega$,
$\binom{v+k-1}{k-1}$ for $d_k$, and $2v+1$ for $\tau(n^2)$.
They belong to $\mathcal M_2$, $\mathcal M_2$, $\mathcal M_2$,
$\mathcal M_k$ and $\mathcal M_3$, respectively.
Apply Theorem~\ref{thm:main-multiplicative}.
\end{proof}

For the set $A_k$ of squarefree integers with exactly $k\ge1$ prime
factors,
\[
 \sum_{m\in A_k}\frac1{B^m-1}
 =\sum_{n\ge1}\binom{\omega(n)}{k}B^{-n}.
\]
Thus Theorem~\ref{thm:main-profile} gives normality in every integer base $B$.
For all squarefree indices together the coefficient is $2^{\omega(n)}$;
its binary case has the nonuniform natural digit law of
Corollary~\ref{cor:bindigits}.

\subsection{\texorpdfstring{The $q$-analogue of $\log 2$}{The q-analogue of log 2}}
For real $q$ with $|q|>1$ use the normalization
\[
 \mathcal L_q(1+z)=\sum_{n\ge1}\frac{(-1)^{n-1}z^n}{q^n-1}
 \qquad(|z|<|q|).
\]
Absolute geometric summation gives
\begin{equation}\label{qlog:identities}
 \mathcal L_q(1+z)=\sum_{n\ge1}\frac{z}{q^n+z},\qquad
 \mathcal L_q(2)=\sum_{n\ge1}\frac1{q^n+1}
 =E(q)-2E(q^2),
\end{equation}
where $E(q)=\sum_{n\ge1}(q^n-1)^{-1}$. Here $q$ is the base, so the
parameter of the $q$-zeta values in \cite{KRZ06} is $1/q$.
Irrationality and approximation properties of these $q$-logarithms
have been studied in \cite{Bor91,MVZ06,Z16}.

\begin{corollary}\label{cor:qlog-dichotomy}
Let $B\ge2$ be an integer and let $q=B$ or $q=-B$.
Then $\mathcal L_q(2)$ is normal in the positive base $B$ if and only
if $B$ is not a power of $2$.
\end{corollary}

\begin{proof}
For $n=2^vm$ with $m$ odd, the coefficient of $q^{-n}$ is
$\sum_{d\mid n}(-1)^{d-1}=(1-v)\tau(m)$.
For $q=B$ this belongs to $\mathcal M_2^*$: outside the exceptional
prime $2$ use $G_p(v)=v+1$, and at $2$ use $H_2(v)=1-v$.
For $q=-B$ only $H_2(0)$ changes, from $1$ to $-1$.
In both cases $H_2(0)\ne0$ and $|H_2(v)|\le2^v$.
Theorem~\ref{thm:I} gives the independent case. The signed
form of Theorem~\ref{thm:zero} gives the resonant case for
$B\ge3$. For $B=2$, all primes outside the exceptional prime
$2$ are active and Theorem~\ref{thm:res-general} applies,
with the same local factors; this last branch uses the
two-point estimate.
\end{proof}

\begin{remark}\label{rem:signed-lambert-combinations}
For an integer $B\ge2$ and $q=\pm B$, the same dichotomy holds for
every nontrivial rational linear combination of $E(q)$ and $\mathcal L_q(2)$, for
$\mathcal L_q(1\pm q^{-r})$ with integer $r\ge0$, and for
$\sum_{n\ge1}\operatorname{csch}(n\log B)$.
To prove the first assertion, clear denominators and write the
integer coefficients as $c_1,c_2$. At $n=2^vm$, $m$ odd, the
coefficient of $B^{-n}$ in the entire combination for $q=B$ is
\[
 \bigl((c_1+c_2)+(c_1-c_2)v\bigr)\tau(m).
\]
For $q=-B$, only the value at $v=0$ changes sign.
If $c_1+c_2\ne0$, these are the exceptional local factors at two
of a coefficient in $\mathcal M_2^*$; at the other primes the
factor is $v+1$. Theorems~\ref{thm:I}, \ref{thm:zero} and
\ref{thm:res-general} give the independent, resonant $B\ge3$,
and binary cases, respectively.
If $c_1+c_2=0$, \eqref{qlog:identities} reduces the combination
to $2c_1E(q^2)=2c_1E(B^2)$.
Lemma~\ref{lem:normal-transfers} transfers its classification
between bases $B^2$ and $B$ and removes the rational multiplier.
The remaining assertions follow from the exact identities
\[
 \begin{split}
 \mathcal L_q(1-q^{-r})
   &=-E(q)+\sum_{j=1}^r(q^j-1)^{-1},\\
 \mathcal L_q(1+q^{-r})
   &=\mathcal L_q(2)-\sum_{j=1}^r(q^j+1)^{-1},\\
 \sum_{n\ge1}\operatorname{csch}(n\log B)
   &=E(B)+\mathcal L_B(2).
 \end{split}
\]
The finite corrections are rational, so the same transfer lemma
applies. These arguments use the coefficients of each entire
combination. The binary value $\mathcal L_2(2)$ has the signed
natural digit law of Corollary~\ref{cor:res-plus-lambert}; we do not prove a rate of convergence.
\end{remark}

\subsection{Support filters in base two}

Here $\mu_{\rm Mob}$ is the M\"obius function and $\phi_{\rm E}$ is
Euler's totient function.

\begin{corollary}[Support filters in base two]\label{cor:binary-support}
Each of the following numbers is not normal in base $2$:
\[
 \sum_{n\ge1}\mu_{\rm Mob}^2(n)\tau(n)2^{-n},\qquad
 \sum_{\substack{n\ge1\\n\text{ odd}}}\tau(n)2^{-n},\qquad
 \sum_{\substack{n\ge1\\3\nmid n}}\tau(n)2^{-n}.
\]
More generally, the same holds for
$\sum_{(n,q)=1}\tau(n)2^{-n}$ whenever $\phi_{\rm E}(q)/q<\log2$.
\end{corollary}

\begin{proof}
For the first sequence use $G_p(1)=2$ and $G_p(v)=0$ for $v\ge2$.
Its support density is
$\prod_p(1-p^{-2})\le(1-2^{-2})(1-3^{-2})=2/3<\log2$.
The last strict inequality follows, for example, by integrating the
strictly convex function $1/x$ on $[1,2]$ and comparing with its value
at the midpoint. Thus no evaluation of the infinite product is needed.
For the filter $(n,q)=1$ take $S_0=\{p:p\mid q\}$,
$H_p(0)=1$ and $H_p(v)=0$ for $v\ge1$; outside $S_0$ use
$G_p(v)=v+1$. Its support density is
$\prod_{p\mid q}(1-1/p)=\phi_{\rm E}(q)/q$. The cases $q=2$ and $q=3$
have densities $1/2$ and $2/3$. Apply Theorem~\ref{thm:zero} with
$a=B=2$ and a sufficiently small positive $\epsilon$.
\end{proof}

The first coefficient sequence in Corollary~\ref{cor:binary-support}
differs from that of the Lambert series over squarefree \emph{indices}:
\[
 \sum_{m\ge1}\frac{\mu_{\rm Mob}^2(m)}{B^m-1}
 =\sum_{n\ge1}2^{\omega(n)}B^{-n}.
\]
The latter coefficients are nonzero for every $n$ and have support
density $1$.

\subsection{\texorpdfstring{Thin Lambert series and Erd\H{o}s Problem~257}{Thin Lambert series and Erdos Problem 257}}\label{ssec:erdos257}
Erd\H{o}s Problem~257 asks whether
$X_A=\sum_{a\in A}(2^a-1)^{-1}$ is irrational for every infinite
$A\subset\mathbb N$. Through the binary law of
Corollary~\ref{cor:bindigits}, Theorem~\ref{thm:main-binary} gives a
necessary condition for rationality on the complement of $A$
(Remark~\ref{rem:erdos257}). The tool is a description of the
Lambert series with thin coefficients in the sense of
Section~\ref{ssec:thin}. For an integer base $B\ge2$ the associated
series is
$\sum_{n\ge1}e(n)B^{-n}=\sum_{a\ge1}c_a(B^a-1)^{-1}$.
Proposition~\ref{prop:badic}(ii) and Corollary~\ref{cor:cothin}
together give the statement \eqref{eq:erdos257-both} on Problem~257.
Corollary~\ref{cor:thin} and Proposition~\ref{prop:badic} do not use
the two-point estimate;
Corollary~\ref{cor:cothin} uses it through
Corollary~\ref{cor:bindigits}.

A thin series alone is never normal (Corollary~\ref{cor:thin} with
$f=0$). The next statement shows that it is not well approximable by
$B$-adic rationals unless it is an integer, and that it is irrational
unless only finitely many coefficients are nonzero.
Write $\|\cdot\|$ for the distance to the nearest integer.

\begin{proposition}[Thin series]\label{prop:badic}
Let $B\ge2$ be an integer, let $(c_a)$ be thin, and put
$x=\sum_{a\ge1}c_a(B^a-1)^{-1}$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item If $x$ is not an integer, then for every $\eta>0$ and all
sufficiently large integers $h\ge1$,
\[
 |x-pB^{-h}|>B^{-(1+\eta)h}\qquad(p\in\Z).
\]
In particular $x$ is not a $B$-adic rational, and if $x$ is rational
then its reduced denominator is coprime to $B$.
\item If $c_a\ne0$ for infinitely many $a$, then $x$ is irrational.
\end{enumerate}
\end{proposition}

\begin{proof}[Proof idea]
Multiplication by $B^N-1$ leaves a displacement whose mean over
multiples of $\lcm(1,\ldots,k)$ is at most $\eta_k+o(1)$.
This gives (i), as shown in Appendix~\ref{app:thin}; (ii) is the
case $\beta=B$, $\alpha=1$ of Theorem~\ref{thm:pisot-large-divisors}
below.
\end{proof}

The \emph{$B$-adic approximation exponent} of a real number $x$ is the
supremum of all $\mu$ such that $|x-pB^{-h}|<B^{-\mu h}$ has a solution
$p\in\Z$ for infinitely many integers $h\ge1$. Taking
$p=\lfloor B^hx\rfloor$ shows that it is at least one, and
Proposition~\ref{prop:badic}(i) says that it equals one for the numbers
$x$ considered there.
Equivalently, under the hypotheses of Proposition~\ref{prop:badic}(i), a
block of zeros, or of digits $B-1$, in the base-$B$ expansion of $|x|$
that begins at the $h$-th digit after the radix point has length $o(h)$
as $h\to\infty$.

Put \(g_R(n)=\sum_{a\mid n,\,a>R}|c_a|\). Thin coefficients have
\(X^{-1}\sum_{n\le X}g_R(n)\le\sum_{a>R}|c_a|/a\).
It suffices to control a positive fractional moment of this tail.

\begin{theorem}[Rare large divisors]\label{thm:pisot-large-divisors}
Let \(\beta>1\) be a Pisot number, let \(c_a\in\Z\), and suppose that
for some \(0<\alpha\le1\)
\begin{equation}\label{eq:pisot-large-moment}
 t_R=\sup_{X\ge1}X^{-1}\sum_{n\le X}g_R(n)^\alpha
 \longrightarrow0 .
\end{equation}
Then \(x=\sum_a c_a/(\beta^a-1)\) belongs to \(\mathbb Q(\beta)\)
if and only if \(c\) has finite support. Its expansion is not normal
in base \(\beta\).
The same assertions hold for
\(\sum_{n\ge1}\chi(n)(\sum_{a\mid n}c_a)\beta^{-n}\)
if \(\chi\) is integer-valued of period \(d\), is nonzero on the units
modulo \(d\), and every index in the support of \(c\) is coprime to \(d\).
\end{theorem}

\begin{proof}[Proof idea]
A value in the base field makes the trace of the past and the real
tail satisfy an integral relation. Both sides of the observation
time matter. We first change one prime-power divisibility condition,
keeping a window on either side fixed. The relation then forces every
prime power in a support index \(a\) to be \(O(\log(2a))\).
On such a sparse support a second comparison isolates one coefficient.
Reading it a few places before it occurs puts it strictly between
two consecutive integers. The details are in
Appendix~\ref{ssec:pisot-divisor-proof}.
\end{proof}

For \(c=\ind_A\), \(A\) infinite, there is also a one-sided conclusion
in an integer base \(B\): for every \(\varepsilon>0\) there are
infinitely many \(N\ge1\) with \(B^N x\in x+(0,\varepsilon)+\Z\).
Equivalently, every initial digit block of $x$ recurs infinitely often
with a larger continuation. For signed coefficients satisfying
\eqref{eq:pisot-large-moment},
the integer-base approximation bound of Proposition~\ref{prop:badic}(i)
also holds. Under \eqref{eq:pisot-large-moment} addition of the Lambert series
preserves the normality criterion of Corollary~\ref{cor:thin}, by
the same periodic approximations.

\begin{corollary}[Shifted prime indices]\label{cor:pisot-prime-shifts}
For every integer \(s\) and every Pisot number \(\beta>1\),
\[
 \sum_{p+s\ge1}\frac1{\beta^{p+s}-1}\notin\mathbb Q(\beta),
 \qquad
 \sum_{p+s\ge1}\frac1{F_{p+s}}\notin\mathbb Q(\sqrt5),
\]
where \(p\) runs over primes and \(F_n\) denotes the Fibonacci numbers.
The first sum is normal in base \(\beta\) exactly when \(s=0\).
The second is normal in the golden base exactly when \(s=0\).
\end{corollary}

\begin{proof}
At \(s=0\) use Theorem~\ref{thm:addpisot} and
Corollary~\ref{cor:prime-index}. For \(s\ne0\) the large-divisor
estimate of Lemmas~\ref{lem:ew} and~\ref{lem:shifted-omega}, followed
by Lemma~\ref{lem:rate-to-moment}, gives \eqref{eq:pisot-large-moment}
with every $0<\alpha<1/384$ for the shifted primes and all their subsets. This proves the first assertion. The same proof applies to every infinite subset
of a finite union of positive integer multiples of the shifted indices
when \(s\ne0\): a divisor \(k(p+s)>y\) supplies a divisor \(p+s>y/k\).

For Fibonacci sums the more general conclusion proved at the end of
Appendix~\ref{ssec:pisot-divisor-proof} is useful. Every infinite set
\(A\) satisfying \eqref{eq:pisot-large-moment} for \(\ind_A\) gives
an irrational sum, nonnormal in the golden base. It belongs to
\(\mathbb Q(\sqrt5)\) exactly when its odd part is finite and its
even part \(E\) satisfies \(|E\triangle 2E|<\infty\).
Omit the possible term for \(p=2\). For even \(s\) there are infinitely
many odd indices. For odd \(s\) the even part has \(\gg X/\log X\)
elements up to \(X\), whereas \(|E\triangle2E|<\infty\) permits only
finitely many doubling chains and \(O(\log X)\) elements. This gives
the second assertion.
\end{proof}

Theorem~\ref{thm:pisot-large-divisors} completes Corollary~\ref{cor:thin}
in every Pisot base. If $f$ is as there and $\sum_{p:f(p)\ne0}1/p<\infty$,
write $f=1*c'$ with $c'_{p^j}=f(p^j)-f(p^{j-1})$ and $c'_a=0$
away from prime powers. Then $c'$ is thin: $c'_p=f(p)$ and
$|c'_{p^j}|\le2Cj$. Thus, for any integer sequence $c$ satisfying
\eqref{eq:pisot-large-moment}, the perturbed series belongs to
$\mathbb Q(\beta)$ exactly when $c+c'$ has finite support.
Subadditivity proves the moment condition for $c+c'$; if needed,
use $g^\alpha\le g$ for nonnegative integers $g$ to lower the exponent
for $c'$.

\begin{corollary}[Thin complements]\label{cor:cothin}
Let $(c_a)$ be thin and $x=\sum_{a\ge1}c_a(2^a-1)^{-1}$. Then
$E(2)+x$ and $Q_2+x$ are irrational. In particular
$\sum_{n\notin C}(2^n-1)^{-1}$ is irrational for every thin set $C$.
\end{corollary}

\begin{proof}
The idea is that a rational value would make the orbit of the
perturbed number almost periodic in mean, while the binary law of
Theorem~\ref{thm:main-binary} is mixing and atomless.
Recall $Q_2=\sum_{a\ge1}\mu_{\rm Mob}(a)^2(2^a-1)^{-1}$, by
$2^{\omega(n)}=\sum_{a\mid n}\mu_{\rm Mob}(a)^2$.
Let $\alpha\in\{E(2),Q_2\}$ and let $\mu$ be the corresponding law in
Corollary~\ref{cor:bindigits}. Let $Ty=2y$ on $\mathbb R/\Z$. Since
the $S_j$ are integers,
$T\{\sum_{j\ge1}S_j2^{-j}\}=\{\sum_{j\ge1}S_{j+1}2^{-j}\}$. Thus $\mu$
is $T$-invariant and $(T,\mu)$ is a factor of the Bernoulli shift of
the independent identically distributed sequence $(S_j)$; in
particular it is mixing. Put
$\kappa_s=\int\|T^sy-y\|\,d\mu(y)$. Approximating $\|y'-y\|$ uniformly
by finite sums of products, mixing gives
\[
 \lim_{s\to\infty}\kappa_s
 =\iint\|y'-y\|\,d\mu(y)\,d\mu(y')=:\kappa>0,
\]
because $\mu$ is atomless. In both binary specializations
$\mathsf t'=1$, and $y\mapsto\|(2^s-1)y\|$ is continuous on the circle.
By Theorem~\ref{thm:res-digits}(i), for every fixed $s$,
\begin{equation}\label{eq:cothin-limit}
 \frac1Y\sum_{Y<m\le2Y}\|2^{m+s}\alpha-2^m\alpha\|\longrightarrow\kappa_s
 \qquad(Y\to\infty\text{ through all real scales}).
\end{equation}
Suppose that $\alpha+x=r\in\mathbb Q$. Fix $H$ and split $x=x'+x''$
with $x'=\sum_{a\le H}c_a(2^a-1)^{-1}\in\mathbb Q$. The sequence
$2^m(r-x')$ modulo one is periodic for $m\ge m_0$, with some period
$q$. Hence, for $q\mid s$ and $m\ge m_0$,
\[
 \|2^{m+s}\alpha-2^m\alpha\|\le\|2^{m+s}x''\|+\|2^mx''\|.
\]
Now $2^mx''\equiv\sum_{i\ge1}2^{-i}e_{>H}(m+i)$ modulo one, where
$e_{>H}(n)=\sum_{a\mid n,\,a>H}c_a$ satisfies
$\sum_{n\le Z}|e_{>H}(n)|\le Z\eta_H$. Therefore
$\sum_{m\le Z}\|2^mx''\|\le(Z+2)\eta_H$, and the sum in
\eqref{eq:cothin-limit} is at most $(4Y+s+4)\eta_H$ for
$Y\ge m_0$. Consequently $\kappa_s\le4\eta_H$ whenever $q\mid s$.
Letting $s\to\infty$ through multiples of $q$ gives
$\kappa\le4\eta_H$, and $H\to\infty$ gives $\kappa=0$, a
contradiction. For the last assertion take $\alpha=E(2)$ and
$c=-\ind_C$.
\end{proof}

\begin{remark}[Entropy]\label{rem:bindigits-entropy}
Let $\alpha$, $\mu$ and $T$ be as in the proof of Corollary~\ref{cor:cothin}.
In this remark entropy uses natural logarithms. Every binary word has
frequency equal to its $\mu$-probability (Corollary~\ref{cor:bindigits}),
so $\alpha$ is generic for $\mu$. The cylinder bound
$\mu(I_w)\le q^{|w|}$, $q=(1+e^{-2})/2<1$, in the proof of that
corollary gives $h(\mu)\ge-\log q>0$, whereas
$h(\mu)\le-p_0\log p_0-(1-p_0)\log(1-p_0)<\log2$ because $p_0\ne1/2$.
For thin $(c_a)$ and an integer base $B\ge2$, adding
$x=\sum_ac_a(B^a-1)^{-1}$ preserves normality in base $B$
(Lemma~\ref{transfer:periodic-approximation}). Thus Rauzy's theorem
\cite[Theorem~(ii) and Lemma~2]{Rau76} makes $x$ completely deterministic
in that base: every empirical limit measure has entropy zero.
Addition of such a number preserves both lower and upper entropy
\cite[Proposition~4.9]{BD25}. Taking $B=2$, every binary empirical limit
measure for $\alpha+x$ therefore has entropy $h(\mu)>0$, giving the
irrationality in Corollary~\ref{cor:cothin} once more; reflection does
not change these entropies. Since $\mu$ is $T$-invariant and ergodic,
Host's theorem \cite{Host95,Hoch22} implies that $\mu$-almost every
number is normal in base three. These results decide neither the
base-three normality nor the transcendence of $E(2)$.
The usual Borel normality conjecture that every irrational algebraic
number is normal in every integer base \cite[p.~547]{AB07} would imply the latter,
since $E(2)$ is irrational and not simply normal in base two.
\end{remark}

\begin{remark}[Problem~257]\label{rem:erdos257}
For $X_A=\sum_{a\in A}(2^a-1)^{-1}$, Proposition~\ref{prop:badic}(ii)
and Corollary~\ref{cor:cothin} give
\begin{equation}\label{eq:erdos257-both}
 \text{if $A$ is infinite and $X_A\in\mathbb Q$, then}\qquad
 \sum_{a\in A}\frac1a=\infty
 \quad\text{and}\quad
 \sum_{n\notin A}\frac1n=\infty .
\end{equation}
The first half holds in every integer base and does not use the
two-point estimate. It was stated by Erd\H{o}s~\cite[p.~222]{E68}, who
proved it for pairwise coprime $A$; Cook gives a complete proof
\cite[Theorem~A.1]{Cook26}, also by averaging over multiples of a modulus. Again in every integer base and without
the two-point estimate, the sum in the first half may be restricted
to the elements of $A$ that are not prime: if that sum converges,
then $A$ differs from the set of its primes by a thin set, and $X_A$
is normal by Corollary~\ref{cor:thin} if $\sum_{p\in A}1/p$ diverges
and irrational by Proposition~\ref{prop:badic}(ii) otherwise, $A$
then being thin. In particular $X_A$ is irrational for every infinite
pairwise coprime $A$, and more generally for every infinite $A$ such
that each prime $p$ divides at most $K_p$ elements of $A$ with
$\sum_pK_p/p^2<\infty$,
for instance with $K_p$ bounded or $K_p\le p/\log p$. Indeed, a
nonprime element of $A$ other than $1$ is divisible by its least
prime factor $p$ and is at least $p^2$, so the nonprime elements
contribute at most $1+\sum_pK_p/p^2$. For pairwise coprime $A$,
Erd\H{o}s's case is the one with $\sum_{a\in A}1/a<\infty$.
The second half uses the two-point estimate. Duverney and Tachiya~\cite[Corollary~1.2 and Example~1.1]{DT19} had
shown that the sums over the nonsquares and over the squarefree
numbers are irrational. By Corollary~\ref{cor:thin}, $X_A$ is
moreover normal whenever $A$ differs by a thin set from a set of
primes with divergent reciprocal sum.
It is not normal in base two whenever $A$ differs by a thin set from
$\mathbb N$ or from the squarefree numbers, for instance for the
nonsquares: then $X_A$ differs from $E(2)$ or $Q_2$ by a thin Lambert
series, and adding one preserves normality in both directions
(Lemma~\ref{transfer:periodic-approximation}).
Applied to $c=\ind_A-\ind_{A'}$, Proposition~\ref{prop:badic}(ii)
shows that $X_A-X_{A'}$ is irrational whenever $A\triangle A'$ is
infinite and thin, so at most one of $X_A$ and $X_{A'}$ is rational;
the same holds with $2$ replaced by any integer $B\ge2$.
Thinness cannot be dropped in Proposition~\ref{prop:badic}:
$\sum_{j\ge1}\mu_{\rm Mob}(j)(2^{aj}-1)^{-1}=2^{-a}$ for every $a\ge1$, and
$\sum_{a\ge1}\phi_{\rm E}(a)(2^a-1)^{-1}=\sum_{n\ge1}n2^{-n}=2$.
Theorem~\ref{thm:pisot-large-divisors} allows divergent reciprocal sums
when large divisor tails have a vanishing positive moment. In particular,
$X_{\mathcal P-1}$ is irrational and nonnormal, whereas
$\sum_{a\in\mathcal P\cup(\mathcal P-1)}(\beta^a-1)^{-1}$ is normal
in every Pisot base: the added set $(\mathcal P-1)\setminus\mathcal P$
satisfies the moment condition, and the periodic approximation transfer
preserves the prime-series criterion. Here $\mathcal P$ denotes the primes.
For $\mathcal P-1$, the large-divisor bound originates in
\cite[Theorem~2]{EW80}; the complete sieve argument below covers every
fixed nonzero shift. Problem~257 itself remains open.
\end{remark}

\begin{remark}[The set of values]\label{rem:erdos257-values}
For $\beta>1$ put
$\mathcal V_\beta=\{\sum_{a\in A}(\beta^a-1)^{-1}:A\subseteq\mathbb N\}$,
including finite and empty $A$, and write
$w_n=(\beta^n-1)^{-1}$, $R_n=\sum_{m>n}w_m$ and
$E(\beta)=\sum_{n\ge1}w_n$. The identity
\[
 w_n-R_n=\sum_{k\ge1}\frac{\beta^k-2}{\beta^k-1}\,\beta^{-nk}
\]
gives the following description. For $\beta\ge2$ every value has a
unique representing set $A$, and $\mathcal V_\beta$ is a Cantor set;
for integer bases this is already observed in
\cite[Remark~4.1]{KT25}, and the same strict-tail argument applies here.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item If $\beta>2$, then $\mathcal V_\beta$ is null and has Hausdorff
dimension $\log2/\log\beta$. Indeed, it is the decreasing intersection
of the $2^n$ disjoint intervals $[s,s+R_n]$, where
$s=\sum_{m\le n,\,m\in A}w_m$. Their lengths are $O_\beta(\beta^{-n})$
and their mutual distances are at least
$\frac{\beta-2}{\beta-1}\beta^{-n}$. The intervals give the upper
dimension bound; assigning each mass $2^{-n}$ gives the lower bound.
\item If $\beta=2$, then $w_n-R_n\asymp4^{-n}$, but
$\lambda(\mathcal V_2)=\lim_n2^nR_n=1$, where $\lambda$ is Lebesgue
measure. Thus the nowhere dense set has positive measure.
\item If $1<\beta<2$, then $w_n/R_n\to\beta-1<1$, so $w_n\le R_n$
for $n\ge n_0$. Every $t\in(0,R_{n_0-1}]$ has a representation by
an infinite $A\subseteq\{n_0,n_0+1,\ldots\}$. Namely, take $w_n$
exactly when the current remainder exceeds $R_n$. This keeps the
remainder in $(0,R_n]$; since $R_n\to0$, infinitely many terms are
taken and their sum is $t$. This is the interval criterion of
Kakeya~\cite[p.~251]{Kakeya14}; see also \cite[Remark~3.1]{KT25}.
In particular, every rational in this interval is an infinite subsum.
The same holds throughout $(0,\sum_{n\ge1}1/F_n]$ for Fibonacci
subsums, since
\[
 \sum_{m>n}\frac1{F_m}\ge
 \frac1{F_{n+1}}+\frac1{F_{n+2}}+\frac1{F_{n+3}}
 \ge\frac{31}{30F_n}>\frac1{F_n}\qquad(n\ge1).
\]
Here $F_{n+1}\le2F_n$, $F_{n+2}\le3F_n$ and $F_{n+3}\le5F_n$.
Thus an irrationality statement for arbitrary infinite Fibonacci
subsums needs a restriction on the indices, as in Problem~267.
\end{enumerate}
The analogue of Problem~257 therefore fails for $1<\beta<2$.
For $\beta\ge2$, neither measure nor dimension decides whether an
infinite subsum can be rational. For fixed $n$, equidistribution of
reduced fractions with denominator at most $Q$ gives the limiting
proportion $2^nR_n/E(\beta)$ in the level-$n$ interval union, relative
to all such fractions in $[0,E(\beta)]$. Letting $n\to\infty$
after $Q\to\infty$ gives $1/E(2)$ for $\beta=2$ and $0$ for
$\beta>2$. For the limiting set these are upper bounds, which
exclude no individual rational value.
\end{remark}

\subsection{Lambert series over ideals}

For a finite extension $K/\mathbb Q$, let $\mathcal O_K$ be its ring of
integers and let $N\mathfrak a=[\mathcal O_K:\mathfrak a]$ be the absolute
norm of a nonzero integral ideal. Put
\[
 E_K(x)=\sum_{0\ne\mathfrak a\subseteq\mathcal O_K}
             \frac{1}{x^{N\mathfrak a}-1}\qquad(x>1).
\]
The unit ideal is included. These series and their divisor coefficients
are studied in \cite{BK21,BK25}. The following classification uses the
local ideal factors and the simple pole of the Dedekind zeta function.

Let $L$ be a Galois closure of $K$, let $G=\operatorname{Gal}(L/\mathbb Q)$,
and let $X=\operatorname{Hom}(K,L)$. Define the active prime values by
\[
 \mathcal V_K=\{1+\#X^\sigma:\sigma\in G,\ \#X^\sigma>0\}.
\]
These are exactly the values greater than one at unramified primes:
every class of $G$ occurs as a Frobenius class
(Appendix~\ref{app:galois-proof}).

\begin{theorem}[Number fields]\label{thm:fields}
Let $K$ be any number field.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item For every integer $B\ge2$, if some $v\in\mathcal V_K$ is
multiplicatively independent of $B$, then $E_K(B)$ is normal in base $B$.
\item For every integer $B\ge2$, if every $v\in\mathcal V_K$ is
multiplicatively dependent on $B$,
then $E_K(B)$ is not normal in base $B$.
\item For every Pisot number $\beta>1$ of degree at least two, the full
greedy expansion of $E_K(\beta)$ is generic for the Parry measure.
\end{enumerate}
\end{theorem}

The coefficients $g_K=1*r_K$, where $r_K(n)$ counts ideals of norm $n$,
belong to $\mathcal M^\sharp$ with the values in $\mathcal V_K$.
Each class has a positive proportion of the active reciprocal mass,
by the poles of finitely many Dedekind zeta functions. Theorems
\ref{thm:I}, \ref{thm:zero} and~\ref{thm:J} give the classification
except when $B=2$ and all active values are powers of two. In that case
$[K:\mathbb Q]=2^m-1$; the binary proof in
Appendix~\ref{app:fields-binary} treats the non-Galois fields, and the
Galois cases use Corollaries~\ref{cor:galois-binary-degree-one}
and~\ref{cor:galois-binary}. The complete proof is in
Appendix~\ref{app:galois-proof}.

\begin{corollary}[Galois Lambert series]\label{cor:galois}
Let $K/\mathbb Q$ be finite Galois of degree $d$. In each integer
base $B\ge2$, $E_K(B)$ is normal if and only if $B$ and $d+1$ are
multiplicatively independent. For every nonintegral Pisot number
$\beta>1$, the full greedy expansion of $E_K(\beta)$ is generic
for the Parry measure.
\end{corollary}

\begin{proof}
In the regular action of a Galois group only the identity has fixed
points, so $\mathcal V_K=\{d+1\}$. Apply Theorem~\ref{thm:fields}.
\end{proof}

\begin{remark}[Examples]\label{rem:field-examples}
For a non-Galois cubic the values are $1,2,4$, of respective group
proportions $1/3,1/2,1/6$; thus $E_K(B)$ is normal precisely when
$B$ is not a power of two. Quartic fields with Galois group
$A_4,D_4,S_4$ have active values $\{2,5\}$, $\{3,5\}$,
$\{2,3,5\}$ respectively, so they are normal in every integer base
\cite[Example~8.37]{MilneANT}.
More generally a transitive linear action on
$\mathbb F_2^m\setminus\{0\}$ has values $2^{\dim\ker(\sigma-1)}$.
For a number field whose faithful Galois action is such a linear
action, the field is non-Galois exactly when its point stabilizer is
nontrivial; regular actions give the Galois case.
\end{remark}

\begin{corollary}[Gaussian and cyclotomic examples]\label{cor:gaussian}
For every integer $B\ge2$, the Gaussian ideal series
\[
 E_{\mathbb Q(i)}(B)
 =\frac14\sum_{(m,n)\in\mathbb Z^2\setminus\{(0,0)\}}
                  \frac1{B^{m^2+n^2}-1}
\]
is normal in base $B$ exactly when $B$ is not a power of $3$.
For an odd prime $\ell$, the series $E_{\mathbb Q(\zeta_\ell)}(B)$
is normal in base $B$ exactly when $B$ is not a power of $\ell$.
Both families are normal in every nonintegral Pisot base at the
corresponding argument.
\end{corollary}

\begin{proof}
Every nonzero Gaussian ideal is principal and has four generators;
the norm of $(m+in)$ is $m^2+n^2$
\cite[Chapter~I, Propositions~1.2, 1.3 and~10.2, and \S6, p.~35]{Neuk}.
This gives the lattice identity. The degrees are $2$ and $\ell-1$,
respectively \cite[Chapter~I, Lemma~10.1]{Neuk}, so the assertions
follow from Corollary~\ref{cor:galois}.
\end{proof}

Appendix~\ref{app:partial-ideal} also gives the digit laws of $E_K(B)$
in the dependent bases: in base two, for quadratic fields in powers of
three, where the split primes have density one half
(Corollary~\ref{cor:galois-ternary}), and for the other locally pure
resonances (Corollary~\ref{cor:galois-pure-resonance}). Theorem~\ref{thm:fields} also covers every non-Galois field.

\subsection{Reciprocal quadratic recurrences}\label{ssec:quadratic-proof}
Reciprocal sums of second-order linear recurrences are Lambert series
in the associated quadratic Pisot base. Theorem~\ref{thm:main-pisot},
in the form of Theorems~\ref{thm:J} and~\ref{thm:addpisot-twist},
therefore decides their normality; the golden base with the Fibonacci
and Lucas numbers is the leading example.
Lambert-series identities for Fibonacci--Lucas-type sequences are
classical; see \cite{AJ90}. Their known irrationality properties are described in
\cite{Duv97,Tac04Report}. The following assertion concerns the full
word frequencies in the associated Pisot base.

\begin{corollary}\label{cor:quadratic-reciprocals}
Let $k$ be an integer. Suppose either $\varepsilon=-1$ and $k\ge1$, or $\varepsilon=1$ and $k\ge3$.
Put
\[
 \beta=\frac{k+\sqrt{k^2-4\varepsilon}}2,\qquad
 \Delta=k^2-4\varepsilon.
\]
Define
\[
 U_0=0,\quad U_1=1,\qquad V_0=2,\quad V_1=k,
 \qquad R_{n+2}=kR_{n+1}-\varepsilon R_n.
\]
For both permitted signs, the full greedy base-$\beta$ expansion of
$\sum_{n\ge1}1/U_n$ is generic for the Parry measure.
For $\varepsilon=-1$ the same holds for $\sum_{n\ge1}1/V_n$.
In each case the consecutive pair orbit is uniformly distributed
modulo $\mathbb Z^2$.
Moreover, when $\varepsilon=-1$, the normalized even part
\[
 A_{\rm even}=\frac1{\sqrt\Delta}\sum_{n\ge1}\frac1{U_{2n}}
\]
has $(\beta^{2m}A_{\rm even},\beta^{2m+2}A_{\rm even})_{m\ge0}$
uniformly distributed modulo $\mathbb Z^2$.
For $\varepsilon=1$, put $\xi=\sum_{n\ge1}1/V_n$.
The pairs $(\beta^m\xi,\beta^{m+1}\xi)$ tend to zero modulo
$\mathbb Z^2$ along a set of natural density one. The full greedy
base-$\beta$ expansion of $\xi$ has digit $0$ with natural frequency one,
and $\xi$ is not normal in base $\beta$.
\end{corollary}

\begin{proof}[Proof idea]
Geometric expansion turns each reciprocal sum into a Lambert series
in base $\beta$ or $\beta^2$. Its main coefficients are divisor
functions restricted to odd divisors and satisfy Theorem~\ref{thm:J};
the factor $1/\sqrt\Delta$ is removed by an integral torus
endomorphism. The remaining coefficient comes from a character
modulo four; it has support of density zero and bounded mean, so its
orbit tends to zero in density. For $\varepsilon=1$ this coefficient
alone forms $\xi$, and the greedy digits of $\xi$ vanish wherever the
orbit is small. Appendix~\ref{app:quadratic} gives the proof.
\end{proof}

The normal sums lie outside $\mathbb Q(\beta)$ by eventual
periodicity in this field \cite[Th\'eor\`eme~V, p.~282]{BM86}.
For $A_{\rm even}$ apply Lemma~\ref{lem:mme}(ii) in base $\beta^2$
and use $\mathbb Q(\beta^2)=\mathbb Q(\beta)$.
For $\varepsilon=-1$, $k=1$ gives the Fibonacci and Lucas sequences,
and $k=2$ gives the Pell and Pell--Lucas sequences, with associated
bases $(1+\sqrt5)/2$ and $1+\sqrt2$, respectively.

For $\varepsilon=1$ and $k=3$, $\beta=\phi^2$ with
$\phi=(1+\sqrt5)/2$, and $V_n=L_{2n}$. For all $k\ge3$,
$\xi$ is transcendental by \cite[Theorem~3, p.~94]{DNNS98}.
The corollary applies to $\xi_j=\sum_{n\ge1}1/V_{jn}$ in base
$\beta^j$ with trace $V_j$, for every $j\ge1$.
In base $\beta$ the coefficients of $\xi$ are
$h(N)=\sum_{d\mid N,\ d\ {\rm odd}}\chi_4(d)$, where $\chi_4$ is the
nonprincipal character modulo $4$ (Appendix~\ref{app:quadratic}).
By Jacobi's two-square theorem \cite[Theorem~278]{HW08},
$4h(N)=r_2(N)=\#\{(u,v)\in\mathbb Z^2:u^2+v^2=N\}$ for $N\ge1$.
Thus
$1+4\xi_j=\theta_3(\beta^{-j})^2$, where
$\theta_3(q)=\sum_{\nu\in\mathbb Z}q^{\nu^2}$.
At the algebraic nome $e^{\pi i\tau}=\beta^{-1}$,
\cite[Theorem~1, p.~72]{ELT19} gives pairwise algebraic independence
of the theta values over $\mathbb Q$. This property passes to
their squares and hence to the $\xi_j$.

\begin{corollary}[The golden base]\label{cor:golden}\label{cor:psi}\label{cor:tauphi}
Put $\phi=(1+\sqrt5)/2$, and let $F_0=0$, $F_1=1$ and
$F_{n+2}=F_{n+1}+F_n$. Each of
\[
 \psi=\sum_{n\ge1}\frac1{F_n},\qquad
 \alpha_\tau=\sum_{n\ge1}\frac1{\phi^n-1}
\]
is normal in base $\phi$. Its greedy expansion has digits $0,1$, no
two consecutive $1$'s, and every admissible word has its Parry
frequency. In particular, the frequency of $1$ is
\[
 \frac1{\phi^2+1}=\frac{5-\sqrt5}{10}=0.2763\ldots.
\]
For either number $\alpha$, the pairs
$(\{\phi^m\alpha\},\{\phi^{m+1}\alpha\})_{m\ge0}$ are uniformly
distributed in $[0,1)^2$.
\end{corollary}

\begin{proof}
Corollary~\ref{cor:quadratic-reciprocals}, with $k=1$ and
$\varepsilon=-1$, treats $\psi$; Corollary~\ref{cor:pisot-lambert}
treats $\alpha_\tau$. Lemma~\ref{lem:mme}(ii) gives the pair
formulation. For $\beta=\phi$, Parry's density is
\[
 \frac{1+\phi^{-1}\mathbf1_{[0,\phi^{-1})}(x)}{1+\phi^{-2}}.
\]
The digit $1$ is read on $[\phi^{-1},1)$, whose measure is
$\phi^{-2}/(1+\phi^{-2})=1/(\phi^2+1)$.
The greedy map sends this interval into $[0,\phi^{-1})$, so a $1$
is followed by a $0$; Parry's admissibility criterion
\cite[Theorem~3, p.~406]{Par60} gives exactly the binary words
with no adjacent $1$'s.
\end{proof}

\begin{corollary}[Prime indices]\label{cor:prime-index}
Let $k,\varepsilon,\beta,U_n,V_n$ be as in
Corollary~\ref{cor:quadratic-reciprocals}, with either permitted
sign, and let $\mathcal A$ be a set of primes. Each of
$\sum_{p\in\mathcal A}1/U_p$ and $\sum_{p\in\mathcal A}1/V_p$ is
normal in base $\beta$ if and only if $\sum_{p\in\mathcal A}1/p$
diverges, and in that case it does not lie in $\mathbb Q(\beta)$. In
particular, with the Lucas numbers $L_0=2$, $L_1=1$,
$L_{n+2}=L_{n+1}+L_n$, the sums $\sum_p1/F_p$ and $\sum_p1/L_p$ over
all primes are normal in base $\phi$ and do not lie in
$\mathbb Q(\sqrt5)$.
Moreover, for every Pisot number $\beta>1$ and every set of primes
$\mathcal A$, the number $\sum_{p\in\mathcal A}(\beta^p+1)^{-1}$ is
normal in base $\beta$ exactly when $\sum_{p\in\mathcal A}1/p$
diverges. The same conclusions hold if the prime-index set $\mathcal A$
is replaced throughout by any $A\subset\mathbb N$ with
$\sum_{a\in A\triangle\mathcal A}1/a<\infty$, with the criterion still
expressed in terms of $\mathcal A$.
\end{corollary}

\begin{proof}[Proof idea]
Over odd primes the reciprocal sums are Lambert series whose
coefficients are additive functions counting the primes of
$\mathcal A$ that divide the exponent, multiplied by the periodic
factor $\ind_{\rm odd}$, $\chi_4$ or $(-1)^{N-1}$. These factors do
not vanish on residues prime to their period, so
Theorem~\ref{thm:addpisot-twist} applies. The prime $2$ adds rational
terms, and a thin change of indices is removed by periodic
approximation. Appendix~\ref{app:quadratic} gives the proof.
\end{proof}

Duverney, Suzuki and Tachiya \cite{DST20} proved that
$\sum_\ell1/F_{n_\ell}$, $\sum_\ell1/L_{n_\ell}$ and $1$ are linearly
independent over $\mathbb Q(\sqrt5)$ for pairwise coprime odd indices
with convergent reciprocal sum. In Example~1.3 of their preprint they
recorded that irrationality was unknown for the sums over all primes.
Corollary~\ref{cor:prime-index} gives normality for the full prime
sums. Combining the two results places each sum outside
$\mathbb Q(\sqrt5)$ for every infinite set of primes. Since the
$j$th element $n_j$ of such a set is at least the $j$th prime, this
covers prime indices in the variant $n_j/j\to\infty$ of
Erd\H{o}s Problem~267 on the irrationality of $\sum_j1/F_{n_j}$.

\subsection{Further questions}\label{ssec:further-questions}
As noted in the introduction, $E(\beta)$ and $\mathcal L_\beta(2)$ are
values at $q=1/\beta$ of $q$-analogues of weight one. Each has
companions of higher weight, obtained by inserting the factor
$n^{s-1}$: the $q$-zeta values
$\zeta_q(s)=\sum_{n\ge1}n^{s-1}q^n/(1-q^n)
=\sum_{n\ge1}\sigma_{s-1}(n)q^n$ \cite[Section~1]{KRZ06} in the first
case and $\sum_{n\ge1}n^{s-1}/(\beta^n+1)$ in the second; the ideal
series of Corollary~\ref{cor:galois} have companions of the same kind.
Two parameters lead beyond the results of this paper.

\emph{The weight.} Is
$\sum_{n\ge1}n/(B^n-1)=\sum_{n\ge1}\sigma(n)B^{-n}$ normal in base
$B$ for every integer $B\ge2$? The method of this paper follows where
a single coefficient lands. For each fixed integer $s\ge2$ the coefficient
$\sigma_{s-1}(n)$ has about $(s-1)\log_Bn$ digits, so the digit strings
of about that many consecutive summands overlap before carrying. The same
question arises for the other families.

\emph{The base.} The proofs use the Pisot property at the two places
named at the beginning of Section~\ref{sec:pisot}; neither step applies
as it stands beyond Pisot bases, for instance to Salem numbers, which
have conjugates on the unit circle. In Pisot bases
$q=1/\beta$ is at most $0.7548\ldots$, the reciprocal of the smallest
Pisot number \cite{Siegel44}; whether Salem numbers come arbitrarily
close to $1$ is a case of Lehmer's problem \cite[Section~2]{Smyth15}.
The Tribonacci constant is a Pisot number, but the reduction to Lambert
series in Section~\ref{ssec:quadratic-proof} uses that the second root
is $\pm1/\beta$ and is not available for the reciprocal sum
$\sum_{n\ge1}1/T_n$ of the Tribonacci numbers ($T_0=0$, $T_1=T_2=1$);
we do not know its digit statistics in that base.

\emph{Mixed coefficients.} By Corollary~\ref{cor:pisot-lambert-complete}
and Lemma~\ref{lem:normal-transfers}\textup{(b)},
no $E(2^p)$ is normal in base two. Nevertheless
$\sum_pE(2^p)=\sum_{n\ge1}\omega(n)/(2^n-1)$ and
$\sum_{n\ge1}\Omega(n)/(2^n-1)$ are normal in base two, and so is
$\sum_{p\in Q}E(2^p)$ for every set of primes $Q$ carrying a positive
proportion of the reciprocal prime sum, for instance the primes
$p\equiv1\pmod4$ (Corollary~\ref{cor:lattice-lambert}). Their
coefficients, for instance $\sum_{d\mid n}\Omega(d)=\tfrac12\Omega(n)\tau(n)$,
multiply the resonant divisor count of $E(2)$ by an additive factor,
which supplies the scatter. Neither
Theorem~\ref{thm:main-multiplicative} nor Theorem~\ref{thm:main-profile}
applies, and Proposition~\ref{prop:lattice-profile} extends the exchange
argument with the heights as cards. Which property of such mixed
coefficients decides normality?

\emph{Rigidity.} Theorem~\ref{thm:main-multiplicative} parallels the
rigidity theorems for multiplication by independent integers $a,b$ on
the circle; Lagarias drew a related analogy between Bailey--Crandall's
Hypothesis~A and Furstenberg's measure conjecture \cite[Section~6]{Lag01}.
Furstenberg proved that every infinite closed set invariant
under both maps is the whole circle \cite{Furst67}. For a probability
measure invariant under both maps, ergodic under their joint action and
of positive entropy under one map, Rudolph proved that the measure is
Lebesgue when $(a,b)=1$ \cite{Rud90}; Johnson removed the coprimality
assumption \cite{John92}. For a $\times a$-invariant ergodic probability
measure of positive entropy, almost every point is normal in base $b$:
Host proved this for $(a,b)=1$ \cite{Host95}, Lindenstrauss when
$a\nmid b^k$ for every $k\ge1$ \cite[Theorem~3.2]{Lind01}, and Hochman
and Shmerkin for all independent $a,b$ \cite[Theorem~1.10]{HS15}.
Host relates entropy to conservativity under translations by $a$-adic
rationals \cite[Abstract]{Host95}; Lindenstrauss uses $p$-adic foliations and estimates in
residue classes \cite[Sections~2--3]{Lind01}.
Our exchange proof concerns explicit numbers. It uses the rotation by
$\log_aB$, also present in Hochman's proof \cite[Section~4.2]{Hoch22},
with a quantitative Diophantine bound from \cite{BW}, as in the second
proof of \cite[Theorem~1.4]{BLMV09}. It also gives Parry-genericity in
Pisot bases (Theorem~\ref{thm:main-pisot}); the criterion in
\cite[Theorem~1.10]{HS15} applies to Pisot bases as well.

For ideal Lambert series, Theorem~\ref{thm:fields} identifies the same
algebraic condition: $E_K(B)$ is normal precisely when $B$ and the
\emph{unramified} prime values $1+\#X^\sigma$, with $1$ omitted,
generate a non-lacunary semigroup. For $g\in\mathcal M_a^*$ and
independent $a,B$, Theorem~\ref{thm:rate} gives a bound $O(\nu^{-\gamma}(\log\nu)^{1/3})$ for word-frequency errors,
uniformly in word length, where $\nu=\log A(Y)$ and
$\gamma=\delta_F/[3(1+\delta_F)]$. For
$A(Y)\asymp\log\log Y$, this is
$O((\log\log\log Y)^{-\gamma}(\log\log\log\log Y)^{1/3})$;
it is in particular a bound by every smaller negative power of the
triple logarithm. A triple logarithm also occurs in the covering-radius
bound for finite rational $\times a,\times b$ orbits in
\cite[Theorem~1.10]{BLMV09}.

%% file: sections/auxiliary_estimates.tex
\section{Auxiliary estimates}\label{app:imports}

This appendix supplies the counting, entropy and geometric estimates
used in the proofs. Standard prime estimates, the divisor-interval bound
and the facts about Pisot expansions are cited in the form needed; the
relative-error sieve and the entropy passage to the torus are proved here.

\subsection*{Proof of Lemma~\ref{lem:tower}}
\phantomsection\label{app:tower-proof}
\begin{proof}
Put $I_i^{(m)}=[a_i-K_m-\tau_m,b_i-K_m]$ and
$A_m=\{Y_m\in\bigcup_iI_i^{(m)}\}$. By (T1), the desired event is
contained in every $A_m$. The intervals $I_i^{(m)}$ have length at
most $\iota+\tau_m$ and mutual distance at least $3\gp/4$; hence
at most one meets $[y_m^-,y_m^+]$, whose length is at most $\gp/2$.
The events $E_{m,i}$ of such intersection are measurable in
$\cG_m$ and pairwise disjoint. Applying (T2) to each interval gives
\[
 \P(A_m\mid\cG_m)
 \le\sum_i\ind_{E_{m,i}}
       \P(Y_m\in I_i^{(m)}\mid\cG_m)\le\vartheta_m.
\]
By (T3), $A_{m'}$ is $\cG_m$-measurable for $m'<m$.
Thus iterated conditioning gives
$\P(\bigcap_{i\le m}A_i)\le\vartheta_m
\P(\bigcap_{i<m}A_i)$ and proves the product bound.
The sigma-algebras need not be nested.
\end{proof}
\subsection{Prime sums}

We use Chebyshev's estimates and Mertens' theorems in the following
forms; see \cite[Proposition~3.13, (3.17), (3.25), and
Theorems~3.14--3.15, pp.~94--97]{Pollack}:
\begin{gather*}
 \Psi(x):=\sum_{p^a\le x}\log p<3x\quad(x\text{ sufficiently large}),
 \\[2pt]
 \pi(x)\ll\frac{x}{\log x},\qquad
 \sum_{p\le x}\frac{\log p}{p}=\log x+O(1),
\end{gather*}
\begin{equation}\label{prime:mertens}
 \sum_{p\le x}\frac1p
   =\log\log x+C_{\rm M}+O(1/\log x),\qquad
 \prod_{p\le x}(1-1/p)\asymp\frac1{\log x}
 \quad(x\ge2).
\end{equation}
In particular, the modulus in Appendix~\ref{app:normality-frame} satisfies
$\log L^*=\Psi(D)+\sum_{p\le D}\log p<6D$ for all sufficiently large $D$.
For the reciprocal quadratic sums of Section~\ref{ssec:quadratic-proof}
we also need
\begin{equation}\label{prime:modfour}
 \sum_{\substack{p\le x\\p\equiv1\ (4)}}\frac1p
 =\frac12\log\log x+O(1),\qquad
 \sum_{\substack{p\le x\\p\equiv3\ (4)}}\frac1p
 =\frac12\log\log x+O(1).
\end{equation}
For completeness, the short argument passing from an Euler product to
these sums is included in the proof of Corollary~\ref{cor:galois}:
apply \eqref{galois:mertens} to $K=\mathbb Q(i)$, whose odd completely
split primes are those congruent to $1$ modulo $4$
\cite[Chapter~I, Corollary~10.4, p.~63]{Neuk}; subtracting from
\eqref{prime:mertens} gives the other residue class.

\subsection{Entropy and normality}

For a discrete law $p$ put $H(p)=\sum_i-p_i\log_2p_i$, with
$0\log_20=0$. We use the entropy chain rule, Gibbs' inequality,
conditioning, subadditivity and concavity in their usual finite-alphabet
forms \cite[Theorems~2.5.1, 2.6.3--2.6.6 and~2.7.3, pp.~22, 28--32]{CT06}.
The cross-entropy inequality also holds for countable alphabets:
merge all but the first $K$ atoms. The resulting entropies increase to
$H(p)$, while the merged cross-entropy is at most
$\sum_i-p_i\log_2q_i$. This proves the inequality without assuming
$H(p)<\infty$ in advance. The chain rule follows by summing
nonnegative terms; all later entropy subtractions are finite.
Entropy is continuous on each fixed finite alphabet.
Two discrete laws admit a coupling with disagreement probability
$\|p-q\|_{\rm TV}$: first match the mass $\min(p_i,q_i)$ at each atom,
then couple the disjoint remainders.

\begin{lemma}\label{lem:entropytools}
\textup{(E1)} If $V$ is an integer variable, $c\in\Z$ and
$\E|V-c|\le m$, then $H(V)\le\log_2(1+m)+3$. \textup{(E2)} Two laws at total
variation distance at most $\epsilon\le1/2$ on an alphabet of size $A$ have
entropies differing by at most $h_2(\epsilon)+\epsilon\log_2A$.
\end{lemma}

\begin{proof}
(E1) If $m=0$, then $V=c$ almost surely. Otherwise compare the law
of $X=|V-c|$ to the geometric law
$q_j=(1+m)^{-1}(m/(1+m))^j$, $j\ge0$. The preceding countable
Gibbs inequality gives
\[
 H(X)\le\log_2(1+m)+\E X\log_2(1+1/m)
 \le\log_2(1+m)+\log_2 e.
\]
One more bit specifies the sign of $V-c$, proving (E1).
(E2) Couple $X\sim\nu$ and $X'\sim\nu'$ with $\P(X\ne X')\le\epsilon$. Then
$X$ is a function of $X'$, the indicator of $\{X\ne X'\}$ and, on this
event, the value of $X$; so
$H(X)\le H(X')+h_2(\epsilon)+\epsilon\log_2A$, and symmetrically.
\end{proof}

\begin{lemma}[Normality and deficits]\label{lem:deficit}
In the notation of \S\ref{sec:frame}, $\alpha$ is normal in base $B$ if and
only if $\delta_r(Y)\to0$ as $Y\to\infty$ for every fixed $r\ge1$.
\end{lemma}

\begin{proof}
Fix $r$ and let $\nu_Y$ be the law of $\Xi_r(m)$ for $m$ uniform on
$P_Y$. On the finite probability simplex the entropy is continuous and,
by Gibbs' inequality, has its unique maximum $r\log_2B$ at the uniform
law. Compactness therefore shows that $H_r(Y)\to r\log_2B$ if and only
if $\nu_Y$ converges to that law: otherwise a subsequence bounded away
from it would have a different entropy-maximizing limit.
Thus $\delta_r(Y)\to0$ if and only if every word of length $r$ has
frequency $B^{-r}+o(1)$ among the positions in $(Y,2Y]$.
This is equivalent to the same statement for positions in $(0,X]$:
in one direction split $(0,X]$ into the blocks
$(X2^{-k-1},X2^{-k}]$, $k<K$, and a rest of proportion $2^{-K}$,
let $X\to\infty$ and then $K\to\infty$; in the other direction subtract
the counts for $(0,2Y]$ and $(0,Y]$.
\end{proof}

\begin{lemma}[Elementary normality transfers]\label{lem:normal-transfers}
Let $B\ge2$ be an integer and $x\in\mathbb R$.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=*]
\item For $r\in\mathbb Q\setminus\{0\}$ and $s\in\mathbb Q$,
$x$ is normal in base $B$ if and only if $rx+s$ is normal in base $B$.
\item For every integer $h\ge1$, $x$ is normal in base $B$ if and only if
it is normal in base $B^h$.
\end{enumerate}

Moreover, for $\Phi$ as in Section~\ref{sec:pisot} and $z\in\mathbb T^q$,
if $(T_\Phi^nz)_{n\ge0}$ is Haar-generic, then so is
$(T_\Phi^{hn+r}z)_{n\ge0}$ for all integers $h\ge1$ and $0\le r<h$.
\end{lemma}

\begin{proof}
For (a), Maxfield's theorem \cite[Theorem~6, pp.~194--195]{Max53}
with $k=1$, applied to a rational scalar and its reciprocal, preserves
normality under nonzero rational multiplication. Choose integers
$D\ge1$, $A\ne0$, $C$ with $D(rx+s)=Ax+C$ and use integer translation.

For the progression assertion, write $T=T_\Phi$ and
$\chi_j(t)=e^{2\pi i j\cdot t}$, $j\in\Z^q\setminus\{0\}$.
By Weyl's criterion \cite[Satz~3, p.~319]{Weyl16} it suffices to show
that every such character has vanishing average on each time class.
Fix $h,r$ and put $A_M=M^{-1}\sum_{0\le i<M}\chi_j\circ T^{hi}$.
Its frequencies $(\Phi^T)^{hi}j$ are distinct, since $\Phi$ is
nonsingular and has no root-of-unity eigenvalue. Thus
$\int|A_M|^2\,d\mathfrak m=1/M$.
For $N_r=\#\{0\le n<N:n\equiv r\pmod h\}$, the class averages of
$\chi_j$ and $A_M$ differ by at most $(M-1)/N_r$, by comparing
the endpoints of each shifted sum. Cauchy--Schwarz, nonnegativity,
$N/N_r\to h$ and full Haar genericity imply
\[
 \limsup_{N\to\infty}\left|
 \frac1{N_r}\sum_{\substack{0\le n<N\\n\equiv r\pmod h}}
 \chi_j(T^nz)\right|^2
 \le h\int|A_M|^2\,d\mathfrak m=\frac hM.
\]
Let $M\to\infty$. For $\Phi=(B)$, the usual power-orbit criterion
for base-$B$ normality now gives the forward direction of (b).
Conversely, Haar genericity of $B^{hn}x$ implies that of
$B^{hn+r}x$ for every $r<h$, since integer multiplication sends
nonzero characters to nonzero characters. Combining the classes
proves (b).
\end{proof}

\begin{lemma}[The law of the positions]\label{lem:positions}
For the law $\mu_N$ of \S\ref{app:normality-frame} and $d\in\cD$, the law of
$m_d=\lceil n/d\rceil$ under $\mu_N$ is within total variation
$4(L^*+D)/N$ of the uniform law on $P_{N/d}$.
\end{lemma}

\begin{proof}
Let $N'$ be the number of integers in $(N,2N]$. As
$|I_{N,s}|=N'/L^*+\vartheta$ with $|\vartheta|\le1$, the law $\mu_N$ gives
every $n\in I_{N,s}$ the mass $1/(L^*|I_{N,s}|)$, and its distance from the
uniform law on $\Z\cap(N,2N]$ is
$\frac12\sum_s\bigl|\frac1{L^*}-\frac{|I_{N,s}|}{N'}\bigr|\le L^*/N'$. For
$n$ uniform on $\Z\cap(N,2N]$ every value of $\lceil n/d\rceil$ has exactly
$d$ preimages, except at most two values at the ends, and
$|P_{N/d}|=N/d+\vartheta$; a direct count bounds the distance of the law of
$\lceil n/d\rceil$ from the uniform law on $P_{N/d}$ by $4d/N$.
\end{proof}

\subsection{Integers with a divisor in a dyadic interval}

Let $\rho_{\rm div}(D)$ be the natural density of the positive integers
divisible by an integer in $(D/2,D]$; this density exists by periodicity.
The decay of this density goes back to Erd\H{o}s \cite{E35}.
We use the following weak consequence of Ford's estimate.

\begin{lemma}\label{lem:erdos}
There is an absolute constant $C_E$ such that
$\rho_{\rm div}(D)\le C_E(\log D)^{-1/16}$ for $D\ge3$.
\end{lemma}

Indeed, \cite[Corollary~2, p.~372]{F08}, with interval ratio $2$, gives
\[
 \rho_{\rm div}(D)\ll
 \frac{1}{(\log D)^{\delta_F}(\log\log D)^{3/2}},
 \qquad
 \delta_F=1-\frac{1+\log\log2}{\log2}>\frac1{16}
\]
for large $D$. Enlarging the constant covers the remaining values.

\subsection{One sieve lemma}\label{ssec:sieve}
The frame needs the joint law of the numbers of prime factors at many
offsets up to a small error in total variation
(Lemma~\ref{lem:model}); Section~\ref{sec:resonance} needs the
probabilities of rare events at a few offsets up to a small \emph{relative}
error. Both follow from the next lemma. It is a Brun--Hooley form of the fundamental lemma of sieve theory
\cite{Ho94,FH00}: truncate in bands of primes, then combine the
upper bounds by a product inequality. We prove the precise form below
because both the relative error and its dependence on the number of
offsets are used later. The product inequality itself is the standard
one of \cite[Lemma~1]{FH00}.

\begin{lemma}[A sieve with relative error]\label{lem:sieve}
There is an absolute constant $w_1$ with the following property. Let
$m\ge1$ and $k_0\ge2m$ be integers, $k_0$ even, such that
$\varepsilon_{m,k_0}:=4e^{2m}(em/k_0)^{k_0}\le1$. Let $N\ge w_1$,
$2\le z\le N^{1/(8k_0+16)}$, let $\mathcal Q$ be a set of primes in
$(\max(2m,w_1),z]$, $Q\ge1$ an integer coprime to all $p\in\mathcal Q$,
$I$ a set of $X\ge1$ consecutive terms of an arithmetic progression with
difference $Q$, and $h_1,\dots,h_m$ integers that are pairwise incongruent
modulo every $p\in\mathcal Q$. Then, with
$V=\prod_{p\in\mathcal Q}(1-m/p)$,
\[
 \Bigl|\#\bigl\{n\in I:\ p\nmid\textstyle\prod_{i}(n+h_i)\
 \forall p\in\mathcal Q\bigr\}-XV\Bigr|\le
 \tfrac12\varepsilon_{m,k_0}XV+N^{1/4}(\log N)^{m+1}.
\]
\end{lemma}

\begin{proof}
We compare a bandwise Bonferroni truncation with independent residue
classes. The truncation level increases towards smaller primes, keeping
every modulus below $N^{1/4}$.

Let $z_i=z^{2^{-i}}$ and $\mathcal Q_i=\mathcal Q\cap(z_{i+1},z_i]$,
$i\ge0$; at most $\log N$ of these bands are nonempty. By Mertens' theorem
there is $w_1$ such that $\sum_{x<p\le x^2}1/p\le1$ whenever $x^2>w_1$, so
$\sigma_i:=\sum_{p\in\mathcal Q_i}m/p\le m$ for every band. Put
$k_i=k_0+2i$, and for $n\in I$ let $A_i(n)$ be the number of
$p\in\mathcal Q_i$ dividing $\prod_l(n+h_l)$. For an even number $k$ and an
integer $A\ge0$,
\[
 U_k(A):=\sum_{h=0}^{k}(-1)^h\binom Ah=\ind_{A=0}+\binom{A-1}{k}\ind_{A\ge1},
 \qquad 0\le U_k(A)-\ind_{A=0}\le\binom Ak .
\]
The set to be counted is $\{n:A_i(n)=0\ \forall i\}$. With $U_i=U_{k_i}(A_i)$,
and since $0\le x_i\le y_i$ implies
$0\le\prod y_i-\prod x_i\le\sum_i(y_i-x_i)\prod_{i'\ne i}y_{i'}$,
\begin{equation}\label{sieve:hooley}
 \prod_iU_i-\sum_i\binom{A_i}{k_i}\prod_{i'\ne i}U_{i'}\ \le\
 \prod_i\ind_{A_i=0}\ \le\ \prod_iU_i .
\end{equation}
Each of the functions $F=\prod_iU_i$ and
$F_i=\binom{A_i}{k_i}\prod_{i'\ne i}U_{i'}$ is a sum
$\sum_e\pm\ind\{e\mid\prod_l(n+h_l)\}$ over distinct squarefree numbers
$e=\prod_ie_i$, where $e_i$ is a product of at most $k_i$ primes of
$\mathcal Q_i$; hence
$e\le z^{\sum_i(k_0+2i)2^{-i}}\le z^{2k_0+4}\le N^{1/4}$. The numbers
$n$ with $e\mid\prod_l(n+h_l)$ fill $m^{\omega(e)}$ residue classes modulo
$e$, and $I$ meets each class in $X/e+\vartheta$ points, $|\vartheta|\le1$,
because $(e,Q)=1$. Let $\E_\circ$ refer to independent uniform residues
$V_p$ modulo $p$ in place of $n$, so that
$\E_\circ\ind\{e\mid\prod_l(V+h_l)\}=m^{\omega(e)}/e$.
Assigning each complete prime-power factor of $n$ to one of $m$ positions
gives $m^{\omega(n)}\le d_m(n)$, where $d_m(n)$ counts ordered
factorizations into $m$ positive integers. Counting the last factor gives
\begin{equation}\label{sieve:divisorcount}
 \sum_{n\le x}m^{\omega(n)}\le\sum_{n\le x}d_m(n)
 \le x\Bigl(\sum_{a\le x}\frac1a\Bigr)^{m-1}
 \le x(1+\log x)^{m-1}\qquad(x\ge1).
\end{equation}
Thus for each of these functions
\[
 \Bigl|\sum_{n\in I}F(n)-X\,\E_\circ F\Bigr|\le
 \sum_{e\le N^{1/4}}m^{\omega(e)}
 \le N^{1/4}(1+\tfrac14\log N)^{m-1}.
\]
Under $\E_\circ$ the bands are independent, $A_i$ is a sum of independent
indicators of probabilities $m/p\le1/2$, and therefore
\begin{gather*}
 \E_\circ\binom{A_i}{k_i}\le\frac{\sigma_i^{k_i}}{k_i!},\qquad
 V_i:=\P_\circ(A_i=0)=\prod_{p\in\mathcal Q_i}\Bigl(1-\frac mp\Bigr)
 \ge e^{-2\sigma_i}\ge e^{-2m},\\
 V_i\le\E_\circ U_i\le V_i(1+\varepsilon_i),\qquad
 \varepsilon_i=e^{2m}m^{k_i}/k_i! .
\end{gather*} As
$k_i!\ge k_0!\,k_0^{2i}$, $m\le k_0/2$ and $k_0!\ge(k_0/e)^{k_0}$,
$\sum_i\varepsilon_i\le\frac43e^{2m}(em/k_0)^{k_0}
=\frac13\varepsilon_{m,k_0}\le\frac13$. Taking $\E_\circ$ in
\eqref{sieve:hooley}, with $V=\prod_iV_i$,
\begin{gather*}
 \E_\circ F\le Ve^{\varepsilon_{m,k_0}/3}\le V(1+\tfrac12\varepsilon_{m,k_0}),
 \\
 \sum_i\E_\circ F_i\le\sum_iV_i\varepsilon_i\prod_{i'\ne i}V_{i'}(1+\varepsilon_{i'})
 \le\tfrac13\varepsilon_{m,k_0}e^{1/3}V\le\tfrac12\varepsilon_{m,k_0}V,
\end{gather*}
and $\E_\circ F\ge\P_\circ(A_i=0\ \forall i)=V$. Summing \eqref{sieve:hooley}
over $n\in I$ and comparing each of the at most $1+\log N$ functions with
its mean under $\E_\circ$ gives the claim. For the additive term,
$(1+\log N)(1+\tfrac14\log N)^{m-1}\le(\log N)^{m+1}$ when
$\log N\ge2$, as we may assume by enlarging $w_1$.
\end{proof}

\subsection*{The fixed independent model}

\begin{proof}[Proof of Lemma~\ref{lem:model}]
We first compare the arithmetic law with independent residue classes,
separating small and large core products. We then replace the residue
indicators by independent coloured Poisson counts.
The empty offset set is immediate. Put $R=|\mathcal T|\ge1$ and
$k_0=8\lceil\xi^3\rceil$. For large $\xi$,
$8k_0+16\le\xi^4$ and $k_0\ge8R$. All primes in $\mathcal P'$ exceed
$2R$, the offset diameter and the fixed threshold of
Lemma~\ref{lem:sieve}. Also $\xi^{12}<N^{1/\xi^4}$ for large $N$, since
$\xi\le2\log\log N$.

Write $\P$ for the law of $n$ and $\P_\circ$ for independent uniform
residues $V_p$ modulo the primes in $\mathcal P'$. Define
$d_t=\prod_{p\in\mathcal P',\,p\mid n+t}p$ and $d_t^\circ$ using $V_p$
in place of $n$. Each prime can occur at only one offset. Thus every
value of either family is an atom $\mathbf d=(d_t)_t$ of pairwise
coprime squarefree numbers with prime factors in $\mathcal P'$.
Put $D_c=\prod_td_t$.

\emph{Small atoms.} If $D_c\le N^{1/2}$, the congruences
$n\equiv s\pmod Q$, $n\equiv-t\pmod{d_t}$ form one progression of
difference $QD_c\le N^{5/8}$. It has
$X=N/(QD_c)+O(1)\ge1$ terms in $(N,2N]$.
The atom additionally requires every prime of
$\mathcal Q=\{p\in\mathcal P':p\nmid D_c\}$ to avoid all offsets.
Apply Lemma~\ref{lem:sieve} with $m=R$, $z=N^{1/\xi^4}$
and modulus $QD_c$.
As $e^2<8$,
\[
 \varepsilon_{R,k_0}
 =4e^{2R}(eR/k_0)^{k_0}
 \le4e^{2\xi^3-k_0}\le e^{-\xi^3}.
\]
With $V=\prod_{p\in\mathcal Q}(1-R/p)$, the atom has reference mass
$\P_\circ(\mathbf d)=V/D_c$. Let $J_{\mathrm{prog}}=N/Q+O(1)$ be the number of
points in the original progression $n\equiv s\pmod Q$ in $(N,2N]$.
The counting errors have absolute value at most $1$, so
$|X/J_{\mathrm{prog}}-1/D_c|\le4Q/N$. Dividing the sieve estimate by $J_{\mathrm{prog}}$ gives
\[
 |\P(\mathbf d)-\P_\circ(\mathbf d)|
 \le\tfrac12e^{-\xi^3}\P_\circ(\mathbf d)
       +3QN^{-3/4}(\log N)^{R+1}.
\]
Here the additive term absorbs $6Q/N$, since
$N^{1/4}(\log N)^{R+1}\ge6$ for large $N$.
By \eqref{sieve:divisorcount} the number of small atoms is at most
$\sum_{D_c\le N^{1/2}}R^{\omega(D_c)}
 \le N^{1/2}(2\log N)^R$. Hence
\begin{equation}\label{wcrt:small}
 \sum_{\mathbf d:\,D_c\le N^{1/2}}
 |\P(\mathbf d)-\P_\circ(\mathbf d)|
 \le\tfrac12e^{-\xi^3}+3QN^{-1/4}(2\log N)^{2R+1}.
\end{equation}

\emph{Large atoms.} Under $\P_\circ$, the product $D_c^\circ$ has each
prime present independently with probability $R/p$. Set
$\eta=2\xi^4/\log N$. Convexity gives
$p^\eta-1\le(e^2-1)\xi^4\log p/\log N$ for $p\le N^{1/\xi^4}$.
The prime-sum calculation at the start of this appendix gives
$\sum_{p\le x}(\log p)/p\le2\log x$ for large $x$. Therefore
\[
 \E_\circ(D_c^\circ)^\eta
 \le\exp\left(R\sum_{p\in\mathcal P'}\frac{p^\eta-1}{p}\right)
 \le e^{14R},\qquad
 \P_\circ(D_c^\circ>N^{1/2})
 \le e^{-\xi^4+14R}\le e^{-\xi^3}
\]
for large $\xi$. No arithmetic large-atom moment is needed: since both
laws have total mass $1$, their total variation distance is at most
the sum in \eqref{wcrt:small} plus the reference mass of large atoms.
Using $Q\le N^{1/8}$ and $R\le\xi^3$, this is at most
\begin{equation}\label{poly:countTV}
 2e^{-\xi^3}+3N^{-1/8}(2\log N)^{2\xi^3+1}.
\end{equation}

\emph{Coloured Poisson counts.} For a prime $p$, the residue indicator
vector has mass $1-R/p$ at zero and $1/p$ at each unit vector.
Comparing these masses with $R$ independent Poisson variables of mean
$1/p$ gives total variation
$(R/p)(1-e^{-R/p})\le R^2/p^2$. Embed this vector in the coordinates
of the single class containing $p$, couple independently over the
primes, and add. Distinct pairs $(t,b)$ sum disjoint Poisson variables,
so the resulting sums are independent with means $\mu_b$. The extra error is
at most $2\xi^6/(\xi^{12}-1)$; no factor for the number of colours occurs.
The atoms determine all coloured counts. Their total error is thus
\[
 2e^{-\xi^3}+3N^{-1/8}(2\log N)^{2\xi^3+1}
       +\frac{2\xi^6}{\xi^{12}-1}\le4\xi^{-4}.
\]
The middle term has logarithm
$-\tfrac18\log N+O((\log\log N)^4)$ and is
$o((\log\log N)^{-4})$, uniformly for $\xi\le2\log\log N$.
The other terms are $o(\xi^{-4})$. Empty prime classes give constant
zero coordinates. A maximal coupling of the count vectors extends to
$n$ by choosing uniformly in the corresponding finite count fibre.
\end{proof}

\subsection{Poisson estimates}

\begin{lemma}[Poisson estimates]\label{lem:poissonmass}
Let $Z\sim\mathrm{Pois}(\mu)$, $\mu\ge1$. Then
$\sup_z\P(Z=z)\le3/\sqrt\mu$. There is $c>0$
such that, for large $\mu$ and all integers $|z-\mu|\le4\sqrt\mu$,
\[
 c/\sqrt\mu\le\P(Z=z)\le3/\sqrt\mu.
\]
Moreover $(Z-\mu)/\sqrt\mu$ converges in law to the standard normal
law as $\mu\to\infty$, jointly for every fixed number of independent
copies. For $0<a\le\mu$,
\[
 \P(|Z-\mu|\ge a)\le2\exp(-a^2/(4\mu)).
\]
\end{lemma}

\begin{proof}
Write $p_\mu(z)=e^{-\mu}\mu^z/z!$ and $m=\lfloor\mu\rfloor$.
The ratio $p_\mu(z+1)/p_\mu(z)=\mu/(z+1)$ is decreasing, so the
maximum is at $m$. Robbins' Stirling bounds
\cite[p.~26, (1)--(2)]{Rob55} and $\log x\le x-1$ give
\[
 p_\mu(m)\le
 \frac{\exp(-\mu+m+m\log(\mu/m))}{\sqrt{2\pi m}}
 \le\frac1{\sqrt{\pi\mu}}<\frac3{\sqrt\mu},
\]
and, uniformly for $|z-\mu|\le T\sqrt\mu$ with fixed $T$,
\[
 p_\mu(z)=\frac1{\sqrt{2\pi\mu}}
 \exp\left(-\frac{(z-\mu)^2}{2\mu}+O_T(\mu^{-1/2})\right).
\]
The latter gives the local lower bound. Also
$\E e^{t(Z-\mu)}=\exp(\mu(e^t-1-t))\le e^{\mu t^2}$ for
$|t|\le1/2$; Markov at $t=\pm a/(2\mu)$ proves the stated tails.
Riemann sums in the local formula, followed by $T\to\infty$ using
these tails, give the normal limit. Independence gives the fixed
finite-dimensional limit.
\end{proof}

\subsection{Geometric tails and periodic approximation}

\begin{lemma}[Geometric tails]\label{transfer:geometric-tails}
Let $u:\mathbb N\to\mathbb R$ have polynomial growth, extend it by zero
at nonpositive integers, and fix $0<\eta\le1$, $b>1$ and $0<\rho<1$.
Let $m=m_N$ be a random integer with $1\le m\le C_0N$ and
$\E|u(m+j)|^\eta\le A_N$ for every $|j|\le N$.
If $r,H\ge0$, $r=o(N)$ and $r+H\le N$, then
\begin{align*}
 \E\left(\sum_{j>r+H}|u(m+j)|b^{r-j}\right)^\eta
   &\ll A_Nb^{-\eta H}+o(1),\\
 \E\left(\sum_{j>H}|u(m-j)|\rho^j\right)^\eta
   &\ll A_N\rho^{\eta H}+o(1).
\end{align*}
The constants and errors are uniform in the law of $m$ under these
hypotheses; they may depend on the displayed fixed data and on $u$.
\end{lemma}

\begin{proof}
Apply $(\sum x_j)^\eta\le\sum x_j^\eta$ and sum the geometric weights
for $j\le N$. If $|u(n)|\le C(1+n)^C$, the remaining forward terms are
bounded by $C'b^{\eta r}\sum_{j>N}(1+j)^{C\eta}b^{-\eta j}=o(1)$.
The backward terms with $j>N$ vanish for $j\ge m$ and are bounded by
$C'N^{C\eta}\sum_{j>N}\rho^{\eta j}=o(1)$. These bounds prove both
assertions without independence assumptions.
\end{proof}

\subsection{Torus orbits with one expanding eigenvalue}
Use the notation of \S\ref{app:pisot-verification}.

\begin{lemma}[Bilateral identity]\label{lem:bilateral}
For every integer sequence $u$ of polynomial growth and every $m\ge0$,
\[
 \Phi^mx_u\equiv\sum_{j\ge1}u(m+j)\beta^{-j}e_u
 -\sum_{j=0}^{m-1}u(m-j)\Phi^jP_sv\pmod{\Z^q}.
\]
\end{lemma}

\begin{proof}
Split the defining series at $n=m$. For $n\le m$ use
$\Phi^{m-n}e_u=\Phi^{m-n}v-\Phi^{m-n}P_sv$ and discard the integer vector
$u(n)\Phi^{m-n}v$.
\end{proof}

\begin{lemma}[Periodic approximation]\label{transfer:periodic-approximation}
Use the torus setting of Section~\ref{sec:pisot}. Let $u$ be an integer
sequence of polynomial growth. Suppose that integer-valued periodic
sequences $u_R$ satisfy, for a fixed $0<\eta\le1$,
\[
 \frac1X\sum_{n\le X}|u(n)-u_R(n)|^\eta\le t_R
 \quad(X\ge1),\qquad t_R\longrightarrow0.
\]
Then the orbit of $x_u$ is approximable in Ces\`aro mean torus distance
by periodic sequences. It is not Haar-generic, and adding $x_u$ to
any torus point preserves Haar genericity of its orbit in both directions.
\end{lemma}

\begin{proof}
Extend $u-u_R$ by zero to nonpositive integers. Its mean $\eta$-moment
after a shift by $j$ is at most $(1+|j|/X)t_R$. The metric
$d(z,0)=\sum_i\|z_i\|_{\mathbb R/\mathbb Z}$ is bounded by
$C_{q,\eta}\|z\|_1^\eta$. Subadditivity and the two exponential kernels
in Lemma~\ref{lem:bilateral} therefore bound the mean distance between
the orbits of $x_u$ and $x_{u_R}$ by $C_{\Phi,v,\eta}t_R$.
Extend $u_R$ periodically to all integers in the bilateral formula.
Completing the backward sum gives a periodic sequence $z_R(m)$, and
the added tail is $O_R(\rho_\Phi^m)$. Thus
\[
 \limsup_{X\to\infty}\frac1X\sum_{m\le X}
 d(T_\Phi^mx_u,z_R(m))\ll_{\Phi,v,\eta}t_R.
\]
Every Haar-generic orbit is Haar-generic on each time residue class
by Lemma~\ref{lem:normal-transfers}. Adding a fixed periodic sequence
therefore preserves its continuous averages; approximation and
Lipschitz test functions prove the same for addition of $x_u$.
Subtract the same approximants for the converse. Finally, a Haar-generic
orbit has mean distance $q/4$ from every fixed periodic sequence,
since $\int d(z,z_0)\,dz=q/4$ on each time residue class.
This contradicts the preceding bound as $R\to\infty$.
\end{proof}

\begin{lemma}[Shifted cubes]\label{lem:cubes}
In dimension $q$, the itinerary partition satisfies the cardinality
bound \textup{(M2)} and the integrated perturbation bound \textup{(M3)}
of \S\ref{app:pisot-verification}.
\end{lemma}

\begin{proof}
In fixed real coordinates adapted to the contracting and expanding
subspaces, cover a fundamental domain by $O_\varepsilon(\beta^r)$ boxes
of width $\varepsilon$ in each contracting direction and
$\varepsilon\beta^{1-r}$ in the expanding direction. Choose $\varepsilon$
small enough that every image of a box at times $0\le k<r$ has coordinate
diameters $<1/(4J)$, using $\sup_k\|\Phi^kP_s\|<\infty$. Each image meets
at most one grid hyperplane per coordinate. Thus on each box the itinerary
is constant on every relatively open face of an arrangement of at most
$qr$ hyperplanes. An arrangement of $n$ hyperplanes in fixed dimension
$q$ has $O_q((1+n)^q)$ faces of all dimensions: inserting one hyperplane
adds at most twice the number of faces of the induced arrangement on it,
which gives the bound by induction. This also counts the boundary words
for half-open cubes and proves \textup{(M2)}.

For points $x,x+\delta$ the proportion of translations putting them in
different cubes is at most $\sum_{i=1}^q\min(1,J|\delta_i|)\le J\|\delta\|_1$.
Thus the mismatch probability $p_{d,k}(\theta)$ at each letter has
$\int_\Theta p_{d,k}\,d\theta\le Je$. Given one itinerary array, the
mismatch indicators and the new letters determine the other. Its
conditional entropy in either direction is at most
$\sum_{d,k}[h_2(p_{d,k})+p_{d,k}\log_2(J^q)]$. Integrate and use concavity
of $h_2$ and its monotonicity up to $Je\le1/2$ to obtain \textup{(M3)}.
\end{proof}

\subsection{Truncation and the itinerary frame}

\begin{lemma}[A common truncation]\label{lem:truncation}
Fix $0<\eta_0\le1$. Let $u$ be an integer sequence of polynomial growth,
extended by zero at nonpositive arguments. Use the sample of
Appendix~\ref{app:normality-frame}, with $D\to\infty$, $\ell=o(Y)$, and a
nonnegative integer $H=o(\ell)$. Suppose that
\[
 \mathbb E_{\mu_N}|u(m_d+j)|^{\eta_0}\le A_Y
 \qquad(d\in\mathcal D,\ |j|\le N).
\]
In the bilateral identity keep only $-H\le j\le\ell+H$, and put
\[
 \widetilde X_d=
 \Bigl(\sum_{j=1}^{\ell+H}u(m_d+j)\beta^{-j}\Bigr)e_u
 -\sum_{j=0}^{H}u(m_d-j)\Phi^jP_sv,
 \qquad
 \Phi^{m_d}x_u\equiv\widetilde X_d+\Delta_d\pmod{\mathbb Z^q}.
\]
Then
\begin{equation}\label{X:trunc}
 \max_{d,\,0\le k<\ell}
 \mathbb E_{\mu_N}\|\Phi^k\Delta_d\|_1^{\eta_0}
 \ll_{\Phi,v,\eta_0}
 A_Y\bigl(\beta^{-\eta_0 H}+\rho_\Phi^{\eta_0 H}\bigr)+o(1).
\end{equation}
If the right side tends to zero, the itinerary maps of the truncated
points satisfy the recovery hypothesis \eqref{frame:recovery}.
Consequently, the remaining hypotheses of Proposition~\ref{prop:frame}
on all large scales imply uniform distribution of the orbit of $x_u$.
\end{lemma}

\begin{proof}
After any $k<\ell$ iterates, the omitted expanding kernel is bounded
by $C\beta^{\ell-j}$ and the contracting kernel by
$C\rho_\Phi^j$. Lemma~\ref{transfer:geometric-tails}, with
$r=\ell$, $b=\beta$ and $\rho=\rho_\Phi$, therefore gives
\eqref{X:trunc}; the zero extension covers every backward term.

The shifted-cube calculation of Lemma~\ref{lem:cubes} also applies to
a fractional moment, because
\[
 \min\{1,J\|\delta\|_1\}\le J^{\eta_0}\|\delta\|_1^{\eta_0}.
\]
If $e_Y$ denotes the maximum in \eqref{X:trunc}, the integrated
mismatch probability of each letter is at most
$\varepsilon_Y=J^{\eta_0}e_Y$. Mismatch indicators and replacement
letters recover either name array from the other, so concavity of
binary entropy gives, in both directions,
\[
 \int_\Theta H(A_\theta\mid B_\theta)\,d\theta
 \le M\ell\{h_2(\varepsilon_Y)+q\varepsilon_Y\log_2J\}=o(M\ell)
\]
when $e_Y\to0$. This is \eqref{frame:recovery}; combine the alphabet
bound (M2), Proposition~\ref{prop:frame} and Lemma~\ref{lem:mme}(i).
\end{proof}

\subsection{The Parry measure}

Let $X_\beta$ be the closure of the greedy digit sequences of points of
$[0,1)$, with its left shift $\sigma$. For an invariant probability
$\nu$ on this finite-alphabet shift, write
$h(\nu)=\lim_{n\to\infty}n^{-1}H_\nu(d_1,\ldots,d_n)$.
Digit frequencies in base $\beta$ are measured against the Parry
measure, which we recall.

\begin{lemma}[The Parry measure]\label{lem:parrymarkov}
Let $\beta>1$ be a Pisot number and
$T_\beta(x)=\beta x-\lfloor\beta x\rfloor$ on $[0,1]$. The probability
measure on $[0,1)$ with density
\[
 \frac{\displaystyle\sum_{n\ge0}\beta^{-n}
             \mathbf1_{[0,T_\beta^n(1))}(x)}
      {\displaystyle\sum_{n\ge0}\beta^{-n}T_\beta^n(1)},
 \qquad T_\beta^0(1)=1,
\]
is invariant and ergodic under $T_\beta$. Its image under the greedy
digit map is a shift-invariant ergodic probability $\mu_\beta$ on
$X_\beta$.
\end{lemma}

The density is Parry's \cite[Theorem~2, p.~404]{Par60}; it lies
between $1-\beta^{-1}$ and $(1-\beta^{-1})^{-1}$, so the measure is
equivalent to Lebesgue measure. For nonintegral $\beta$, R\'enyi
proves that $T_\beta$ is ergodic with respect to an invariant measure
equivalent to Lebesgue measure \cite[\S4, Theorem~2, p.~489, and
p.~491]{Ren57}; hence so is the measure of the lemma. For integral
$\beta$ the density is $1$, and ergodicity of $x\mapsto\beta x\bmod1$
for Lebesgue measure is classical. The digit map intertwines
$T_\beta$ with $\sigma$, which gives the second assertion. Thus $\mu_\beta$
is the R\'enyi--Parry measure of \cite[D\'efinition~IV, p.~284]{BM86},
for which Th\'eor\`eme~VIII there is stated. It is also the unique
invariant probability on $X_\beta$ of maximal entropy $\log_2\beta$
\cite[pp.~274, 280, 300]{BM86}, \cite[p.~398]{BM96}; this is not used
below, where entropy is computed on the torus.

For $t>0$, choose an integer $M\ge0$ with $\beta^{-M}t<1$ and move the
radix point in the greedy expansion of $\beta^{-M}t$. This defines the
full greedy expansion of $t$; increasing $M$ only inserts leading
zeros. For $t<0$ use the digits of $|t|$. These are the conventions of
\cite[pp.~398--399]{BM96}.

\subsection{Full entropy and greedy normality}

\begin{lemma}[Full entropy and greedy normality]\label{lem:mme}
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item In the partition setting of Appendix~\ref{app:pisot-verification},
let $x\in\mathbb T^q$. If, for every $r\ge1$,
\[
 \liminf_{Y\to\infty}\int_\Theta
 H\bigl(\mathcal P_\theta^{(r)}(\Phi^mx):
                  m\text{ uniform on }P_Y\bigr)\,d\theta\ge rh,
\]
then $(\Phi^mx)_{m\ge0}$ is uniformly distributed on $\mathbb T^q$.
\item Let $\beta>1$ be a Pisot number of degree $q$ and $t\in\mathbb R$.
The full greedy base-$\beta$ expansion of $t$ is generic for the measure
$\mu_\beta$ of Lemma~\ref{lem:parrymarkov} if and only if
\[
 \bigl(\{\beta^mt\},\{\beta^{m+1}t\},\ldots,
                       \{\beta^{m+q-1}t\}\bigr)_{m\ge0}
\]
is uniformly distributed on $[0,1)^q$. For negative $t$ the digit
expansion is that of $|t|$.
\end{enumerate}
\end{lemma}

\begin{proof}[Proof of Lemma~\ref{lem:mme}]
For (i), we pass to weak limits of the orbit averages and identify them
by their entropy. We use the standard fact that a nonsingular hyperbolic
integer matrix induces a torus endomorphism whose unique measure of
maximal entropy is Haar measure, with entropy
$\sum_{|\lambda|>1}\log_2|\lambda|$; see
\cite[Proposition~4, pp.~966--967, and the toral specialization
on p.~974]{Mih12}. Here the only expanding eigenvalue is $\beta$, so
that entropy is $h=\log_2\beta$. No unimodularity is required.
The whole torus is a hyperbolic basic set: the map is nonsingular,
and mixing with respect to Haar measure, hence transitivity, follows
from the character criterion, since $\| (\Phi^T)^n k\|\to\infty$ for every nonzero
$k\in\mathbb Z^q$. Indeed, a nonzero integer vector cannot lie in
the contracting subspace. The dimension-free Proposition~4 also
covers degree one; for $x\mapsto Bx\bmod1$, Haar entropy is
$\log_2B$ by the $B$-adic digit partition.

Put $\nu_Y=|P_Y|^{-1}\sum_{m\in P_Y}\delta_{\Phi^mx}$
and let $\nu_{Y_j}$ converge weakly to $\nu$. The two endpoint terms
in a consecutive orbit average show that $\nu$ is $T_\Phi$-invariant.
For each point of the torus, the set of shifts $\theta$ for which
it lies on a cube boundary has Lebesgue measure zero. Fubini,
invariance and a countable union over the iterates therefore imply
that, for almost every $\theta$, all partitions
$\mathcal P_\theta^{(r)}$, $r\ge1$, have $\nu$-null boundaries.
For those shifts and every fixed $r$, weak convergence gives
\[
 H_{\nu_{Y_j}}(\mathcal P_\theta^{(r)})
       \longrightarrow H_\nu(\mathcal P_\theta^{(r)}).
\]
These entropies lie between $0$ and $rq\log_2J$. Dominated convergence
and the hypothesis of (i) give
\[
 \int_\Theta H_\nu(\mathcal P_\theta^{(r)})\,d\theta\ge rh
 \qquad(r\ge1).
\]
For invariant $\nu$, subadditivity gives
$h_\nu(T_\Phi,\mathcal P_\theta)
 =\lim_{r\to\infty}r^{-1}H_\nu(\mathcal P_\theta^{(r)})$.
Divide the last display by $r$ and use dominated convergence again:
\[
 h\le\int_\Theta h_\nu(T_\Phi,\mathcal P_\theta)\,d\theta
       \le h_\nu(T_\Phi)\le h.
\]
Thus $\nu$ has maximal entropy and equals Haar measure. Every weak
subsequential limit is Haar. The dyadic decomposition used in
Lemma~\ref{lem:deficit} therefore gives Haar averages on all initial
intervals, proving (i).

Part (ii) is precisely Bertrand--Mathis's equivalence
\cite[Th\'eor\`eme~VIII, p.~284; proof pp.~311--314]{BM86}, with the
full-expansion and sign conventions of \cite[pp.~398--399]{BM96};
the restatement \cite[Th\'eor\`eme~6(1), p.~404]{BM96} covers the
same convention. Neither statement assumes that $\beta$ is a unit.
For $t<0$, reflection of the torus preserves Haar distribution, while
the digits are those of $|t|$. At $t=0$ both assertions are false: the
torus orbit and digit sequence are constant, and $\mu_\beta$ is not a
point mass. For degree one, $\beta$ is an integer and the
equivalence is the usual base-$\beta$ normality criterion, also
included in the discussion on p.~399 of \cite{BM96}.
\end{proof}

\subsection*{Proof of Corollary~\ref{cor:pisot-lambert-complete}}
\phantomsection\label{app:proof-pisot-lambert}
\begin{proof}
Absolute geometric summation gives
$E(\beta)=\sum_{n\ge1}\tau(n)\beta^{-n}$.
The local factors $G_p(v)=v+1\le2^v$ put $\tau$ in
$\mathcal M_2\subset\mathcal M_2^*$, with full support and all primes active.
For nonintegral Pisot $\beta$, use Corollary~\ref{cor:pisot-lambert}.
For an integer $B\ge3$, Theorem~\ref{thm:I} gives normality when
$B$ is not a power of two, and Theorem~\ref{thm:zero} gives
nonnormality for $B=2^j$, $j\ge2$, since $1<\log B$.
The case $B=2$ is Corollary~\ref{cor:bindigits}.
Only this last case uses the two-point estimate.
\end{proof}

%% file: sections/counting_proofs.tex
\section{The counting mechanism}\label{app:counting}

\input{sections/counting_core}

\subsection*{Proof of Proposition~\ref{prop:arith-interface}}
\phantomsection\label{app:proof-arithmetic-counting}
\begin{proof}
For the marked array use $\mathcal P_0$; for $n\pm f(n)$ use all
primes, $\mathsf r=\mathsf t=1$, $\varkappa=f$, $U=1$, $A_0=0$.
Constants may depend on fixed $C,\kappa_0$. The void and collision
lower bounds use no correlation estimate.

\subsubsection{A common elementary moment bound}
For any set of primes $\mathcal A$, write
$\Omega_{\mathcal A}(n)=\sum_{p\in\mathcal A}v_p(n)$.
For each fixed $1<z<2$ and $v\ge2$,
\begin{equation}\label{eq:arith-prime-moment}
 \frac1v\sum_{n\le v}z^{\Omega_{\mathcal A}(n)}
 \ll_z
 \exp\left((z-1)\sum_{\substack{p\in\mathcal A\\p\le v}}\frac1p\right).
\end{equation}
Its divisor expansion has coefficients $(z-1)z^{a-1}\ge0$ at
$p^a$ for $p\in\mathcal A$, and zero otherwise. Counting multiples
bounds the mean by
\[
 \prod_{\substack{p\in\mathcal A\\p\le v}}
       \frac{1-1/p}{1-z/p}.
\]
The local logarithm is $(z-1)/p+O_z(p^{-2})$, with summable error
also at $p=2$ since $z<2$. This proves \eqref{eq:arith-prime-moment},
also for intervals of length comparable with $v$ in $[1,Cv]$,
with a constant depending on $C$.

\subsubsection{Parameters, the enlarged modulus, and the position law}
At output scale $Y$ set
\[
 \lambda=\log\log Y,\quad \nu=\log\lambda,\quad
 D=\lfloor e^{\sqrt\nu}\rfloor,\quad N=DY,\quad
 \ell=\lfloor\lambda^2\rfloor.
\]
Choose the fixed margin
\[
 K=\lceil8C/\mathsf r\rceil+8,\qquad
 x_0=\lceil K\lambda\rceil,\qquad L'=\ell+x_0.
\]
For unmarked maps use $\mathsf r=\mathsf t=1$, $A_0=0$ and
$f(p^v)\le Cv$. This subsection's symmetric margin leaves the
normality construction unchanged.
Put
\begin{equation}\label{eq:arith-parameters}
\begin{gathered}
 P=\lceil\lambda^{12}\rceil,\quad
 Q=\prod_{p\le P}p^{e_p^Q},\quad
 e_p^Q=\lceil30\nu/\log p\rceil,\\
 w=\lceil\nu^2\rceil,\quad
 m_1=\nu^{3/4},\quad B_1=(\log(2+\nu))^2.
\end{gathered}
\end{equation}
The superscript on $e_p^Q$ distinguishes a modulus valuation from
the exponent of a local coefficient.

For large $Y$ all primes of $S_0$ are at most $D$, every $d\le D$
divides $Q$, and $Q\le N^{1/8}$.  To check the last two claims,
use
\[
 v_p(d)\le\frac{\log D}{\log p}
       <\frac{30\nu}{\log p}\le e_p^Q,\qquad
 \log Q\le30\nu\pi(P)+\sum_{p\le P}\log p
       =O(\lambda^{12}\nu)=o(\log N).
\]
Moreover, for every fixed integer $q$, eventually
\begin{equation}\label{eq:arith-period-divisibility}
 q\mid Q/d\qquad\text{for every }d\le D.
\end{equation}
For each prime dividing $q$, the lower bound
$e_p^Q-v_p(d)\ge(30\nu-\log D)/\log p$ tends to infinity,
uniformly in $d$.  In particular this applies to
$q=\mathsf t$ and to every fixed local-data period.

Sample $s\bmod Q$ uniformly, and then sample $n$ uniformly in
$(N,2N]\cap(s+Q\mathbb Z)$; denote the resulting law by $\mu_N^Q$.
Each residue-class size is $N/Q+O(1)$, so
\begin{equation}\label{eq:arith-atom}
 \mu_N^Q(\{n\})=\frac{1+O(Q/N)}N,\qquad
 \Pr_{\mu_N^Q}(\lceil n/d\rceil=m)
       \le(1+O(Q/N))\frac dN .
\end{equation}
Counting the at most two incomplete endpoint fibres of
$n\mapsto\lceil n/d\rceil$ also gives
\begin{equation}\label{eq:arith-positions}
 d_{\rm TV}\left(\operatorname{law}_{\mu_N^Q}(\lceil n/d\rceil),
       {\rm Unif}(\mathbb Z\cap(N/d,2N/d])\right)
       \le\frac{4(Q+D)}N .
\end{equation}
This proves Lemma~\ref{lem:positions} with modulus $Q$.
Use \eqref{eq:arith-positions} for bounded tests and
\eqref{eq:arith-atom} for pair counts and moments.

Let $\mathcal D=(D/2,D]\cap\mathbb Z$, with $M=|\mathcal D|$.
For $d\in\mathcal D$ put
\[
 m_d=\lceil n/d\rceil,\qquad t_d=dm_d-n,\qquad
 t=t_d+dj\quad(1\le j\le L').
\]
The offset list and all its incidence pairs $(d,j)$ are fixed by
$s$, since $d\mid Q$.  There are $I=ML'$ incidences.  All possible
offsets lie in
$\mathcal T=[0,D(L'+1)]\cap\mathbb Z$, where
\begin{equation}\label{eq:arith-offsets}
 |\mathcal T|\le\lambda^3,\qquad
 \operatorname{diam}\mathcal T<\lambda^{12},\qquad
 |\mathcal T|/I=O(1).
\end{equation}
These follow from $D=\exp(\sqrt\nu+o(1))$ and
$L'=\lambda^2+O_g(\lambda)$.

\subsubsection{The globally defined clipped model}
For each candidate offset $t$ let
\[
 A_t=\prod_{p\le P}p^{\min(v_p(n+t),e_p^Q)} .
\]
It is a function of $s$ alone, including at saturated valuations,
and $d\mid A_t$ whenever $(d,j)$ has offset $t$.
Let $Z_t$ count the distinct active prime divisors of $n+t$ in
$(P,N^{1/\lambda^4}]$, and put
\[
 V_t=\min\left(w,\ \sum_{\substack{p>N^{1/\lambda^4}\\p\in\mathcal P_0}}\mathbf1_{p\mid n+t}\right).
\]
Primes in $(D,P]$ belong to $A_t$, not $V_t$; hence
Lemma~\ref{lem:rest} does not apply to this enlarged modulus.

Lemma~\ref{lem:model} applies on every $s\bmod Q$ with
$\xi=\lambda$: \eqref{eq:arith-offsets} verifies the offset conditions,
$Q\le N^{1/8}$, $\lambda\le2\log\log N$, and the window primes
are coprime to $Q$. Its prime-subset form omits a possible prime
at the rounded endpoint $P$. The whole field couples to independent
$Z_t^*\sim{\rm Pois}(\mu)$ with
\begin{equation}\label{eq:arith-coupling}
 \Pr((Z_t)_t\ne(Z_t^*)_t\mid s)\le4\lambda^{-4},\qquad
 \mu=\sum_{\substack{P<p\le N^{1/\lambda^4}\\p\in\mathcal P_0}}\frac1p
       =\kappa_0\lambda+O(\nu).
\end{equation}
This uses \eqref{class:active-mertens}; in the fully active case
$\mu=\lambda-4\nu-\log(12\nu)+o(1)$.
The variables $Z^*$ and $V$ need not be independent.

The comparison with the arithmetic data fails with probability
$o(\lambda^{-5})$, before adding the coupling error:
\begin{align}
 \Pr(\exists t\in\mathcal T,\ p>P:p^2\mid n+t)
       &\ll\lambda^3(P^{-1}+N^{-1/2})=O(\lambda^{-9})+o(\lambda^{-10}),
       \label{eq:arith-squares}\\
 \Pr_s(\exists t\in\mathcal T,\ p\le P:p^{e_p^Q}\mid s+t)
       &\le|\mathcal T|P\lambda^{-30}=O(\lambda^{-15}).
       \label{eq:arith-saturation}
\end{align}
For \eqref{eq:arith-squares}, use \eqref{eq:arith-atom} before
division by $d$, count multiples up to $3N$, and sum over
$p\le\sqrt{3N}$.  For \eqref{eq:arith-saturation}, uniformity of
$s\bmod Q$ gives probability exactly $p^{-e_p^Q}$ at fixed $t,p$.

For the two remaining comparisons fix $1<z<2$.
The reciprocal sum of primes above $N^{1/\lambda^4}$ up to $3N$
is $4\nu+O(1)$.  Equation~\eqref{eq:arith-prime-moment} and
Markov therefore bound the probability that the cap on $V_t$
changes any count by
$\lambda^3z^{-w}\exp(O_z(\nu))
=\exp(-c_z\nu^2+O_z(\nu))$.
For fixed $t$, the capped valuations of $A_t$ under uniform
$s\bmod Q$ are independent and dominated by geometric valuations.
Thus
\[
 \mathbb E_sz^{\Omega(A_t)}
 \le\prod_{p\le P}\frac{1-1/p}{1-z/p}
 \ll_z(\log P)^{z-1},
\]
and the classes with $\max_{t\in\mathcal T}\Omega(A_t)>w$ have
the same sufficient bound
$\exp(-c_z\nu^2+O_z(\nu))$.
Both estimates are $o(\lambda^{-A})$ for every fixed $A$.

On classes in \eqref{eq:arith-saturation} or with
$\max_t\Omega(A_t)>w$, assign empty lists, retaining their weights
and cell counts. Other exceptions pay for model comparison,
without conditioning.

For every outcome, define
\[
 Y_t=Z_t^*+V_t,\qquad
 \kappa_{dt}=\varkappa(A_t/d),\qquad u_{dt}=U(A_t/d).
\]
An incidence with $u_{dt}=0$ is inactive.  Otherwise define its
model height relative to $m_d$ and its subcell by
\begin{equation}\label{eq:arith-landing}
 x_{dj}=j-\left\lfloor
           \frac{\mathsf tY_t+\kappa_{dt}}{\mathsf r}\right\rfloor,
 \qquad
 \rho_{dj}=(\mathsf tY_t+\kappa_{dt})\bmod\mathsf r ,
 \qquad U_{dj}=u_{dt}.
\end{equation}
This is defined globally and equals the arithmetic height and mark
on the comparison event: primes above $P$ are simple, contribute
$\mathsf t$ or zero to $\varkappa$ according to activity, and one to $U$.
The constant $A_0$ occurs once, in $\kappa_{dt}$.
On the good initial classes,
\begin{equation}\label{eq:arith-small-data-bound}
 0\le\kappa_{dt}\le A_0+Cw,\qquad 0\le V_t\le w .
\end{equation}
For an unmarked map instead set
$x_{dj}=j+\sigma(Y_t+f(A_t/d))$ and use a single mark and
subcell.  Here $\kappa_{dt}=f(A_t/d)$ is at most $Cw$ on good classes;
additivity gives the same split at $D$ with small part at most $CB_1$.

There are at most $L'$ hits in each word.  A global comparison
failure changes the sum of ordered pair counts by at most
$ML'^2$.  Equations \eqref{eq:arith-coupling}--\eqref{eq:arith-saturation}
and the cap estimates therefore give a normalized pair error
\begin{equation}\label{eq:arith-pair-coupling-error}
 O\bigl(L'(\lambda^{-4}+o(\lambda^{-5}))\bigr)=O(\lambda^{-2})+o(1).
\end{equation}
Bounded window tests cost only the global error probability.

\subsubsection{Deletion costs and the entropy budget}
Let
$b(v)=\#\{d\in\mathcal D:d\mid v\}$
be the full periodic word multiplicity.  Delete an offset if
$b(s+t)>m_1$ or $\Omega_{\le D}(A_t)>B_1$.
These decisions depend only on $s$; any excess deletion improves
the retained multiplicity bound.

Because $\operatorname{lcm}(1,\ldots,D)\mid Q$, uniformity of
$s+t$ gives
\[
 \mathbb E b(s+t)^2
 =\sum_{d,d'\in\mathcal D}\frac{\gcd(d,d')}{dd'}
 =\sum_{h\le D}\frac{\varphi(h)}{h^2}
       \left(\sum_{D/(2h)<a\le D/h}\frac1a\right)^2
 \ll\log D .
\]
For fixed $1<z<2$, conditioning on $d\mid s+t$ and extending
the capped residual valuations to geometric valuations gives
\[
 \mathbb E\bigl[b(s+t)z^{\Omega_{\le D}(A_t)}\bigr]
 \le
 \prod_{p\le D}\frac{1-1/p}{1-z/p}
 \sum_{d\le D}\frac{z^{\Omega(d)}}d
 \ll_z(\log D)^{2z-1}.
\]
The actual incidence multiplicity is bounded by $b(s+t)$.
Using \eqref{eq:arith-offsets} and taking $z=3/2$, the mean
deleted fraction is consequently at most a constant times
\begin{equation}\label{eq:arith-deletion}
 \frac{\log D}{m_1}
 +(3/2)^{-B_1}(\log D)^2
 =O(\nu^{-1/4})+
   \exp\bigl(-\log(3/2)(\log\nu)^2+\log\nu+O(1)\bigr)
 =o(1).
\end{equation}

Order retained read offsets using $s$; represent all others by
deterministic dummy variables and empty lists. Charge only retained
read variables.
Let $r_{t,s}$ be the conditional marginal of $V_t$, and use the
convolution reference $q_{t,s}=p_\mu*r_{t,s}$ for $Y_t$.
Lemma~\ref{lem:inc-budget} gives
\[
 K_s\le2\sum_{t\ {\rm retained\ and\ read}}H_s(V_t).
\]
Each entropy is at most $\log(w+1)=O(\log(2+\nu))$ in nats.
The periodic divisor criterion and Lemma~\ref{lem:erdos} give
\[
 \mathbb E_s\#\{t\ {\rm read}\}
 \le|\mathcal T|\rho_{\rm div}(D),\qquad
 \rho_{\rm div}(D)\ll(\log D)^{-1/16}\ll\nu^{-1/32}.
\]
Thus
\begin{equation}\label{eq:arith-entropy}
 \overline K/I\ll
 \varepsilon:=\nu^{-1/32}\log(2+\nu).
\end{equation}
This budget charges only read offsets and requires no independence
of the remainder.

\subsubsection{Cells, co-degree, and the separate small-atom condition}
For fixed $R$ use all cells
\[
 a=(d,x,\rho,\gamma),\qquad
 d\in\mathcal D,\quad x_0<x\le\ell,\quad
 0\le\rho<\mathsf r,\quad
 \gamma\in(\mathbb Z/B^R\mathbb Z)^\times .
\]
Every initial class, including empty-list classes, has the same
$J\asymp_R I$ cells, a fixed multiple of $M(\ell-x_0)$.
Each landing value hits at most one cell per word; site multiplicities
sum to at most $I$ and are individually at most $m_1$.

Split
$\kappa_{dt}=\kappa_{>D,t}+\kappa_{\le D,dt}$.
The first term is independent of $d$.  All primes of $S_0$ are
at most $D$, so all zero-valuation constants occur in the second
term, which lies in $[0,A_0+CB_1]$.
For distinct offsets $t,t'$ and fixed landing values $y,y'$,
equality of height and subcell in a common word forces
\[
 \mathsf r\,\frac{t-t'}d
     =\mathsf t(y-y')+\kappa_{dt}-\kappa_{dt'} .
\]
The numbers $(t-t')/d$ are distinct integers as $d$ varies.
The allowed interval has length at most
$2(A_0+CB_1)/\mathsf r$.  A valid co-degree bound is therefore
\begin{equation}\label{eq:arith-codegree}
 c_0=2\lceil A_0+CB_1\rceil+1=O_g((\log(2+\nu))^2).
\end{equation}
For the unmarked plus sign the sign of the constant term changes;
the interval length and the bound are the same.
For the binary exponents $\omega$ and $v_2(\tau)$, one has
$A_0=0$ and $0\le\kappa_{\le D,dt}\le B_1$.
The binary bound remains $2B_1+1$: every interval of length
$2B_1$ contains at most $2B_1+1$ integers.
In particular, $c_0\overline K=o_R(J)$ by
\eqref{eq:arith-entropy}.

Project each countable $Y_t$ to its target list by
Lemma~\ref{lem:inc-finite-reduction}, preserving counts, geometry
and reference hit masses while decreasing relative entropy.
Compute conditional probabilities and stops in this finite filtration.

A fixed subcell in one word requires at most one value of $Y_t$,
and its reference mass is at most
$\eta_0=\max_k p_\mu(k)\ll\mu^{-1/2}$.
Lemma~\ref{lem:inc-antipin} gives
\begin{equation}\label{eq:arith-antipin}
 \frac{S_2}{I}
 \le\sqrt{\eta_0}
       +\frac{3m_1\overline K}{I\log(1/\eta_0)}
 \ll\lambda^{-1/4}+\nu^{-9/32}\log(2+\nu)=o(1).
\end{equation}
Here $\log(1/\eta_0)=\nu/2+O(1)$.
This separate small-atom bound uses no collision upper bound.

\subsubsection{The prescribed targets and their square sum}
For a cell $a=(d,x,\rho,\gamma)$ prescribe
\[
 \lambda_a(s)=\lambda_{\rho,\gamma}(m_d+x)
 =\frac{\mathsf t}{\mathsf r}
       \pi_{\gamma,\,(\rho-\mathsf r(m_d+x))\bmod\mathsf t}.
\]
This is determined by $s$ before the field is read:
\eqref{eq:arith-period-divisibility} gives
$\mathsf t'\mid Q/d$, hence $m_d\bmod\mathsf t'$ is fixed by $s$.
The targets lie in $[0,\mathsf t/\mathsf r]$.
They are prescribed intensities, not the sums of the one-site
reference probabilities.

For each $\phi\bmod\mathsf t$, the congruence
$\rho-\mathsf r h\equiv\phi\pmod{\mathsf t}$, with
$0\le\rho<\mathsf r$ and $h\bmod\mathsf t'$, has exactly
$\mathsf r'$ solutions.  Indeed it is soluble for a given $\rho$
exactly when $\rho\equiv\phi\pmod{g_0}$, and then has one solution
modulo $\mathsf t'$; there are $\mathsf r'$ such $\rho$.
Consequently, for every $s,d$,
\[
 \sum_{x_0<x\le\ell}\sum_{\rho=0}^{\mathsf r-1}
       \lambda_{\rho,\gamma}(m_d+x)^2
 =(\ell-x_0)\frac{\mathsf t}{\mathsf r}
                  \sum_{\phi\bmod\mathsf t}\pi_{\gamma,\phi}^2
       +O_R(1).
\]
Since $L'/(\ell-x_0)\to1$, this proves
\begin{equation}\label{eq:arith-target-squares}
 \frac1I\mathbb E_s
       \sum_{\substack{a\\\text{mark }\gamma}}\lambda_a(s)^2
       =\frac{\mathsf t}{\mathsf r}
                    \sum_{\phi}\pi_{\gamma,\phi}^2+o_R(1)
       =2\Gamma_\gamma+o_R(1).
\end{equation}
Summing over $\gamma$ gives the corresponding identity for all
cells.  In the unmarked cases all targets are one and the
normalized sum in \eqref{eq:arith-target-squares} is $1+o(1)$.

\subsubsection{The target-weighted actual first moment}
A non-exceptional simple prime contributes zero to $\varkappa\bmod\mathsf t$
and one to $U$, whether active or inactive. Thus the same periodic
source labels apply to every active set considered here.
At the incidence $(d,j)$ define its initial source label by
\[
 \gamma_{dj}=u_{dt}\bmod B^R,\qquad
 \psi_{dj}=(\kappa_{dt}-\mathsf r(m_d+j))\bmod\mathsf t
\]
when $u_{dt}\ne0$.  Both labels are fixed by $s$; here
$\mathsf t\mid Q/d$ suffices for the second assertion.
Whenever the model incidence lands in a cell $a$, the identity
\[
 \rho_{dj}-\mathsf r(m_d+x_{dj})
       =\mathsf tY_t+\kappa_{dt}-\mathsf r(m_d+j)
\]
shows that its target weight is precisely
\begin{equation}\label{eq:arith-source-weight}
 \lambda_a(s)=
     \frac{\mathsf t}{\mathsf r}\pi_{\gamma_{dj},\psi_{dj}}.
\end{equation}
This initial weight determines the weighted first moment.
We compute its uniform initial average.
Fix a prime cutoff $P_0$ containing $S_0$ and a valuation cutoff
$k$, and put
\[
 \Delta(P_0,k)=\sum_{p>P_0}p^{-2}
                       +\sum_{p\le P_0}p^{-k-1}.
\]
Lemma~\ref{lem:res-local-densities} supplies periodic support, mark
and phase approximants, with fixed period $q$ divisible by $\mathsf t$
and the required small prime powers. Under uniform $s\bmod Q$,
$m_d+j\bmod Q/d$ is uniform, with $d$ preimages per residue.
Eventually $q\mid Q/d$ for every $d$ by
\eqref{eq:arith-period-divisibility}, so each approximant has its
period mean uniformly in $d,j$.

For the clipped data, disagreement with that approximant requires
a square of a prime in $(P_0,P]$ or a valuation exceeding $k$
at a prime at most $P_0$.  Every $p^2$, $p\le P$, divides $Q/d$
for large scales: if $p>D$ this follows from $e_p^Q\ge3$, and
if $p\le D$ it follows from
$e_p^Q-v_p(d)\ge(30\nu-\log D)/\log p$.
Thus the same bound $\Delta(P_0,k)$ holds under the uniform
initial residue, uniformly in $d,j$.  It also bounds the
difference between the period mean and $\pi_{\gamma,\phi}$.
Taking the scale limit with $P_0,k$ fixed, and then making
$\Delta(P_0,k)$ arbitrarily small, proves
\begin{equation}\label{eq:arith-source-label-density}
 \mathbb E_s\mathbf1_{\{u_{dt}\ne0,\,
                    \gamma_{dj}=\gamma,\ \psi_{dj}=\phi\}}
       =\pi_{\gamma,\phi}+o_R(1)
\end{equation}
uniformly in $d$ and $1\le j\le L'$.

For $2x_0<j\le\ell-x_0$, a retained active incidence lands in
the target-height range whenever $Z_t^*\le2\lambda$.
Indeed \eqref{eq:arith-small-data-bound} bounds its displacement by
\[
 \frac{2\mathsf t\lambda+\mathsf t w+A_0+Cw}{\mathsf r}<x_0
\]
for large scales.  The same statement holds for the unmarked
plus sign.  The exceptional Poisson probability is
$\exp(-c\lambda)$, uniformly in $s,t$; the dependence between
$Z^*$ and $V$ does not affect this upper bound.  Only
$O_g(M\lambda)$ incidences lie outside this central source range.

Thus actual hits and initial source weights
\eqref{eq:arith-source-weight} differ in expected total by $o_R(I)$:
deletions cost $o_R(I)$ by \eqref{eq:arith-deletion}, as do
empty-list classes and the boundary and Poisson errors.
By \eqref{eq:arith-source-label-density}, for each mark class,
\[
 \frac1I\mathbb E_s
     \sum_{\substack{a\\\text{mark }\gamma}}
        \lambda_a(s)\mathbb E[N_a\mid s]
   =\frac{\mathsf t}{\mathsf r}
         \sum_\phi\pi_{\gamma,\phi}^2+o_R(1).
\]
Together with \eqref{eq:arith-target-squares} this is exactly
\begin{equation}\label{eq:arith-weighted-first}
 \mathbb E_s\sum_a\lambda_a(s)\mathbb E[N_a\mid s]
       =\mathbb E_s\sum_a\lambda_a(s)^2+o_R(I).
\end{equation}
It holds for the whole cell family and for the predetermined
subfamily of one mark class.  Each such subfamily has
$J_\gamma=\mathsf r M(\ell-x_0)\asymp_g I$ cells, so the
normalizations for that restriction are valid.
For an unmarked map the same central-source argument proves
\eqref{eq:arith-weighted-first} with all targets equal to one.

\subsubsection{Comparison with arithmetic source pairs}
Fix $d$ and put $u=N/d$.  In the arithmetic model every pair read
by a word has both sources in $(u,2u+L'+O(1)]$.
A fixed pair is read for at most $L'$ starting positions, each
of mass at most $(1+O(Q/N))/u$ by \eqref{eq:arith-atom}.
Extending the source interval $(u,2u]$ by $O(L')$ creates only
$O_g(L'\log u)$ possible collision pairs:
$\varkappa(n)\le A_0+C\log_2n$ gives at most $O_g(\log u)$ possible
partners for each source in these intervals.
For either unmarked sign, $f(n)\le C\Omega(n)\le C\log_2n$
gives the same partner bound.

It follows, for each mark class, that
\begin{equation}\label{eq:arith-pair-transfer}
 \frac1I\sum_{\substack{a\\\text{mark }\gamma}}
          \mathbb E N_a(N_a-1)
 \le\frac2M\sum_{D/2<d\le D}C_\gamma(DY/d)+o_R(1).
\end{equation}
The boundary error is $O_g(L'\log Y/Y)=o(1)$, and the coupled
pair error is \eqref{eq:arith-pair-coupling-error}.
The factor $1+O(Q/N)$ in the atom bound adds $o(1)$ here,
since the same partner bound gives $C_\gamma(u)=O_g(\log u)$.
Deleting incidences or initial classes only lowers the
nonnegative arithmetic pair count.  The targets in
\eqref{eq:arith-target-squares} are evaluated separately; a
signed excess on an excluded class is never assumed nonnegative.
For an unmarked map use $C^f_\sigma$, in particular
$C^\omega_\sigma$ when $f=\omega$.

With \eqref{eq:arith-weighted-first}, all hypotheses of
\eqref{eq:inc-variable-collision-lower} hold for a fixed mark
$\gamma$, with $J_\gamma\asymp_g I$. Hence
\[
 \frac1I\sum_{\substack{a\\\text{mark }\gamma}}
          \mathbb E N_a(N_a-1)
       \ge2\Gamma_\gamma-o_R(1).
\]
Combining this with \eqref{eq:arith-pair-transfer} proves the full-mean
bound in part~\textup{(i)}.

Fix $0<\eta<1/4$, put $T=((1-\eta)D,D]\cap\mathbb Z$ and
$I_T=|T|L'\ge\eta I$. Apply \eqref{eq:inc-variable-collision-finite}
to the cells of mark $\gamma$ with $d\in T$, using the subfamily
bound of Proposition~\ref{prop:inc-stopped}. Its three errors are
$o_R(I)$. The square sum preceding \eqref{eq:arith-target-squares}
holds word by word. By \eqref{eq:arith-source-weight} and the uniform
estimate \eqref{eq:arith-source-label-density}, the initial source
weights have the same sum in expectation, up to $o_R(I)$.
Deletions, empty-list classes, boundary positions and Poisson tails
cost at most their full-array $o_R(I)$. Thus both the square sum and
the weighted first moment are $2\Gamma_\gamma I_T+o_R(I)$.
The wordwise comparison proving \eqref{eq:arith-pair-transfer} gives
\[
 |T|^{-1}\sum_{d\in T}C_\gamma(DY/d)\ge\Gamma_\gamma-o_{R,\eta}(1).
\]
For the unmarked maps the same calculation has unit targets.

Put $q=(1-\eta)/2$. Every pair counted at $u=DY/d$, $d\in T$,
has both sources in $(Y,Y/q]$, and $u\ge Y$. Hence each summand is at most
$[N_{2,\gamma}(Y/q)-N_{2,\gamma}(Y)]/Y$.
Sum the resulting increment bounds at $Y=xq^j$, $1\le j\le J$.
Taking $x\to\infty$ and then $J\to\infty$ gives a lower limit
of at least $\Gamma_\gamma q/(1-q)$. Now let $\eta\downarrow0$.
The same summation applies to either unmarked sign.

Summing \eqref{eq:arith-pair-transfer} over the marks bounds
$I^{-1}\sum_a\mathbb E N_a(N_a-1)$ by
$2M^{-1}\sum_{d,\gamma}C_\gamma(DY/d)+o_R(1)$.
The signed hypothesis and \eqref{eq:arith-target-squares} give
\eqref{eq:inc-pair-upper}. All other hypotheses of
Theorem~\ref{thm:inc-array}(iii) were verified above, so its
absolute conditional characteristic-function conclusion applies.
The proof for either unmarked map uses the same signed estimate.

\subsubsection{Admissible windows and the starting phase}
Fix a starting phase $b\bmod\mathsf t'$.  On class $s$ use
\[
 (d,x),\qquad x_0<x\le\ell-R,\qquad
                  m_d+x\equiv b\pmod{\mathsf t'},
\]
with all their cells $(d,x+j,\rho,\gamma)$ for $1\le j\le R$.
The congruence is decided before the field is read.
Each word has $(\ell-R-x_0)/\mathsf t'+O(1)$ such windows,
uniformly in $s$.  Their number is at least a fixed positive
$R$-dependent fraction of $J$, every cell is in at most $R$
windows, and a site can hit at most one cell of a window.
This is an admissible scheme for \eqref{eq:inc-absolute-char}.
Normalizing separately within a word or uniformly over all
these windows changes bounded averages by $O_R(1/\ell)$.

The target vector on these windows is the fixed vector
$(\lambda_{\rho,\gamma}(b+j))_{j,\rho,\gamma}$.
For arbitrary fixed characteristic parameters its product
Poisson value is
\[
 \Phi_b=
 \exp\left(\sum_{j=1}^R\sum_{\rho,\gamma}
       \lambda_{\rho,\gamma}(b+j)
                         (e^{i\theta_{j,\rho,\gamma}}-1)\right).
\]
By \eqref{eq:inc-absolute-char}, the mean absolute conditional error
from $\Phi_b$ tends to zero, uniformly in the characteristic parameters
at fixed window size since $|e^{i\theta}-1|\le2$.

\subsubsection{Restoring all arithmetic sources}
A deleted source incidence can affect at most $R$ starting
windows, with change at most two in a bounded characteristic
test.  Restoring the deletions therefore costs $o_R(1)$.
Empty-list classes, cap exceptions, and the global coupling
failure also cost $o_R(1)$.

Consider now an exterior source $n'=m_d+j$ with target
$m_d+x'$, $x_0<x'\le\ell$.
For the resonant minus map, $j\le0$ is impossible since
$\mathsf h(n')\le n'$.
If $j>L'$, then
$\lfloor \varkappa(n')/\mathsf r\rfloor=j-x'\ge x_0$, so
\[
 \Omega(n')\ge(\mathsf r x_0-A_0)/C\ge8\lambda
\]
at sufficiently large scales.
For $n+f(n)$ the right exterior is impossible and a left exterior
requires $f(n')\ge x_0$, hence $\Omega(n')\ge x_0/C\ge8\lambda$.
For $n-f(n)$ the exterior is on the right with the same threshold.

Since $\varkappa(n')\le A_0+C\log_2n'$, every relevant exterior source
is $O_g(Y)$ and lies within $O_g(\log N)$ relative positions
of $m_d$; the extra interval length $\ell=O(\lambda^2)$ is
smaller than this order.
Use the unconditional atom bound \eqref{eq:arith-atom},
\eqref{eq:arith-prime-moment} with $z=3/2$, and a union bound
over these positions.  The probability of any exterior
preimage is at most
\[
 O_g((\log N)^{3/2}(3/2)^{-8\lambda})=o(1).
\]
This bounded-event comparison is independent of mark size;
rare initial classes are paid separately. All preimages are now
restored for both unmarked signs and the marked minus map.

\subsubsection{Removing the dilation average}
Let $A(m)$ be the joint characteristic test on the restored
arithmetic counts.  For a starting phase $b$ put
\[
 B_b(u)=\frac{\mathsf t'}u
    \sum_{\substack{u<m\le2u\\m\equiv b\;(\mathsf t')}}A(m).
\]
This differs from the correctly normalized conditional uniform
mean by $O_R(1/u)$.
Apply Jensen to the absolute conditional error before
averaging in $d$.
Phase-selected windows can be obtained from unrestricted
windows by inserting
$\mathbf1_{m_d+x\equiv b\;(\mathsf t')}$; their relative number
is $1/\mathsf t'+O_R(1/\ell)$, uniformly in $s,d$.
Using \eqref{eq:arith-positions} for the bounded test with this
indicator, and then translating back by $x\le\ell$, gives,
with $\mathcal X=\{x:x_0<x\le\ell-R\}$,
\[
 \frac1{|\mathcal X|}\sum_{x\in\mathcal X}
  \mathbb E_{\mu_N^Q}
   \left[\mathbf1_{m_d+x\equiv b\;(\mathsf t')}
                    (A(m_d+x)-\Phi_b)\right]
 =\frac{B_b(N/d)-\Phi_b}{\mathsf t'}
      +O_R((Q+D)/N+\ell/Y).
\]
Its absolute value averaged over $d$ tends to zero by the
conditional endpoint bound and Jensen.  Therefore
\begin{equation}\label{eq:arith-absolute-dilation}
 \frac1M\sum_{D/2<d\le D}|B_b(DY/d)-\Phi_b|\longrightarrow0.
\end{equation}
The translation of the dyadic interval costs $O_R(\ell/Y)$.

For fixed $0<\eta<1/4$, a proportion $\asymp\eta$ of the
dilations lie in $((1-\eta)D,D]$.
There $DY/d\in[Y,Y/(1-\eta)]$, and direct endpoint counting
gives $|B_b(DY/d)-B_b(Y)|=O_R(\eta+1/Y)$.
Use \eqref{eq:arith-absolute-dilation} on this subfamily,
first let $Y$ tend to infinity on the proposed scales, and
then let $\eta\downarrow0$.
It follows that $B_b(Y)\to\Phi_b$.
The characteristic-function continuity theorem proves
part~\textup{(ii)}.
The phase proportions are $1/\mathsf t'+O(1/Y)$, giving the
asserted unconditioned mixture.
For the unmarked maps $\mathsf t'=1$.

\subsubsection{Merged cells and the unconditional void bound}
Fix $0<\eta<1/4$ before this incidence construction, and retain
only $\mathcal D_\eta=((1-\eta)D,D]\cap\mathbb Z$.
Write $M_\eta=|\mathcal D_\eta|$.
Keep the same initial modulus, candidate offsets, deletion
decisions, and reading order; project to the variables actually
read by the retained words.
The full-word budget and deletion estimates, divided by the
new incidence count, increase by at most $O(1/\eta)$.
They still tend to zero for each fixed $\eta$.

Merge all residual subcells and marks at a height, leaving
one cell $(d,x)$ for $d\in\mathcal D_\eta$ and $x_0<x\le\ell$.
The exact normalizations are
\begin{equation}\label{eq:arith-merged-normalization}
 I_\eta=M_\eta L',\qquad
 J_\eta=M_\eta(\ell-x_0),\qquad I_\eta/J_\eta\longrightarrow1.
\end{equation}
One source still contributes at most one height per word,
and the maximum site multiplicity is unchanged.

For two fixed landing values at distinct offsets, equality
of merged heights permits the residual values modulo
$\mathsf r$ to differ.
The possible integers $(t-t')/d$ now lie in an interval
of length at most
$[2(A_0+CB_1)+2(\mathsf r-1)]/\mathsf r$.
Thus a valid merged co-degree is
\[
 c_{\rm mer}=2\lceil A_0+CB_1\rceil+3=O_g(B_1+1).
\]
For $\mathsf r=1$ no residual interval is added; the binary bound
$2B_1+1$ remains valid after merging marks.

Finite target-list projection preserves merged counts and decreases
entropy. Recheck the small conditional hit probabilities for the
merged events.

At a fixed merged height the condition on $Y_t$ is
$\lfloor(\mathsf tY_t+\kappa_{dt})/\mathsf r\rfloor=k$.
Its half-open interval contains at most
$h_*=\lceil\mathsf r/\mathsf t\rceil$ integers.
The reference probability of this whole event is at most
$h_*\eta_0$.
Applying Lemma~\ref{lem:inc-antipin} to this event gives
\begin{equation}\label{eq:arith-merged-antipin}
 \frac{S_{2,\rm mer}}{I_\eta}
 \le\sqrt{h_*\eta_0}
 +\frac{3m_1\overline K_\eta}
          {I_\eta\log(1/(h_*\eta_0))}
 =o_\eta(1).
\end{equation}
The denominator is $\nu/2+O_g(1)$.
The entropy and co-degree estimates also give
$c_{\rm mer}\overline K_\eta=o_\eta(J_\eta)$.
For an unmarked map a merged cell still requires one value.

Apply the uniform local-data average from
\eqref{eq:arith-source-label-density} just to the support
indicator.
Before deletion the mean number of active source incidences
is $\delta I_\eta+o(I_\eta)$.
The central-source argument loses only
$O_g(M_\eta\lambda)+I_\eta e^{-c\lambda}$ hits, and the
deletions and empty-list initial classes cost $o_\eta(I_\eta)$.
The actual mean intensity of the merged cells is therefore
\begin{equation}\label{eq:arith-merged-mean}
 \frac1{J_\eta}\sum_a\mathbb E N_a\longrightarrow\delta.
\end{equation}
For either unmarked map all sources are active and the limit
is one.

The geometry and \eqref{eq:arith-merged-normalization}--\eqref{eq:arith-merged-mean}
verify Theorem~\ref{thm:inc-array}(ii), giving mean void fraction
at least $e^{-\delta}-o_\eta(1)$, without a collision upper bound
or the Poisson conclusion.

Restore the true sample, the discarded incidences, and the
exterior sources as above.
Each restored incidence changes at most one merged void
indicator, with normalized cost
$o_\eta(I_\eta/J_\eta)=o_\eta(1)$.
The exterior-source estimate applies to the same margins
and costs $o(1)$.
For the true empty-height indicator $a(m)$ and
$F(u)=u^{-1}\sum_{u<m\le2u}a(m)$,
the atom and position estimates then give
\[
 \frac1{M_\eta}\sum_{d\in\mathcal D_\eta}F(DY/d)
       \ge e^{-\delta}-o_\eta(1).
\]
The construction holds through all real $Y\to\infty$.
On these already restricted words
$|F(DY/d)-F(Y)|=O(\eta+1/Y)$.
Take $Y\to\infty$ with $\eta$ fixed and then
$\eta\downarrow0$ to obtain \eqref{eq:arith-merged-void}.
The restriction could not be postponed until after an
unrestricted one-sided average.

If $V(x)$ counts empty heights up to $x$, then for every
fixed integer $k\ge1$,
\[
 \frac{V(x)}x\ge\sum_{j=1}^k2^{-j}F(x/2^j).
\]
First take the lower limit as $x\to\infty$ at fixed $k$,
and then let $k\to\infty$.
This proves the lower natural density assertion and
completes part~\textup{(iii)}.
\end{proof}

\subsection*{Proof of Theorem~\ref{thm:res-general}}
\phantomsection\label{app:proof-finite-marks}
\begin{proof}
Both truncation estimates are needed: the local growth assumption
allows $\mathbb E|W(T)|=\infty$.

\subsubsection{The uniform logarithmic moment}
Put
\[
 D_*(n)=1+\sum_{p\in S_0}v_p(n)
                  +\sum_{\substack{p\notin S_0\\v_p(n)\ge2}}v_p(n).
\]
There is a fixed constant $C_4$ such that
\begin{equation}\label{eq:res-type-square-moment}
 \sup_{x\ge1}\frac1x\sum_{n\le x}D_*(n)^2\le C_4.
\end{equation}
Indeed
\[
 \sum_{p:\,v_p(n)\ge2}v_p(n)
       \le2\sum_p\sum_{i\ge2}\ind_{\{p^i\mid n\}}.
\]
After squaring, count multiples using
$\lfloor x/[p^i,q^j]\rfloor\le x/[p^i,q^j]$.
For $p\ne q$ the resulting series factors into convergent
series $\sum_p\sum_{i\ge2}p^{-i}$.
For one prime,
\[
 \sum_{i,j\ge2}p^{-\max(i,j)}
      =\sum_{k\ge2}(2k-3)p^{-k}
      =\frac{p+1}{p(p-1)^2}=O(p^{-2}).
\]
The finitely many exceptional primes allow indices starting at
one and still have convergent geometric double sums.
This proves \eqref{eq:res-type-square-moment}.
It also implies
$\sum_T\pi_TD_*(T)^2\le C_4$, by taking density limits over
finite sets of types and then increasing those finite sets.

For every $n$, a denominator of $W_0(n)$ is a power of $a$
with exponent at most $D_*(n)$, and
\[
 \log^+|W_0(n)|\le C_5D_*(n).
\]
For a nonzero $w\in\mathbb Z[1/B]$ and a nonnegative integer $b$
such that $B^b w\in\mathbb Z$,
the elementary geometric estimate
\begin{equation}\label{eq:res-circle-orbit-sum}
 \sum_{j\in\mathbb Z}\|B^jw\|_{\mathbb R/\mathbb Z}
       \le C_B\bigl(1+b+\log^+|w|\bigr)
\end{equation}
holds because terms with $j\ge b$ vanish, those with
$B^j|w|\le1$ have bounded geometric sum, and the remaining
$O_B(1+b+\log^+|w|)$ terms are at most $1/2$.
The sum vanishes for $w=0$. For fixed integer $h$ the same bound
holds for $|e(hB^jw)-1|\le2\pi|h|\|B^jw\|$.

\subsubsection{Finite encoding and finite-height convergence}
Fix integers $P\ge2$ and $k\ge2$, with every prime of $S_0$
at most $P$.
At each prime $p\le P$ outside $S_0$ distinguish the categories
$v=0\text{ or }1$, $v=2,\ldots,k$, and $v>k$.
At each $p\in S_0$ distinguish $v=0,\ldots,k$ and $v>k$.
Give every nontrivial category its own distinct coding prime,
none dividing $c$; the category $v=0\text{ or }1$ outside
$S_0$ has tag one.  The product of the tags is a positive
unit mark $U^*_{P,k}(n)$ taking finitely many values.
The auxiliary coefficients
\[
 a^{\omega(n)}U^*_{P,k}(n)
\]
are pure.  Their exponent is exactly $\mathsf t\omega(n)$.
In particular the tags at exceptional valuation zero affect
the raw unit mark, not the proxy exponent.

Choose a fixed $R'$ with
$B^{R'}>\max_n U^*_{P,k}(n)$.
Unique factorization then recovers the entire finite dataset
from the mark modulo $B^{R'}$.
The pure hitting law therefore gives independent Poisson counts
for every such dataset in every fixed finite family of proxy
subcells, with the means obtained by aggregating
\eqref{eq:res-proxy-rates}.
No character of the original impure weight is used.

Define $W_{P,k}(n)$ by retaining the factors in
\eqref{eq:res-proxy-weight} at $p\le P$ with $v_p(n)\le k$,
and replacing the remaining factors by one.
At non-exceptional primes the factors at valuations zero or one are
already one.  Let
\[
 g_{P,k}(n)=a^{\omega(n)}W_{P,k}(n),\qquad
 \alpha_{P,k}=\sum_{n\ge1}g_{P,k}(n)B^{-n}.
\]
The integer $g_{P,k}(n)$ need not be pure; the auxiliary theorem
decodes its finite dataset. At fixed $P,k$, the weights are bounded
with common denominator $B^b$.
Thus columns $j\le-b$ give integer jumps. For a fixed right cutoff
$L$, put $m'=m-b$ and $j'=j+b$: the window $-b<j\le L$ becomes
$1\le j'\le L+b$, and the starting phase becomes $\psi-b$.
Choose $R'\ge L+b$ also large enough to distinguish all marks.
The identity $(\psi-b)+j'=\psi+j$ preserves the model rates;
translation of the dyadic interval costs $O_{b,\mathsf t'}(1/Y)$
for bounded tests. These cutoffs are fixed before $Y\to\infty$.  The right weighted tail is
$O_{P,k}(B^{-L}(1+(L+1)/Y))$, by the same prefix counting as in
\eqref{eq:res-weighted-tail}, now with bounded weights.
The finite-code circle law therefore follows from the pure
hitting law.  The relevant Poisson law is exactly the model
\eqref{eq:res-proxy-rates} with $W(T)$ replaced by $W_{P,k}(T)$.

\subsubsection{Uniform arithmetic truncation on the circle}
The two weights agree outside
\[
 \mathcal E_{P,k}
 =\{n:\exists p>P,\ p^2\mid n\}
       \ \cup\ \{n:\exists p\le P,\ p^{k+1}\mid n\}.
\]
Uniformly for every prefix length $x$,
\begin{equation}\label{eq:res-bad-type-density}
 \frac1x\#(\mathcal E_{P,k}\cap[1,x])
 \le\varepsilon_{P,k}:=
          \sum_{p>P}p^{-2}+\sum_{p\le P}p^{-k-1}.
\end{equation}
Let
$w(n)=c^{\rho_0(n)}(W_0(n)-W_{P,k}(n))$.
Both a common denominator exponent $b(n)$ for this difference
and $\log^+|w(n)|$ are at most $C_6D_*(n)$, uniformly in the
cutoffs.  All denominator factors are powers of the same $a$,
and every retained numerator has size at most a fixed constant
times $K^{D_*(n)}$.  Thus
\eqref{eq:res-circle-orbit-sum} and Cauchy--Schwarz give
\begin{equation}\label{eq:res-arithmetic-truncation}
 \limsup_{Y\to\infty}\frac1Y\sum_{Y<m\le2Y}
 \left|e(hB^m\alpha_B(g))-e(hB^m\alpha_{P,k})\right|
       \le C_h\sqrt{\varepsilon_{P,k}}
\end{equation}
for fixed $h\in\mathbb Z$. Telescoping bounds it by
$\sum_n|e(hB^{m-h_0(n)}w(n))-1|$.
For $n\le4Y$, first sum over all integers $m$; translation by
$h_0(n)$ disappears from \eqref{eq:res-circle-orbit-sum}, leaving
the normalized bound
\[
 \frac{C_h}{Y}\sum_{\substack{n\le4Y\\n\in\mathcal E_{P,k}}}D_*(n)
       \ll_h\sqrt{\varepsilon_{P,k}}
\]
by \eqref{eq:res-type-square-moment} and
\eqref{eq:res-bad-type-density}.
For $n>4Y$, both $g(n)$ and $g_{P,k}(n)$ are bounded by
$C_7 n^{C_7}$ with constants independent of $P,k$.
Their scaled tails
$\sum_{n>4Y}C_7n^{C_7}B^{2Y-n}$ tend to zero uniformly in
the cutoffs.  This proves \eqref{eq:res-arithmetic-truncation}.
Restricting $m$ to a fixed phase costs only the fixed factor
$\mathsf t'$.

\subsubsection{The full law and its limiting passage}
Use one independent Poisson family indexed by $(j,\rho,T)$
for all finite cutoffs.  For a type $T$, let $b(T)$ be a
nonnegative integer with $B^{b(T)}W(T)\in\mathbb Z$.
We may choose $b(T)\le C_8D_*(T)$.
Among the columns $j\le0$, only $-b(T)<j\le0$ can give
noninteger jumps.  Their total expected number is at most
\[
 \mathsf t\sum_T\pi_T b(T)<\infty.
\]
Thus only finitely many such left-hand jumps occur almost
surely.  On the right, the geometric estimate gives
\[
 \sum_{j\ge1}\sum_{\rho,T}\lambda_{j,\rho,T}^{(\psi)}
       \min\{1,|c^\rho W(T)|B^{-j}\}
 \ll\sum_T\pi_T(1+\log^+|W(T)|)<\infty.
\]
Almost surely only finitely many right-hand jumps exceed one in magnitude,
and the rest sum absolutely. This constructs the circle law
without $\mathbb E|W|<\infty$.

For every integer $h$ its Fourier transform is
\begin{equation}\label{eq:res-general-fourier}
 \widehat{\widetilde\mu}_\psi(h)=
 \exp\left(
   \sum_{j\in\mathbb Z}\sum_{\rho,T}
    \lambda_{j,\rho,T}^{(\psi)}
       \bigl(e(hc^\rho W(T)B^{-j})-1\bigr)\right).
\end{equation}
The exponent is absolutely convergent by
\eqref{eq:res-circle-orbit-sum} and
$\sum_T\pi_TD_*(T)<\infty$.
In particular its value at $h=1$ is nonzero.
The same bound gives
\[
 \sum_{j,\rho,T}\lambda_{j,\rho,T}^{(\psi)}
       \|c^\rho W(T)B^{-j}\|_{\mathbb R/\mathbb Z}<\infty.
\]
The realized circle distances therefore have finite sum almost surely,
justifying regrouping on the circle without summing integer jumps
in $\mathbb R$.

The same coupling constructs the model with $W_{P,k}$.
Its expected circle distance from the full model is at most
\[
 C_9\sum_{T\in\mathcal E_{P,k}}\pi_TD_*(T)
       \le C_{10}\sqrt{\varepsilon_{P,k}},
\]
by the type versions of \eqref{eq:res-bad-type-density} and
\eqref{eq:res-type-square-moment}. Thus the finite-code circle laws
converge weakly to $\widetilde\mu_\psi$.

Fix the finite cutoffs $P,k$ first. Their auxiliary coefficients
are pure with only finitely many exceptional primes, so
the pure hitting law applies through all real scales, either from
Proposition~\ref{prop:res-collision-upper} or directly from
\eqref{eq:res-general-all-scale-excess} in the conditional variant. Let $Y\to\infty$ with these
cutoffs fixed. Then use \eqref{eq:res-arithmetic-truncation} and
the model coupling above, and let the cutoffs increase so that
$\varepsilon_{P,k}\to0$. Every Fourier coefficient converges to
\eqref{eq:res-general-fourier}; trigonometric polynomial
approximation on the compact circle gives the asserted weak
convergence through all scales. The fixed auxiliary modulus may
be arbitrarily large, since it is held fixed before taking the
scale limit. Its character expansion requires the two-point
estimate only at progression modulus one.

\subsubsection{Atoms, words, and agreement with the pure law}
Consider the type $T_0$ with no prime square outside $S_0$,
all valuations at $S_0$ equal to zero, and
$\xi(T_0)=1\bmod\mathsf t'$.  This type has positive
density: the finitely many local restrictions are compatible
with the residue class, and the product excluding the
remaining prime squares is positive.
Its weight is the nonzero integer
$C_*:=\prod_{p\in S_0}H_p(0)$.
The subcell $\rho=0$ occurs for this type whenever
$j\equiv1-\psi\pmod{\mathsf t'}$.
Taking the positive columns of that progression, its
independent contribution is a nonzero real multiple of
\[
 \sum_{k\ge1}P_k(B^{\mathsf t'})^{-k},
 \qquad P_k\ \hbox{independent Poisson}
       \left(\frac{\mathsf t}{\mathsf r}\pi_{T_0}\right).
\]
The scaled-Poisson argument in the proof of
Theorem~\ref{thm:res-digits} makes this component atomless;
reduction modulo one and convolution with the remaining independent
contribution preserve atomlessness.
Thus $\widetilde\mu_\psi$ is atomless.
Word frequencies and nonnormality now follow exactly as in
Theorem~\ref{thm:res-digits}, using
Corollary~\ref{cor:inc-logfrequency}, the reflection in
Lemma~\ref{lem:res-digit-reflection}, and the nonzero Fourier
coefficient.

Every word has positive frequency. Indeed,
Lemma~\ref{lem:res-full-support} applies to the Poisson family
defining $\widetilde\mu_\psi$, by the summability displayed after
\eqref{eq:res-general-fourier}. The cells $(j,0,T_0)$ with
$j\equiv1-\psi\pmod{\mathsf t'}$ have the mean
$(\mathsf t/\mathsf r)\pi_{T_0}>0$, and for all sufficiently large
$j$ of this progression their jumps satisfy
$0<|C_*|B^{-j}<|I|$ for a given open arc $I$. Hence
$\widetilde\mu_\psi$ charges every open arc, and so does its
reflection.

Finally suppose that the original coefficients are pure.
On every type of nonzero weight, put
$\Delta(T)=\varkappa(n)-\mathsf t\omega(n)$.
This is determined by $T$, and $W(T)=c^{\Delta(T)}U(T)$.
For a proxy subcell define
\[
 q(T,\rho_0)=
       \left\lfloor\frac{\rho_0+\Delta(T)}{\mathsf r}\right\rfloor,
 \qquad
 \rho=\rho_0+\Delta(T)-\mathsf r q(T,\rho_0),
 \qquad j=j_0-q(T,\rho_0).
\]
This bijectively relabels the proxy subcells of the type and
preserves the jump:
\[
 c^{\rho_0}W(T)B^{-j_0}=U(T)c^\rho B^{-j}.
\]
It also changes the phase condition into
\[
 \rho-\mathsf r(\psi+j)
       \equiv\Delta(T)-\mathsf r\xi(T)\pmod{\mathsf t},
\]
which is precisely the pure source phase $\varkappa(n)-\mathsf rn$.
Superposing types with the same unit and source phase
therefore gives the means in \eqref{eq:res-circle-model}.
The relabelled columns $j\le0$ are integral and disappear
on the circle.  Zero types contribute nothing in either
description.  This proves equality of the two laws and
completes the proof.
\end{proof}
\subsubsection*{Details for the additive-shift extensions}
\phantomsection\label{app:additive-shift-extensions}
The following estimates complete the short proof of
Corollary~\ref{cor:additive-shift-extensions}.

We give the changes to the counting interface.
For \textup{(i)}, truncate higher prime powers as in
Lemma~\ref{lem:additive-shift-truncation}, retaining the original
prime values. The wild-source error is still $\Delta$ there.
The primes with $g\nmid w(p)$ have convergent reciprocal sum.
If $\delta(P_1)$ denotes its tail above $P_1$, then, outside a set
of upper density at most $\Delta+\delta(P_1)$, the residue
$n+w(n)\pmod g$ is determined by $n$ and the capped valuations
at $p\le P_1$. These are periodic; letting the cutoffs grow proves
the existence of $\pi_b$.

In the construction use $\xi=\psi(Y)$, $\nu=\log\xi$,
$D=\lfloor e^{\sqrt\nu}\rfloor$, $N=DY$,
$x_0=\lceil(8C'+8)\xi\rceil$ and
$\ell=x_0+g\lfloor\xi^2/g\rfloor$, where $C'$ bounds the
truncated prime-power values. Replace $\lambda$ by $\xi$ in
\eqref{eq:arith-parameters} and denote its cap by
$w_\nu=\lceil\nu^2\rceil$. The active window mean is
$\mu_{\rm act}=\xi+O(\log\xi)$: removing its upper and lower
ends costs at most $4\log\xi+O(\log\log\xi)$ by
\eqref{prime:mertens}. Apply the coloured form of
Lemma~\ref{lem:model} with colour $w(p)$ and set
$Z_t^*=\sum_{i=1}^C iZ_{t,i}^*$. Use
$V_t=\min(Cw_\nu,\sum_{p>N^{1/\xi^4}}w(p)\ind_{p\mid n+t})$
and land $(d,j)$ at $j+Z_t^*+V_t+w^\flat(A_t/d)$.
A colour of mean at least $\mu_{\rm act}/C$ gives
$\sup_k\Pr(Z_t^*=k)\ll_C\xi^{-1/2}$ by conditioning on the
other colours. Co-degree is at most $2\lceil C'B_1\rceil+1$;
the entropy and deletion bounds are unchanged.
Each phase has exactly $M_\eta(\ell-x_0)/g$ target cells and
mean intensity tending, as the fixed cutoffs grow, to $g\pi_b$.
The probability of a thin-prime phase error is at most
$\delta(P_1)+o(1)$ per incidence; no union bound over all offsets
is needed. The void and collision inequalities give the stated
phase bounds, discarding wild incidences for the latter.
Left exterior sources satisfy $w^\flat(m_d-r)>x_0+r$;
\eqref{eq:arith-prime-moment} bounds their total probability by
\[
 O_{P_1,C'}\left(e^{\xi/2}
       \sum_{r\ge0}(3/2)^{-(x_0+r)/C'}\right)=o(1).
\]
The position transfer, restricted-dilation block summation and
truncation then proceed as in
Corollary~\ref{cor:additive-shift-pairs}.
When $w(p)=c$, the high-frequency arcs are
$\theta=(j+v)/c$, and the low-frequency kernel is
$\ind_{c\mid v_*}K(v_*/c)$ for
$v_*=w^\flat(n+b)-w^\flat(n)+b$.
Periodic approximation modulo $c$ gives target rates $c\pi_b$;
Poisson summation gives ordered collision constant
$c\sum_b\pi_b^2$. The counting interface and then truncation
prove the phase-conditioned laws at every dyadic scale and
their natural prefix distributions.

For \textup{(ii)}, keep $\lambda=\log\log Y$ and use
$x_0=\lceil(12\lambda)^\alpha\rceil$ and
$\ell=\lfloor\lambda^{(3+\alpha)/2}\rfloor$.
Then $x_0=o(\ell)$, $|\mathcal T|\le\lambda^3$ and the pair
coupling error $O(\ell\lambda^{-4})$ is $o(1)$.
Land incidence $(d,j)$ at
$j+\lfloor(Y_t+\omega(A_t/d))^\alpha\rfloor$.
The $d$-dependent part of $\omega(A_t/d)$ takes at most
$\lfloor B_1\rfloor+1$ values; thus co-degree is at most
$(\lfloor B_1\rfloor+1)^2$, still compatible with
\eqref{eq:arith-entropy}. A landing cell has reference mass
\[
 O_\alpha\bigl(\lambda^{-\min(1/2,\alpha-1/2)}\bigr)=o(1):
\]
for $\alpha\ge1$ its inverse image contains at most one integer;
for $\alpha<1$ and exponents at most $4\lambda$ it contains
$O_\alpha(\lambda^{1-\alpha})$ integers, while larger exponents
have an exponentially small Poisson tail. Lemma~\ref{lem:inc-antipin}
applies. Exterior sources cost
$O_\alpha((\log N)^{\alpha+1/2}(3/2)^{-12\lambda})=o(1)$.
Central sources supply mean one. This proves all lower bounds.

For the upper collision bound put
$K_0=\lceil(3\alpha+4)\lambda\rceil$ at outer scale $X$.
Pairs with an exponent above $K_0$ cost $o(1)$ by the same moment
bound. For each $k,l\le K_0$ with
$b_{kl}=\lfloor k^\alpha\rfloor-\lfloor l^\alpha\rfloor\ne0$,
expand $\ind_{\omega(n)=k}\ind_{\omega(n+b_{kl})=l}$ by a
two-dimensional Fourier integral. Splitting each frequency with
$\eta(L_0\theta)$, $L_0=\lambda^{1/4}$, gives at every
$\sqrt X\le u\le X$ the high-frequency error
$O_\alpha(K_0^2e^{-a\sqrt\lambda})=o(1)$
by Theorem~\ref{thm:AS}, interchanging the two
functions when necessary. This step uses its arbitrary second
function, not only \eqref{hyp:log-correlation}.
Impose the cap event simultaneously on
$\{0\}\cup\{b_{kl}\}$; its failure probability is
$\beta_X=O_\alpha(\lambda^{-10})$.
The two-site coupling and the kernel bounds give total
low-frequency replacement error
\[
 O_\alpha\left(K_0^2L_0^{-2}\beta_X+w_\nu/L_0
 +K_0^2w_\nu L_0^{-3}\lambda^{-4}
 +K_0^2L_0^{-2}\lambda^{-4}\right)=o(1),
 \qquad w_\nu=\lceil(\log\lambda)^2\rceil.
\]
For each $(k,l)$ first use the unconditional two-site coupling
to replace the expected kernel and derivative envelopes by those
of an independent Poisson pair with the common window mean;
the displayed coupling errors are charged separately for each pair.
Only then sum these model expectations over $k,l$, using lattice
sums $O(1)$ and $O(L_0^{-1})$. This avoids a pointwise summation
of the different variables $Z_{b_{kl}}$.
For independent Poisson $Z_1,Z_2$ of the common window mean,
the remaining ordered sum is
\[
 \left(\sum_{k=0}^{K_0}\mathbb E K(Z_1-k)\right)^2
 -\sum_{\lfloor k^\alpha\rfloor=\lfloor l^\alpha\rfloor}
       \mathbb E K(Z_1-k)\mathbb E K(Z_2-l)=1+o(1).
\]
Poisson summation and the Poisson and kernel tails evaluate
the first term as $1+o(1)$. For clarity put
$p_k=\mathbb E K(Z_1-k)$. The lattice bound and the maximal
Poisson atom give
\[
 \sum_{k=0}^{K_0}|p_k|\ll1,\qquad
 \max_{0\le k\le K_0}|p_k|\ll\lambda^{-1/2}.
\]
Indeed the first inequality follows by taking expectation in
$\sum_k|K(Z_1-k)|\ll1$, and the second by convolving the
Poisson mass function with the same absolute kernel sum.
Each fiber of $k\mapsto\lfloor k^\alpha\rfloor$ up to $K_0$
has size $O_\alpha(1+\lambda^{1-\alpha})$, by the mean value
theorem. The absolute value of the omitted matching-fiber sum
is therefore
\[
 O_\alpha\bigl((1+\lambda^{1-\alpha})\lambda^{-1/2}\bigr)
       =o(1)\qquad(\alpha>1/2).
\]
The Fourier endpoint corrections cost
$O_\alpha(K_0^2\lambda^\alpha/u)=o(1)$, since
$|b_{kl}|=O_\alpha(\lambda^\alpha)$. Thus the ordered collision
limit is one at every source scale. The full dilation mean,
finite-window interface and Corollary~\ref{cor:inc-logfrequency}
give the asserted dyadic and natural prefix Poisson laws.

For \textup{(iii)}, translate $F$ so that $\min F=0$, put
$M_F=1+\max F$, and truncate $w$ as above. Independently choose
$r$ uniformly in $\{0,\ldots,M_F-1\}$ and group the cells in each
restricted word into disjoint sets
\[
 \{(d,x_0+1+r+M_Fu+f):f\in F\},\qquad
 0\le u<\left\lfloor\frac{\ell-x_0-\max F}{M_F}\right\rfloor.
\]
For fixed $r$ the sets are disjoint. Their co-degree is at most
$2\lceil C'B_1\rceil+2\max F+1$, and a hit has at most $|F|$
possible inverse images. Averaging over $r$ gives mean intensity
at most $|F|+o(1)$, since each original cell is used at most
$|F|$ times. Theorem~\ref{thm:inc-array}(ii) gives $e^{-|F|}-o(1)$.
The pairs $(r,u)$ enumerate consecutive starting positions;
\eqref{eq:arith-positions} therefore transfers this bound to
$m+F$. Each wild source changes at most $|F|$ such patterns.
Let the cutoffs grow, and sum dyadic intervals for the lower
natural density.

%% file: sections/counting_core.tex
\subsection{One finite counting theorem}\label{sec:inc-array}

Entropy on the read sites and small co-degree give collision and void
lower bounds. A matching upper pair bound forces the predictable
intensities to their targets and gives Poisson windows. Entropies are
in nats; multiply entropies in bits by $\log2$.

An initial parameter $s$ fixes an ordered finite set of sites, finite
alphabets $E_i$, reference laws $q_i$, and maps
$A_i:E_i\to\mathcal P(\mathcal C)$ to a cell set of cardinality $J$.
The cardinality $J$ and the deterministic bounds $I,c$ are common to
all $s$. A common finite number of sites is used at each array
index; empty lists pad absent sites or cells. The geometry is
\begin{equation}\label{eq:inc-geometry}
 |A_i(z)|\le m_i,\qquad \sum_i m_i\le I,\qquad
 |A_i(z)\cap A_j(z')|\le c\quad(i\ne j),\qquad c\ge1.
\end{equation}
Let $P_s$ be the actual joint law, with
$K_s=\operatorname{KL}(P_s\|\bigotimes_iq_i)<\infty$.
In its natural filtration put
\[
 w_i=\mathcal L(X_i\mid\mathcal F_{i-1}),\quad
 k_i=\operatorname{KL}(w_i\|q_i),\quad
 \eta_i(a)=\ind_{a\in A_i(X_i)},\quad
 p_i(a)=\E(\eta_i(a)\mid\mathcal F_{i-1}),
\]
and
\[
 q_i(a)=q_i\{z:a\in A_i(z)\},\quad l_a=\sum_iq_i(a),\quad
 N_a=\sum_i\eta_i(a),\quad \Lambda_a=\sum_ip_i(a),\quad
 M_a=N_a-\Lambda_a.
\]
The same notation $q_i$ thus denotes a site law and its hit-event
probabilities. The chain rule gives $\sum_i\E k_i=K_s$.
Write $\overline K=\E_sK_s$ and
$S_2=\E_sS_{2,s}$, where $S_{2,s}=\sum_{a,i}\E p_i(a)^2$.
Unsubscripted expectations include $s$ when it varies. All maps and
conditional laws are measurable in $s$; conditional on $s$ the model
is a finite probability tree. Sites are chosen before their values
are revealed, and a later stopping rule does not remove their entropy
cost.

\begin{lemma}[Transport to a finite read field]
\label{counting:cell-transport}\label{lem:inc-budget}
\label{lem:inc-finite-reduction}\label{lem:inc-antipin}
The following three estimates have separate hypotheses.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item Conditional on $s$, let the $Z_i$ be independent with laws
$p_i^0$, let $W$ be arbitrarily coupled with $Z$, and suppose
$X_i=f_i(Z_i,W_i)$, with $f_i(\cdot,w)$ injective.
For $r_i=\mathcal L(W_i)$ and $q_i=(f_i)_*(p_i^0\otimes r_i)$,
provided the entropies are finite,
\begin{equation}\label{eq:inc-budget}
 \operatorname{KL}(\mathcal L(X)\|\textstyle\bigotimes_iq_i)
 \le2\sum_iH(W_i).
\end{equation}
Countable alphabets are allowed in this part.
\item For countable site alphabets, projection to
$Y_i=A_i(X_i)$ on the finite image $A_i(E_i)$ preserves the
counts, geometry and reference hit probabilities. With the projected
reference laws and their coarser filtration,
$K_s'\le K_s$ and $S_{2,s}'\le S_{2,s}$, also after averaging in $s$.
\item If $0<\eta\le e^{-6}$, $q_i(a)\le\eta$ and $m_i\le m_*$, then
\begin{equation}\label{eq:inc-antipin}
 S_{2,s}\le I\sqrt\eta+\frac{3m_*K_s}{\log(1/\eta)}.
\end{equation}
\end{enumerate}
The last condition concerns hit events, not individual site atoms;
the empty target list may have large probability.
\end{lemma}
\begin{proof}
For (i), injectivity gives
$H(X)\ge H(Z\mid W)\ge\sum_iH(p_i^0)-\sum_iH(W_i)$.
At the actual values, $q_i(X_i)\ge p_i^0(Z_i)r_i(W_i)$, so the
cross-entropy is at most $\sum_iH(p_i^0)+\sum_iH(W_i)$; subtraction
proves the bound and absolute continuity in the stated direction.
For $X_i=Z_i+V_i$ the reference is the convolution $p_i^0*r_i$;
for $X_i=(Z_i+V_i,R_i)$ use $W_i=(V_i,R_i)$.

In (ii), projection preserves the product form of the reference and incidences;
data processing decreases relative entropy. In the projected
filtration $\mathcal G_{i-1}$,
$p_i'(a)=\E(p_i(a)\mid\mathcal G_{i-1})$, so conditional Jensen
bounds $S_2$. Recompute the compensators and stops in this filtration.

For (iii), binary data processing for an event of reference mass
$v\le\eta$ and actual mass $u\ge\sqrt\eta$ gives
\[
 k_i\ge u\log(u/v)+v-u
 \ge u(\log(u/\eta)-1)\ge\tfrac13u\log(1/\eta).
\]
Thus $\max_ap_i(a)\le\sqrt\eta+3k_i/\log(1/\eta)$.
Since $\sum_ap_i(a)\le m_i$ pathwise, summing
$\sum_ap_i(a)^2\le m_i\max_ap_i(a)$ proves the claim.
\end{proof}

\paragraph{The common entropy step.}
For $\theta>0$, suppose a past-measurable $T_i(z)$ has mean zero and
$\E e^{\pm\theta T_i(z)}\le e^{\theta^2v_i}$ for fixed $s,i,z$
and deterministic $v_i$. The entropy variational inequality gives
\begin{equation}\label{counting:entropy-response}
 \left|\sum_i\E\langle w_i-q_i,T_i\rangle\right|
 \le K_s/\theta+\theta\sum_iv_i.
\end{equation}
Indeed, conditionally on the past,
$\pm\langle w_i,T_i\rangle\le
\theta^{-1}(k_i+\log\langle q_i,e^{\pm\theta T_i}\rangle)$.
Jensen and Fubini bound the expectation of the logarithm by
$\theta^2v_i$, while $\E\langle q_i,T_i\rangle=0$.
This uses the actual past under $P_s$; no independent past is assumed.

For $A>0$ stop a cell strictly before
$\sigma_a=\min\{i:\sum_{j\le i}p_j(a)>A\}$, with empty minimum
$\infty$. Put $\mathcal S=\{a:\sigma_a<\infty\}$ and
$M_a^A=\sum_{i<\sigma_a}(\eta_i(a)-p_i(a))$.

\begin{proposition}[Stopped cells]
\label{counting:stopped-poisson}\label{prop:inc-dilution}
\label{prop:inc-stopped}
For deterministic real targets $\lambda_a$ and $0<\theta\le1/c$,
\begin{equation}\label{eq:inc-dv-theta}
 \left|\sum_a\E[(\Lambda_a-\lambda_a)M_a^A]\right|
 \le K_s/\theta+\theta cAI.
\end{equation}
In particular this is at most
\begin{equation}\label{eq:inc-dv}
 D_A(K_s):=cK_s+2\sqrt{cAIK_s}.
\end{equation}
If $0\le\lambda_a\le L$ and $A>L+1$, then
\begin{align}
 &\E\sum_{a\notin\mathcal S}(\Lambda_a-\lambda_a)^2
 +(A-1-L)^2\E|\mathcal S|\notag\\
 &\quad\le\sum_a\{\E N_a(N_a-1)-2\lambda_a\E N_a+\lambda_a^2\}
       +S_{2,s}+2D_A(K_s).\label{eq:inc-master}
\end{align}
These bounds hold for every predetermined cell subfamily with the
same $I$, and average over $s$ with $D_A(\overline K)$.
\end{proposition}
\begin{proof}
Since each stopped martingale has mean zero, replace $\lambda_a$
by $l_a$. Expanding and cancelling later innovations gives
\[
 \sum_a\E[(\Lambda_a-l_a)M_a^A]
 =\sum_i\E\langle w_i-q_i,T_i\rangle,
 \quad T_i(z)=\sum_{a\in A_i(z)}\sum_{j<i,\ j<\sigma_a}
                         (\eta_j(a)-p_j(a)).
\]
For fixed $i,z$, its increment at $j$ is $X_j-\mu_j$, where
$X_j=\sum_{a\in A_i(z)}\ind_{j<\sigma_a}\eta_j(a)$ and
$\mu_j=\E(X_j\mid\mathcal F_{j-1})$.
The co-degree gives $0\le X_j\le c$, and the predictable stop gives
$\sum_{j<i}\mu_j\le A|A_i(z)|\le Am_i$ pathwise.
For $\theta c\le1$, $e^u-1-u\le u^2$ on $|u|\le1$ and
$X_j^2\le cX_j$ imply
$\E(e^{\pm\theta(X_j-\mu_j)}\mid\mathcal F_{j-1})
\le e^{\theta^2c\mu_j}$.
Iterating before using the pathwise bound gives
$\E e^{\pm\theta T_i(z)}\le e^{\theta^2cAm_i}$.
Equation~\eqref{counting:entropy-response} proves
\eqref{eq:inc-dv-theta}. Choose
$\theta=(c+\sqrt{cAI/K_s})^{-1}$ for $K_s>0$, and let
$\theta\downarrow0$ if $K_s=0$.

For the second assertion put $H_a=\Lambda_a-\lambda_a$.
Replacing the later indicator in each pair by its conditional mean
gives the exact factorial identity
\begin{equation}\label{eq:inc-factorial}
 \E N_a(N_a-1)-2\lambda_a\E N_a+\lambda_a^2
 +\E\sum_ip_i(a)^2=\E H_a^2+2\E(H_aM_a).
\end{equation}
Split at the predictable stop into $\Lambda',\Lambda''$,
$N''$ and $M''=N''-\Lambda''$; the suffix vanishes if there is no
stop. On a stopped cell $A-1<\Lambda'\le A$.
Predictability gives $\E[(\Lambda'-\lambda_a)M'']=0$, since
the coefficient at each suffix step is already measurable.
The suffix factorial identity gives
\[
 0\le\E N''(N''-1)
 =\E(\Lambda'')^2-\E\sum_{j\ge\sigma_a}p_j(a)^2
      +2\E(H_aM'')\le\E(\Lambda'')^2+2\E(H_aM'').
\]
Since $M_a=M_a^A+M''$, the right side of
\eqref{eq:inc-factorial} is at least
$\E(H_a^2-(\Lambda'')^2)+2\E(H_aM_a^A)$.
The first integrand equals $H_a^2$ off $\mathcal S$ and is at least
$(A-1-L)^2$ on $\mathcal S$, because there it equals
$(\Lambda'-\lambda_a)(\Lambda'-\lambda_a+2\Lambda'')$.
Summing and applying \eqref{eq:inc-dv} proves
\eqref{eq:inc-master}. Intersect lists with a subfamily to obtain
its version; concavity of the square root gives the averaged bound.
\end{proof}

\begin{theorem}[The three counting conclusions]
\label{counting:cell-theorem}\label{thm:inc-array}\label{prop:inc-void}
Consider arrays with geometry \eqref{eq:inc-geometry} and
\begin{equation}\label{eq:inc-small}
 I=O(J),\qquad c\overline K=o(J),\qquad S_2=o(J).
\end{equation}
The last two conditions are separate.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item With $\lambda_J=J^{-1}\sum_a\E N_a$,
\begin{equation}\label{eq:inc-collision-lower}
 J^{-1}\sum_a\E N_a(N_a-1)\ge\lambda_J^2-o(1).
\end{equation}
More generally, targets $0\le\lambda_a(s)\le L$ for one fixed $L$ satisfying
\eqref{eq:inc-first} below give
\begin{equation}\label{eq:inc-variable-collision-lower}
 \sum_a\E N_a(N_a-1)\ge\E_s\sum_a\lambda_a(s)^2-o(J).
\end{equation}
Neither conclusion needs an upper pair bound.
\item If
\begin{equation}\label{eq:void-hypotheses}
 \limsup\lambda_J\le\lambda<\infty,
\end{equation}
then
\begin{equation}\label{eq:inc-void-lower}
 \liminf J^{-1}\sum_a\P(N_a=0)\ge e^{-\lambda}.
\end{equation}
This also needs no upper pair bound.
\item Suppose $0\le\lambda_a(s)\le L$ for a fixed $L$ and
\begin{align}
 \E_s\sum_a\lambda_a\E(N_a\mid s)
 &=\E_s\sum_a\lambda_a^2+o(J),\label{eq:inc-first}\\
 \sum_a\E N_a(N_a-1)&\le\E_s\sum_a\lambda_a^2+o(J).
 \label{eq:inc-pair-upper}
\end{align}
Then
\begin{equation}\label{eq:inc-comp-limit}
 J^{-1}\sum_a\E\min(1,|\Lambda_a-\lambda_a|)\longrightarrow0.
\end{equation}
For every admissible window scheme, its conditional count laws
approach the product Poisson kernels in the absolute-error sense
\eqref{eq:inc-absolute-char} below.
\end{enumerate}
A predetermined cell subfamily is allowed if these hypotheses are
checked with its own exact $s$-independent cardinality as normalization.
\end{theorem}

Here an admissible scheme, conditional on $s$, is a family
$\mathcal W_s$ of ordered $r$-tuples of distinct cells, with fixed
$r$, $|\mathcal W_s|\ge\kappa J$, each cell in at most $b$ windows,
and $|A_i(z)\cap W|\le1$ for every $i,z,W$.
The constants $\kappa>0,b$ are independent of $s$ and the array.
Choose $W$ uniformly, independently of the field given $s$.
For fixed $\theta_1,\ldots,\theta_r$, the conclusion is
\begin{equation}\label{eq:inc-absolute-char}
 \E_{s,W}\left|\E\left(e^{i\sum_j\theta_jN_{a_j}}\mid s,W\right)
 -\exp\left(\sum_j\lambda_{a_j}(s)(e^{i\theta_j}-1)\right)\right|
 \longrightarrow0.
\end{equation}
Fixed targets give independent Poisson limits. Varying targets give
conditional-kernel comparison, without a limiting mixing distribution
or control of individual cells.

\begin{lemma}[Endpoint product]\label{lem:inc-endpoint}
Let $\gamma_i$ be adapted, $|1+\gamma_i|=1$, and
$\alpha_i=\E(\gamma_i\mid\mathcal F_{i-1})$.
For $K_0\ge1$, $b\in\mathbb C$, put
\[
 \varepsilon=|\sum_i\alpha_i-b|+\sum_i|\alpha_i|^2,
 \quad\mathcal G=\{\max_i|\alpha_i|\le1/2,\ \sum_i|\alpha_i|\le K_0\}.
\]
Then, also conditionally on initial data,
\begin{equation}\label{eq:inc-endpoint}
 \left|\E\prod_i(1+\gamma_i)-e^b\right|
 \le2e^{3K_0+|b|}\E\min(1,\varepsilon)
 +(1+e^{2K_0+|b|})\P(\mathcal G^c).
\end{equation}
\end{lemma}
\begin{proof}
Stop before either restriction defining $\mathcal G$ first fails.
The stopped product $T_* =\prod(1+\gamma_i)/(1+\alpha_i)$ has
mean one and modulus at most $e^{2K_0}$.
On $\mathcal G$, principal logarithms give
$\prod_i(1+\alpha_i)=e^{b+\varepsilon_*}$ with
$|\varepsilon_*|\le\varepsilon$.
Use $|e^v-1|\le2|v|$ for $|v|\le1$; if $\varepsilon>1$ use
$|1+\alpha_i|\le1$. Off $\mathcal G$, bound the difference of the
full unit-modulus product and $T_*e^b$ by $1+e^{2K_0+|b|}$.
Taking expectations gives the inequality.
\end{proof}

\subsubsection*{Collision and Poisson conclusions}
\phantomsection\label{app:proof-abstract-counting}
\begin{proof}[Proof of Theorem~\ref{thm:inc-array}(i),(iii)]
Dropping the nonnegative left side of \eqref{eq:inc-master} gives
\begin{align}
 \sum_a\E N_a(N_a-1)&\ge
 2\E_s\sum_a\lambda_a\E(N_a\mid s)-\E_s\sum_a\lambda_a^2\notag\\
 &\quad-S_2-2c\overline K-4\sqrt{cAI\overline K}.
 \label{eq:inc-variable-collision-finite}
\end{align}
Its last three terms are $o(J)$ for fixed $A$. With
\eqref{eq:inc-first} this proves the variable-target bound.
Since $\lambda_J\le I/J=O(1)$, constant target $\lambda_J$ gives
the first bound.

For (iii) choose $A=L+2$. The two moment assumptions in
\eqref{eq:inc-master} give
$\E\sum_{a\notin\mathcal S}(\Lambda_a-\lambda_a)^2=o(J)$ and
$\E|\mathcal S|=o(J)$. Cauchy--Schwarz proves
\eqref{eq:inc-comp-limit}.
Adjoin the independent window choice to the initial data and set
\[
 \gamma_i=\sum_j(e^{i\theta_j}-1)\eta_i(a_j),\quad
 \alpha_i=\sum_j(e^{i\theta_j}-1)p_i(a_j),\quad
 b_W=\sum_j(e^{i\theta_j}-1)\lambda_{a_j}.
\]
The at-most-one-hit condition gives $|1+\gamma_i|=1$.
Positive window density and bounded overlap transfer
\eqref{eq:inc-comp-limit} to
$\sum_i\alpha_i-b_W\to0$ in probability and
$\sum_i|\alpha_i|\le2rL+o_{\P}(1)$.
Moreover $|\alpha_i|^2\le4r\sum_jp_i(a_j)^2$, so
$\sum_i|\alpha_i|^2=o_{\P}(1)$.
Apply Lemma~\ref{lem:inc-endpoint} with $K_0=2rL+2$;
$|b_W|\le2rL$ makes its constants uniform.
It gives \eqref{eq:inc-absolute-char}, and the characteristic-function
continuity theorem gives the joint laws.
\end{proof}

\subsubsection*{The void conclusion}\label{subsec:inc-void}
\phantomsection\label{app:proof-void-probability}
\begin{proof}[Proof of Theorem~\ref{thm:inc-array}(ii)]
Put $b=\lambda_J$. Fix $B_{\mathrm v}>4$. For each cell $a$, start $L^a_0=1$.
Before step $i$, freeze the process permanently if it has already been
frozen, or if $L^a_{i-1}\ge B_{\mathrm v}$, or if $p_i(a)>1/2$.
On an active step set
\[
 L^a_i=L^a_{i-1}\frac{1-\eta_i(a)}{1-p_i(a)}.
\]
After an active hit it remains zero. This defines a nonnegative
martingale with $0\le L_i^a\le2B_{\mathrm v}$ and conditional mean one given $s$.
Let $Q_a$ be the probability measure whose density relative to the
conditional original measure is $L^a_k$.
Thus $Q_a\ll P_s$, without assuming reverse absolute continuity. The entropy
budget remains under $P_s$ on its fixed read field.

For the averaged rate response, fix $i,z$ and set
\[
 T_i(z)=\sum_{a\in A_i(z)}(L^a_{i-1}-1).
\]
For $j<i$, its increment is $\mu_j-X_j$, where
\[
 b_{ja}=\mathbf1_{\{j\text{ active for }a\}}
          \frac{L^a_{j-1}}{1-p_j(a)},\quad
 X_j=\sum_{a\in A_i(z)}b_{ja}\eta_j(a),\quad
 \mu_j=\mathbb E(X_j\mid\mathcal F_{j-1}).
\]
The weight $b_{ja}$ is defined to be zero on every inactive step,
including steps with $p_j(a)=1$. It is predictable and at most $2B_{\mathrm v}$.
The last condition in \eqref{eq:inc-geometry} gives
$0\le X_j\le2B_{\mathrm v}c$.

For each cell and on every path,
\begin{equation}\label{eq:void-path-budget}
 \sum_{j<i}b_{ja}p_j(a)\le2B_{\mathrm v}.
\end{equation}
Before the first hit the summands telescope the increases of $L^a$.
At a killing step, adding the hypothetical increase gives endpoint
$L^a_{j-1}/(1-p_j(a))\le2B_{\mathrm v}$. All later summands vanish;
freezing adds none. Thus $\sum_{j<i}\mu_j\le2B_{\mathrm v}m_i$ pathwise.

For $0<\theta\le(2B_{\mathrm v}c)^{-1}$, the centered-increment bound
$e^u\le1+u+u^2$ for $|u|\le1$ implies
\[
 \mathbb E(e^{\pm\theta(\mu_j-X_j)}\mid\mathcal F_{j-1})
 \le \exp(2B_{\mathrm v}c\theta^2\mu_j).
\]
Iterate the exponential supermartingale with this predictable
compensator, and only then use \eqref{eq:void-path-budget}. It follows
that, conditional on $s$,
\[
 \mathbb E e^{\pm\theta T_i(z)}
 \le e^{4B_{\mathrm v}^2\theta^2cm_i},\qquad \mathbb E T_i(z)=0.
\]
Equation~\eqref{counting:entropy-response}, averaged over $s$, gives
\begin{equation}\label{eq:void-rate-response}
 \left|\sum_{a,i}\E[(L^a_{i-1}-1)p_i(a)]\right|
 \le\frac{\overline K}{\theta}+4B_{\mathrm v}^2\theta cI.
\end{equation}
Here expanding the actual list gives the rate response on the left;
the reference term has mean zero.
For $\overline K>0$ choose
\[
 \theta=\frac1{2B_{\mathrm v}(c+\sqrt{cI/\overline K})}.
\]
This is admissible on all initial classes and bounds
\eqref{eq:void-rate-response}, divided by $J$, by
\begin{equation}\label{eq:void-defect}
 \Delta_{\mathrm v}:=\frac{2B_{\mathrm v}c\overline K+4B_{\mathrm v}\sqrt{cI\overline K}}J.
\end{equation}
If $\overline K=0$, let $\theta\downarrow0$, giving $\Delta_{\mathrm v}=0$.
Under \eqref{eq:inc-small}, $\Delta_{\mathrm v}=o_{B_{\mathrm v}}(1)$.

Choose the initial class and a uniform cell with their original
probabilities, then use $Q_a$ conditionally. Call this joint law $Q$
and the unmodified law $P$. Initial probabilities are preserved by
$\mathbb E(L_k^a\mid s)=1$. On positive $Q$-mass paths no active
step hits. Set $\zeta_i^a=-\log(1-p_i(a))$ on active steps and zero
otherwise, avoiding the logarithm at $p_i(a)=1$. Then
$\log L_k^a=\sum_i\zeta_i^a$ on these paths, and
\[
 D_{\rm KL}(Q\Vert P)
 =\frac1J\sum_{a,i}\mathbb E[L^a_{i-1}\zeta_i^a].
\]
The martingale property makes $L^a_{i-1}$ the density for predictable
tests before site $i$. On active steps,
$-\log(1-p_i(a))\le p_i(a)+2p_i(a)^2$; on inactive steps the cost
is zero. Hence
\begin{align}
 D_{\rm KL}(Q\Vert P)
 &\le\frac1J\sum_{a,i}\mathbb E[L^a_{i-1}p_i(a)]
           +\frac{4B_{\mathrm v}}JS_2 \notag\\
 &\le b+\Delta_{\mathrm v}+\frac{4B_{\mathrm v}}JS_2=:\kappa_{\mathrm v}.
 \label{eq:void-entropy-cost}
\end{align}
In the first term the frozen steps were added by nonnegativity.

On positive $Q$-mass paths, $\log L_k^a\ge0$. If freezing occurs
because $L^a\ge B_{\mathrm v}$, this terminal logarithm is at least $\log B_{\mathrm v}$.
The $Q$-probability of this type of freeze is therefore at most
$\kappa_{\mathrm v}/\log B_{\mathrm v}$. The $Q$-probability of freezing because an active
step would have $p_i(a)>1/2$ is at most
\[
 \frac1J\sum_{a,i}\mathbb E\left[
 L^a_{i-1}\mathbf1_{\{p_i(a)>1/2\}}\right]
 \le\frac{8B_{\mathrm v}}JS_2,
\]
using the current density $L^a_{i-1}$ for the predictable event.
Without either freeze the cell has no hit. Thus, for $D=\{N_a=0\}$,
\begin{equation}\label{eq:void-qmass}
 Q(D)\ge1-\frac{\kappa_{\mathrm v}}{\log B_{\mathrm v}}-\frac{8B_{\mathrm v}}JS_2.
\end{equation}

For $q=Q(D)$ and $p=P(D)$, binary data processing gives
\[
 D_{\rm KL}(Q\Vert P)\ge q\log(1/p)-h(q),
 \qquad h(q)=-q\log q-(1-q)\log(1-q).
\]
Take the array limit with $B_{\mathrm v}$ fixed, and then let $B_{\mathrm v}\to\infty$.
Equations \eqref{eq:void-entropy-cost}--\eqref{eq:void-qmass} give
$\limsup\kappa_{\mathrm v}\le\lambda$ and $q\to1$ in this order of limits,
proving the result.
\end{proof}

For an explicit finite inequality, let
$\alpha_{\mathrm v}=1-\kappa_{\mathrm v}/\log B_{\mathrm v}-8B_{\mathrm v}S_2/J$.
Whenever $\alpha_{\mathrm v}\ge1/2$, the same proof yields
\[
 \frac1J\sum_a\mathbb P(N_a=0)
 \ge\exp\!\left(-\frac{\kappa_{\mathrm v}+h(\alpha_{\mathrm v})}{\alpha_{\mathrm v}}\right).
\]
This bounds the finite array, without a rate for its asymptotic hypotheses.

\begin{remark}[What the small-atom condition excludes]
\label{rem:inc-affine}
Let $q$ tend to infinity through primes, with sites $t\in\mathbb F_q$,
rows $d\in\mathbb F_q$ and cells $(d,x)$.  Take independent uniform
$A,B\in\mathbb F_q$, put $X_t=At+B$, and let the target in row $d$
be $x=X_t-dt$.  Relative to independent uniform site values,
\[
 I=J=q^2,\quad c=1,\quad K=(q-2)\log q=o(I),\quad l_a=1.
\]
For $d\ne A$ every cell has one hit.  In row $A$ one cell has $q$
hits and the other cells are empty.  Thus
$\sum_aN_a(N_a-1)=q(q-1)\le J$, while a uniform cell converges in
probability to one hit.  After two sites the remaining values are
determined, and $S_2=2+q(q-2)\sim J$.  This example satisfies the
entropy, co-degree, reference intensity and upper pair conditions but
fails the explicit small-atom condition.  It prevents dropping that
condition from the abstract statement.
\end{remark}

\begin{remark}[Why a positive proportion of windows is required]
\label{rem:inc-thin-windows}
Keep the preceding geometry, but let $(X_t)_{t\in\mathbb F_q}$ be a
uniform random permutation of $\mathbb F_q$.  Relative to independent
uniform site values,
\[
 K=\log(q^q/q!)\le q=o(J),\qquad S_2=q\sum_{j=1}^q\frac1j=o(J).
\]
Each ordered pair of distinct sites hits a common cell in exactly one
row, so the total ordered-pair count is $q(q-1)\le J$.  Every cell has
mean one.  Nevertheless, all cells in the row $d=0$ have exactly one
hit.  This row contains only $q=o(J)$ cells.  The averaged Poisson
conclusion therefore cannot be strengthened to an arbitrary thin family
of windows, even when all the stated array hypotheses hold.
\end{remark}

\subsubsection{From dyadic laws to natural frequencies}
\begin{corollary}[From scale means to natural frequencies]
\label{cor:inc-logfrequency}
Let $a(m)$ be bounded and put
$\mathcal M(u)=u^{-1}\sum_{u<m\le2u}a(m)$.
If $\mathcal M(u)\to b$ as $u\to\infty$ through all real
values, then
\[
 \frac1X\sum_{m\le X}a(m)\longrightarrow b.
\]
The same assertion applies after multiplication by a fixed
residue-class indicator and its fixed normalization.
\end{corollary}
\begin{proof}
For each fixed positive integer $J$,
\[
 \frac1X\sum_{m\le X}a(m)
 =\sum_{j=1}^J2^{-j}\mathcal M(X/2^j)+R_J(X),
 \qquad |R_J(X)|\le\|a\|_\infty2^{-J}.
\]
The dyadic partition makes this exact. Let $X\to\infty$ at fixed $J$,
then $J\to\infty$.
A fixed phase normalization is another bounded sequence;
its conditional denominator differs from $X/q$ by $O(1)$.
\end{proof}

%% file: sections/correlation.tex
\section{Correlation estimates and natural-frequency criteria}\label{app:correlations}

\subsection{Prime distance in the fully active case}
\phantomsection\label{app:proof-prime-distance}

Specialize the distance argument of Appendix~\ref{app:AS} to the
fully active case as follows.
Fix $A\ge1$, put $\lambda=\log\log X$, and suppose that $g_1$ is
$1$-bounded and multiplicative, with
$g_1(p)=e(\vartheta)$ for $\lambda^A<p\le X^2$ and
$\|\vartheta\|\ge\tfrac12\lambda^{-1/4}$.

\begin{proof}
Conjugating the first estimate of Lemma~\ref{as:twists} gives,
uniformly for $q\le(\log X)^{1/125}$, $|t|\le X^2$, and either
nonprincipal $\chi\bmod q$ or $|t|\ge10\lambda$,
\begin{equation}\label{eq:full-active-prime-block}
 \sum_{\exp((\log X)^{3/4})<p\le X}\frac{\chi(p)p^{it}}p=O(1).
\end{equation}
For principal characters of intermediate height use the second
block of that lemma. For the remaining principal twists,
$|t|<(\log X)^{-1/2}$, the block
$((\log X)^{1/125},\exp((\log X)^{1/4})]$ has reciprocal mass
$\lambda/4-O(\log\lambda)$ and
$|p^{it}-1|\le e^{-\lambda/4}$. Thus the same three cases of
Lemma~\ref{as:half-cutoff}, with every prime active, give
\begin{equation}\label{eq:full-active-prime-distance}
 M(g_1;X^2,(\log X)^{1/125})\ge c_1\sqrt\lambda
\end{equation}
for an absolute $c_1>0$; that lemma permits $c_1=1/8$.
The threshold depends only on $A$. The values at the smaller
primes and at higher prime powers remain arbitrary.

For completeness, put $L=\exp((c_1/48)\sqrt\lambda)$.
Eventually $(2L)^5\le(\log X)^{1/125}$ and
$L^{A_0}\le(\log X)/3$. Restricting the twist range therefore
gives $M(g_1;X^2,(2L)^5)\ge24\log L$.
Proposition~\ref{prop:AS-distance} applies with either ordering
of $g_1$ and any $1$-bounded multiplicative second factor.
Translate by $\min(h_1,h_2)$ and subtract prefixes as in the
proof of Theorem~\ref{thm:AS}. With $a=(c_1/48)\min(1/400,\tau/4)>0$, both the progression modulus
$W$ and the positive gap are at most $L^{1/100}$ whenever
$W,|h_i|\le e^{a\sqrt\lambda}$. The normalized errors are
\[
 \ll W L^{-\tau}+W(|\min(h_1,h_2)|+1)/u
 \ll e^{-a\sqrt\lambda},\qquad \sqrt X\le u\le X.
\]
This proves the fully active form of \eqref{eq:as-correlation},
for prefixes and dyadic intervals and every residue class.
No exceptional scales or additional local assumptions occur.
\end{proof}

\subsection{The active-prime parameter}

\begin{proposition}[Partially active prime distance]\label{prop:partial-import}
Fix $A\ge1$, assume $\kappa_0\ne1/2$, and put $\lambda=\log\log X$.
Let $g_1,g_2$ be $1$-bounded multiplicative functions. Suppose that
$g_1(p)=e(\vartheta\ind_{\{p\in\mathcal P_0\}})$ for
$\lambda^A<p\le X^2$, where
$\|\vartheta\|\ge\tfrac12\lambda^{-1/4}$.
For $X$ sufficiently large in terms of $A,\kappa_0$ and the error
bound in \eqref{class:active-mertens},
\begin{equation}\label{eq:partial-distance}
 M(g_1;X^2,(\log X)^{1/125})\ge
 \begin{cases}
  \tfrac12\kappa_0\sqrt\lambda,
       &\|\vartheta\|\ge\lambda^{-1/4},\\
  \tfrac18\kappa_0\sqrt\lambda,
       &\|\vartheta\|\ge\tfrac12\lambda^{-1/4}.
 \end{cases}
\end{equation}
Estimate \eqref{eq:as-correlation} holds in the range and with the
conventions of Theorem~\ref{thm:AS}, with $a,C$
depending only on $\kappa_0$.
\end{proposition}

\begin{proof}
Fix a twist in the infimum and put $T(p)=\overline{\chi(p)}p^{-it}$.
Write $m(S)=\sum_{p\in S}1/p$ for primes $S\subset(\lambda^A,X^2]$.
Comparing $g_1$ with each of $1,e(\vartheta)$ gives
\begin{equation}\label{eq:partial-block}
 \sum_{p\in S}\frac{1-\operatorname{Re}(g_1(p)T(p))}{p}
 \ge m(S)-\left|\sum_{p\in S}\frac{T(p)}p\right|
       -2\min\{m(S\cap\mathcal P_0),m(S\setminus\mathcal P_0)\}.
\end{equation}
For a prime interval $(y,z]$, the mass terms on the right give
$|1-2\kappa_0|(\log\log z-\log\log y)+O(1)$ by
\eqref{class:active-mertens} and \eqref{prime:mertens}.
For nonprincipal $\chi$ or $|t|\ge10\lambda$ use
\eqref{eq:full-active-prime-block} on $(\exp((\log X)^{3/4}),X]$.
For principal $\chi$ and $(\log X)^{-1/2}\le |t|<10\lambda$ use
the second case of the same proof on
$(\exp((\log X)^{1/2}),X^2]$. Both twist sums are $O(1)$, giving
at least $|1-2\kappa_0|\lambda/4-O(1)$.

For the remaining principal twists use only active primes between
$(\log X)^{1/125}$ and $\exp((\log X)^{1/4})$.
They exceed $q$ and $\lambda^A$, have mass
$\kappa_0\lambda/4+O(\log\lambda)$, and satisfy
$|p^{-it}-1|\le e^{-\lambda/4}$. Since
$1-\cos(2\pi\vartheta)\ge8\|\vartheta\|^2$, each contributes at
least $4\|\vartheta\|^2/p$ for large $X$. At the original cutoff this gives
$\kappa_0\sqrt\lambda/2$ for large $X$; at the half cutoff it
gives $\kappa_0\sqrt\lambda/8$. The other two cases dominate
both quantities once $X$ is sufficiently large, because
$\kappa_0\ne1/2$. This proves \eqref{eq:partial-distance}.
Since $\kappa_0\ne1/2$, Theorem~\ref{thm:AS} gives both forms of
\eqref{eq:as-correlation} uniformly in the stated range.
\end{proof}

\subsection*{Proof of Proposition~\ref{prop:res-collision-upper}}
\phantomsection\label{app:proof-collisions}
\begin{proof}
Low frequencies need only $\kappa_0>0$; high frequencies use the
correlation estimate specified below. Constants may depend on the fixed
local data, $\kappa_0,\mathsf r,\mathsf t,R$. Fix $X$; all estimates
are uniform for $\sqrt X\le u\le X$. Put
\[
 \lambda=\log\log X,\quad \nu=\log\lambda,\quad
 H=\lceil\lambda^2\rceil,\quad L_0=\lambda^{1/4},\quad
 P=\lceil\lambda^{12}\rceil,\quad w=\lceil\nu^2\rceil .
\]
Taking $X=u$ at the end gives convergence through all real source scales.
Fix a unit class $\gamma$ and put
$f_\gamma(n)=1_{U(n)\ne0,\ U(n)\equiv\gamma\pmod{B^R}}$.
We use the normalized arithmetic average
\[
 \langle F\rangle_u=\frac1u\sum_{u<n\le2u}F(n).
\]
Retain its mass $1+O(1/u)$ when conditioning.

\subsubsection{Large gaps and source endpoints}
The equality of two subcells is equivalent to
$\varkappa(n+b)-\varkappa(n)=\mathsf r b$.  If $b>H$ and both sources lie in
$(u,2u]$, then $\varkappa(n+b)\ge\mathsf r H$ because $\varkappa\ge0$.
Also $\varkappa(n)\le A_0+C\Omega(n)=O(\log u)$ throughout this interval,
so each source has only $O(\log u)$ possible partners.
The moment estimate \eqref{eq:arith-prime-moment}, with any fixed
$1<z<2$, gives uniformly for $\sqrt X\le u\le X$
\[
 \frac{\#\{u<n\le2u:\varkappa(n)\ge\mathsf r H\}}u
 \ll \exp(O(\lambda)-cH)
\]
for some $c>0$.  The additional factor $\log u$ is absorbed by
$\exp(O(\lambda))$.  Thus all gaps larger than $H$ contribute
$O(\exp(O(\lambda)-cH))=o(1)$.

Counting both signs of the remaining gap gives twice the unordered
count.  Removing the condition $u<n+b\le2u$ changes the normalized
sum by at most
$u^{-1}\sum_{0<|b|\le H}O(|b|)=O(H^2/u)$.  Consequently
\begin{equation}\label{eq:res-pair-fourier}
 2C_\gamma(u)=
 \sum_{0<|b|\le H}
 \left\langle f_\gamma(n)f_\gamma(n+b)
    \int_{\mathbb R/\mathbb Z}
       e\bigl(\theta(\varkappa(n+b)-\varkappa(n)-\mathsf r b)\bigr)\,d\theta
 \right\rangle_u+o(1),
\end{equation}
where this endpoint error is uniform in the indicated range of $u$.
All shifted sources are positive there for sufficiently large $X$.

\subsubsection{High frequencies and nonnormalized local factors}
Choose an even $C^\infty$ function $\eta$, with $0\le\eta\le1$,
equal to one on $[-1,1]$ and supported on $[-2,2]$.
Partition the frequency circle by
\[
 \theta=(j+v)/\mathsf t,
 \qquad 0\le j<\mathsf t,\quad -1/2\le v<1/2,
 \qquad d\theta=dv/\mathsf t.
\]
The high-frequency factor $1-\eta(L_0v)$ is supported where
$\|\mathsf t\theta\|\ge L_0^{-1}=\lambda^{-1/4}$.

The character expansion of $f_\gamma$ has absolute coefficient
sum one.  For a character $\chi$ of the units modulo $B^R$,
extended by zero at a zero mark, set
\[
 F_{\chi,\theta}(n)=\chi(U(n))e(\theta \varkappa(n)).
\]
When some $H_p(0)\ne1$, this function need not be normalized
multiplicative.  Its value at one has modulus one, however, and
\[
 \widetilde F_{\chi,\theta}(n)
   =\frac{F_{\chi,\theta}(n)}{F_{\chi,\theta}(1)}
\]
is a $1$-bounded multiplicative function.  Indeed its local factor
at $p^v$ is
\[
 \frac{\chi(u_p(v))e(\theta e_p(v))}
      {\chi(u_p(0))e(\theta e_p(0))}.
\]
The denominator has modulus one, and the numerator may vanish.
For $p\notin S_0$ the prime value is
$e(\mathsf t\theta\ind_{p\in\mathcal P_0})$.
Normalization disappears under absolute values and affects only
these tests, leaving heights, marks and phases unchanged.

For $\kappa_0\ne1/2$, Theorem~\ref{thm:AS} applies to each
character pair with modulus $1$ and shifts $0,b$; for $\kappa_0=1/2$
use Proposition~\ref{prop:half-import}(i). The exceptional primes
are eventually below $\lambda$, and all higher-prime-power values
are allowed. Since $|b|\le H=\lceil\lambda^2\rceil$, either estimate
bounds the normalized correlation by $o(\lambda^{-2})$, uniformly
for $\sqrt X\le u\le X$. In the first case the stronger bound is
$O(e^{-a\sqrt\lambda})$.
The character coefficients have absolute sum one, and the
$\mathsf t$ frequency intervals, with Jacobian $1/\mathsf t$,
have total measure one. Hence
\begin{equation}\label{eq:res-high-bound}
 \sup_{\sqrt X\le u\le X}|\mathrm{High}_\gamma(u)|
 \le O(H)o(\lambda^{-2})=o(1).
\end{equation}
The gap phase has modulus one. The small-prime model modulus below
is not the progression modulus in this estimate.

\subsubsection{The low-frequency kernel}
Define
\begin{equation}\label{eq:res-kernel}
 K(x)=\int_{-1/2}^{1/2}\eta(L_0v)e(vx)\,dv
     =L_0^{-1}\widehat\eta(x/L_0),
 \qquad
 \widehat\eta(\xi)=\int_{\mathbb R}\eta(s)e(-s\xi)\,ds .
\end{equation}
The equality uses evenness of $\eta$.  Changing variables and
integrating by parts give, for every fixed $A>0$,
\begin{equation}\label{eq:res-kernel-bounds}
 |K(x)|\ll_A L_0^{-1}(1+|x|/L_0)^{-A},\qquad
 |K'(x)|\ll_A L_0^{-2}(1+|x|/L_0)^{-A}.
\end{equation}
For an integer $v_*$, summing over the $\mathsf t$ arcs gives
\[
 \frac1{\mathsf t}\sum_{j=0}^{\mathsf t-1}
   \int\eta(L_0v)e((j+v)v_*/\mathsf t)\,dv
 =1_{\mathsf t\mid v_*}K(v_*/\mathsf t).
\]
Here $v_*=\varkappa(n+b)-\varkappa(n)-\mathsf r b$, and the divisibility
condition is exactly $\phi(n+b)=\phi(n)$.

\subsubsection{A global cap and the conditional two-site model}
For each $p\le P$ put
\[
 k_p=\left\lceil\frac{30\log\lambda}{\log p}\right\rceil,
 \qquad Q=\prod_{p\le P}p^{k_p},\qquad
 T_u=u^{1/\lambda^4}.
\]
Eventually $S_0\subset[1,P]$ and $\mathsf t\mid Q$.
Furthermore $\log Q=O(\lambda^{12}\log\lambda)=o(\log u)$,
so $Q\le u^{1/8}$ uniformly for $\sqrt X\le u\le X$.
For $|b|\le H$ define
\[
 Z_b=\sum_{\substack{P<p\le T_u\\p\in\mathcal P_0}}1_{p\mid n+b},\qquad
 V_b=\min\{\Omega_{\{p>T_u\}\cap\mathcal P_0}(n+b),w\}.
\]
The empty-window convention is immaterial, since $T_u>P$
eventually in the scale limit.

Let $a_p(m)=\min\{v_p(m),k_p\}$ for $p\le P$; these capped
valuations are determined by $m\bmod Q$.  Form the raw small-prime
exponent and mark from $e_p(a_p(m)),u_p(a_p(m))$, including the
factors at valuation zero for $p\in S_0$.  If
$\sum_{p\le P}a_p(m)>w$, replace both recorded values by zero;
otherwise keep them.  Denote the resulting functions by
$\kappa_Q(m),U_Q(m)$.  They are periodic modulo $Q$ and satisfy
$0\le\kappa_Q\le A_0+Cw$.  A recorded zero mark represents
absence from the support.

The following event is imposed simultaneously for all $|b|\le H$:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
 \item no prime $p>P$ has $p^2\mid n+b$;
 \item no prime $p\le P$ has $p^{k_p}\mid n+b$;
 \item $\Omega_{\{p\le P\}\cup\{p>T_u\}}(n+b)\le w$.
\end{enumerate}
Its complement has normalized arithmetic mass
\begin{equation}\label{eq:res-global-bad}
 \beta_X=O(\lambda^{-9})
\end{equation}
uniformly in $u$.  To verify this, for one shift the first two
failure probabilities are
$O(P^{-1}+u^{-1/2})$ and
$O(P(\lambda^{-30}+u^{-1}))$, by counting multiples.
The reciprocal sum of the primes outside $(P,T_u]$, up to $3u$,
is $O(\nu)$ by \eqref{prime:mertens}.  The moment estimate
\eqref{eq:arith-prime-moment} therefore bounds the third
probability by $\exp(-c\nu^2+O(\nu))$.
A union bound over $O(H)$ shifts proves
\eqref{eq:res-global-bad}; the powers of $u^{-1}$ are negligible
uniformly in this range.

On this event every local factor outside $P$ has valuation at
most one.  Hence, including zero-valued small factors,
\begin{equation}\label{eq:res-capped-decomposition}
 U(n+b)=U_Q(n+b),\qquad
 \varkappa(n+b)=\mathsf t(Z_b+V_b)+\kappa_Q(n+b).
\end{equation}
On this event, the residue modulo $Q$ determines the support and phase
$(\kappa_Q(n+b)-\mathsf r(n+b))\bmod\mathsf t$.
Use this event to compare bounded averages, without conditioning
the Poisson coupling.

Apply Lemma~\ref{lem:model} on each residue class modulo $Q$,
with $N=u$, $\xi=\lambda$, the two offsets $0,b$, and the prime
subset $(P,T_u]\cap\mathcal P_0$. All its quantitative hypotheses hold:
$\lambda\le2\log\log u$, $|b|\le H<\lambda^{12}$, and the
selected primes are coprime to $Q$.  The lemma allows prime
subsets, so a prime at the rounded lower endpoint is omitted if
necessary.  Uniformly in the residue, the two counts couple to
independent Poisson variables of the same mean
\[
 \mu_u=\sum_{\substack{P<p\le T_u\\p\in\mathcal P_0}}\frac1p
       =\kappa_0\lambda+O(\nu)
\]
with disagreement probability $O(\lambda^{-4})$.
Their common difference law $J_u$, used separately for each gap,
is independent of the nonzero $b$ and residue class at fixed $u$.
It has $\mathbb EJ_u=0$ and $\mathbb EJ_u^2=2\mu_u$.

\subsubsection{Summing the remainder before periodic approximation}
Put $\alpha_0=\mathsf r/\mathsf t$ and
\[
 \psi_u(b)=\mathbb E K(J_u-\alpha_0b).
\]
Write $F^Q_{\gamma,\phi}(m)$ for the indicator of the recorded
mark $\gamma$ and recorded phase $\phi$, and define
\[
 G_Q(n,b)=\sum_{\phi\bmod\mathsf t}
                F^Q_{\gamma,\phi}(n)F^Q_{\gamma,\phi}(n+b),
 \qquad A_Q(b;u)=\langle G_Q(n,b)\rangle_u .
\]
The functions $F^Q_{\gamma,\phi}$ and $G_Q$ take values in $[0,1]$,
and $G_Q$ is fixed on each residue class modulo $Q$.

The low-frequency argument, on the event above, is
\[
 \frac{\varkappa(n+b)-\varkappa(n)-\mathsf r b}{\mathsf t}
   =(Z_b-Z_0)-\alpha_0b+\delta_b,
 \qquad
 \delta_b=V_b-V_0+
       \frac{\kappa_Q(n+b)-\kappa_Q(n)}{\mathsf t}=O(w).
\]
The capped expression defining $\delta_b$ is bounded in this way
everywhere.  As $w=o(L_0)$, \eqref{eq:res-kernel-bounds} gives
\[
 |K(x+\delta_b)-K(x)|
 \ll \frac{w}{L_0^2}(1+|x|/L_0)^{-2}.
\]
For every real $J$,
\begin{equation}\label{eq:res-grid-bounds}
 \sum_{b\in\mathbb Z}(1+|J-\alpha_0b|/L_0)^{-2}\ll L_0,
 \qquad
 \sum_{b\in\mathbb Z}|K(J-\alpha_0b)|\ll1,
\end{equation}
with constants depending on the fixed ratio $\alpha_0$.
Transfer the bounded first envelope to the two-site model for
each gap and then sum it.  The cost of replacing the exponent
argument is at most
\[
 O\left(\frac w{L_0}
       +\frac{wH\lambda^{-4}}{L_0^2}
       +\frac{H\beta_X}{L_0}\right)=o(1).
\]
The last term uses $\|K\|_\infty=O(L_0^{-1})$ on the global bad event.
Coupling the remaining kernel on each $Q$-class gives the same mean
$\psi_u(b)$ and total error $O(H\lambda^{-4}/L_0)$.
We have proved, uniformly in $u$,
\begin{equation}\label{eq:res-low-weighted}
 \mathrm{Low}_\gamma(u)
       =\sum_{0<|b|\le H}\psi_u(b)A_Q(b;u)+o(1),
 \qquad
 \sum_b|\psi_u(b)|\ll1.
\end{equation}
No independence between a Poisson count and the large-prime
remainder has been used.

Replacing recorded data in $A_Q$ by true data costs $O(\beta_X)$
in \eqref{eq:res-low-weighted}, by \eqref{eq:res-global-bad} and
the absolute weight bound.
For $\varepsilon>0$, Lemma~\ref{lem:res-local-densities}
provides periodic indicators $F^q_{\gamma,\phi}$ of fixed period
$q$, which may be taken divisible by $\mathsf t$, approximating
the true support, mark and phase simultaneously.  Their mismatch
set has cardinality at most $\varepsilon x$ in every prefix
$[1,x]$, after choosing the fixed prime and valuation cutoffs.
Since $n$ and $n+b$ belong to $[1,3u]$, the one-site prefix bound
and a union bound give a two-site error at most $6\varepsilon$
in the normalized average, uniformly for $|b|\le H$.
Counting a periodic function over $(u,2u]$ then gives
\[
 A_Q(b;u)=A_q(b)+O(\beta_X+\varepsilon+q/u),
 \qquad
 A_q(b)=\frac1q\sum_{a\bmod q}\sum_{\phi\bmod\mathsf t}
                F^q_{\gamma,\phi}(a)F^q_{\gamma,\phi}(a+b).
\]
The summed error is $O(\beta_X+\varepsilon+q/u)$, without a factor
$H\varepsilon$; fix $q$ before $X\to\infty$.

The omitted term $b=0$ has size $O(L_0^{-1})$.
On $|J_u|\le\alpha_0H/2$, the decay of $K$ shows that the
absolute tail over $|b|>H$ is $O(L_0/H)$.  On the complementary
event use \eqref{eq:res-grid-bounds} and Chebyshev's inequality.
Consequently
\begin{equation}\label{eq:res-kernel-gap-tail}
 \sum_{|b|>H}|\psi_u(b)|
 \ll \frac{\mu_u}{H^2}+\frac{L_0}{H}=o(1).
\end{equation}
This justifies extending the weighted sum to every integer $b$.

\subsubsection{Poisson summation and the factor $\mathsf t/\mathsf r$}
The Fourier transform of $K$, with the convention in
\eqref{eq:res-kernel}, is $\widehat K(\xi)=\eta(L_0\xi)$.
Set $\beta=\alpha_0q=\mathsf rq/\mathsf t$.
For every real $v_0$, Poisson summation gives
\[
 \sum_{k\in\mathbb Z}K(v_0-\beta k)
 =\frac1\beta\sum_{m\in\mathbb Z}
      e(mv_0/\beta)\eta(L_0m/\beta)
 =\frac1\beta=\frac{\mathsf t}{\mathsf rq}
 \qquad(L_0>2\beta).
\]
This condition eventually holds for the fixed period $q$.
Taking expectation with $v_0=J_u-\alpha_0b_0$ therefore yields
\[
 \sum_{b\equiv b_0\pmod q}\psi_u(b)
       =\frac{\mathsf t}{\mathsf rq}.
\]
It follows exactly that
\begin{align*}
 \sum_{b\in\mathbb Z}\psi_u(b)A_q(b)
 &=\frac{\mathsf t}{\mathsf r q^2}
      \sum_{a,b\bmod q}\sum_{\phi\bmod\mathsf t}
             F^q_{\gamma,\phi}(a)F^q_{\gamma,\phi}(a+b)\\
 &=\frac{\mathsf t}{\mathsf r}
      \sum_{\phi\bmod\mathsf t}
        \left(\frac1q\sum_{a\bmod q}F^q_{\gamma,\phi}(a)\right)^2.
\end{align*}
The period means approach $\pi_{\gamma,\phi}$ as the fixed
approximation error tends to zero.  First let $X\to\infty$,
with that approximation fixed, and then let
$\varepsilon\downarrow0$.  Equations
\eqref{eq:res-low-weighted}--\eqref{eq:res-kernel-gap-tail}
give
\[
 \mathrm{Low}_\gamma(u)
       =\frac{\mathsf t}{\mathsf r}
          \sum_{\phi\bmod\mathsf t}\pi_{\gamma,\phi}^2+o(1)
       =2\Gamma_\gamma+o(1)
\]
uniformly for $\sqrt X\le u\le X$.
Combining this with the large-gap and endpoint bounds and the
pointwise high-frequency estimate \eqref{eq:res-high-bound}
proves \eqref{eq:res-collision-integrated}, by taking $X=u$.
The number of mark classes is finite for fixed $R$.

\subsubsection{Full dilation means at every output scale}
Let $G_R$ be as in \eqref{eq:res-collision-integrated} and put
\[
 F_R(Y)=\frac1{M(D(Y))}\sum_{D(Y)/2<d\le D(Y)}
                         G_R(D(Y)Y/d).
\]
For every summand $Y\le D(Y)Y/d<2Y$, and the weights sum to one.
Consequently
\[
 0\le\operatorname{Ex}_R(Y)\le F_R(Y)
       \le\sup_{v\ge Y}G_R(v)\longrightarrow0.
\]
Thus \eqref{eq:res-absolute-excess} holds at every real scale and
\eqref{eq:res-good-scale-measure} for every fixed dataset,
resolution and auxiliary truncation, without regularity of $D(Y)$.

\subsubsection{The unmarked additive maps}
For the class $0\le f(p^v)\le Cv$, $f(p)=1$, the minus map is
already the pure choice $\varkappa=f,U=1,\mathsf r=\mathsf t=1$.
For the plus map its collision equation is
$f(n+b)-f(n)+b=0$. Replace $-b$ by $+b$ above. A large positive
gap forces $f(n)>H$, and hence $\Omega(n)>H/C$, so the same
moment estimate controls it. High frequencies use the multiplicative
tests $e(\theta f(n))$, whose prime values are $e(\theta)$.
The capped small-prime exponent satisfies $0\le\kappa_Q\le Cw$,
and the comparison event gives
$f(n+b)-f(n)+b=Z_b-Z_0+b+\delta_b$, $|\delta_b|=O_C(w)$.
The kernel and coupling errors below \eqref{eq:res-grid-bounds}
are therefore multiplied only by a fixed constant. The remaining
sum is $\sum_{0<|b|\le H}\E K(J_u+b)=1+o(1)$ by
\eqref{eq:res-kernel-gap-tail} and Poisson summation
$\sum_{b\in\mathbb Z}K(J+b)=1$ for $L_0>2$.
Thus the unordered limit is $1/2$ on every source scale, and its
full dilation mean has the same limit. The signs remain separate
arithmetic laws.
\end{proof}

\subsection*{Proof of Corollary~\ref{cor:single-gap}}
\phantomsection\label{app:proof-single-gap}

Fix the data, $b\ge1$ and $m$; all constants below may depend on them.
For a large scale $u$ take $X=u$ and define
$\lambda,\nu,L_0,P,w,k_p,Q,T_u,Z_h,V_h,\kappa_Q$, the kernel $K$ and
the law $J_u$ as in the proof of
Proposition~\ref{prop:res-collision-upper}, now with
$\lambda=\log\log u$ and only for the two shifts $h\in\{0,b\}$.
Put $\mu=\mu_u$,
\[
 p_j=\P(J_u=j),\qquad v_*(n)=\varkappa(n+b)-\varkappa(n)-m,
\]
and, for integers $W\ge1$ and $s$,
\[
 N(u;s,W)=\frac1u\#\{u<n\le2u:\ n\equiv s\ (\mathrm{mod}\ W),\
   v_*(n)=0\}.
\]

\paragraph{The Skellam law.}
With $\varphi(\theta)=\exp(-2\mu(1-\cos2\pi\theta))$ one has
$p_j=\int_{-1/2}^{1/2}\varphi(\theta)\cos(2\pi j\theta)\,d\theta$.
Since $1-\cos2\pi\theta\ge8\theta^2$ on $[-1/2,1/2]$,
\[
 0\le p_0-p_j\ll j^2\mu^{-3/2},\qquad
 p_0=e^{-2\mu}I_0(2\mu)=\frac{1+O(\mu^{-1})}{\sqrt{4\pi\mu}} .
\]
For large $u$ we have $L_0>4$, so $\widehat K(\xi)=\eta(L_0\xi)$.
Poisson summation gives $\sum_{j\in\Z}K(j)=\eta(0)=1$.
Since \eqref{eq:res-kernel-bounds} gives
$\sum_{j\in\Z}j^2|K(j)|\ll L_0^2$, the bound for $p_0-p_j$ yields
\begin{equation}\label{eq:sg-kernel-main}
 \E K(J_u)=p_0-\sum_jK(j)(p_0-p_j)
 =p_0+O(L_0^2\mu^{-3/2})=p_0\bigl(1+O(\lambda^{-1/2})\bigr),
\end{equation}
and, since $p_j\le p_0$,
\begin{equation}\label{eq:sg-envelope}
 \E\bigl(1+|J_u|/L_0\bigr)^{-2}\le p_0\sum_j(1+|j|/L_0)^{-2}
 \le(2L_0+1)\,p_0 .
\end{equation}
Finally $\mu_u=\lambda+O(\nu)$, so
$p_0=(4\pi\lambda)^{-1/2}(1+O(\nu/\lambda))$.

\begin{lemma}\label{lem:sg-progressions}
Uniformly for $W\mid Q$ with $W\le\lambda^{25}$ and for all residues
$s$,
\[
 W\,N(u;s,W)=p_0\,D(s,W)+O\bigl(p_0\,\nu^2\lambda^{-1/4}\bigr),
\]
where
\[
 D(s,W)=\frac WQ\#\{a\bmod Q:\ a\equiv s\ (\mathrm{mod}\ W),\
   \mathsf t\mid\kappa_Q(a+b)-\kappa_Q(a)-m\}\in[0,1].
\]
\end{lemma}

\begin{proof}
Write $\ind_{v_*=0}=\int_0^1e(\theta v_*)\,d\theta$ and split the
circle as in the proof of Proposition~\ref{prop:res-collision-upper}:
\[
 \ind_{v_*=0}=\ind_{\mathsf t\mid v_*}K(v_*/\mathsf t)
 +\frac1{\mathsf t}\sum_{j=0}^{\mathsf t-1}\int_{-1/2}^{1/2}
  \bigl(1-\eta(L_0v)\bigr)e\bigl((j+v)v_*/\mathsf t\bigr)\,dv .
\]

\emph{High frequencies.}
Put $g_\theta(n)=e(\theta(\varkappa(n)-\varkappa(1)))$. This is a $1$-bounded
multiplicative function with $g_\theta(p)=e(\mathsf t\theta)$
outside $S_0$. Eventually $S_0\subset[1,\lambda]$.
For $\theta=(j+v)/\mathsf t$ with $1-\eta(L_0v)\ne0$ we have
$\|\mathsf t\theta\|=|v|\ge\lambda^{-1/4}$.
At $X=u$ apply Theorem~\ref{thm:AS}
(see Appendix~\ref{app:AS}) to $g_\theta(n+b)$ and
$\overline{g_\theta(n)}$ on $n\equiv s\pmod W$.
The bound for the sum normalized by $W/u$ is $Ce^{-a\sqrt\lambda}$,
uniformly for $W\le\lambda^{25}$ and in $\theta$.
The factor $e(-\theta m)$ has modulus one, so integration costs
$O(e^{-a\sqrt\lambda})$ in $W N(u;s,W)$.

\emph{The good event for two sites.}
Impose conditions (i)--(iii) of the proof of
Proposition~\ref{prop:res-collision-upper} for $h\in\{0,b\}$ only.
Within the progression, condition~(i) fails with normalized mass
$O(P^{-1}+Wu^{-1/2})$, since every prime above $P$ is coprime to $W$.
For~(ii), write $e=v_p(W)$, so $e=0$ when $p\nmid W$.
Since $p^{k_p}\ge\lambda^{30}>W$, we have $e<k_p$.
For each $h\in\{0,b\}$ the congruence $p^{k_p}\mid n+h$
requires $p^e\mid s+h$. When this holds there is one class modulo
$Wp^{k_p-e}$, of normalized mass $p^{e-k_p}+O(W/u)$.
Using $\sum_{p\mid W}p^{v_p(W)}\le W$ and summing over both sites,
we obtain $O((P+W)\lambda^{-30}+PW/u)=O(\lambda^{-5})$.
For~(iii) the full-interval bound $\exp(-c\nu^2+O(\nu))$ loses at most
the factor $W\le\lambda^{25}$. Hence the bad mass in the progression
is $\beta_W\ll\lambda^{-5}$.

\emph{Low frequencies.}
On the good event \eqref{eq:res-capped-decomposition} gives
$\ind_{\mathsf t\mid v_*}=\ind_{\mathsf t\mid\kappa_Q(n+b)-\kappa_Q(n)-m}$
and $v_*/\mathsf t=Z_b-Z_0+\delta$, where
\[
 \delta=V_b-V_0+\frac{\kappa_Q(n+b)-\kappa_Q(n)-m}{\mathsf t}.
\]
This recorded expression is defined everywhere and satisfies
$|\delta|\le C_1w$, since $0\le V_h\le w$ and
$0\le\kappa_Q\le A_0+Cw$. Replacing the true low part by the recorded
one on the bad event costs $O(\beta_W\|K\|_\infty)=O(\lambda^{-5}L_0^{-1})$.
As $w=o(L_0)$, \eqref{eq:res-kernel-bounds} gives
\[
 |K(Z_b-Z_0+\delta)-K(Z_b-Z_0)|
 \ll\frac{w}{L_0^2}\bigl(1+|Z_b-Z_0|/L_0\bigr)^{-2}.
\]
Split the progression into the $Q/W$ classes $a\bmod Q$ with
$a\equiv s\pmod W$; each contains $u/Q+O(1)$ integers of $(u,2u]$.
On each class, Lemma~\ref{lem:model} with $N=u$, $\xi=\lambda$,
$\mathcal T=\{0,b\}$ and the primes in $(P,T_u]$ couples $(Z_0,Z_b)$ to
independent Poisson variables of mean $\mu_u$, with error
$4\lambda^{-4}$ uniformly in $a$. The recorded indicator is constant
on the class. By \eqref{eq:sg-envelope} the shift by $\delta$ costs
\[
 \ll\frac w{L_0^2}\bigl((2L_0+1)p_0+\lambda^{-4}\bigr)
 \ll\frac{w}{L_0}\,p_0 ,
\]
and on each class the kernel has mean $\E K(J_u)+O(\lambda^{-4}L_0^{-1})$.
Summing over the classes with weights $W/Q+O(W/u)$ and using
\eqref{eq:sg-kernel-main},
\[
 W N(u;s,W)=p_0D(s,W)
 +O\Bigl(\frac{w}{L_0}p_0+\lambda^{-1/2}p_0
   +\frac{\lambda^{-4}}{L_0}+e^{-a\sqrt\lambda}+\frac Qu\Bigr).
\]
Since $p_0\asymp\lambda^{-1/2}$, $w\ll\nu^2$, $L_0=\lambda^{1/4}$ and
$Q\le u^{1/8}$, each error is $O(p_0\nu^2\lambda^{-1/4})$.
\end{proof}

\paragraph{Truncated marks.}
Fix $y\ge\max S_0$ and $k\ge1$. Put $W_0=\prod_{p\le y}p^{k+1}$ and
\[
 U_{y,k}(n)=\prod_{p\in S_0}u_p\bigl(\min\{v_p(n),k\}\bigr)
 \prod_{\substack{p\le y,\ p\notin S_0\\ p\mid n}}
   u_p\bigl(\min\{v_p(n),k\}\bigr),
\]
a function of $n\bmod W_0$. Let $\mathcal M$ be the set of $n$ such
that $p^{k+1}\mid n$ for some $p\le y$ or $p^2\mid n$ for some $p>y$.
Outside $\mathcal M$ one has $U(n)=U_{y,k}(n)$, because
$u_p(0)=u_p(1)=1$ for $p\notin S_0$. In every prefix $[1,z]$ the set
$\mathcal M$ has at most $\varepsilon z$ elements, where
\[
 \varepsilon=\varepsilon(y,k)=\sum_{p\le y}p^{-k-1}+\sum_{p>y}p^{-2}.
\]
Let $\mathcal G$ be the set of classes $s\bmod W_0$ with
$(U_{y,k}(s),U_{y,k}(s+b))\in\mathcal S$, and put
\[
 N_{\mathcal S}(u)=\frac1u\#\{u<n\le2u:\ (U(n),U(n+b))\in\mathcal S,\
   v_*(n)=0\}.
\]
Then
\begin{equation}\label{eq:sg-mark-split}
 \Bigl|N_{\mathcal S}(u)-\sum_{s\in\mathcal G}N(u;s,W_0)\Bigr|
 \le\sum_{h\in\{0,b\}}
   \frac1u\#\{u<n\le2u:\ n+h\in\mathcal M,\ v_*(n)=0\}.
\end{equation}

\paragraph{The main classes.}
Eventually $W_0\mid Q$ and $W_0\le\lambda^{25}$. By
Lemma~\ref{lem:sg-progressions},
\[
 \sum_{s\in\mathcal G}N(u;s,W_0)
 =p_0\,\frac1Q\#\{a\bmod Q:\ a\bmod W_0\in\mathcal G,\
   \mathsf t\mid\kappa_Q(a+b)-\kappa_Q(a)-m\}
 +O(p_0\nu^2\lambda^{-1/4}).
\]
The count on the right is periodic modulo $Q$, so it equals its
average over $(u,2u]$ up to $O(Q/u)$. On the good event the recorded
phase difference agrees with $\varkappa(n+b)-\varkappa(n)$ modulo $\mathsf t$, by
\eqref{eq:res-capped-decomposition}, and the bad mass is
$O(\lambda^{-5})$. The phase $\varkappa\bmod\mathsf t$ is a local function as
in Lemma~\ref{lem:res-local-densities}: after a fixed prime and
valuation truncation it is periodic outside a set with at most
$\varepsilon'z$ elements in every prefix $[1,z]$, and
$\varepsilon'\to0$ as the truncation is removed. Hence the normalized
count tends to
\[
 \kappa_{y,k}=d\{n:\ (U_{y,k}(n),U_{y,k}(n+b))\in\mathcal S,\
   \varkappa(n+b)\equiv \varkappa(n)+m\pmod{\mathsf t}\},
\]
and this density exists. The sets defining $\kappa_{y,k}$ and $\kappa$
differ only on $\mathcal M\cup(\mathcal M-b)$. So the upper and lower
densities of the set defining $\kappa$ lie within $2\varepsilon(y,k)$
of $\kappa_{y,k}$. Since $\inf_{y,k}\varepsilon(y,k)=0$, the density
$\kappa$ exists and $|\kappa_{y,k}-\kappa|\le2\varepsilon(y,k)$.

\paragraph{The mismatch set.}
Fix $h\in\{0,b\}$. If $p\le y$ and $p^{k+1}\mid n+h$, or if
$y<p\le P$ and $p^2\mid n+h$, then $n$ lies in one residue class
modulo $W=p^{k+1}$ or $W=p^2$. Both moduli eventually divide $Q$,
since $k_p\ge3$ for $p\le P$ and $k_p>k$ for fixed $p$ and large $u$,
and both are at most $\lambda^{25}$. Lemma~\ref{lem:sg-progressions}
and $D\le1$ give
$N(u;-h,W)\le W^{-1}p_0\bigl(1+O(\nu^2\lambda^{-1/4})\bigr)$.
Primes $p>P$ contribute at most
$\sum_{P<p\le\sqrt{3u}}(p^{-2}+u^{-1})\ll P^{-1}+u^{-1/2}$. Summing,
\[
 \frac1u\#\{u<n\le2u:\ n+h\in\mathcal M,\ v_*(n)=0\}
 \le p_0\bigl(1+O(\nu^2\lambda^{-1/4})\bigr)\varepsilon(y,k)
   +O(\lambda^{-12}).
\]
Since $\lambda^{-12}/p_0\to0$, each normalized mismatch has limit
superior at most $\varepsilon(y,k)$. Remove $y,k$ after the scale limit.

\paragraph{One scale.}
By \eqref{eq:sg-mark-split} and the two preceding paragraphs,
\[
 \limsup_{u\to\infty}\Bigl|\frac{N_{\mathcal S}(u)}{p_0}-\kappa\Bigr|
 \le4\varepsilon(y,k)
\]
for all admissible $y,k$, where $p_0=p_0(u)$. Since
$\inf_{y,k}\varepsilon(y,k)=0$ and
$p_0(u)=(1+o(1))(4\pi\log\log u)^{-1/2}$,
\[
 N_{\mathcal S}(u)=\frac{\kappa+o(1)}{2\sqrt{\pi\log\log u}}
 \qquad(u\to\infty\ \text{through all real values}).
\]

\paragraph{Dyadic summation.}
Put $\Lambda=\log\log x$, $J=\lceil2\log_2\Lambda\rceil$ and
$u_j=x2^{-j}$. Uniformly for $1\le j\le J$,
\[
 \log\log u_j=\Lambda+\log(1-j\log 2/\log x)
             =\Lambda+O(\log\Lambda/\log x).
\]
Since $u_J>x/(2\Lambda^2)\to\infty$, the one-scale error is uniform.
The intervals tile $(u_J,x]$ and the omitted prefix contains at most
$x/\Lambda^2$ integers. Summing $u_jN_{\mathcal S}(u_j)$ gives
\eqref{eq:single-gap}.

\paragraph{The examples.}
For $\omega$ and $\Omega$ take $c=2$, $\mathsf t=1$, $S_0=\emptyset$,
and $e_p(v)=1$ or $e_p(v)=v$ for $v\ge1$. Then $U=1$, and with
$\mathcal S=\Z^2$, $m=0$ one has $\kappa=1$. No marks are needed: with
$W=1$ in Lemma~\ref{lem:sg-progressions} one has $D(0,1)=1$, so
$N_{\Z^2}(u)=p_0(1+O(\nu^2\lambda^{-1/4}))$ with
$p_0=(4\pi\lambda)^{-1/2}(1+O(\nu/\lambda))$. The dyadic summation
keeps this relative error.

For $\tau$ take $c=2$, $\mathsf t=1$, $S_0=\emptyset$,
$e_p(v)=v_2(v+1)$ and $u_p(v)=(v+1)2^{-e_p(v)}$. These data are
$c$-pure, since $v_2(v+1)\le v$ and $u_p(v)\le v+1$, and
$\varkappa(n)=v_2(\tau(n))$, $U(n)=U_\tau(n)$. For $r=2^ka/a'$ take $b=1$,
$m=k$ and $\mathcal S=\{(u_1,u_2):a'u_2=au_1\}$; then
$\tau(n+1)=r\tau(n)$ exactly when $\varkappa(n+1)-\varkappa(n)=k$ and
$(U(n),U(n+1))\in\mathcal S$. The congruence condition is empty for
$\mathsf t=1$, so $\kappa=d\{n:a'U_\tau(n+1)=aU_\tau(n)\}$. The case
$r=1$ is $\tau(n)=\tau(n+1)$.

To identify the constant by local data, let the pairs
$(V_p,V'_p)$ be independent over primes, with
\[
 \begin{gathered}
 \P((V_p,V'_p)=(0,0))=1-2/p,\\
 \P((V_p,V'_p)=(j,0))=\P((V_p,V'_p)=(0,j))
       =(1-1/p)p^{-j}\quad(j\ge1).
 \end{gathered}
\]
Put
\[
 c_p=\frac{\log(1+V'_p)-\log(1+V_p)}{\log2}
          \pmod1.
\]
If both valuations are at most one then $c_p=0$, so
$\P(c_p\ne0)\le2/p^2$. Thus only finitely many $c_p$ are nonzero
almost surely, and $\sum_pc_p$ is well-defined on $\mathbb R/\mathbb Z$.
For fixed $y,K$, cap both valuations at $K$ for $p\le y$.
The Chinese remainder theorem gives the product of the capped
$(V_p,V'_p)$ laws in natural density. Removing the cap costs at most
$2\sum_{p\le y}p^{-K-1}$ in both arithmetic upper density and model
probability. Letting $K\to\infty$ identifies the density of
\[
 \sum_{p\le y}\frac{\log(1+v_p(n+1))-\log(1+v_p(n))}{\log 2}
            \equiv\frac{\log(a/a')}{\log 2}\pmod 1
\]
with $\P(\sum_{p\le y}c_p=\log(a/a')/\log 2\bmod 1)$.
A prime $p>y$ can change this phase only when $p^2$ divides $n$
or $n+1$. The upper density of this exception is at most
$2\sum_{p>y}p^{-2}$, and the same bound holds for the model by
$\P(c_p\ne0)\le2/p^2$. The full phase test says exactly that
$a'U_\tau(n+1)=aU_\tau(n)$. Letting $y\to\infty$ gives
\[
 \kappa=c_{\tau,a/a'}
 =\P\left(\sum_pc_p=\frac{\log(a/a')}{\log2}\pmod1\right),
 \qquad c_{\tau,1}=c_\tau.
\]

Choose distinct odd primes $q_1,q_2$. Prescribe
$(v_{q_1}(n),v_{q_1}(n+1))=(0,a-1)$ and
$(v_{q_2}(n),v_{q_2}(n+1))=(a'-1,0)$. Both local masses are
positive, including the mass $1-2/q_i$ when the prescribed pair
is $(0,0)$. At every other prime $p$ require both valuations to
be at most one. This has local density $1-2/p^2$, including $1/2$
at $p=2$. By the Chinese remainder theorem and the square-divisor
tail bound above, the simultaneous conditions have density equal
to the product of the two prescribed masses and
$\prod_{p\ne q_1,q_2}(1-2/p^2)>0$. On this set $U_\tau(n)=a'$
and $U_\tau(n+1)=a$. Hence $c_{\tau,a/a'}>0$. \qed

\subsection*{Supplementary arguments for the collision and shift criteria}
\phantomsection\label{app:log-correlation-contract}

\paragraph{Derivation of the correlation hypothesis.}
For $\kappa_0\ne1/2$, Theorem~\ref{thm:AS} gives the prefix
bound $O(e^{-a\sqrt\lambda})=o(\lambda^{-2})$ with arbitrary
second factor. For half activity, Proposition~\ref{prop:half-import}(i)
gives the required $o(\lambda^{-2})$ under its distance hypothesis.
In either case extend the prescribed prime values from $2Z$ to
$Z^2$ before applying the result: no argument of the target prefix
exceeds $2Z$ for large $Z$. The paired-prime version
\eqref{hyp:log-correlation} is a restriction of either estimate;
elsewhere it remains a sufficient hypothesis; we do not show
that the active density alone implies it.

\paragraph{Sufficiency for the one-frequency collision calculation.}
Fix the outer scale $X$ and the parameters used in the proof of
Proposition~\ref{prop:res-collision-upper}. For a given
$\sqrt X\le u\le X$, subtract the prefix estimates at
$Z=u$ and $Z=2u$. Increasing the fixed exceptional-prime
exponent from $A$ to $A+1$, if necessary, absorbs the bounded
difference between $\log\log Z$ and $\lambda$.
The first prime phase on the high arcs is
$\pm\mathsf t\theta$, the second is its negative, and its
integer distance is at least $\lambda^{-1/4}$.
For both prefixes this exceeds
$\tfrac12\lambda_Z^{-1/4}$ for large $X$. The relevant gaps
satisfy $|b|\le H=\lceil\lambda^2\rceil
\le\lceil2\lambda_Z^2\rceil$.
The first prime prescription extends to $2Z$: the original
range extends to $X^2$, and $2Z\le4X\le X^2$ eventually.
The normalized dyadic correlation is therefore
$o(\lambda^{-2})$ for each gap, uniformly in frequency and
characters. For $b<0$, change variable to $n+b$, interchange
the functions and reverse the first prime phase. Restoring
both original endpoints costs $O(H/u)$ per gap.
After summing over the $O(H)$ gaps, the total high-frequency
cost is
\[
 o(H\lambda^{-2})+O(H^2/u)=o(1).
\]
All low-frequency estimates remain the pointwise estimates
already proved. Thus \eqref{hyp:log-correlation} alone suffices
for the one-frequency pure collision law, its partially active
version, and every fixed finite encoding. The argument for
$f=w^\flat$ in Theorem~\ref{thm:additive-shift}(ii) is identical,
with first prime phase $\theta$ and second phase $-\theta$.
The full dilation bound then gives the natural hitting and
circle laws. The two-frequency nonlinear-shift argument uses
Theorem~\ref{thm:AS} with an arbitrary second factor and is not inferred
from this weaker hypothesis.

\phantomsection\label{par:infinite-collision-criterion}

%% file: sections/carry_certificates.tex
\section{Certificates for the binary carry laws}\label{app:certificates}

This appendix proves the numerical bounds in
Corollary~\ref{cor:bindigits} and the phase separation for $d_4$.
All finite probability calculations below use integers and rational
numbers. The scripts and their results are available at
\url{https://github.com/StefanRinger/erdos-borwein-lambert-digits}.
They implement the stated recurrences: \path{certify_zero_digit.py} treats
the two zero-digit probabilities, and \path{certify_elementary_bounds.py}
checks the rational constants for phase separation.

\subsection{The zero-digit probabilities}

\begin{proposition}[Certified zero-digit probabilities]
\label{prop:zero-digit-certificates}
For the two laws in Corollary~\ref{cor:bindigits}, let
$p_0=\mu([0,1/2))$. Then
\[
 \begin{array}{ll}
 E(2):&0.50754291\le p_0\le0.50754579,\\
 Q_2:&0.5140071734829\le p_0\le0.5140071734830.
 \end{array}
\]
In particular, the first lower bound is strictly greater than $1/2$.
\end{proposition}

\begin{proof}
Write $T=\sum_{j\ge1}Y_j2^{-j}$ for the real series underlying
either circle law. Its independent columns have the rate-one
compound-Poisson jump law $U$ of Corollary~\ref{cor:bindigits};
for $Q_2$, $U=1$. Put $C=\lfloor T\rfloor$. The identity
$T\stackrel d=(Y+T')/2$, with $Y$ independent of $T'$, shows that
the carry law is stationary for
$c\mapsto\lfloor(c+Y)/2\rfloor$. The first fractional bit is
$(\lfloor T'\rfloor+Y)\bmod2$. Every jump is odd, so
$\mathbb E(-1)^Y=e^{-2}$ and
\begin{equation}\label{eq:certificate-parity}
 p_0=\frac12+e^{-2}\left(\mathbb P(C\text{ even})-\frac12\right).
\end{equation}

Here is a finite rational certificate for the divisor law. Let
$M=2^{100}$, $K=511$, and let $[x]_M=\lfloor Mx\rfloor/M$.
Compute lower jump masses $p_u^-$, $1\le u\le K$, as follows.
At each prime $p\le2048$, valuations zero and one together have
mass $1-p^{-2}$ and mark one. A valuation $v\ge2$ has mass
$(p-1)p^{-v-1}$ and mark $\operatorname{odd}(v+1)$.
Round these masses down to the grid $M^{-1}$; stop once a
valuation mass rounds to zero. Multiply the local distributions,
rounding each resulting coefficient down and discarding products
larger than $K$.
For $2048<p\le4{,}000{,}000$, retain only the masses
\[
 a_p=[1-p^{-2}]_M,\qquad b_p=[(p-1)p^{-3}]_M
\]
at marks one and three. Multiply the polynomials $a_p+b_pz$,
retaining degrees $0,\ldots,5$ and rounding each coefficient down
after every multiplication. A degree $k$ represents the mark
$3^k$. Multiply this polynomial into the small-prime law with the
same rounding and cutoff. Finally multiply each mass by
$1-1/4{,}000{,}000$ and round down once more. This last factor is
valid because
\[
 \mathbb P(V_p\le1\text{ for all }p>L)
 \ge1-\sum_{p>L}p^{-2}\ge1-L^{-1}.
\]
All discarded masses remain missing; there is no renormalization.
Every operation has nonnegative coefficients, so the resulting
$p_u^-$ are coefficientwise lower bounds for the full jump law.

Put $a_m(x)=\sum_{j=0}^m(-x)^j/j!$ and compute lower column
masses by
\[
 q_0^-=[a_{49}(1)]_M,\qquad
 q_n^-=\left[\frac1n\sum_{u=1}^n u p_u^-q_{n-u}^-\right]_M
 \quad(1\le n\le K).
\]
The compound-Poisson generating function is
$\exp(-1+\sum_up_uz^u)$, hence the recurrence is positive and
$q_n^-\le\mathbb P(Y=n)$. In particular the constant $-1$
in the exponent is unchanged when jump mass is discarded.
Starting with $r_0(0)=1$ and $r_0(c)=0$ for $c>0$, perform
56 updates
\[
 r_{i+1}(c')=
 \left[\sum_{\substack{0\le c,y\le K\\
                     \lfloor(c+y)/2\rfloor=c'}}
                   r_i(c)q_y^-\right]_M.
\]
These are lower masses for the zero-start carry. Let
$E_- =\sum_{c\text{ even}}r_{56}(c)$ and
$O_- =\sum_{c\text{ odd}}r_{56}(c)$. The integer recurrences give
\begin{align*}
 M E_-&=704478455041235416698122425953,\\
 M O_-&=563146471818847047029768186050.
\end{align*}
Thus $1-E_--O_-$ accounts for all omitted primes, valuations,
mark products, column values and rounding losses in the finite
calculation.

To bound the stationary boundary error, the local sequence
$1,1,3,4,5,\ldots$ majorizes $\operatorname{odd}(v+1)$ and has
geometric expectation
$1+2/p^2+1/[p^2(p-1)]$. Consequently
\[
 \mathbb E C\le\mathbb E T=\mathbb E U
 \le\exp\left(3\sum_{n\ge2}n^{-2}\right)
 \le e^{97/48}<\frac{363}{47}<8.
\]
Here the sum is at most
$1/4+1/9+1/16+\int_4^\infty x^{-2}\,dx=97/144$;
the exponential bound follows from $e<11/4$ and
$e^{1/48}\le48/47$.
Couple a stationary carry and the zero-start carry using the
same true columns. A gap $d$ becomes at most $\lceil d/2\rceil$
at every update. Except on an event of probability at most
$8/2^{24}$, the gap after 24 updates is at most one. A unit
gap survives one further update only for a specified parity
of the next independent column, with probability at most
$q=(1+e^{-2})/2<4/7$. Therefore
\[
 \varepsilon_{56}=8\,2^{-24}+(4/7)^{32},\qquad
 E_--\varepsilon_{56}\le\mathbb P(C\text{ even})
 \le1-O_-+\varepsilon_{56}.
\]
Finally $a_{49}(2)<e^{-2}<a_{49}(2)+2^{50}/50!$.
Insert both endpoints of this interval and both endpoints of
the carry-bias interval into \eqref{eq:certificate-parity} and
take the minimum and maximum. Exact rational comparison gives
the asserted divisor interval, rounded outwards to $10^{-8}$.

For $U=1$ the following smaller exact calculation gives the
narrower stated interval. Set
\[
 a=a_{41}(1)<e^{-1},\quad D=41!\,32!,\quad
 w_k=(41!a)\frac{32!}{k!}\quad(0\le k\le32).
\]
The $w_k$ are integers and $w_k/D$ are lower Poisson masses.
Begin with the integer mass vector $v^{(0)}_c=\ind_{c=0}$,
$0\le c\le32$, and apply 59 updates
\[
 v^{(i+1)}_{c'}=
 \sum_{\substack{0\le c,k\le32\\\lfloor(c+k)/2\rfloor=c'}}
             v^{(i)}_c w_k.
\]
Define the integer
$Z_0=\sum_{c+k\text{ even}}v^{(59)}_cw_k$ and put
\[
 L_{60}=Z_0/D^{60},\qquad
 \Delta_{60}=1-\left(\sum_{k=0}^{32}w_k/D\right)^{60}.
\]
The zero-start probability for 60 columns is between
$L_{60}$ and $L_{60}+\Delta_{60}$. For a coupled gap $2h$
the next gap equals $h$; for a gap $2h+1$ its conditional
mean is at most $h+q\le q(2h+1)$. Since $\mathbb EC\le1$
and $q<57/100$, the stationary error after 59 carry updates
is at most $q^{59}<4(57/100)^{60}=\varepsilon_{60}$.
The 60th column is the final bit test. Thus
\[
 L_{60}-\varepsilon_{60}\le p_0
 \le L_{60}+\Delta_{60}+\varepsilon_{60}.
\]
Exact integer comparison of these two rational endpoints with
$5140071734829/10^{13}$ and $5140071734830/10^{13}$ gives the
unmarked interval. These certificates concern the limiting
laws; the natural-frequency arithmetic interpretation follows from
Corollary~\ref{cor:bindigits}.
\end{proof}

\subsection{A phase difference that survives all carries}

\begin{proposition}[The two phases of $d_4$]
\label{prop:carry-phase-d4}
For the coefficient $d_4$ in base two, the circle laws
$\mu_0$ and $\mu_1$ of \eqref{eq:res-circle-model} satisfy
\begin{equation}\label{eq:d4-finite-separation}
 \frac1{2^{20}}\sum_{k=0}^{2^{20}-1}(-1)^k
 \log\frac{|\widehat\mu_0(k)|}{|\widehat\mu_1(k)|}>\frac15.
\end{equation}
In particular, they are different, and at least one finite
binary word has different natural frequencies on the two
starting-position parities of $\sum_{n\ge1}d_4(n)2^{-n}$.
\end{proposition}

\begin{proof}
Write $f(v)=\binom{v+3}{3}=2^{e(v)}u(v)$ with $u(v)$ odd,
and put $s(v)=(-1)^{e(v)}$. Then $s(0)=s(1)=1$ and $s(2)=-1$.
Let $\pi_{u,a}$ be the natural density of exact mark $u$ and
source phase $a=\varkappa(n)-n\pmod2$, and put $\pi_a=\sum_u\pi_{u,a}$.
Lemma~\ref{lem:res-local-densities} gives these densities.
Independent geometric prime valuations give
\[
 \pi_0-\pi_1=C_2\prod_{p>2}C_p,
 \quad
 C_2=-\sum_{\substack{v\ge1\\s(v)=-1}}2^{-v}\le-\frac14,
 \quad
 C_p=(1-p^{-1})\sum_{v\ge0}s(v)p^{-v}\ge1-\frac2{p^2}.
\]
The factor at two includes the sign of $(-1)^n$: it is negative
at valuation zero and positive at every higher valuation.
Finite prime and valuation cutoffs justify the product, and
the omitted square probabilities are summable. Since
\[
 \sum_{p>2}p^{-2}\le\sum_{j\ge1}(2j+1)^{-2}
 \le\frac19+\int_1^\infty(2x+1)^{-2}\,dx=\frac5{18},
\]
the inequality $\prod_i(1-x_i)\ge1-\sum_ix_i$ yields
$\prod_{p>2}C_p\ge4/9$ and hence $\pi_0-\pi_1\le-1/9$.

An explicit mark moment controls the remaining Fourier tail.
For $x=1/p$ the local expected mark is at most
\[
 A(x)=(1-x)^{-3}-3x(1-x)
     =1+9x^2+10x^3+15x^4+\cdots.
\]
Here $A(1/2)=29/4$, while the nonnegative coefficients show
$A(x)\le1+(123/8)x^2$ for $0\le x\le1/3$.
Independence and monotone convergence therefore imply
\[
 \mathbb EU\le\frac{29}4
       \exp\left(\frac{123}8\sum_{p>2}p^{-2}\right)
 \le\frac{29}4 e^{205/48}<\frac{29}4\,3^5<1762.
\]

Put $F_\psi(k)=\widehat\mu_\psi(k)$. By
\eqref{eq:res-fourier}, all these coefficients are nonzero and
\[
 \log|F_\psi(k)|
 =2\sum_{j\ge1}\sum_{u\text{ odd}}
   \pi_{u,\psi+j\bmod2}
       \left(\cos(2\pi ku/2^j)-1\right).
\]
The exponent is absolutely convergent by the mark moment.
For $R\ge1$ define
$A_{\psi,R}=2^{-R}\sum_{0\le k<2^R}(-1)^k\log|F_\psi(k)|$.
For odd $u$, the alternating average of
$\cos(2\pi ku/2^j)$ equals one at $j=1$ and zero for
$2\le j\le R$, by the finite geometric-sum identity.
For $j>R$, pairing $k=2l$ and $k=2l+1$ bounds its modulus by
$\tfrac12|1-e(u/2^j)|\le\pi u2^{-j}$.
The constant terms cancel, giving
\[
 |A_{\psi,R}-2\pi_{\psi+1\bmod2}|
 \le2\pi\,\mathbb EU\,2^{-R}.
\]
At $R=20$ this implies
\[
 A_{0,20}-A_{1,20}\ge\frac29-4\pi\,\mathbb EU\,2^{-20}
 >\frac29-\frac1{45}=\frac15,
\]
because $\pi<22/7$ and $45\cdot88\cdot1762<7\cdot2^{20}$.
This proves \eqref{eq:d4-finite-separation} for the complete
circle laws, after all carries. Dyadic cylinder intervals
determine a Borel probability measure, so some finite word
has different probabilities under the two laws.
Theorem~\ref{thm:res-digits} identifies them with the indicated
natural frequencies. The argument does not identify the word, and we
do not prove a rate of convergence of the arithmetic frequencies.
\end{proof}

\subsection*{Proof of Corollary~\ref{cor:res-plus-lambert}}
\phantomsection\label{app:proof-plus-lambert}
\begin{proof}
Absolute convergence of the geometric expansions gives
\[
 L_+(2)=\sum_{m\ge1}g_+(m)2^{-m},\qquad
 g_+(2^vq)=(1-v)\tau(q)\quad(q\text{ odd}).
\]
Indeed the coefficient is the number of odd divisors of $m$
minus the number of its even divisors.
Use $\mathsf r=\mathsf t=1$, $S_0=\{2\}$,
$H_2(v)=1-v$, and $G_p(v)=v+1$ at odd primes.
These are pure local factors.  Their exponents are the
two-adic valuations of the nonzero factors, and their unit
marks are the signed odd parts; the factor at $v=1$ is zero.
Their support density is
$\delta=\mathbb P(v_2(n)\ne1)=3/4$.

More explicitly, let $V_p$ be independent with
$\mathbb P(V_p=v)=(1-1/p)p^{-v}$ and put
\[
 U_+=\operatorname{odd}(1-V_2)
             \prod_{p>2}\operatorname{odd}(V_p+1),
 \qquad \operatorname{odd}(0):=0,
\]
where the odd part retains its sign.
Only finitely many factors outside $p=2$ differ from one
almost surely.  The column variable $S_j$ has compound
Poisson rates $\mathbb P(U_+=u)$ for nonzero odd integers
$u$, and the law is
$\{\sum_{j\ge1}S_j2^{-j}\}$.
The total nonzero jump rate is $3/4$.
All nonzero jumps are odd, so
\[
 \mathbb P(S_j\equiv0\pmod2)=\frac{1+e^{-3/2}}2,
 \qquad
 \mathbb P(S_j\equiv1\pmod2)=\frac{1-e^{-3/2}}2.
\]
Both are positive and smaller than one.  Conditioning on
the tail and exposing the low residues in reverse order
therefore gives, for every word $w$ of length $L$,
\[
 \left(\frac{1-e^{-3/2}}2\right)^L
 \le\mu(I_w)\le
 \left(\frac{1+e^{-3/2}}2\right)^L .
\]
The argument is unchanged by negative jumps: integer
congruences determine the residues after every carry.
Theorem~\ref{thm:res-digits} proves the asserted arithmetic
word frequencies and nonnormality.
\end{proof}

\subsection*{Proof of Corollary~\ref{cor:bailey-crandall}}
\phantomsection\label{app:proof-bailey-crandall}
\begin{proof}
Their Theorem~5.5 states equivalence with $2$-normality of $E(2)$.
To identify the empirical law, put
\[
 R_d=\sum_{j>d}(2^j-1)^{-1},\qquad
 t_d=1-(2^d-1)R_d.
\]
For $j=d+r$, $r\ge1$, termwise comparison gives
\[
 (1-2^{-d})2^{-r}
 <\frac{2^d-1}{2^{d+r}-1}<2^{-r}.
\]
Thus $0<t_d<2^{-d}$ and
$x_d=\{2^dE(2)-E(2)-1+t_d\}$.
For a continuous circle test function $F$, uniform continuity gives
$|F(x_d)-F(\{2^dE(2)-E(2)\})|\to0$. Its Ces\`aro mean therefore
tends to zero. The natural digit law gives the stated rotation. The first four summands
of $E(2)$ give $E(2)>3/2$, while
$(2^n-1)^{-1}\le2^{1-n}$, strictly for $n>1$, gives $E(2)<2$.
The rotated half interval is consequently precisely
$[2-E(2),5/2-E(2))\subset(0,1)$, with no wrap at zero.
Atomlessness transfers the limit to its indicator.
Its probability exceeds its length, so equidistribution
fails.
\end{proof}

%% file: sections/two_point_estimate.tex
\section{Two-point correlations at every scale}\label{app:AS}
\begingroup
\newcommand{\asabs}[1]{\left|#1\right|}
\newcommand{\asnorm}[1]{\left\|#1\right\|}

This appendix proves the two-point correlation estimate used in the
counting and fixed-gap results; its averages are natural, not
logarithmic.
We give the progression statement explicitly, since the local
limit at a single gap also uses it. Write $e(t)=\exp(2\pi it)$.
Every multiplicative function below is extended by zero to
nonpositive integers.

\begin{theorem}[The two-point correlation estimate]\label{thm:AS}\label{prop:ordinary-correlation-import}
Fix $A\ge1$, $0<\kappa\le1$ with $\kappa\ne1/2$, and a set of
primes $\mathcal P_0$ such that, for some $B\ge1$,
\[
 \left|\sum_{\substack{p\le y\\p\in\mathcal P_0}}\frac1p
              -\kappa\log\log y\right|\le B
 \qquad(y\ge3).
\]
Let $\lambda=\log\log X$. Suppose that $g_1,g_2$ are
$1$-bounded multiplicative functions and that
\[
 g_1(p)=e(\vartheta\ind_{p\in\mathcal P_0})
       \quad(\lambda^A<p\le X^2),\qquad
 \|\vartheta\|_{\mathbb R/\mathbb Z}
       \ge\tfrac12\lambda^{-1/4}.
\]
There are an absolute constant $C>0$ and a constant $a>0$ depending
only on $\kappa$, for which the
following assertion holds once $X$ is sufficiently large in terms
of $A,\kappa,B$. For every integer $b$, every integer modulus
$1\le W\le\exp(a\sqrt\lambda)$, every pair of distinct integer
shifts $|h_i|\le\exp(a\sqrt\lambda)$, and \emph{every}
$\sqrt X\le u\le X$,
\begin{equation}\label{eq:as-correlation}
 \frac Wu\left|\sum_{\substack{n\in I\\n\equiv b\pmod W}}
       g_1(n+h_1)g_2(n+h_2)\right|
 \le C\exp(-a\sqrt\lambda),
 \qquad I=(0,u]\ \text{or}\ (u,2u].
\end{equation}
In particular, the same assertion holds, pointwise in
$u\in[\sqrt X,X]$, for \emph{every progression of modulus
$W\le\lambda^{25}$ and every residue class $b$}; the shift
range in \eqref{eq:as-correlation} remains available.
The estimate is uniform in the second factor and in all allowed
values at exceptional primes and at higher prime powers.
For $I=(0,X]$, the prime prescription need only hold through $2X$.
In the fully active case $\mathcal P_0$ is the set of all primes,
and $a$ is absolute as well.
\end{theorem}

The polynomial-modulus assertion follows from
$25\log\lambda\le a\sqrt\lambda$ for sufficiently large $X$.
There is no exceptional set of values of $u$. The threshold may be
ineffective because the proof uses Siegel--Walfisz. The correlation
estimate itself has a rate; the subsequent limit passages
in the digit laws do not give an effective rate.

\paragraph{Sources and precise dependencies.}
The graph construction and the combinatorial proof are due to
OpenAI \cite[Part~I]{OAI007}, an unrefereed manuscript. Its
fixed-parameter statements alone do not supply the uniform
statement above. Part~II proves two-point correlation estimates for two fixed
$1$-bounded multiplicative functions, one of which satisfies
\cite[(1.2)]{OAI007}, at fixed distinct shifts;
Part~III extends them to fixed progressions
\cite[Theorem~1.2 and Proposition~18.4]{OAI007},
without a rate or uniformity in scale-dependent data. We reproduce
the Part~I arguments with a free auxiliary scale, truncated supplies,
complex edge phases and directed tests. The additional output is
\eqref{eq:as-correlation}, uniform down to frequency
$\lambda^{-1/4}/2$ and in all allowed local values, moduli and shifts,
and the distance criterion of Proposition~\ref{prop:AS-distance}.
For precise attribution, the parts of that argument used here are
as follows:
\begin{itemize}[leftmargin=*]
\item The prime supplies, retained mass and centering come from
\cite[(2.1)--(2.7), Lemma~2.2 and Lemma~4.1]{OAI007}.
\item The finite residue comparison comes from
\cite[Lemma~3.1 and Corollaries~3.2--3.3]{OAI007}.
\item The sieve and short-Fourier step, anti-concentration and
edge deletion come from \cite[Lemmas~4.2, 4.4--4.6]{OAI007}.
The short-interval theorem used there as Theorem~4.3 is supplied
here directly by the corrected result of Matom\"aki,
Radziwi{\l}{\l} and Tao specified below.
\item The prohibited words, moment expansion and exceptional-word
bounds come from \cite[Definition~5.1, Lemmas~5.2--5.3,
Theorem~5.4, Lemmas~5.5--5.6 and Lemmas~6.1--6.5]{OAI007}.
\item The universal forest and the sum over padding values come
from \cite[Lemmas~7.1--7.3 and the assembly on pp.~37--38]{OAI007}.
\item The norm transfer, block averaging and final parameter
choice come from \cite[Lemmas~8.1--8.2, Propositions~8.3--8.4
and (8.14)--(8.15)]{OAI007}.
\end{itemize}
All bounds from this list that enter the proof are stated and
proved below. No assertion from Parts~II or~III of that manuscript
is used. The remaining analytic and circuit inputs are
Koukoulopoulos \cite[Theorem~12.1]{Kouk19} for the prime number
theorem in the fixed classes modulo five; Braverman
\cite[Corollary~2 of the short author's version]{Braverman10}
for bounded-depth circuits; Matom\"aki--Radziwi{\l}{\l}--Tao
\cite[Theorem~1.7, corrected version~3]{MRT15} for short Fourier
sums; Tao \cite[Exercise~64]{TaoSW14} for Siegel--Walfisz; and
Khale \cite[Theorem~1.1]{Khale24} for the high-twist zero-free
region. The last two inputs are used only in
Lemma~\ref{as:twists}. The proof of the distance criterion itself
needs none of the density or constant-prime-phase assumptions.

Throughout the proof, $\ell$ denotes the progression modulus
called $W$ in Theorem~\ref{thm:AS}. The distinct symbol
$\mathcal W$ denotes an absolute graph parameter. For a set
$\mathcal S$ of primes put
$\omega_{\mathcal S}(n)=\#\{p\in\mathcal S:p\mid n\}$.

\subsection{The parametric correlation estimate}\label{as:parameters}
\begin{proposition}[Parametric correlation estimate]\label{as:parametric}
Use an absolute $A_0\ge1000$, chosen in the residue comparison, and an absolute $\mathcal W\ge10$, chosen after the graph constants. For $L$ above an absolute threshold, $L^{A_0}\le\log x$, put
\[
 \delta=1/200,\quad \tau=\delta/(6\mathcal W),\quad J=\lfloor\tau\log L\rfloor,\quad
 Y_i=L^{1-\delta}e^{6{\mathcal W}i},\;\; H_0=e^{Y_0},\;\;
 \eta=e^{-J},\;\; K=e^{4J}.
\]
Assume that $h,\ell$ are integers with $1\le h,\ell\le L^{1/100}$ and $b\in\mathbb Z$. Define
\[
 {\mathcal P}_i=\{p\equiv1\bmod5:Y_{i-1}\le\log p<Y_i\},\quad
 \mathcal P=\bigcup_{i=1}^J{\mathcal P}_i,\qquad
 \mathcal Q=\{L<p\le e^L:p\not\equiv1\bmod5\}.
\]
All letters $p$ in these sets denote primes. They are coprime to $h\ell$ (neither factor reaches $L$). Let $f_-,f_+$ be 1-bounded multiplicative functions with
$f_\pm(p^v)=f_\pm(p)^v$, $|f_\pm(p)|=1$ on these supplies. Write $f$ for either one fixed choice of the two. Assume for integers $D$ with $H_0/2\le D\le e^{2L}$ and $xe^{-\eta}\le Y\le xe^{2L}$ that
\begin{equation}\label{eq:as-SI}
 \sup_{\alpha}\sum_{1\le v\le Y}
 \asabs{\sum_{m=1}^D f(v+m)e(\alpha m)}
 \le B_0 YD L^{-4/5},\qquad B_0\ge1 .
\end{equation}
It suffices to impose this on the nonempty pieces in the centering proof. Then
\begin{equation}\label{eq:as-parametric}
 |F(x)|=\asabs{x^{-1}\sum_{\substack{1\le n\le x\\n\equiv b\pmod\ell}}
                 f_-(n)f_+(n+h)}
 \ll (1+B_0)e^{-J}\ll (1+B_0)L^{-\tau}.
\end{equation}
All implicit constants are absolute. If the functions vanish identically the conclusion is immediate.
\end{proposition}

The proof is completed in Section~\ref{as:assembly}.

\subsection{Prime supplies and finite sampling}\label{as:supplies}
\begin{lemma}[Supplies and retained mass]\label{as:mass}
Put $V_i=\sum_{{\mathcal P}_i}1/p$, $V_*=\prod_i V_i$. Let $\mathcal D$ consist of products $d$ of one prime per column, and $Q$ of all squarefree products $q$ from $\mathcal Q$, including 1. Set
\[
 u(q)=4^{\omega(q)},\quad S=\prod_{p\in\mathcal Q}(1+4/p),\quad
 w(n)=5^{\omega_{\mathcal Q}(n)}=\sum_{q\in Q,\,q\mid n}u(q).
\]
For integers $0\le j\eta\le100L$ take bins
\[
 \mathcal S_j=\{(d,q)\in\mathcal D\times Q:\omega(q)\le100\log L,\ 
      j\eta\le\log(dq)<(j+1)\eta\},\quad T_j=xe^{j\eta}.
\]
Then $\mathcal W\le V_i\le2\mathcal W$, $\log d<2L$ and
$SV_*/2\le S_0:=\sum_{j,(d,q)\in \mathcal S_j}u(q)/(dq)\le SV_*$
(the scalar $S_0$ is distinct from the bin $\mathcal S_0$).
\end{lemma}

\begin{proof}
The fixed-modulus prime number theorem \cite[Theorem~12.1]{Kouk19} gives weighted prime counts $\alpha y+O(ye^{-c\sqrt{\log y}})$ with $\alpha=1/4,3/4$ for the two complementary selections before truncation. Partial summation against $1/(y\log y)$ gives $V_i=\frac14\log(Y_i/Y_{i-1})+o(1)=3\mathcal W/2+o(1)$ uniformly, since the integrated error above $H_0$ tends to zero. The sum of the $Y_i$ for $i\ge1$ is at most $L/(1-e^{-6\mathcal W})$. Under $u(q)/(qS)$ each padding prime is independently present with probability $4/(p+4)$. Bounding by all complementary primes, partial summation with $1/y$ and with $1/(y\log y)$ gives $\E\log q\le4L$, $\E\omega(q)\le4\log L$. The probability of exceeding either $98L$ or $100\log L$, respectively, is at most $4/98+4/100<1/2$. All surviving choices work with every $d$. Summation with weights $1/d$ gives both bounds.
\end{proof}

\begin{lemma}[Finite sampling]\label{as:sampling}
In the product law take independent uniform residues modulo each selected prime and modulo $\ell$ (omit 1). Every translate uses the same residues shifted by the specified integer. For arbitrary prime subsets of $[2,e^L]$ coprime to $\ell\le e^L$, a Boolean AND--OR--NOT circuit of depth $\le20$ and size $\le e^{L^6}$ in residue equalities has expectations differing by $\le e^{-L^{10}}$ under this law and a uniform origin in any integer interval of length $N\ge e^{L^{A_0}/2}$. Scalar expansions of total absolute coefficient sum at most $e^{O(L^5)}$ have aggregate error $\le e^{-L^9}$ (for a fixed absolute constant in the exponent). At every translate the integer mean of $w\ind_{\omega_{\mathcal Q}\le400\log L}$ is $\le2S$.
\end{lemma}

\begin{proof}
Encode a residue $R_s$ by the first $\lceil L^{15}\rceil$ bits of $(R_s+U_s)/s$ with independent uniform jitters on $[0,1)$. In the product law the bits are independent fair bits. Under either law the union probability of ambiguous decoding is at most $2^{1-\lceil L^{15}\rceil}(\ell+\sum p)\le e^{3L}2^{-\lceil L^{15}\rceil}$. Fix a decoding on boundary cells. Truth-table substitution gives depth $\le22$ and size $\le e^{L^{17}}$. There are at most $e^{2L}$ bits. By CRT any $t$ of them have variation distance from uniform at most $\ell e^{tL}/N$ since a full residue class count differs from $N$ divided by the product modulus by at most one. Jitter and projection contract variation distance.
Choose $t=\lceil L^{C_1}\rceil$ with $C_1$ large enough for Braverman's theorem \cite[Corollary~2]{Braverman10} at depth 22, size $e^{L^{17}}$, error $\epsilon=e^{-L^{11}}$. Choose $A_0>\max(1000,C_1+20)$. For the integer bit density $v$ relative to uniform, the sum of absolute nonconstant Walsh coefficients of order $\le t$ is at most $2(t+1)e^{2Lt}\ell e^{tL}/N\le\epsilon$. Let $H$ be the sum of those Walsh terms. Then $(v-H+\epsilon)/(1+\epsilon)$ is a nonnegative probability density with uniform marginals through order $t$ by Fourier inversion. Its variation distance from $v$ is $\le3\epsilon/2$ by the triangle inequality. That theorem and both decoding errors prove the circuit bound. Sum errors with absolute coefficients. Finally the exact sets of $\le400\log L$ active padding primes number $\exp(O(L\log L))$, each specified by one conjunction of presences and absences. Their weights are polynomial in $L$. The product mean is at most $\E w=S$, proving the last assertion.
\end{proof}

\subsection{Dilation and the one-sided Fourier input}\label{as:dilation}
\begin{lemma}[Weighted rough shifts]\label{as:rough}
Let $\mathcal Z\subset[D,2D)\cap\mathbb Z$ have no prime factors $\le\exp(L^{0.99})$ in any member, $D,Y$ as in \eqref{eq:as-SI}, $|c_z|\le1$, and fix a residue $b_0$. Assume all $z$ have the same residue modulo $\ell$ if the good function is $f_+$. Then
\[
 \asabs{\frac1Y\sum_{v\le Y,\,v\ge1}\sum_{z\in\mathcal Z}
 \frac{c_z}{z}\ind_{v\equiv b_0\,(\ell)} f_-(v)f_+(v+hz)}
 \ll (1+B_0)(1+h)L^{-21/20}.
\]
\end{lemma}

\begin{proof}
If the good factor is uppermost substitute $v'=v+hz$ and restore the prefix $1\le v'\le Y$, extending the other function by zero outside the positive integers. The new residue $b_0+hz$ is constant. The cost is $O(hD/Y)$ since $\sum_{D\le z<2D}1/z\ll1$. We thus have a good first factor $f$, a bounded second factor $g$, a fixed residue $b'$ and shift $s z$ with $s=\pm h$.

For $B(t)=\sum c_z e(szt)/z$, the sieve estimate underlying \cite[Lemma~4.2]{OAI007}, proved below, gives $\|B\|_\infty\ll L^{-0.99}$ by its count and $\int_0^1|B|^4\ll D^{-1}L^{-3.96}$ by its additive energy count. Indeed after orthogonality the equality is $z_1+z_2=z_3+z_4$, and the weights only decrease the absolute majorant. To recall the counts, sieve the single coordinate, or the three coordinates and their form $z_1+z_2-z_3$, by primes through $y=e^{L^{0.99}}$. For $m=1,4$ forbidden density is $m/p+O(p^{-2})<1$ by pairwise independence of the forms and the all-ones example. Even Bonferroni order $r=2\lceil500\log L\rceil$ gives boundary error $\ll D^{-1}\exp(O(L^{0.99}\log L))$ by CRT (modulus $\le y^r$, discrepancy $O(y^r/D)$ per term, $\le(1+y)^{r+1}$ terms). The next symmetric sum is at most $(5e\log L/(r+1))^{r+1}$. The full avoidance product is $O((\log y)^{-m})$ by the prime harmonic estimate. Multiplying by $D$ or $D^3$ gives the two counts.

Translate the whole summand by $1\le m\le D$ and average, at cost $O(D/Y)$. Orthogonality writes the result as
\[
 \frac1{YD}\sum_{1\le v\le Y}\int_0^1 B(t)F_v(t)G_v(t)\,dt,
\]
where $F_v=\sum_{m=1}^D f(v+m)\ind_{v+m\equiv b'\,(\ell)}e(tm)$ and $G_v=\sum_a g(v+a)e(-ta)$ on an integer interval containing all $a=m+sz$ of length $\le(2h+1)D$ (use $1-2hD\le a\le D$ for negative shifts). Expansion of the progression test into $\ell$ additive characters with absolute coefficient sum one gives $\sum_v|F_v(t)|\le B_0YD L^{-0.8}$ at each $t$. On $|B|\le L^{-1.05}$, Parseval and Cauchy--Schwarz cost at most $\sqrt{2h+1}L^{-1.05}$. The complement has measure $\ll D^{-1}L^{0.24}$. There use the supremum bound for $B$, $|G_v|\le(2h+1)D$ and the preceding bound summed over $v$. The cost is $\ll B_0(2h+1)L^{0.24-0.99-0.8}$. Both endpoint errors are negligible since $\log Y\ge L^{A_0}-1$.
\end{proof}

\begin{lemma}[Weighted centering]\label{as:centering}
Write $\zeta(m)=\overline{f_-(m)f_+(m)}$ on supply products and $a_d(n)=\prod_{p\mid d}(\ind_{p\mid n}-1/p)$, a signed real quantity. Define
\[
 C_j=\frac1{T_j}\sum_{1\le n\le T_j}\sum_{(d,q)\in \mathcal S_j}
 \zeta(qd)u(q)\ind_{q\mid n}\ind_{n\equiv bqd\,(\ell)}
 a_d(n) f_-(n)f_+(n+hqd).
\]
Then
\[
 \asabs{\sum_j C_j-S_0 F(x)}
 \ll SV_*\big(\eta+x^{-1}+(1+B_0)\ell(1+h)2^J\eta^{-1}L^{-1/20}\big).
\]
Here $F$ denotes the complex normalized prefix inside \eqref{eq:as-parametric}.
\end{lemma}

\begin{proof}
For every supply product $t$ and every positive $m$, even when $t$ and $m$ share factors, $f_\pm(tm)=f_\pm(t)f_\pm(m)$ by the local power rule and prime factorization. Keeping all indicators forces $n=qdm$. Since $qd$ is a unit modulo $\ell$ the class becomes $b$. The multiplier is $\zeta(qd)f_-(qd)f_+(qd)=1$. We get $u(q)F(T_j/(qd))/(qd)$, whose argument lies in $(xe^{-\eta},x]$. Changing the cutoff and normalization costs $O(\eta+x^{-1})$ in $F$ by boundedness.

Otherwise let $I\ne\varnothing$ be the columns contributing $-1/p$, $z$ their product, $d'=d/z$. For fixed $j,q,d'$ substitute $n=qd'v$. The residue is $bz$, the shift is $hz$, the phase reduces to $\zeta(z)$ and the outer scalar is $(-1)^{|I|}u(q)/(qd')$. The normalized inner sum is the preceding lemma with $Y=T_j/(qd')$ and $c_z=\zeta(z)$, after splitting by at most $\ell$ residues and two powers-of-two intervals. Indeed $xe^{-\eta}z<Y\le xz$, $H_0\le z\le e^{2L}$ and the logarithmic width is $<\log2$. Factorization precludes repeated $z$. For each $I,j$ the scalar absolute weights sum to at most $S\prod_{i\notin I}V_i\le SV_*$. There are $O(L/\eta)$ bins and $<2^J$ choices of $I$. This proves the estimate. For reciprocal pairs every $\zeta$ equals one.
\end{proof}

\subsection{Truncation and deletion}\label{as:truncation}
\begin{lemma}[Anti-concentration after truncation]\label{as:anticoncentration}
Let $\rho_j(n,d)$ be the sum of $u(q)/w(n)$ over all $q\in Q$ dividing $n$ with $\log(qd)$ in bin $j$, without a degree restriction. Tilt the product law at one site by $w/S$, writing $\E^*$ for expectation. Uniformly in $d$,
\[
 \E^*\sum_j\rho_j(n,d)^2\ll L^{-1}.
\]
\end{lemma}

\begin{proof}
In the tilted law each prime is independently available with probability $5/(p+4)$. Draw two divisors independently given availability, including each available prime with probability $4/5$. Their log-ratio $Z$ has characteristic function
\[
 \varphi(t)=\prod_{p\in\mathcal Q}\left(1-\frac8{5(p+4)}(1-\cos(t\log p))\right).
\]
Indeed each signed nonzero contribution has probability $4/[5(p+4)]$. Factors are nonnegative and the change from $p+4$ to $p$ in the exponential upper bound costs $O(\sum p^{-2})$ in the exponent. For $|t|\le2$ partial summation gives
\[
 \sum_{p\in\mathcal Q}\frac{1-\cos(t\log p)}p
 =\frac34\int_{\log L}^L\frac{1-\cos(ty)}y\,dy+O(1)
 =\frac34\log\frac{1+L|t|}{1+|t|\log L}+O(1).
\]
The derivative of $(1-\cos(t\log y))/(y\log y)$ is $O(1/(y^2\log y))$ uniformly. Against the fixed-modulus PNT remainder it is integrable, and both endpoint errors are bounded. The primitive from 0 to $v$ of $(1-\cos s)/s$ is $\log(1+v)+O(1)$ by Taylor's bound below 1 and integration by parts above it. Thus
\[
 0\le\varphi(t)\ll(1+L|t|)^{-6/5}+(\log L/L)^{6/5}.
\]
Integration over $[-2,2]$ gives $O(L^{-1})$ since $(\log L)^6\le L$ eventually. Same-bin membership implies $|Z|\le1$. The majorant $(\sin Z/Z)^2/\sin^2 1$ for this event equals $(4\sin^2 1)^{-1}\int_{-2}^2(2-|t|)e^{itZ}\,dt$. Taking expectations proves the assertion. This calculation retains the lower endpoint inside the frequency integral.
\end{proof}

\begin{lemma}[Deletion estimate]\label{as:deletion}
Let $\sigma_j$ indicate survival of a translation-covariant residue deletion of probability $\le\exp(-L^{1-\delta}/2)$ and circuit depth and size $\le6,e^{L^3}$. Put
\[
 t_j(n,d)=\ind_{\omega_{\mathcal Q}(n)\le400\log L}\ind_{\rho_j(n,d)\le K/L}\sigma_j(n),
 \qquad \chi_j=t_j\ind_{\omega_{\mathcal P}\le6{\mathcal W}J}.
\]
Insert $\chi_j$ at both endpoints in $C_j$ to obtain $C_j^\circ$. Then
\[
 (SV_*)^{-1}\sum_j|C_j-C_j^\circ|
 \ll 2^J(K^{-1}+L^{-100}+e^{-2{\mathcal W}J})+e^{-L^{0.9}} .
\]
\end{lemma}

\begin{proof}
Drop the progression, phases and functions in absolute value. Use $a_d^+=\prod_{p\mid d}(\ind_{p\mid n}+1/p)$ instead of $|a_d|$. For each numerical edge the product law is translation invariant and the $q,d$ divisibilities agree at both ends. Charge either end by the lower-end cost. The product mean of $a_d^+$ is $2^J/d$, independently of padding. Summing padding at a site costs $\le w$ over all bins, and $\le w\rho_j$ in one bin. Under the tilt the mean degree is at most $4\log L$ by the complementary prime sum. Exponential Markov at exponent one gives tail $\le L^{-400+4(e-1)}$. The excessive bin mass costs at most $(L/K)\E^*\sum_j\rho_j^2\ll1/K$. Under the separate tilt by $da_d^+/2^J$ the selected tuple contributes at most $J$ primes, other tuple primes still have total mean $\le2{\mathcal W}J$. The degree failure costs $\le\exp(-6{\mathcal W}J+J+2(e-1){\mathcal W}J)\le e^{-2{\mathcal W}J}$. Sum $1/d$ to obtain the three displayed terms.

In one bin the unrestricted positive row sum is at most $w\prod_i(\omega_{{\mathcal P}_i}+V_i)$. Its second moment is at most $\prod_{\mathcal Q}(1+24/p)\prod_i(4V_i^2+V_i)\le L^{O(1)}$ by independence and $J\log(18\mathcal W^2)=O(\log L)$. Cauchy--Schwarz with the deletion probability, even summed over bins, gives $O(e^{-L^{0.9}})$.

For integer origins compare the actual positive failure tests before these enlargements. A degree excess is an OR of conjunctions over subsets of the threshold size plus one (integer parts understood). Test excessive bin mass only at low padding degree by enumerating exact active sets as in Lemma~\ref{as:sampling}. The rare test is given. Intersect with the $q$-tests and one of $2^J$ terms from $a_d^+$. Depth is at most 10, size $\le e^{L^4}$. Offsets are unrestricted. There are at most $e^{101L}$ pairs over all bins by disjoint prime supports and the bound on $dq$, and $u(q)\le L^{100\log4}$. The total coefficient mass including state expansions is $\le e^{O(L^4)}$. Comparison at $\lfloor T_j\rfloor\ge e^{L^{A_0}/2}$ costs $\le e^{-L^9}$ in aggregate, and the floor correction costs $\le x^{-1}e^{O(L^4)}$. This proves the claim.
\end{proof}

\subsection{The graph moment with arbitrary edge phases}\label{as:moments}
\begin{lemma}[Graph moment]\label{as:graph}
Fix a bin and put $s=\lfloor L^{1/10}\rfloor$, $k=\lfloor L\rfloor$, $M=\lceil e^{103L}\rceil$. A step is $D_i=\pm hq_id_i$ from this bin. A path is positive if $q_id_i$ divides the departure of each step. A forward prohibited word of length $3\le m\le s$ has adjacent tuples unequal, the occurrences of each tuple prime an interval, and
\[
 p\mid\sum_{i=a}^m D_i,\qquad 1<a<m,\quad p\mid d_1,\quad p\nmid d_m
\]
for some $p,a$. Minimality excludes any shorter contiguous prohibited subword in either orientation. Delete every start of a positive minimal forward prohibited word (a witness). This satisfies the deletion hypotheses of Lemma~\ref{as:deletion}.

On a block of $M$ consecutive sites let $U_d$ be strictly upper triangular, with entries on eligible increasing edges $n'=n+hqd$ given by
\[
 \xi_{d,q}\frac{Lu(q)t_j(n,d)t_j(n',d)}{\sqrt{w(n)w(n')}}
 \ind_{q\mid n}\ind_{n\equiv bqd\,(\ell)}a_d(n)
\]
and zero elsewhere. Here $|\xi_{d,q}|\le1$ are arbitrary fixed numerical scalars, independent of the origin and residue draws. Set $B_d=U_d+U_d^*$, $H_{d,d'}=\ind_{d\ne d'}B_{d'}$. For either the product law or integer origins as in Lemma~\ref{as:sampling},
\[
 \E\|H^k\|_{\rm HS}^2\le [K(C_2\sqrt \mathcal W)^J]^{2k}
\]
with absolute $C_2$ chosen before $\mathcal W$ (the threshold on $L$ may depend on $\mathcal W$).
\end{lemma}

\begin{proof}
The following five steps constitute the proof. We give the counting details because the original theorem is stated only for real matrices, the original supplies and fixed $h,\ell$.

\paragraph{Reciprocal enumeration and witnesses.}
For $R\le4L$ steps there are $O(R\log L)$ prime slots. Their equality partition, orientations and polynomially many choices per slot cost $\exp(O(R\log^2 L))$, by the bound $n^n$ on partitions. One reciprocal per distinct label and the per-step factors $Lu(q)$ fit in the same bound since each harmonic mass is $O(\log L)$. If a tuple prime $z$ is constrained by $az+c=0\bmod p$ with $p\ge H_0$ another tuple prime, $p\nmid a$, and $a,c,p$ independent of $z$, its reciprocal sum is at most $(1+L)/H_0$ by summing over all integers in one progression in $[H_0,e^L]$ (first term plus integral). For triangular constraints sum the selected variables in reverse order, retaining the unit test at each summation. Later variables must be absent from earlier constraints, including their moduli.

Positivity costs at most one reciprocal for each distinct prime by independence. In a prohibited word a column changes on the last step. Its new prime occurs only there. Its coefficient in the prohibited suffix is a unit modulo the controlling $p$, since $p\nmid hq_md_m$. Enumeration, including the choice of suffix and control, costs $\exp(O(s\log^2 L))(1+L)/H_0\le e^{-L^{1-\delta}/2}$. The witness test is the OR over $\exp(O(sL))$ numerical words of conjunctions of $O(s\log L)$ divisibilities. Minimality is numerical. Translation changes only the tested residues.

\paragraph{The two paths and integration.}
Expand an entry of $H^k$ times its complex conjugate, then sum over endpoints and copy indices. Reverse the second path. Since $B_d(n',n)=\overline{B_d(n,n')}$ the result is a closed word of $2k$ steps with unequal adjacent tuples within each half. Imposing the exact joins gives a subset of such words. External indices cost at most $M|\mathcal D|^2\le e^{108L}$, with no further copy choice inside the word. For a fixed numerical word the new multiplier is the product of $\xi_{d_i,q_i}$ on increasing steps and their conjugates on decreasing steps. It is a scalar of modulus at most one even when the two halves do not retrace each other. It factors out of \emph{both} expectations.

Compare the signed word expansion before bounding its terms. At each departure enumerate the exact low padding-degree sets, costing $\exp(O(kL\log L))$ jointly. All denominators and padding cuts are now scalars. Expand the $\le2kJ$ centered factors with signs, preserving the survival predicates. Each event is a conjunction of residue tests, exact states and complements of depth-two witness tests, of depth $\le20$, size $\le e^{L^6}$. Each step costs at most $Lu(q)$ in scalar magnitude before the centered expansion. There are at most $(2e^{101L})^{2k}$ numerical words. With the external indices, the absolute coefficient sum is $\le\exp(O(L^2\log L))$. Lemma~\ref{as:sampling} therefore costs $\le e^{-L^9}$ in aggregate. We now bound the sum of absolute product-law word expectations, dropping the scalar phase only outside each expectation.

Write $n_i=n_1+\sum_{a<i}D_a$. After removing the phase, the integrand is
\[
 R G\prod_i a_{d_i}(n_i),\qquad G=\prod_i\sigma_j(n_i).
\]
Here $R\ge0$ consists of $\prod_i Lu(q_i)\ind_{q_i\mid n_i}/w(n_i)$ times the padding cuts at both ends, block restrictions and progression tests at the \emph{lower} endpoints. Closure pairs the square roots with multiplicity. Centered factors and the edge divisibility agree at both ends. $R$ does not depend on tuple residue draws. No tuple-degree cut has been inserted.

Call a tuple label used once a singleton, and let $S_1$ count them. Expand each nonsingleton occurrence into a lit indicator or an unlit scalar $-1/p$. Write $U$ for the total number unlit. Inconsistent lit tests contribute zero. In a common residue draw force all lit nonsingleton coordinates to the required residues. For a subset of singletons force just those singleton coordinates as well, leaving the rest as drawn. Let $\Delta G$ be the alternating sum of $G$ on these hybrids (sign $(-1)^{\#\text{unforced singletons}}$). For each designation the absolute expectation is bounded by
\[
 b_{\rm lit}\E(R|\Delta G|),\qquad
 b_{\rm lit}=\prod_{\rm singleton}p^{-1}
 \prod_{\rm nonsingleton}p^{-\#\mathrm{unlit}(p)-\ind_{\#\mathrm{lit}(p)>0}}.
\]
Indeed integration against $\ind_{Z=a}-1/p$ gives $p^{-1}\E(F(a)-F(Z))$ on a uniform coordinate. Apply this successively, forcing consistent lit tests once per prime. In particular $|\Delta G|\le2^{S_1}$. Dropping all but the padding divisibilities in $R$ apart from factors $Lu(q_i)$ costs at most the crude $\exp(O(L\log^2 L))$ after enumeration since each distinct padding prime supplies one reciprocal. This includes designations, $2^{S_1}$ and external indices.

\paragraph{Two exceptional classes.}
If $U>L^{1/50}$ there are at least $U/2$ extra reciprocal powers beyond one per distinct label (an entirely unlit label has multiplicity at least two). Thus $H_0^{-U/2}$ beats the crude count.

Fix one column, its partition into labels $z$, all other column values, signs and paddings. At slot $a$ write $t_a=D_a/p_{z_a}$ and $v(i)=\sum_{a<i}t_a e_{z_a}$ in the real coordinate space of labels. The coefficients are independent of this column's prime values. For two lit occurrences $i,i'$ of $z$ use the pair $(e_z,v(i)-v(i'))$. If $r=\lfloor L^{1/50}\rfloor$ pairs have all $2r$ vectors independent, the differences have rank $r$ after deleting the distinct control columns. Fix an invertible real $r$-column minor $B'$ in the remaining columns and all other variables. Lit consistency requires
\[
 c_i\mid (B'y+f(c))_i\qquad(1\le i\le r)
\]
for control primes $c_i$ and minor primes $y_i$. The minor is integral. Enlarge by allowing numerical coincidences, keeping one reciprocal per abstract label, and remove bin and closure constraints. The normalized coordinates now have independent laws proportional to $1/p$, maximum atom $\alpha\le H_0^{-1}$. The padding values are still $\le e^{100L+1}$ and all other column products $\le e^{2L}$. Hence $\|B'(y-y')\|_\infty\le2kh e^{103L+1}\le e^{106L}$ for any second draw $y'$.

Square the probability by Cauchy--Schwarz conditional on $c$ and subtract the two systems to bound that square by the probability that $c_i$ divides each corresponding difference. Any $a$ prescribed difference coordinates vanish with probability at most $\alpha^a$, by solving a nonsingular $a$-minor conditional on remaining variables and $y'$. For nonzero differences the corresponding control succeeds with probability $\le O(L)\alpha$ since there are at most $106L/\log 2$ distinct prime divisors. Sum over exact zero sets. The original probability is $\le[(1+O(L))\alpha]^{r/2}$. Restoring harmonic masses, the choices of column, pairs and minor cost $\le J(2k)^{O(r)}$. The gain $\exp(-\tfrac12 r L^{0.995}+O(r\log L))$ beats the crude count.

\paragraph{Many singletons.}
Suppose $S_1>L^{1/4}$ and $\Delta G\ne0$. Expand $G$ formally as a product of $1-I_w$ over all witness tests at main departures. Some subfamily has nonzero mixed difference. It covers every singleton (otherwise one difference vanishes) and all its witnesses are positive in one hybrid. Take a minimal subcover there. Each member has a private singleton, and there are at least $S_1/(sJ)>T=\lfloor L^{1/12}\rfloor$ members. Keep $T$ and mark a private singleton in each. Combined length is $\le2k+sT\le4L$. No count of the initial subfamilies or hybrids is needed.

Here are the details ensuring triangular elimination. In a minimal witness with steps $E_1,\ldots,E_m$, call a tuple label $x$ active if some contiguous step sum is divisible by a tuple prime $c$ of this witness but its subsum of steps containing $x$ is nonzero modulo $c$. This makes the coefficient of $x$ a unit. Every label $y$ is active or has nonzero contribution modulo an active $z$ to the prefix before a step carrying $z$. To see this, a label $z$ entering on the last step is active by the prohibited suffix, as are all last-step-only labels. If $y$ occurs earlier, let $[a,b]$ be its range before the last step. Unless its sum there is zero modulo $z$ we are done. Otherwise $b>a$ since no earlier step is divisible by $z$. Reversing steps $a$ through $m$ gives a prohibition controlled by $z$ with suffix $b$ through $a$, so minimality forces $a=1$. A label $z'$ newly entering on step 2 contributes to the sum on $[1,b]$ through $[2,b']$ for some $b'\le b$. A zero contribution modulo $z$ would force $b'>2$ and the shorter reverse prohibition from $m$ down to 2. Thus $z'$ is active and $y$ contributes $E_1\ne0\bmod z'$ before step 2.

Order witnesses by main attachment index $a_j$. If at least $T/8$ witnesses have an active label absent from all earlier witnesses, select one each and use the internal activity relations. They are triangular in that order. The same holds in reverse order. Otherwise more than $3T/4$ witnesses have every active label in both an earlier and a later witness. Their private singleton $y_j$ is inactive. Take the active $z_j$ and prefix provided above. If the main position of $y_j$ is $\ge a_j$, compare this departure using $z_j$ with one using $z_j$ in an earlier witness $i$. Positivity in the common hybrid forces $z_j$ to divide the difference of the two departures, namely the main segment $[a_i,a_j)$ plus the difference of witness prefixes. Only the current prefix contains $y_j$, with unit coefficient. In this group every later selected singleton is absent from the prefixes by privacy and from the main segment by its position. The control is shared, hence cannot be private. If the main position is $<a_j$, use a later partner and order this group by decreasing attachment. The main segment now begins at $a_j$, so again neither the current nor any later selected variable in this order occurs there. Ties work with empty segments. Use the larger group.

In every case at least $\lfloor T/8\rfloor$ triangular relations are available. Record the witnesses, partner and slot indices, controlling labels, intervals and order, with at most polynomial choices per slot besides the equality partition. Retain the unit tests. Main tuple reciprocals already occur in $b_{\rm lit}$. Each new tuple label and every padding label has a required residue in the original environment, unchanged by hybrid overwrites. Dropping other conditions costs at most one reciprocal per such label in probability. Use a union bound over the recorded witnesses, then eliminate in reverse order. The bound is
\[
 \exp(O(L\log^2 L))\left((1+L)/H_0\right)^{\lfloor T/8\rfloor}=o(1).
\]

\paragraph{The universal forest and the final sum.}
A nonzero integrand admits a hybrid with $G=1$. All steps with only lit nonsingletons are positive there. There are at most $S_1+U$ other positions. Split each half's maximal perfect stretches into pieces of length $s$ and shorter end pieces, at most $B'\ll1+k/s+S_1+U$ pieces altogether. No tuple label in a piece can return after a gap. Indeed take a shortest gap across columns, from $i$ to $i'$ with an intervening absence of $p$. The substring $i$ through $i'-1$ has interval occurrences. Positivity gives divisibility by $p$ of the sum from $i+1$ to $i'-1$. A single step is impossible since $p\nmid h$ and $p$ is absent. Hence this is a prohibition. Minimal descent, possibly reversing, produces a deleted main vertex, impossible. Similarly a zero-sum subinterval of length at least two must have different endpoint tuples by interval occurrences and nonbacktracking. A first-step prime absent from the last controls the suffix after the first step, impossible in length two and prohibited otherwise. A single step is nonzero. Reversal preserves positivity and the last arrival is a main vertex by closure.

For the remaining words each column has a maximal jointly independent family of fewer than $r$ pairs as above. Quotient the coordinate space by their span. Keep labels whose coordinate images form a basis and omit the other $<2r$. For each kept label all lit departures project onto a single line parallel to its projected coordinate, since a difference outside this direction would extend the independent family. The retained directions are independent. Compress constant runs in each piece. Every kept run moves nontrivially along its line by the nonzero-subinterval property (divide its displacement by the common prime). Cutting out omitted runs leaves at most $(2r+1)B'=O(L^{0.92})$ retained segments and $\le2rB'$ omitted runs.

Form a simple bipartite graph of lines used and distinct projected transition points within segments, with both incident lines joined to each transition point, including isolated used lines. A simple cycle gives a linear dependence of distinct directions with every coefficient nonzero by walking between distinct points on each line. Thus this is a forest. A segment never immediately reverses because consecutive runs differ and each retained run has nonzero increment. In a forest it is the unique simple path between its two endpoint lines, including the one-line case.

Encode imperfect sites, piece and run boundaries and omission flags by $O(k)$ bits. Encode the omitted runs' partition by representative indices, and the typed forest with $\le4k$ vertices by an ordered rooted traversal (parentheses and types), costing $O(k)$ bits for the forest. Give endpoint vertex numbers per segment. Each imperfect site points to a perfect representative of its label if present, otherwise to its first imperfect representative. This determines the partition, with total log-cost
\[
 O(k)+O((L^{0.92}+S_1+U)\log(4k))=O(k).
\]
The decoder uses no coordinates or padding. Thus even the union over all padding choices costs $\exp(O(Jk))$ for all columns together.

Fix a pattern, tuple values, signs and designations. Bound $|\Delta G|\le2^{S_1}$, keep one reciprocal per tuple label, and in $R$ keep only the departure weights, bin and padding divisibilities and departure $\rho_j$ cut. Closure is dropped only after writing the denominator as a product over departures. In one common padding environment, from any site the sum over next paddings is $\le L\rho_j\ind_{\rho_j\le K/L}\le K$. Backward induction from the terminal constant 1 thus bounds the full padding sum by $K^{2k}$ independently of the starting site. There are at most $Jk+S_1/2$ distinct tuple primes, giving harmonic cost at most $(2\mathcal W)^{Jk+L^{1/4}/2}$. Signs, designations, external indices, the mixed difference and pattern counts cost $\exp(O(Jk))$ with absolute constants. For fixed $\mathcal W$, $(2\mathcal W)^{L^{1/4}/2}\le e^k$ for large $L$. This proves the graph lemma with an absolute base $C_2$, absorbing the exceptional classes and integer comparison error. None of the estimates required an upper bound on $x$.
\end{proof}

\subsection{Directed testing}\label{as:testing}
\begin{lemma}[Transfer from the nonbacktracking operator]\label{as:norm}
Let $E$ project onto $\omega_{\mathcal P}\le6{\mathcal W}J$. On every block $\|B_d\|\le2K$ and for $v=Ev$,
\[
 \sum_d\|B_dv\|^2\le4K^2(8\mathcal W)^J\|v\|^2.
\]
Except on a fraction $\le e^{-2k}$ of integer origins as in Lemma~\ref{as:sampling},
$\|E(\sum B_d)E\|\le K(C_3\sqrt \mathcal W)^J$ for absolute $C_3$.
\end{lemma}

\begin{proof}
The absolute row sum weighted by $\sqrt{w(n')/w(n)}$ is at most $K|a_d(n)|$ in each orientation by the departure cut, since both $q$-divisibility and $a_d$ agree along an edge. On any level set of $|a_d|$ the Hermitian quadratic form has absolute value bounded by the weighted row bound times the squared norm. Indeed apply $2|v_nv_{n'}|\le |v_n|^2\sqrt{w(n')/w(n)}+|v_{n'}|^2\sqrt{w(n)/w(n')}$ entrywise. Level sets are invariant, so
$\|B_dv\|^2\le4K^2\sum_n |a_d(n)|^2|v_n|^2$. Use $|a_d|\le1$ and on retained sites
\[
 \sum_d|a_d|^2\le\sum_d|a_d|\le\prod_i(\omega_{{\mathcal P}_i}+V_i)
 \le(8\mathcal W)^J
\]
by the arithmetic-geometric mean inequality.

For clarity, we include the resolvent argument of
\cite[Lemma~8.1]{OAI007}. Put
\[
 m=\max\bigl(2K,2K(8\mathcal W)^{J/2},\rho(H)\bigr).
\]
For real $|t|\le(2m)^{-1}$ the Hermitian operator
\[
 P(t)=I-\sum_d tB_d(I+tB_d)^{-1}
\]
is nonsingular. A nonzero kernel vector $v$ would give a nonzero vector $z_d=(I+tB_d)^{-1}v$ with $tHz=z$. Thus $P(t)$ is positive by continuity from 0. The identity
\[
 P(t)=I-t\sum_d B_d+t^2\sum_d B_d^2(I+tB_d)^{-1}
\]
shows that the last term's quadratic form on the range of $E$ is at most
$2t^2m^2\|v\|^2$. At both endpoints this gives projected norm $\le3m$. By $\rho(H)^{2k}\le\|H^k\|_{\rm HS}^2$ and Markov, $\rho(H)\le eK(C_2\sqrt \mathcal W)^J$ except on the stated fraction. Take $C_3=3\max(2,2\sqrt8,eC_2)$.
\end{proof}

\begin{lemma}[Directed block estimate]\label{as:directed}
For every bin
\[
 |C_j^\circ|\ll SK(C_3\sqrt \mathcal W)^J/L+e^{-L}.
\]
\end{lemma}

\begin{proof}
Use $\xi_{d,q}=\zeta(qd)$ and set $U=\sum_d U_d$. Apply the norm transfer separately to
$B^{(0)}=U+U^*$ and $B^{(1)}=iU-iU^*$ (phases multiplied by $i$). Then $U=(B^{(0)}-iB^{(1)})/2$. This identity isolates the increasing edges even if the two functions are unrelated.

Let $T=T_j$, $N=\lfloor T\rfloor$. On the block $t+1,\ldots,t+M$, $0\le t<N$, take
\[
 v=E\big(\sqrt w\,\ind_{\omega_{\mathcal Q}\le400\log L}\overline{f_-}\big),\qquad
 z=E\big(\sqrt w\,\ind_{\omega_{\mathcal Q}\le400\log L} f_+\big).
\]
Use the inner product conjugate-linear on the left. Each mean squared norm is at most $2MS$ by Lemma~\ref{as:sampling} at each translated position. For each phase the good blocks therefore contribute at most $2MSK(C_3\sqrt \mathcal W)^J$ to the mean absolute form by Cauchy--Schwarz. On every block bounding entries absolutely gives $\le2KM5^{400\log L}(8\mathcal W)^J$ using the preceding row sums at the retained sites. After division by $LM$ the exceptional contribution is $\ll e^{-L}$ since all factors besides $e^{-2k}$ are polynomial in $L$. By the identity for $U$, this bounds the absolute mean of $\langle v,Uz\rangle/(LM)$ as claimed.

Let $c(n;d,q)$ be the summand of $TC_j^\circ$, extended to every positive $n$ by the same formula. Square roots cancel and the complex form before absolute values, averaged and divided by $LM$, equals
\[
 \frac1{MN}\sum_{n,d,q}c(n;d,q)
 [\min(N-1,n-1)-\max(0,n+hqd-M)+1]_+ .
\]
The bracket counts origins containing both endpoints. For $M\le n\le N$ it equals $M-hqd$. At the two ends at most $2M$ additional or deficient sites cost at most $M$ each in multiplicity. The one-direction row bound gives $\sum_{d,q}|c(n;d,q)|\le D_L=K5^{400\log L}(8\mathcal W)^J/L$. The error including normalization is
\[
 \ll D_L(he^{100L+1}/M+M/N+1/T)\ll e^{-L},
\]
using $h\le L^{0.01}$ and $T\ge x\ge\exp(L^{A_0})$. The normalization uses $LM$, with no factor of two. This proves the directed estimate.
\end{proof}

\subsection{Completion of the parametric estimate}\label{as:assembly}
\begin{proof}[Proof of Proposition~\ref{as:parametric}]
Divide the sum of the preceding bounds and the two error estimates by $S_0\ge SV_*/2$. Since $V_*\ge \mathcal W^J$ the result is
\begin{align*}
 |F(x)|\ll{}&\eta+x^{-1}+(1+B_0)\ell(1+h)2^J\eta^{-1}L^{-1/20}\\
 &+2^J(K^{-1}+L^{-100}+e^{-2{\mathcal W}J})+e^{-L^{0.9}}
     +K\eta^{-1}(C_3/\sqrt \mathcal W)^J .
\end{align*}
The exponentially small error from each bin is absorbed even after summing $O(L/\eta)$ bins. Choose $\mathcal W\ge10$ so large that $e^5 C_3/\sqrt \mathcal W\le e^{-1}$. Then the last term is $\le e^{-J}$. For centering, $0.02+(2+\log2)\tau<0.05$. The three deletion terms are each $\le e^{-J}$ by $K=e^{4J}$, $\mathcal W\ge10$ and $(1+\log2)\tau<100$. Finally $e^{-J}\le eL^{-\tau}$. The choices $C_1,A_0,C_2,C_3,\mathcal W$ are independent of the functions and shifts. This proves the proposition.
\end{proof}

\subsection{Short intervals, arbitrary local values and the end of the proof}\label{as:completion}
\begin{proposition}[Distance criterion for arbitrary local factors]\label{prop:AS-distance}
For $R\ge3$ recall the distance
\[
 M(g;R,Q)=\inf_{\substack{|t|\le R,\ q\le Q\\ \chi\bmod q}}
 \sum_{p\le R}\frac{1-\Re(g(p)\overline{\chi(p)}p^{-it})}{p}.
\]
Let $\sqrt X/2\le x\le3X$ and choose $L$ large with $L^{A_0}\le(\log X)/3$, where $A_0$ and $\tau$ are as in Proposition~\ref{as:parametric}. Put $Q_L=(2L)^5$. Let $g_-,g_+$ be arbitrary $1$-bounded multiplicative functions. Suppose that one of them, denoted by $g$, satisfies
\begin{equation}\label{eq:as-distance-assumption}
 M(g;X^2,Q_L)\ge 24\log L .
\end{equation}
Then, uniformly for integers $1\le h,\ell\le L^{1/100}$ and every integer $b$,
\begin{equation}\label{eq:as-distance-conclusion}
 \left|\frac1x\sum_{\substack{1\le n\le x\\n\equiv b\pmod\ell}}
       g_-(n)g_+(n+h)\right|\ll L^{-\tau},
\end{equation}
with an absolute constant. Neither the short-interval condition
\eqref{eq:as-SI} nor any condition on the supply primes is assumed.
\end{proposition}

\begin{proof}
If either factor vanishes identically, the conclusion is immediate. Otherwise, independently for each factor and each supply prime draw a unit complex number with mean equal to its prime value $z$. For example take opposite points $\pm e^{i\arg z}$ with probabilities $(1\pm|z|)/2$ (argument zero at zero). Replace each local factor at exponent $v$ by the $v$th power of the draw, leaving other primes unchanged. These functions are multiplicative. At both arguments simultaneously free of supply prime squares the expected product equals the original product by independence, including between the two functions. The normalized prefix error, even after restricting to one residue, is
\[
 \ll x^{-1}\sum_{p>L}\lfloor (x+h)/p^2\rfloor\ll L^{-1}.
\]
This uses the union bound for each argument and a pointwise difference at most 2. For unit prime values the corresponding replacement is deterministic. We only compare at the final undilated prefix.

For every realization and all twists, replacing prime values changes the distance sum by at most $2\sum_{p\le e^L}1/p\le2\log L+O(1)$. For \eqref{eq:as-SI} set $Z=\lfloor Y\rfloor+1$. Then $\sqrt X/4\le Z\le 3Xe^{2L}+1\le X^2$ and $Q'=\min((\log Z)^{1/125},(\log D)^5)\le Q_L$. In particular we do not assume $(\log Z)^{1/125}\le(\log X)^{1/125}$. The twists at $Z,Q'$ form a subset of those at $X^2,Q_L$, and omitting $Z<p\le X^2$ costs at most $2\sum_{Z<p\le X^2}1/p=O(1)$ by the prime harmonic estimate. Hence the modified good factor $f$ has $M(f;Z,Q')\ge22\log L-O(1)$.

By \cite[Theorem~1.7, corrected version~3]{MRT15} the integral over $0\le y\le Z$ of the absolute short Fourier sum of $f$ of length $D$, at any fixed frequency, is
\[
 \ll ZD\left(e^{-M(f;Z,Q')/20}+\frac{\log\log D}{\log D}
                     +(\log Z)^{-1/700}\right)\ll YD L^{-0.8}.
\]
Indeed $D\ge H_0/2$, $D\le Z$, and $\log Z\gg L^{A_0}$. On $(v,v+1)$ the summation sites are exactly $v+1,\ldots,v+D$ almost everywhere, and removing the translation phase changes no absolute value. Discarding the unused initial interval gives \eqref{eq:as-SI} for every realization with one absolute $B_0$. Apply Proposition~\ref{as:parametric} and average the resulting bound, adding $O(L^{-1})$. This proves the criterion.
\end{proof}

\begin{lemma}[Prime distance at the half cutoff]\label{as:half-cutoff}
With the first prime prescription of Theorem~\ref{thm:AS} and
$Q_X=(\log X)^{1/125}$,
\[
 M(g_1;X^2,Q_X)\ge d_\kappa\sqrt\lambda,\qquad d_\kappa=\kappa/8
\]
eventually under the stated uniformity. The dependence on the density and the half-sized frequency cutoff is explicit.
\end{lemma}

\begin{proof}
For each twist put $T(p)=\overline{\chi(p)}p^{-it}$. Use Lemma~\ref{as:twists}. For nonprincipal $\chi$ or $|t|\ge10\lambda$ the sum of $T(p)/p$ on $(\exp((\log X)^{3/4}),X]$ is $O(1)$. For principal $\chi$ and $(\log X)^{-1/2}\le |t|<10\lambda$ it is $O(1)$ on $(\exp((\log X)^{1/2}),X^2]$. The bounds are independent of $\vartheta$. Details of their justification are given below.

On either block of harmonic mass $m$ and active mass $m_0$, compare $g_1$ with the constant 1 or the constant $e(\vartheta)$, choosing the smaller error. The distance on the block is at least
\[
 m-O(1)-2\min(m_0,m-m_0)\ge |1-2\kappa|\,\lambda/4-O(B+1).
\]
This dominates the required bound for fixed $\kappa\ne1/2$. For the remaining principal twists keep only active primes in $(Q_X,\exp((\log X)^{1/4})]$. They exceed $\lambda^A$ eventually and have mass $\ge\kappa\lambda/8$. There $|p^{-it}-1|\le e^{-\lambda/4}$. Since $1-\cos(2\pi\vartheta)\ge8\|\vartheta\|^2$, the numerator is at least $4\|\vartheta\|^2\ge\lambda^{-1/2}$. All discarded summands are nonnegative. This proves the estimate.
\end{proof}

\begin{lemma}[The two prime-twist sums]\label{as:twists}
Put $Q_X=(\log X)^{1/125}$ and $\lambda=\log\log X$.
For every character $\chi$ of modulus $q\le Q_X$ and every
$|t|\le X^2$, put $T(p)=\overline{\chi(p)}p^{-it}$.
Uniformly for nonprincipal $\chi$, or for $|t|\ge10\lambda$,
\begin{equation}\label{eq:as-first-block}
 \sum_{\exp((\log X)^{3/4})<p\le X}\frac{T(p)}p=O(1).
\end{equation}
For principal $\chi$ and
$(\log X)^{-1/2}\le|t|<10\lambda$,
\begin{equation}\label{eq:as-second-block}
 \sum_{\exp((\log X)^{1/2})<p\le X^2}\frac{T(p)}p=O(1).
\end{equation}
\end{lemma}

\begin{proof}
For small height and nonprincipal $\chi$, Siegel--Walfisz \cite[Exercise~64]{TaoSW14} on $y\ge Y_0=\exp((\log X)^{3/4})$ gives $\sum_{p\le y}\chi(p)\log p\ll_N y(\log y)^{-N}$ for every fixed $N$. Summing over residues costs at most $q\le(\log y)^{1/50}$, absorbed by increasing the exponent. Partial summation against $y^{-1-it}/\log y$ costs $O_N((1+|t|)(\log Y_0)^{-N})$. In the principal intermediate range the same argument starting at $\exp((\log X)^{1/2})$ leaves the integral of $e^{-itv}/v$ from $(\log X)^{1/2}$ to $2\log X$, bounded by integration by parts since $|t|(\log X)^{1/2}\ge1$. Prime divisors of the modulus are below the block.

For large height one may conjugate the character and change the sign of $t$ throughout. Write $T=4\lambda$ and $\epsilon=c(\log X)^{-2/3}\lambda^{-1/3}$ with small absolute $c>0$. Khale's zero-free region \cite[Theorem~1.1]{Khale24} gives no zeros for $\Re s\ge1-\epsilon$, $|\Im s-t|\le T+1$: the height lies between $6\lambda-1$ and $2X^2$, and $\log q\le\lambda/125$. For $q=1,2$ use the principal character modulo 3 and remove or insert the finite Euler factors, whose zeros lie on $\Re s=0$. No pole lies in this rectangle. For $\chi$ nonprincipal, partial sums bounded by $q$ give $|L(s,\chi)|\ll q(1+|s|)/\Re s$ for $\Re s>0$ by partial summation. For principal characters use the integral with fractional part in the continuation of $\zeta(s)$ and bound the finite factors by $2^{\omega(q)}\le q$ for $\Re s>0$. Thus $\log |L|\ll\log X$ on the part with $\Re s\le2$. On disks centered at $1+\epsilon/4+iv$, $|v-t|\le T$, of radius $\epsilon/2$, take the branch of $\log L$ from the Euler product. At the center its magnitude is $\le\log\zeta(1+\epsilon/4)=O(\lambda)$. Borel--Carath\'eodory at radius $3\epsilon/8$ gives $|\log L|\ll\log X$ down to $\Re s=1-\epsilon/8$, uniformly, with the branches agreeing by continuation.

Mellin inversion for the Euler-product logarithm gives the sum of $\Lambda(n)\overline{\chi(n)}n^{-1-it}/\log n$ for $n\ge2$ weighted by $e^{-n/X}-e^{-n/Y_0}$ as the integral on $\Re z=1/\log X$ of
\[
 \Gamma(z)(X^z-Y_0^z)\log L(1+it+z,\bar\chi)\,\frac{dz}{2\pi i}.
\]
Truncate at $|\Im z|=T$ and shift to $-\epsilon/8$. The apparent pole at zero cancels. Stirling and absolute convergence bound the tails by $O(\lambda(1+T)^C e^{-\pi T/2})$, and the horizontals by $O((\log X)(1+T)^C e^{-\pi T/2})$. The new vertical integral is $\ll(\log X)^{O(1)}e^{-\epsilon\log Y_0/8}=o(1)$, using $|\Gamma(z)|\ll1/|z|$ near zero. Removing higher powers costs $O(\sum_p\sum_{v\ge2}1/(vp^v))=O(1)$. At each endpoint $D'$ the difference between $e^{-n/D'}$ and $\ind_{n\le D'}$ has harmonic sum of magnitudes $O(1)$ by $1-e^{-v}\le v$ below the endpoint and exponential decay above. This proves the first block bound.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:AS}]
Take $b_* = d_\kappa/48$, $L=\exp(b_*\sqrt\lambda)$ and $a=b_*\tau/4$. Then $Q_L\le Q_X$, $L^{A_0}\le(\log X)/3$, $2e^{a\sqrt\lambda}\le L^{1/100}$ eventually. Proposition~\ref{prop:AS-distance} applies since the infimum cannot decrease when the modulus range shrinks. Set $m=\min(h_1,h_2)$ and translate the variable by $m$, keeping the lower and upper functions in their actual order. The new class is $b+m$, the gap is $|h_1-h_2|$. For $(u,2u]$ subtract prefixes at $2u+m,u+m$. For $(0,u]$ use the prefix at $u+m$, with initial error at most $|m|+1$ in the unnormalized sum. Nonpositive lower sites contribute zero. All large endpoints belong to $[\sqrt X/2,3X]$. After normalization the total bound is
\[
 \ll \ell L^{-\tau}+\ell(|m|+1)/u\ll e^{-a\sqrt\lambda}.
\]
For a prefix at $X$ all positive arguments are $\le2X$. Extend the first prime prescription to $X^2$ without changing any used value there. This proves Theorem~\ref{thm:AS}, including uniformity in all exceptional local factors. Siegel--Walfisz allows an ineffective threshold. We give no numerical value for the absolute graph exponent.
\end{proof}

\subsection{Half density and the character obstruction}\label{as:half-density}

The missing case is governed by distance from real characters, rather
than by the density alone. Put $\lambda=\log\log X$,
$Q_X=(\log X)^{1/125}$ and, for fixed $A\ge1$, define
\begin{equation}\label{eq:half-mismatch}
 \mathcal B_A(X)=(\lambda^A,\exp((\log X)^{2/5})],\qquad
 \Delta_A(X)=\min_{\substack{q\le Q_X\\\xi\bmod q\ {\rm real}}}
 \sum_{\substack{p\in\mathcal B_A(X)\\
 p\in\mathcal P_0\triangle\{p:\xi(p)=-1\}}}\frac1p .
\end{equation}
Principal characters are included. Mertens' formula gives
$|\Delta_A(X)-\Delta_{A'}(X)|\le|\log(A'/A)|+o(1)$ for fixed
$A,A'\ge1$.

\begin{lemma}[Distance at the half frequency]\label{lem:half-distance}
Suppose \eqref{class:active-mertens} holds with $\kappa_0>0$ and
$g(p)=e(\vartheta\ind_{p\in\mathcal P_0})$ for
$\lambda^A<p\le X^2$, where $g$ is $1$-bounded and multiplicative.
Uniformly in $g,\vartheta$, for sufficiently large $X$ in terms of
$A,\kappa_0$ and the Mertens error bound,
\[
 M(g;X^2,Q_X)\ge
 \begin{cases}
 \min\{\lambda/40,\Delta_A(X)\}-1,
       &\|\vartheta-1/2\|\le\lambda^{-1/4},\\
 (\kappa_0/8)\sqrt\lambda,
       &\|\vartheta\|\ge\tfrac12\lambda^{-1/4},\quad
        \|\vartheta-1/2\|\ge\lambda^{-1/4}.
 \end{cases}
\]
\end{lemma}
\begin{proof}
Squaring a phase near $1/2$ separates nonreal twists; the remaining
real twists are measured directly by $\Delta_A$. Write
$D_S(f,h)^2=\sum_{p\in S}(1-\Re(f(p)\overline{h(p)}))/p$ and
$m(S)=\sum_{p\in S}1/p$, and fix $h=\chi n^{it}$ in the infimum.
The triangle inequality holds on the closed unit disk: represent each
prime value $re^{i\alpha}$ by an independent random sign times
$e^{i\alpha}$ with mean $re^{i\alpha}$, and apply Minkowski to the
weighted direct sum. Also $D_S(f^2,h^2)\le2D_S(f,h)$, since
$1-\Re(z^2)\le4(1-\Re z)$ for $|z|\le1$.

Comparison with the constants $1,e(\vartheta)$ gives
\[
 D_S(g,h)^2\ge m(S)-\left|\sum_{p\in S}\frac{\overline{h(p)}}p\right|
 -2|\sin\pi\vartheta|\min\{m(S\cap\mathcal P_0),m(S\setminus\mathcal P_0)\}.
\]
On the appropriate block of Lemma~\ref{as:twists} the twist sum is
$O(1)$ and $m(S)\ge\lambda/4-O(1)$. With
$w=\|\vartheta-1/2\|$, $1-|\sin\pi\vartheta|\ge2w^2$;
thus $w\ge\lambda^{-1/4}$ gives $D_S^2\ge\sqrt\lambda/2-O(1)$.
For the remaining principal twists, $|t|<(\log X)^{-1/2}$,
the active primes in $(Q_X,\exp((\log X)^{1/4})]$ have mass at
least $\kappa_0\lambda/8$, and $|p^{-it}-1|\le e^{-\lambda/4}$.
Their distance numerators are at least
$4\|\vartheta\|^2\ge\lambda^{-1/2}$, proving the second bound.

For the first bound write $\vartheta=1/2+v\bmod1$,
$|v|\le\lambda^{-1/4}$. If $\chi^2$ is nonprincipal or
$|2t|\ge10\lambda$, use the first block of Lemma~\ref{as:twists}
for $h^2$; if $\chi$ is real and
$(\log X)^{-1/2}\le|2t|<10\lambda$, use its second block.
For $X^2<|2t|\le2X^2$, apply that lemma with $\sqrt2X$;
changing the block endpoints costs $O(1)$.
In either case
$D_S(1,h^2)^2\ge\lambda/4-O(1)$ and
$D_S(1,g^2)^2\le8\pi^2v^2m(S)=O(\sqrt\lambda)$.
The triangle inequality therefore gives
$D_S(g,h)^2\ge\lambda/16-O(\lambda^{3/4})\ge\lambda/40$.
For the remaining real twists, $|2t|<(\log X)^{-1/2}$,
replacing $p^{-it}$ by $1$ on $\mathcal B_A(X)$ costs $o(1)$.
An active prime with $\chi(p)=0$ or $1$ contributes at least $1/p$;
an inactive prime with $\chi(p)=-1$ contributes $2/p$.
These include every mismatch in \eqref{eq:half-mismatch}.
Discarding all other nonnegative summands proves the first bound.
\end{proof}

\begin{proposition}[Two-point correlations at density one half]\label{prop:half-import}
Assume $\kappa_0=1/2$, fix $A\ge1$, take $g_1$ as in
Lemma~\ref{lem:half-distance} with
$\|\vartheta\|\ge\tfrac12\lambda^{-1/4}$, and let $g_2$ be any
$1$-bounded multiplicative function. Both are zero at nonpositive
integers. For $\sqrt X\le u\le X$ and $I=(0,u]$ or $(u,2u]$:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item There is an absolute $C_{\rm AS}$ such that
$\Delta_A(X)\ge C_{\rm AS}\log\lambda$ eventually implies
\[
 \sup_{\substack{|h_i|\le\lceil2\lambda^2\rceil\\h_1\ne h_2}}
 \frac1u\left|\sum_{n\in I}g_1(n+h_1)g_2(n+h_2)\right|
       =o(\lambda^{-2}).
\]
The distance hypothesis at one fixed cutoff exponent suffices for
every fixed prime-prescription exponent.
\item If $\Delta_A(X)\ge c_1\sqrt\lambda$ eventually, $c_1>0$, then
$M(g_1;X^2,Q_X)\ge d_*\sqrt\lambda-1$, where
$d_*=\min(c_1,1/20)$, and \eqref{eq:as-correlation} holds with
$a=a(c_1)>0$ and an absolute $C$.
\end{enumerate}
The bounds are uniform in the allowed local values and frequencies.
For $I=(0,X]$ the prime prescription need only extend through $2X$.
Thresholds may depend on the onset of the distance hypothesis.
\end{proposition}
\begin{proof}
Lemma~\ref{lem:half-distance} gives
$M(g_1;X^2,Q_X)\ge\min\{\sqrt\lambda/20,\Delta_A(X)\}-1$.
Choose an absolute $K>\max(200,2/\tau)$ and set
$C_{\rm AS}=24K+1$. For (i) take $L=\lambda^K$; for (ii) take
$L=\exp(b\sqrt\lambda)$, $b=d_*/48$.
In both cases $Q_L=(2L)^5\le Q_X$ and
$L^{A_0}\le(\log X)/3$ eventually. Restricting the infimum to
$q\le Q_L$ increases $M$, so the displayed bound proves exactly
\[
 M(g_1;X^2,Q_L)\ge24\log L.
\]
This remains true after the bounded loss from changing the fixed
cutoff exponent in (i). Apply Proposition~\ref{prop:AS-distance};
no density hypothesis is needed for that criterion.
The translation and prefix subtraction in the proof of
Theorem~\ref{thm:AS} give
$O(\ell L^{-\tau}+\ell(|\min(h_1,h_2)|+1)/u)$.
In (i), $\ell=1$, the gaps are at most $L^{1/100}$ eventually,
and $K\tau>2$. In (ii) choose
$a=b\min(1/400,\tau/4)$; the same gap condition holds and the
error is $O(e^{-a\sqrt\lambda})$.
Extending the prime prescription above $2X$ does not change any
argument of the target prefix at $X$.
\end{proof}

\begin{definition}[Character case]\label{def:half-character-case}
Partially active pure data are in the \emph{character case} if some
primitive real Dirichlet character $\xi$ satisfies
$\sum_{p\in\mathcal P_0\triangle\{p:\xi(p)=-1\}}1/p<\infty$.
\end{definition}
Such a character is nonprincipal and unique, and $\kappa_0=1/2$:
a principal minus set is empty; a fixed nonprincipal real character
has minus-set mass $\frac12\log\log y+O_\xi(1)$ by the fixed-modulus
prime number theorem; and the product of two distinct primitive
real characters is nonprincipal on the common modulus, so its minus
set has divergent reciprocal mass. A summable symmetric difference
therefore cannot match two such characters. For the unique character,
its fixed conductor is eventually at most $Q_X$ and
$0\le\Delta_A(X)\le
\sum_{p>\lambda^A,\,p\in\mathcal P_0\triangle\{p:\xi(p)=-1\}}1/p=o(1)$.

\endgroup

%% file: sections/normality_proofs.tex
\section{Normality and resonant block proofs}\label{app:normality}
We prove the entropy criterion and its multiplicative, additive,
periodic and profile applications, the resonant block bound by relative
sieving, and the thin Lambert and reciprocal quadratic results.
Common tail and periodic estimates are in Appendix~\ref{app:imports}.

\subsection{Arithmetic sample and entropy frame}\label{app:normality-frame}
A single integer reads many long words. Separate independent prime
counts from a remainder, paying its entropy once per read offset.

\subsubsection{Parameters}\label{ssec:parameters}
Fix $B$ and a number $\eta_0\in(0,1]$, the \emph{tail exponent} of the
coefficients (see \eqref{tail:eta} and Lemma~\ref{lem:tail}).
For $\mathcal M^\sharp$ use its sets $\mathcal P_0,S_0$.
For $\mathcal A$ take one class containing all primes and $S_0=\varnothing$.
Use $i$ for a prime class and $\mathcal B$ for the fixed set of class indices;
write $R=|\mathcal B|$.
All sufficiently large scales are understood to satisfy $D>\max S_0$,
where $\max\varnothing=1$.
For $\xi>1$ and $N>1$ write
\[
 \mathcal P(\xi,N)=\{p\text{ prime}:\ \xi^{12}<p\le N^{1/\xi^4}\}.
\]
At output scale $Y$ take $\lambda=A(Y)$ for $\mathcal M^\sharp$ and
$\lambda=\log\log Y$ for $\mathcal A$. Put
\begin{gather*}
 \nu=\log\lambda,\quad
 D=\lfloor e^{\sqrt\nu}\rfloor,
 \quad N=DY,\quad \cD=\Z\cap(D/2,D],\quad M=|\cD|,\\
 L=\lcm(1,\dots,D),\quad L^*=L\prod_{p\le D}p,\quad
 \ell=\lfloor\lambda^2\rfloor,\quad
 H_0=\bigl\lceil4\lambda/(\eta_0\log B)\bigr\rceil,\\
 L'=\ell+H_0,\qquad
 \mathcal P_{\rm full}=\mathcal P(\lambda,N),\quad
 \mathcal P=\mathcal P_0\cap\mathcal P_{\rm full},\qquad
 \mu=\sum_{p\in\mathcal P}\frac1p.
\end{gather*}
The same prime window will be used when backward offsets are added.
For all large $Y$:
\begin{equation}\label{par:orders}
\begin{gathered}
 \log D=\sqrt\nu+o(1),\quad M\ge D/3,\quad
 L^*\le e^{6D}\le N^{1/8},\quad H_0\le C\lambda=o(\ell),\\
 D(L'+1)+1\le\lambda^3,\qquad
 \frac{D(L'+1)+1}{M\ell}\le4,\\
 \mu=\lambda+O(\nu).
\end{gathered}
\end{equation}
Indeed $\log L^*=\Psi(D)+\sum_{p\le D}\log p<6D$ by the
prime estimates in Appendix~\ref{app:imports}, and
$\log\log N=\log\log Y+o(1)$ since $\lambda\le\log\log Y+O(1)$.
For large $Y$ the window lies below $Y$. By \eqref{prime:mertens} the primes
omitted up to $Y$ have reciprocal sum at most $\log(12\nu)+4\nu+O(1)$.
This gives the stated mean. With all primes active the window has mass
$\log\log N-4\nu-\log(12\nu)+o(1)$.
All primes in $\mathcal P$ exceed $D$. Write
$\mathcal P^{(i)}=\mathcal P_i\cap\mathcal P_{\rm full}$ and
$\mu_i=\sum_{p\in\mathcal P^{(i)}}1/p$, so $\mu=\sum_i\mu_i$.
If a collection $\mathcal I$ of classes has
$\liminf_x\sum_{i\in\mathcal I}A_i(x)/A(x)>0$, its largest window
mass is at least $c\lambda$ for some fixed $c>0$ and all large $Y$:
the omitted mass is $O(\nu)$. Relabel that class as $1$ at the
current scale. In particular
\begin{equation}\label{eq:pivot-mass}
 c\lambda\le\mu_1\le\mu=\lambda+O(\nu).
\end{equation}
There are only finitely many possible pivots; every fixed constant and
threshold below may be chosen uniformly over them.

The choices give $H_0=o(\ell)$ and
$\rho_{\rm div}(D)\log\nu\to0$, making tail and remainder costs
negligible, while $\log D=o(\nu)$ supplies enough unshared pivots
with gain of order $\nu$.

For $s\bmod L^*$ let $I_{N,s}=\{n\in\Z:N<n\le2N,\ n\equiv s\ (L^*)\}$, of
size $J_{N,s}\ge N/(2L^*)$, with uniform law $\P_{N,s}$, expectation $\E_{N,s}$
and entropy $H_{N,s}$. Let $\mu_N$ be the law of $n$ when $s$ is uniform
and then $n$ is uniform on $I_{N,s}$; then $\mu_N(\{n\})\le2/N$. For
$d\in\cD$ take $0\le t_d<d$ with $d\mid s+t_d$, and
$m_d=(n+t_d)/d=\lceil n/d\rceil$. The \emph{site} of $(d,j)$, $j\ge1$, is
the offset $t=t_d+dj$; then $n+t=d(m_d+j)$. Each dilation thus reads after $m_d=\lceil n/d\rceil$, whose law
under $\mu_N$ approximates the uniform law on $P_{N/d}$
(Lemma~\ref{lem:positions}); Figure~\ref{fig:readings} shows the indexing.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=0.23cm,y=0.78cm,>=stealth,font=\small]
 \foreach \d/\y/\m in {5/3/168,6/2/140,7/1/120,8/0/105}{
   \draw[gray!45] (0,\y)--(40,\y);
   \node[anchor=east] at (-1,\y) {$d=\d,\ m_d=\m$};
   \foreach \j in {1,...,5}{
      \pgfmathtruncatemacro{\t}{\d*\j}
      \fill (\t,\y) circle (1.6pt);
      \node[above=2pt] at (\t,\y) {\scriptsize $\t$};
   }
 }
 \draw[very thick,orange!80!black,dashed] (24,0)--(24,2);
 \draw[very thick,blue!65!black] (25,3) circle (4pt);
 \node[anchor=north,align=center] at (24,-0.35)
   {shared offset $24$};
 \node[anchor=south,align=center] at (25,3.52)
   {unshared offset $25$};
\end{tikzpicture}
\caption{For $n=840$ and $D=8$, the rows read words after
$\lceil n/d\rceil$. The labels are offsets $t=dj$ of the same integer
$n$. Offset $24$ occurs in two rows. At offset $25$, the cofactor
$173$ has no prime factor at most $8$, which ensures that the site is
unshared. This finite picture illustrates the indexing only.}
\label{fig:readings}
\end{figure}

For an integer $t$ define the class counts
\[
 Z_{t,i}(n)=\sum_{p\in\mathcal P^{(i)}}\ind_{p\mid n+t},\qquad
 V_{t,i}(n)=\sum_{\substack{p>D,\ p\in\mathcal P_i\\p\notin\mathcal P_{\rm full}}}
                  \ind_{p\mid n+t},
\]
and their totals $Z_t=\sum_i Z_{t,i}$, $V_t=\sum_i V_{t,i}$.
For $p>D$ put $b_p(v)=G_p(v)$ in $\mathcal M^\sharp$ and
$b_p(v)=1$ in $\mathcal A$. Let $Q_t$ be the multiset of records
\[
 (v_p(n+t),\epsilon_p,b_p(v_p(n+t))),\qquad p>D,\quad p^2\mid n+t,
\]
where $\epsilon_p=i$ on $\mathcal P_i$ and $\epsilon_p=0$ at inactive
primes. Put $a_0=1$.
All repeated large primes are recorded, but their identities are not.
Let $E_t^{\rm cap}$ be the set of pairs $(p,v_p(n+t))$ over $p\le D$
with $p^{v_p(L^*)}\mid s+t$, and set
$W_t=((V_{t,i})_i,Q_t,E_t^{\rm cap})$. With one class we identify the
vector with its single coordinate. These data are shared by all rows
reading $t$; the small-prime factors can still depend on $d$.

\begin{lemma}[Structure]\label{lem:structure}\label{lem:active-structure}
Fix $d\in\cD$, $j\in\mathbb Z$, and $t=t_d+dj$.
For $n\in I_{N,s}$ with $m=m_d+j\ge1$ the following hold.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=*]
\item Put $\omega_0(m)=\sum_{p\in\mathcal P_0}\ind_{p\mid m}$.
The number $\gamma_t=g_{d,t}(s)$ of active primes $p\le D$ dividing $m$
depends on $(s,d,t)$ only, and $\omega_0(m)=Z_t+V_t+\gamma_t$.
\item The excess $e_t=\Omega(m)-\omega(m)\ge0$ is a function of
$(s,d,t,W_t)$. In the additive full-prime case
$\mathcal P_0=\{\text{all primes}\}$,
\[
 \omega(m)=Z_t+V_t+\gamma_t,\qquad
 \Omega(m)=Z_t+V_t+\gamma_t+e_t.
\]
\item For $g\in\mathcal M^\sharp$, write $F_p=H_p$ on $S_0$ and
$F_p=G_p$ otherwise. Then
\begin{equation}\label{F:structure}
 \begin{split}
 g(m)&=\prod_i a_i^{Z_{t,i}(n)}c_{d,t}(s,W_t),\\
 c_{d,t}
 &=\prod_i a_i^{V_{t,i}}\prod_{p\le D}F_p(v_p(m))
       \prod_{(v,\epsilon,h)\in Q_t}h\,a_\epsilon^{-1}
       \ \in\ \mathbb Z[1/\prod_i a_i].
 \end{split}
\end{equation}
\item If $m$ is squarefree then $e_t=0$. For $g\in\mathcal M^\sharp$,
if $m$ has no prime factor at most $D$ and is squarefree, then
$c_{d,t}=C_*\prod_i a_i^{V_{t,i}}$.
\end{enumerate}
\end{lemma}

\begin{proof}
For $p>D$, coprimality with $d$ makes its valuations in $m$ and
$n+t$ equal. The active large-prime count is $Z_t+V_t$.
Extracting $a_i$ at each class-$i$ prime leaves correction $G_p(v)/a_i$
when repeated; inactive primes contribute $G_p(v)$ when repeated
and $1$ otherwise. This gives the large-prime factors in \textup{(c)}.

For $p\le D$, $v_p(m)=v_p(n+t)-v_p(d)$. If
$p^{v_p(L^*)}\nmid s+t$, the valuation of $n+t$ is fixed by $s$;
otherwise it is recorded in $E_t^{\rm cap}$. Moreover $p\mid m$
exactly when $p^{v_p(d)+1}\mid n+t$, and
$v_p(L^*)\ge v_p(d)+1$. This proves \textup{(a)} and the small-prime
part of \textup{(c)}. All large-prime excesses $v-1$ are in $Q_t$,
whether or not the prime is active, so their sum and the known
small-prime excesses prove \textup{(b)}.
Finally, under the hypotheses in \textup{(d)}, $Q_t$ is empty and
every small-prime valuation in $m$ is zero; the product of the
corresponding local factors is $\prod_{p\in S_0}H_p(0)=C_*$.
\end{proof}

Write $\gamma_t=g_{d,t}(s)$, retaining its dependence on $d$
at shared offsets.

For a fixed finite offset set $\mathcal T\subset\Z$, let
$\cR_s=\{t\in\mathcal T:\ d\mid s+t\text{ for some }d\in\cD\}$ be
its \emph{read} offsets, and put $W=(W_t)_{t\in\cR_s}$.
Unless otherwise stated take
$\mathcal T=\Z\cap[0,D(L'+1)]$. For each fixed $t$ the residue
$s+t\bmod L$ is uniform, so
\begin{equation}\label{read:average}
 \frac1{L^*}\sum_{s\bmod L^*}|\cR_s|=|\mathcal T|\rho_{\rm div}(D),
\end{equation}
where $\rho_{\rm div}(D)\le C_E(\log D)^{-1/16}$ is the density of the integers with
a divisor in $(D/2,D]$ (Lemma~\ref{lem:erdos}).

\begin{lemma}[The omitted primes]\label{lem:rest}\label{lem:var}
Fix a class $i$. Let $\sigma_i$ be the sum of $1/p$ over its primes
$D<p\le N^{1/3}$ outside the full window $\mathcal P_{\rm full}$,
and let $\bar v_i$ be the nearest
integer to $\sigma_i$.
For large $Y$, every $s$ and every integer $t$ with $|t|\le\sqrt N$,
\[
 \E_{N,s}V_{t,i}\le5\nu+C,\qquad
 H_{N,s}(V_{t,i})\le\log_2(5\nu+C)+3,
\]
\[
 \Var_{N,s}(V_{t,i})\le10\nu+C,\qquad
 \E_{N,s}(V_{t,i}-\bar v_i)^2\le10\nu+C,\qquad \bar v_i\le6\nu.
\]
The integer $\bar v_i$ is independent of $s,t$.
\end{lemma}

\begin{proof}
Suppress $i$ in the proof. Write $V_t=A+A'$, where $A$ counts the omitted primes at most $N^{1/3}$.
Then $0\le A'\le3$, since $n+t\le3N$. Put $J_{N,s}=|I_{N,s}|\ge N/(2L^*)$.
Counting multiples of primes and of products of two distinct primes in
the progression gives, uniformly in $s,t$,
\[
 \E A=\sigma+O(N^{1/3}/J_{N,s}),\qquad
 \E A(A-1)=\sigma^2-\sum_p p^{-2}+O(N^{2/3}/J_{N,s}).
\]
The sum in the second identity is over the primes counted by $A$.
Bounding $\sigma$ by the corresponding sum over all omitted primes,
we obtain from Mertens' theorem
\[
 \sigma\le4\nu+\log(12\nu)-\log\log D+C\le5\nu+C.
\]
As $N^{2/3}/J_{N,s}\to0$ and $\sigma N^{1/3}/J_{N,s}\to0$, we obtain
$\Var(A)\le\sigma+o(1)$ and $\E V_t\le\sigma+3+o(1)$.
Also $\Var(A')\le9/4$, so
$\Var(V_t)\le2\Var(A)+2\Var(A')\le10\nu+C$.
Since $|\E V_t-\bar v|\le4$ for large $Y$, the centered second moment
has the same bound after enlarging $C$. Also $\bar v\le\sigma+1/2\le6\nu$ for large $Y$.
Finally apply (E1) to $V_t$.
\end{proof}

\begin{lemma}[Entropy of the remainder]\label{lem:Frest}
For large $Y$ and every finite
$\mathcal T\subset\Z\cap[-\sqrt N,\sqrt N]$,
\[
 \frac1{L^*}\sum_s\sum_{t\in\cR_s}H_{N,s}(W_t)\le
 C_4\log\nu\,|\mathcal T|\rho_{\rm div}(D)+\frac{C|\mathcal T|}{\log D}.
\]
In particular the average joint remainder entropy is $o(M\ell)$ if
$|\mathcal T|=O(M\ell)$ and
$\rho_{\rm div}(D)\log\nu+1/\log D\to0$.
\end{lemma}

\begin{proof}
By definition $W_t=((V_{t,i})_i,Q_t,E_t^{\rm cap})$.
\emph{First}, $H((V_{t,i})_i)\le R(\log_2(5\nu+C)+3)$ by
Lemma~\ref{lem:rest}. \emph{Second}, let $S=\sum_{p>D}(v_p(n+t)-1)_+$.
Counting multiples of $p^{e}$ in the progression,
$\E S\le\sum_{p>D}\sum_{e\ge2}(p^{-e}+J_{N,s}^{-1}\ind_{p^e\le3N})\le3/D$ and
$q=\P(S>0)\le3/D$. Given $S\ge1$, the positive excesses $v-1$
have at most $2^{S-1}$ ordered compositions. There are at most $S$
records, their exponents sum to at most $2S$, and a record of exponent
$v$ has at most $(R+1)(K_*^v+1)\le2(R+1)K_*^v$ choices for its class label and
numerical factor. Thus there are at most $[4(R+1)K_*^2]^S$ possible
multisets. This also covers the dummy factor in the additive case.
With $C_K=\log_2(4(R+1)K_*^2)$, we obtain
\[
 H(Q_t)\le H(S)+C_K\,\E S
 \le h_2(q)+q\bigl(\log_2(1+\E S/q)+3\bigr)+C_K\,\E S
 \le\frac{C\log D}{D},
\]
using (E1) conditionally on $S>0$; constants may depend on the fixed
local-factor bounds. \emph{Third}, for a prime $p\le D$ with
$p^{v_p(L^*)}\mid s+t$ the excess $v_p(n+t)-v_p(L^*)$ is at least $x$ with
probability at most $p^{-x}+J_{N,s}^{-1}\ind_{p^x\le3N}$, so its mean is at most
$1+o(1)$ and by (E1) its entropy is at most $5$ bits. For fixed $t$ and uniform $s$ the expected number of such primes is
$\sum_{p\le D}p^{-v_p(L^*)}\le\pi(D)/D$, because $p^{v_p(L^*)}>D$. Sum over
$t\in\mathcal T$, using \eqref{read:average} for the first two parts.
Subadditivity and the two stated bounds give the last assertion. For
the default choice they follow from \eqref{par:orders} and
$\rho_{\rm div}(D)\log\nu\le C_E\nu^{-1/32}\log\nu\to0$.
\end{proof}

\begin{lemma}[A common mean bound]\label{lem:active-mean}
For $x\ge1$,
\begin{equation}\label{tail:mean}
 \sum_{n\le x}2^{\Omega(n)}\ll x\bigl(\log(2x)\bigr)^2.
\end{equation}
For $u\in\mathcal M^\sharp$ we also have
$\sum_{n\le x}|u(n)|^{\eta_0}\ll_u x\exp(A(x)/2)$.
\end{lemma}

\begin{proof}
Let $f$ be multiplicative with $f(1)=1$ and
$f(p^v)=2^{v-1}$ for $v\ge1$. Then $2^\Omega=1*f$ and $f\ge0$, so
$\sum_{n\le x}2^{\Omega(n)}\le x\sum_{d\le x}f(d)/d$.
For $p\ge3$ the full local factor is
$1+\sum_{v\ge1}2^{v-1}p^{-v}=1+1/(p-2)$.
Its logarithm is $1/p+O(p^{-2})$, so the product over $3\le p\le x$
is $O(\log(2x))$ by \eqref{prime:mertens}.
At $p=2$ the truncated factor is
$1+\frac12\lfloor\log_2x\rfloor=O(\log(2x))$.
Multiplying these factors proves \eqref{tail:mean}.
For the second bound put $b=3/2$ and let $M$ be multiplicative with
$M(p^v)=b^v$ except that $M(p)=1$ off $S_0\cup\mathcal P_0$.
Then $|u|^{\eta_0}\le C_0^{\eta_0}M$. Write $M=1*h$.
Its local differences $h(p^v)=M(p^v)-M(p^{v-1})$ are nonnegative, so
$x^{-1}\sum_{n\le x}M(n)\le\prod_{p\le x}(1+\sum_{v\ge1}h(p^v)p^{-v})$.
On $S_0\cup\mathcal P_0$ the factor is $(p-1)/(p-b)=1+1/(2p-3)$.
Elsewhere $h(p)=0$ and the factor is $1+O(p^{-2})$, since $b<2$.
The exceptional product is finite and the active log factors sum to
$\tfrac12\sum_{p\le x,\,p\in\mathcal P_0}1/p+O(1)$.
\end{proof}

\begin{lemma}[Tail]\label{lem:tail}
Let $u$ be of class $\mathcal M^\sharp$ or $\mathcal A$, with tail exponent
$\eta_0$, and $\tau_d=\sum_{j>L'}|u(m_d+j)|B^{L'-j}$. For large $Y$,
$\mu_N\bigl(\exists d\in\cD:\tau_d\ge B^{H_0}\bigr)\le1/\nu$. On the
complement, $\bigl|\sum_{j>L'}u(m_d+j)B^{-j}\bigr|<B^{-\ell}$ for every
$d$.
\end{lemma}

\begin{proof}
Put $F_Y=e^{\lambda/2}$ for $\mathcal M^\sharp$ and
$F_Y=(\log(4N))^2$ for $\mathcal A$; in both cases $F_Y\ll e^{2\lambda}$.
By Lemma~\ref{lem:active-mean}, \eqref{tail:eta},
$A(4N)-A(Y)=o(1)$, and the at most $d$ preimages of $m_d$, we have
$\E_{\mu_N}|u(m_d+j)|^{\eta_0}\ll_u DF_Y$ for $|j|\le N$
(with zero extension). Lemma~\ref{transfer:geometric-tails}, with
$r=L'$, $H=0$, gives $\E\tau_d^{\eta_0}\ll_u DF_Y+o(1)$.
As $B^{\eta_0H_0}\ge e^{4\lambda}$, Markov's inequality bounds the
probability for each $d$ by $CDF_Ye^{-4\lambda}\le1/(D\nu)$.
Sum over $d$ and use $B^{H_0-L'}=B^{-\ell}$.
\end{proof}

\begin{lemma}[The independent model]\label{lem:model}
Let $N\to\infty$ and $\xi\to\infty$, with $\xi\le2\log\log N$.
Let $Q\le N^{1/8}$ be a positive integer and let $\mathcal T\subset\Z$
be finite, with $|\mathcal T|\le\xi^3$ and
$\operatorname{diam}\mathcal T<\xi^{12}$. Choose a set
$\mathcal P'\subset\mathcal P(\xi,N)$ of primes coprime to $Q$,
partitioned into finitely many classes $\mathcal P'_b$, $b\in\mathcal B$.
For $n$ uniform on $\{N<n\le2N:\ n\equiv s\pmod Q\}$ put
\[
 Z_{t,b}(n)=\sum_{p\in\mathcal P'_b}\ind_{p\mid n+t},\qquad
 \mu_b=\sum_{p\in\mathcal P'_b}\frac1p.
\]
For all sufficiently large scales, uniformly in $s$, there is a coupling
to independent $Z^*_{t,b}\sim\mathrm{Pois}(\mu_b)$ such that
\[
 \P\bigl((Z_{t,b}(n))_{t,b}\ne(Z^*_{t,b})_{t,b}\bigr)\le4\xi^{-4}.
\]
With one class we write $Z_t$ and $\mu$.
\end{lemma}

\begin{proof}
The proof is given in Appendix~\ref{app:imports}.
\end{proof}

In the frame take $\xi=\lambda$, $Q=L^*$,
$\mathcal T=\Z\cap[0,D(L'+1)]$ and $\mathcal P'=\mathcal P$,
partitioned into the classes $\mathcal P^{(i)}$. All hypotheses follow from \eqref{par:orders}; in particular
the primes exceed $D$ and are coprime to $L^*$. Write
$\delta_Y=4\lambda^{-4}$ for the resulting coupling error.

Only the counts are coupled; all arguments allow arbitrary dependence
between $Z^*$ and the remainder $W$.

\subsubsection{Unshared sites along a progression}\label{ssec:unshared}
Call the site $t$ of $(d,j)$ \emph{unshared} if $d$ is the only element of
$\cD$ dividing $s+t$; this depends only on $s$. An unshared site enters
the word of one dilation only.

Fix $d\in\cD$. For $s\in[0,L^*)$ put $x_0=\lceil s/d\rceil$, so
$s+t_d=dx_0$. The offset of $(d,j)$ is $t=t_d+dj$, with
$s+t=d(x_0+j)$. Let $\Lambda=L^*/d$.
As $s$ runs over $[0,L^*)$, $x_0\bmod\Lambda$ is exactly uniform, because
each residue is taken by $d$ values of $s$. Moreover $v_p(\Lambda)\ge1$ for
every prime $p\le D$, and $m_d+j\equiv x_0+j\pmod\Lambda$.

Call the site of $(d,j)$ \emph{rough} if $x_0+j$ has no prime
factor $\le D$, and write $R_j$ for this event; it depends only on $s$. From now on
\[
 \varrho=\prod_{p\le D}(1-1/p)\asymp\frac1{\log D}\asymp\nu^{-1/2},
 \qquad L_0=\lceil\nu^{9/10}\rceil .
\]
The \emph{search length} $L_0$ satisfies $\varrho L_0\to\infty$ and
$L_0=o(\nu)$: a stretch of $L_0$ consecutive sites of a dilation contains
many rough sites on average over $s$, and is short compared with the default pivot gain
of order $\nu$. Thus rough sites are denser than one per pivot gain.

\begin{lemma}\label{lem:unshared}
If the site of $(d,j)$ is rough, then the site $t$ of $(d,j)$ is unshared,
and for every $n\in I_{N,s}$ the number $m_d+j$ has no prime factor
$\le D$; in particular $\gamma_t=0$.
\end{lemma}

\begin{proof}
Let $x=x_0+j$ and let $d'\in\cD$, $d'\ne d$, $d'\mid dx$. Put
$g=\gcd(d,d')$, $b=d'/g$. Then $\gcd(b,d/g)=1$ and $b\mid(d/g)x$, so
$b\mid x$. As $b\le D$ and $x$ has no prime factor $\le D$, $b=1$. Then
$d'\mid d$, so $d'\le d/2\le D/2$, which is impossible. For the second
assertion, every prime $p\le D$ divides $\Lambda$ and
$m_d+j\equiv x\pmod\Lambda$.
\end{proof}

\begin{lemma}\label{lem:chain}
Let $\mathcal J$ be a set of $K\ge1$ consecutive positive integers and
$X=\sum_{j\in\mathcal J}\ind_{R_j}$. For $s$ uniform modulo $L^*$,
\[
 \E_sX=K\varrho,\qquad \Var_s(X)\le K\varrho.
\]
Consequently, uniformly in $d,D$ and the position of $\mathcal J$,
\[
 \P_s(X=0)\le\frac1{K\varrho},\qquad
 \P_s\bigl(X<\tfrac35K\varrho\bigr)\le\frac7{K\varrho}.
\]
\end{lemma}

\begin{proof}
Put $P=\prod_{p\le D}p$. The variable $x_0=\lceil s/d\rceil$ is
uniform modulo $\Lambda=L^*/d$, and $P\mid\Lambda$. Thus
$\P_s(R_j)=\varrho$. For each $q\mid P$ define the nonnegative number
\[
 c_q=\prod_{p\mid q}\frac1p\prod_{p\mid P/q}\left(1-\frac2p\right).
\]
For $h\ge1$, CRT and expansion of a finite product give
\[
 \P_s(R_j\cap R_{j+h})
 =\prod_{p\le D}\left(1-\frac2p+\frac{\ind_{p\mid h}}p\right)
 =\sum_{\substack{q\mid P\\q\mid h}}c_q,\qquad
 \sum_{q\mid P}\frac{c_q}q
 =\prod_{p\le D}\left(1-\frac2p+\frac1{p^2}\right)=\varrho^2.
\]
The decreasing function $(K-qx)_+$ satisfies
$\sum_{r\ge1}(K-qr)_+\le\int_0^\infty(K-qx)_+\,dx=K^2/(2q)$.
Therefore
\[
 \E_sX^2
 =K\varrho+2\sum_{q\mid P}c_q\sum_{r\ge1}(K-qr)_+
 \le K\varrho+K^2\varrho^2.
\]
Subtracting $(\E_sX)^2$ proves the variance bound. Chebyshev gives
the two probability bounds, since $(1-3/5)^{-2}=25/4<7$.
\end{proof}

All bounds of this subsection are uniform in the dilation $d$.

For the coefficients of class $\mathcal M^\sharp$ and for $f=\Omega$ we also
need sites at which $m_d+j$ is squarefree
(Lemma~\ref{lem:structure}(d)). At a rough site this is the condition
\begin{enumerate}[leftmargin=*]
\item[(Q)] no prime $p>D$ satisfies $p^2\mid m_d+j$,
\end{enumerate}
which depends on $n$, not only on $s$.

\begin{lemma}\label{lem:Q}
For large $Y$, each $d\in\cD$, every $s$ and each integer $j$ with
$|j|\le\sqrt N$: $\P_{N,s}(\neg Q_j)\le2/D$.
\end{lemma}

\begin{proof}
Write $n=s+L^*q$, so $m_d+j=x_0+j+\Lambda q$ with $q$ uniform on $J_{N,s}$
consecutive integers. As $1\le m_d+j\le3N$, only primes $p\le\sqrt{3N}$
can have $p^2\mid m_d+j$. A prime $p>D$ does not divide $\Lambda$, so
$p^2\mid m_d+j$ requires $q$ in one class modulo $p^2$, which has
probability at most $p^{-2}+J_{N,s}^{-1}$. Sum over $D<p\le\sqrt{3N}$ and use
$\sum_{p>D}p^{-2}\le1/D$ and $D\sqrt{3N}/J_{N,s}\to0$.
\end{proof}

The next lemma converts an unconditional atom bound for each fixed
pattern into an entropy lower bound, paying the remainder entropy
under arbitrary coupling.

\begin{lemma}[Cross-entropy with a remainder]\label{lem:cross}
Let $Z$ and $W$ be random variables on one probability space, $W$ with
finitely many values and $Z$ with countably many values and
$H(Z)<\infty$. For every value $w$ of $W$ let $A_w$ be a map from the
values of $Z$ to a finite set, $\eta_w$ a map from the values of $Z$ to a
countable set, and $g(w,e)\ge0$ real numbers such that
\begin{equation}\label{cross:atom}
 \P\bigl(A_w(Z)=c,\ \eta_w(Z)=e\bigr)\le
 \P\bigl(\eta_w(Z)=e\bigr)\,2^{-g(w,e)}\qquad\text{for all }w,c,e .
\end{equation}
Then
\[
 H\bigl(A_W(Z)\bigr)\ge\E\,g\bigl(W,\eta_W(Z)\bigr)-H(W).
\]
\end{lemma}

In \eqref{cross:atom}, $w$ is fixed and probabilities use the law of
$Z$ alone, without conditioning on $W$.

\begin{proof}
Put $Q_w(e)=\P(\eta_w(Z)=e)$, a probability distribution in $e$ for each
$w$. The event $\{A_W(Z)=c,\ W=w,\ \eta_W(Z)=e\}$ is contained in
$\{A_w(Z)=c,\ \eta_w(Z)=e\}$, so by \eqref{cross:atom} its probability is
at most $Q_w(e)2^{-g(w,e)}$. Taking $-\log_2$ and expectations,
\[
 H\bigl(A_W(Z),W,\eta_W(Z)\bigr)\ge\E\,g\bigl(W,\eta_W(Z)\bigr)
 +\E\bigl[-\log_2Q_W(\eta_W(Z))\bigr].
\]
The left side is finite, because the triple is a function of $(Z,W)$. By
Gibbs' inequality, applied for each value $w$ of $W$ to the conditional law
of $\eta_W(Z)$ given $W=w$ and the distribution $Q_w$, the last expectation
is at least $H(\eta_W(Z)\mid W)$, which is at most $H(Z)<\infty$. Finally
$H(A_W(Z),W,\eta_W(Z))\le H(A_W(Z))+H(W)+H(\eta_W(Z)\mid W)$. Subtract.
\end{proof}

Let $(\Theta,d\theta)$ be a probability space, possibly a single point.
For each $\theta$ let $a_\theta(m)$, $m\ge0$, be a deterministic sequence. All families of random
variables below are measurable in $\theta$. Write
$A_{\theta,r}(m)=(a_\theta(m),\ldots,a_\theta(m+r-1))$ for its name of
length $r$. Suppose the names take at most $K_r$ values and
$r^{-1}\log_2K_r\to h>0$, uniformly in $\theta$. Put
\[
 \mathsf H_r(V)=\int_\Theta H(A_{\theta,r}(m):m\text{ uniform on }P_V)
 \,d\theta .
\]
Keep the sample of \S\ref{app:normality-frame}, allowing any $D,\ell$ with
$D,\ell\to\infty$, $\ell=o(Y)$ and $(L^*+D)/N\to0$.

\begin{proposition}[Itinerary frame]\label{prop:frame}
Let $\mathcal Y$ be an unbounded set of scales. On each residue class
suppose that a countable model $Z^*$ of finite entropy is coupled to a
variable $Z$ in the same countable state space, with
$\P_{N,s}(Z\ne Z^*)\le\delta_Y\to0$, and that a
finite-valued remainder $W$ satisfies
\[
 \frac1{L^*}\sum_sH_{N,s}(W)=o(M\ell).
\]
For each $\theta$ fix a common finite alphabet $E_{\theta,\ell}$
of size at most $K_\ell$ containing all true and model names below.
For every $s,w$ let $\widetilde A_{\theta,w}$ be a map from the model
space to $E_{\theta,\ell}^{\cD}$; the alphabet is independent of $s,w$.
Let $\widetilde A_\theta=\widetilde A_{\theta,W}(Z)$ under $\mu_N$, and
suppose that its recovery cost from the true names is
\begin{equation}\label{frame:recovery}
 \int_\Theta H_{\mu_N}\bigl(\widetilde A_\theta\mid
       (A_{\theta,\ell}(m_d))_{d\in\cD}\bigr)\,d\theta=o(M\ell).
\end{equation}
Suppose that for each fixed $s,w$ there is a countable-valued map
$\eta_w$ and nonnegative gains $G_s(w,e)$ such that
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item for every $\theta,c,e$,
\[
 \P\bigl(\widetilde A_{\theta,w}(Z^*)=c,\ \eta_w(Z^*)=e\bigr)
 \le\P(\eta_w(Z^*)=e)\,2^{-G_s(w,e)};
\]
\item under the actual coupling, with $\eta^*=\eta_W(Z^*)$,
\[
 \frac1{L^*}\sum_s\E_{N,s}G_s(W,\eta^*)\ge(1-o(1))M\ell h .
\]
\end{enumerate}
Then $\liminf_{Y\to\infty,\,Y\in\mathcal Y}\mathsf H_r(Y)/r\ge h$
for every fixed $r\ge1$. All errors and limits above are along
$Y\in\mathcal Y$.
\end{proposition}

\begin{proof}
Transfer the model gain to true long words, select a dilation near
the original scale, and split into fixed-length blocks.

Fix $s,\theta$. Lemma~\ref{lem:cross}, applied with gain $G_s$, gives
\begin{equation}\label{frame:class}
 H_{N,s}(\widetilde A_{\theta,W}(Z^*))
 \ge\E_{N,s}G_s(W,\eta^*)-H_{N,s}(W).
\end{equation}
Replacing $Z^*$ by $Z$ costs at most $1+\delta_YM\log_2K_\ell$ by (E2).
Average over $s$, then use entropy concavity for the mixture $\mu_N$.
By (ii), the remainder bound and $\log_2K_\ell=O(\ell)$, this gives
$H_{\mu_N}(\widetilde A_\theta)\ge(1-o(1))M\ell h$, uniformly in
$\theta$. The inequality $H(V)\ge H(U)-H(U\mid V)$ and
\eqref{frame:recovery} transfer this bound to the integrated entropy of
the true joint names. Subadditivity and Lemma~\ref{lem:positions} now give
\begin{equation}\label{frame:dilated}
 \frac1M\sum_{d\in\cD}\mathsf H_\ell(N/d)\ge(1-o(1))\ell h;
\end{equation}
the change of the law of each position costs at most
$1+\eta_N\log_2K_\ell$, where $\eta_N=4(L^*+D)/N\to0$.

It remains to pass to fixed lengths at $Y$. Put
$b_\ell=\ell^{-1}\log_2K_\ell\to h$. The nonnegative deficits
$b_\ell-\mathsf H_\ell(N/d)/\ell$ have mean $e_Y=o(1)$ by
\eqref{frame:dilated}. For fixed $0<\theta_0\le1/6$, at least
$\theta_0M/3$ dilations lie in $[D/(1+\theta_0),D]$ for large $Y$.
One of them therefore has deficit at most $3e_Y/\theta_0$ and
$Y\le N/d\le(1+\theta_0)Y$. The uniform laws on $P_Y$ and $P_{N/d}$
are within total variation $3\theta_0$, so (E2) yields
\[
 \frac{\mathsf H_\ell(Y)}\ell
 \ge(1-3\theta_0)b_\ell-\frac{3e_Y}{\theta_0}-\frac1\ell.
\]
Split the length-$\ell$ name into $\lfloor\ell/r\rfloor$ consecutive
length-$r$ names and fewer than $r$ letters. Each position shift costs
at most $2\ell/Y=o(1)$ in total variation, hence
$h_2(2\ell/Y)+(2\ell/Y)\log_2K_r=o(1)$ in entropy for fixed $r$. Thus (E2) and
subadditivity give
$\mathsf H_\ell(Y)\le(\ell/r)\mathsf H_r(Y)+o(\ell)$; the leftover costs
at most $r\log_2K_1$, since the length-one names take at most $K_1$ values. Taking the lower limit and then
$\theta_0\downarrow0$ proves the claim.
\end{proof}

\emph{Integer digits.} Take $\Theta$ to be a point,
$K_r=B^r$, $h=\log_2B$, and $A_r(m)=\Xi_r(m)$. For coefficients of
class $\mathcal M^\sharp$ or $\mathcal A$, Lemma~\ref{lem:structure} defines
\[
 U_d(\zeta;w)=\sum_{j=1}^{L'}u(m_d+j)B^{-j}
 \quad\text{with each }Z_{t,i}\text{ replaced by }\zeta_{t,i},
\]
and $\operatorname{top}_d(\zeta;w)=\lfloor B^\ell\{U_d(\zeta;w)\}\rfloor$.
For fixed $c$,
\begin{equation}\label{top:target}
 \operatorname{top}_d=c\quad\Longleftrightarrow\quad
 U_d\in\mathcal T_c:=\Z+[cB^{-\ell},(c+1)B^{-\ell}),
\end{equation}
whose intervals have length $B^{-\ell}$ and gap at least $1/2$.
Use $\widetilde A_w=(\operatorname{top}_d(\,\cdot\,;w))_d$.
For the default parameters of \S\ref{ssec:parameters},
Lemmas~\ref{lem:model} and \ref{lem:Frest} give the model and remainder
hypotheses. Outside the event of Lemma~\ref{lem:tail}, the tail has absolute value below
$B^{-\ell}$, leaving at most three truncated words per true word.
Thus \eqref{frame:recovery} costs at most
$1+2M+\nu^{-1}M\ell\log_2B=o(M\ell)$.
In the local constructions below, $P_d(e;s,w)$ counts the retained pivots
in row $d$, and $0<\vartheta<1$ bounds their conditional interval masses.
It therefore suffices to prove (i) with
$G_s(w,e)=\sum_dP_d(e;s,w)\log_2(1/\vartheta)$ and to show
\[
 \frac1{L^*}\sum_s\E_{N,s}\sum_dP_d(\eta^*;s,W)
     \log_B(1/\vartheta)\ge(1-o(1))M\ell.
\]
The conclusion is $\delta_r(Y)\to0$ along $\mathcal Y$; if all large
scales are included, Lemma~\ref{lem:deficit} gives normality.

\begin{remark}[Where the multiplication table enters]
The multiplication-table estimate enters through the remainder
bounds of Lemma~\ref{lem:Frest}: the arithmetic remainder is paid
once per read offset,
and the read offsets have density $\rho_{\rm div}(D)\to0$ among all offsets, because
most integers have no divisor in $(D/2,D]$. The entropy comes from sites
that are unshared; the ones we use have density $\varrho\asymp1/\log D$
among the sites of one dilation, so each pivot has to supply about $\log D$
digits or more. This forces long words ($\ell\to\infty$) and local lemmas that bound
the largest atom of a sum, not a single digit.
\end{remark}

\subsubsection{A local atom bound}\label{sec:tower}

Condition (i) of Proposition~\ref{prop:frame} asks for a bound on the
probability that a sum of contributions falls into a thin
periodic set, with a gain for every pivot. Both regimes obtain it from the
following lemma. It processes the pivots in the order of decreasing size:
when the $m$-th pivot is examined, everything larger is known, and
everything smaller is so small that it cannot move the sum from one
interval of the target set to another.

\begin{lemma}[Tower]\label{lem:tower}
Let $I_i=[a_i,b_i]$, $i$ in a countable index set, be closed intervals with
$b_i-a_i\le\iota$, any two at distance at least $\gp>0$. Let $U$ be a real random variable and, for $1\le m\le P$,
let $\cG_m$ be a $\sigma$-algebra, $K_m,Y_m,T_m$ real random variables, and
$\tau_m\in[0,\gp/4]$, $\vartheta_m\ge0$ numbers such that, almost surely,
\begin{enumerate}[label=\textup{(T\arabic*)},leftmargin=*]
\item $U=K_m+Y_m+T_m$, where $K_m$ is $\cG_m$-measurable, $0\le T_m\le\tau_m$,
and $y_m^-\le Y_m\le y_m^+$ for $\cG_m$-measurable random variables
$y_m^-\le y_m^+\le y_m^-+\gp/2$;
\item $\P(L\le Y_m\le R\mid\cG_m)\le\vartheta_m$ for all $\cG_m$-measurable
random variables $L\le R\le L+\iota+\tau_m$;
\item $K_{m'}$ and $Y_{m'}$ are $\cG_m$-measurable for every $m'<m$.
\end{enumerate}
Then $\P\bigl(U\in\bigcup_iI_i\bigr)\le\prod_{m=1}^P\vartheta_m$. In
particular $\P(U\in\mathcal T)\le\prod_m\vartheta_m$ for every Borel set
$\mathcal T\subset\bigcup_iI_i$.
\end{lemma}

A set contained in a union of arbitrary intervals of length at most $\iota$
at mutual distance at least $\gp$ is contained in the union of their
closures, which have the same lengths and distances; so the lemma applies
to the target sets \eqref{top:target}.

The proof is given in Appendix~\ref{app:tower-proof}.

\begin{remark}[The two instances]\label{rem:instances}
\emph{(a) Single sites (additive regime).} Let $\zeta_1,\dots,\zeta_P$ be
independent, $U=\sigma+\sum_mf_m(\zeta_m)$ with $\sigma$ fixed,
$0\le f_m\le r_m$, $r_m\le\gp/2$, and $\tau_m=\sum_{i>m}r_i\le\gp/4$. With
$\cG_m$ generated by $\zeta_1,\dots,\zeta_{m-1}$,
$K_m=\sigma+\sum_{i<m}f_i(\zeta_i)$, $Y_m=f_m(\zeta_m)\in[0,r_m]$ and
$T_m=\sum_{i>m}f_i(\zeta_i)$, conditions (T1) and (T3) hold. Since
$\zeta_m$ is independent of $\cG_m$, (T2) holds with
$\vartheta_m=\sup_I\P(f_m(\zeta_m)\in I)$, the supremum over fixed closed
intervals of length at most $\iota+\tau_m$. Here the pivot is one central count, and the gain comes from the number of values that $f_m$
takes at mutual distance more than $\iota+\tau_m$.

\emph{(b) Exchange (exponential regime).} The construction in
\S\ref{ssec:construction} uses $Y_m=\rho_{t_m}a^{s_m}$, where the size
class $a^{s_m}$ is known and the site $t_m$ holding it is not.
Lemma~\ref{lem:exchange} proves (T2) by weighted exchanges of two sites. Here the pivot is the identity of the site,
and the gain comes from the number of distinct mantissas $\rho_t$ in the
cell.
\end{remark}

The remaining task is to verify (T2) and to supply enough pivots.

\subsection{The multiplicative exchange construction}\label{app:exchange-construction}

For $g\in\mathcal M^\sharp$ use
$g(m_d+j)=\prod_i a_i^{Z_{t,i}}c_{d,t}$ from \eqref{F:structure} and
$C_*=\prod_{p\in S_0}H_p(0)\ne0$.
Condition on term sizes, retaining entropy in their locations.
The construction for real algebraic $\beta>1$ covers integer and
Pisot bases.

\begin{lemma}[Weighted exchanges]\label{lem:exchange}
Let $F$ be a finite set of $f\ge1$ sites and $C$ a set of $f$ labelled
cards. A random bijection $\pi:C\to F$ has probability proportional to
$\prod_{c\in C}w(\pi(c),c)$, where $w\ge0$ and the total weight is
positive. Fix a card $c_0$ and $\Lambda\ge1$. If
\[
 w(u,c_0)w(v,c)\le\Lambda\,w(v,c_0)w(u,c)
 \quad(u\ne v,\ c\ne c_0),
\]
then for every $S\subset F$,
\[
 \P(\pi(c_0)\in S)\le\Lambda |S|/f.
\]
The same assertion holds after fixing any other card placements, with
the remaining sites and cards, whenever that conditioning has positive
probability.
\end{lemma}

\begin{proof}
Swapping the cards at $u$ and $v$ is a bijection between the assignments
with $\pi(c_0)=u$ and those with $\pi(c_0)=v$. The weight of each first
assignment is at most $\Lambda$ times that of its partner. Summation
gives $\P(\pi(c_0)=u)\le\Lambda\P(\pi(c_0)=v)$; the inequality also
holds for $u=v$. Summing over $v$ gives $\P(\pi(c_0)=u)\le\Lambda/f$,
and then summing over $u\in S$ proves the bound. Fixing placements
leaves exactly the same product law on the remaining bijections.
\end{proof}

Only this transposition argument is needed here; for broader
anti-concentration results for uniform random permutations,
see \cite{DNPTV}.

We use the setting of \S\ref{ssec:unshared}: $d\in\cD$ is fixed,
$x_0=\lceil s/d\rceil$. For the offset $t=t_d+dj$ we have
$s+t=d(x_0+j)$. Roughness means that $x_0+j$ has no prime factor
$\le D$, and
$\varrho=\prod_{p\le D}(1-1/p)$. Let $\alpha_0>0$ be a real number of finite
type: for some $\kappa\ge2$ and $c_0>0$,
\begin{equation}\label{X:type}
 |\alpha_0-p/q|\ge c_0q^{-\kappa}\qquad(p\in\Z,\ q\ge1).
\end{equation}
For $\alpha_0=\log\beta/\log a$ with $a\ge2$ an integer and $\beta>1$ an
algebraic number such that $\beta^q\ne a^p$ for all integers $p,q\ge1$, this
follows from Baker's theorem on linear forms in two logarithms: there is an
effective $C=C(a,\beta)$ with
$|q\log\beta-p\log a|\ge\max(|p|,q,2)^{-C}$ \cite[p.~20]{BW}.
When $|\alpha_0-p/q|<1$, we have
$\max(|p|,q,2)\le\max(2,1+\alpha_0)q$; division by $q\log a$
gives \eqref{X:type} with $\kappa=\max(2,C+1)$ and a sufficiently
small $c_0=c_0(a,\beta)>0$. The other approximants satisfy it trivially.
Put
$\xi_j=\lceil j\alpha_0\rceil-j\alpha_0=\{-j\alpha_0\}$.

\begin{lemma}[Mantissas]\label{lem:cells}
Let $\mathcal J$ be a set of $\Delta$ consecutive integers and
$\delta_*=\Delta^{-1/(2\kappa)}$. If $\Delta\ge\Delta_0(\alpha_0)$, then for
every interval $I$ of length at most $\delta_*$,
\[
 \#\{j\in\mathcal J:\ \xi_j\in I\}\le2\Delta\delta_* .
\]
\end{lemma}

\begin{proof}
Put $Q=\lfloor\Delta^{(\kappa-1)/\kappa}\rfloor$.
Two of $0,\{\alpha_0\},\ldots,\{Q\alpha_0\}$ lie in the same one of
$Q$ equal subintervals of $[0,1)$. Subtracting their indices and reducing
the resulting fraction gives coprime integers $p,q$, $1\le q\le Q$, with
$|\alpha_0-p/q|\le1/(qQ)$. By \eqref{X:type},
\[
 q\ge(c_0Q)^{1/(\kappa-1)}\gg\Delta^{1/\kappa}.
\]
In any block $j_0,\ldots,j_0+q-1$, the points
$\{-j_0\alpha_0-h\alpha_0\}$, $0\le h<q$, are within circular distance
$1/Q\le1/q$ of the translated grid
$\{-j_0\alpha_0-hp/q\}$.
An interval of length $\delta$ therefore contains at most $q\delta+4$
of these points: enlarge the interval by $1/Q$ on each side and count
the $q$ equally spaced grid points. Splitting $\mathcal J$ into full
blocks of length $q$ and a remainder of fewer than $q$ indices gives
\[
 \#\{j\in\mathcal J:\xi_j\in I\}
 \le\Delta|I|+\frac{4\Delta}{q}+q
 \le\Delta\delta_*+C\Delta^{1-1/\kappa}
 \le2\Delta\delta_*
\]
for large $\Delta$. All estimates are uniform in the starting index.
\end{proof}

The count is over all $j$ of the window, not only over the rough sites.
Restricting it to a cell of $\asymp\varrho\Delta$ sites loses a factor
$1/\varrho$ in the bound for a pivot, that is, $O(\log\nu)$ in its
logarithm, which is negligible against the gain of order $\nu$. So no sieve
has to be combined with the rotation.

\subsubsection{The construction}\label{ssec:construction}
Conditioning on whole count vectors cancels nonpivot Poisson factors
in a transposition. The pivot count controls its cost; separated sizes
supply entropy, and smaller reserve cards keep sites available.

Choose a pivot satisfying \eqref{eq:pivot-mass}, relabel it as $1$, and
put $a=a_1$, $\alpha_0=\log_a\beta$, where $\beta>1$ and
\eqref{X:type} holds. With $\theta_i=\log_a a_i$ and
$\Theta_*:=\sum_i\theta_i$, consider
\begin{equation}\label{X:U}
 U_d(\zeta;w)=\sum_{j=1}^{L'}c_{d,t}(s,w_t)
                      \prod_i a_i^{\zeta_{t,i}}\beta^{-j},
 \qquad t=t_d+dj.
\end{equation}
Each target $\mathcal T_d$ is contained in intervals of length
$\iota\le C_T\beta^{-\ell}$ at mutual distance at least $\gp>0$,
with fixed $C_T,\gp$. Use $L_0=\lceil\nu^{9/10}\rceil$, the
centers $\bar v_i$ of Lemma~\ref{lem:var}, and
\[
 H_{\rm cell}=\lfloor\sqrt{\mu_1}\rfloor,\quad
 \delta=H_{\rm cell}^{-1/(2\kappa)},\quad
 k=\lceil\log_a(1/\delta)\rceil+\lceil(2\Theta_*+3)L_0\rceil,
 \qquad \mathsf M=\sum_i\theta_i(\mu_i+\bar v_i).
\]
Then $k\asymp\nu$, $L_0=o(k)$, $k=o(H_{\rm cell})$,
$L_0H_{\rm cell}=o(\mu_1)$ and $\mathsf M\asymp\lambda=o(\ell)$.

\emph{Cells and cards.}
For $b\in H_{\rm cell}\Z$ with
$[b,b+H_{\rm cell})\subset[-\alpha_0\ell+2\mathsf M,-4H_{\rm cell}]$,
put $\mathcal J_b=\{j:b\le\mathsf M-j\alpha_0<b+H_{\rm cell}\}$.
These disjoint windows lie in $[1,\ell]$ and contain
$K_b=H_{\rm cell}/\alpha_0+O(1)$ consecutive integers.
The base set $C_b^0$ consists of their rough sites.
By Lemma~\ref{lem:chain}, its size $N_b(s)$ satisfies
\begin{equation}\label{X:full}
 \E_sN_b=\varrho K_b,\qquad
 \P_s(N_b<\varrho K_b/2)\ll(\varrho K_b)^{-1}=o(1).
\end{equation}
For fixed $w$, a base site is a \emph{member} if $Q_t=\varnothing$
and $|V_{t,i}-\bar v_i|\le L_0$ for every $i$. These sites form $C_b$;
all others are outer. At a member the multiplier is
$C_*\prod_i a_i^{V_{t,i}}$ by Lemma~\ref{lem:structure}(d).
For every site of the window, member or not, define a card and its size by
\[
 n_t=\lceil j\alpha_0\rceil-\bar v_1,\quad
 \mathsf c_t=(q_t,z_t)=(\zeta_{t,1}-n_t,(\zeta_{t,i})_{i\ne1}),\qquad
 \mathsf s(q,z)=q+\sum_{i\ne1}\theta_i(z_i+\bar v_i).
\]
The card is independent of $w$. At a member put
$\varepsilon_{t,i}=V_{t,i}-\bar v_i$ and
$\rho_t=a^{\xi_j+\sum_i\theta_i\varepsilon_{t,i}}$. Then
\begin{equation}\label{eq:card-factor}
 C_*^{-1}c_{d,t}\prod_i a_i^{\zeta_{t,i}}\beta^{-j}
 =\rho_t a^{\mathsf s(\mathsf c_t)},\qquad
 a^{-\Theta_*L_0}\le\rho_t<\rho_+:=a^{\Theta_*L_0+1}.
\end{equation}
Under the product Poisson law the independent cards have masses
$\pi_1(q+n_t)\prod_{i\ne1}\pi_i(z_i)$, where
$\pi_i(v)=\P(\operatorname{Pois}(\mu_i)=v)$.
Call a card \emph{typical} if
$|Y(z)|\le L_0H_{\rm cell}$, where
$Y(z)=\sum_{i\ne1}\theta_i(z_i-\mu_i)$.
Since $\Var Y\ll\mu_1$, the atypical probability is $O(L_0^{-2})$.

\begin{lemma}[Local card masses]\label{lem:card-local}
For every site in $\mathcal J_b$ and half-open interval
$I=[x,x+u)\subset[b-2H_{\rm cell},b+H_{\rm cell})$, $u\ge1$,
\begin{equation}\label{X:local}
 \P(\mathsf c_t\text{ typical},\ \mathsf s(\mathsf c_t)\in I)
 \ge cu/H_{\rm cell},
\end{equation}
with fixed $c>0$. If $(q,z)$ is typical and its size lies in this
range, then at every site $v$ of the cell
$|q+n_v-\mu_1|\le(L_0+4)H_{\rm cell}\le\mu_1/2$.
\end{lemma}
\begin{proof}
The size is
$\zeta_{t,1}-\mu_1+\mathsf M-\lceil j\alpha_0\rceil+Y(z_t)$,
where $\mathsf M-\lceil j\alpha_0\rceil\in(b-1,b+H_{\rm cell})$.
For a fixed sufficiently large $C$, Chebyshev gives
$\P(|Y|\le CH_{\rm cell})\ge1/2$. On this event the required pivot
values lie in $\mu_1+O_C(H_{\rm cell})$. Every translate of $I$
contains at least $\lfloor u\rfloor\ge u/2$ integers, each of
Poisson mass $\gg_C\mu_1^{-1/2}$ by the proof of
Lemma~\ref{lem:poissonmass}. For large $Y$ these cards are typical,
proving \eqref{X:local}. The last assertion follows by solving the
size identity for $q+n_v$ and using $|Y(z)|\le L_0H_{\rm cell}$.
\end{proof}

\emph{Selection.}
Fix $0<c_*\le c/(8\alpha_0)$, decreasing it if necessary.
A cell is active if at least $c_*\varrho H_{\rm cell}$ typical member
cards have size in $[b-2H_{\rm cell},b-H_{\rm cell})$; these form its
reserve. Split $[b,b+H_{\rm cell})$ into full half-open blocks of
length $k+L_0$, and call their first $L_0$ units the bottoms.
In each occupied bottom of an active cell select a typical member
card of smallest size. Let $\eta$ record the multisets of member cards in all cells, with
canonical copy numbers for identical cards. Order ties by card value
and then by copy number; in the assignment proof distribute identical
copies uniformly over their occurrences after conditioning.
A cell with no selected card keeps no reserve.
For each dilation order the selected cards by decreasing size, writing
$s_m$ for the current size and $P_d(\eta)$ for their number.
Consecutive sizes differ by more than $k$, including across cells;
every reserve still hidden at step $m$ lies below $s_m-H_{\rm cell}$.

\emph{The atom bound.}
Fix $s,w$, a multiset value $\eta$ of positive probability, and every
outer count. Divide the sum and targets by $C_*$; member contributions
are now positive, and targets are scaled by $1/|C_*|$ and reflected
if $C_*<0$.
The cells use disjoint sites by Lemma~\ref{lem:unshared}. Their
conditional assignments are independent, with weights proportional to
$\prod_t\pi_1(q_{\mathsf c(t)}+n_t)$: all other Poisson factors are
constant on a fixed multiset.

At step $m$ open all cards that are neither selected nor reserve,
all earlier selected cards, and reserves of completed cells. With
$\mathcal G_m$ the resulting information, write
$U_d/C_*=K_m+Y_m+T_m$, where $K_m$ is known and
$Y_m=\rho_{t_m}a^{s_m}$. The size gaps give
\[
 0\le T_m\le\tau_m:=\rho_+a^{s_m}
 \left(\frac{a^{-k}}{1-a^{-k}}+L'a^{-H_{\rm cell}}\right)
 \ll a^{\Theta_*L_0-k}a^{s_m}.
\]
Since $s_m\le-4H_{\rm cell}$, both $Y_m$ and $\tau_m$ are smaller
than the fixed target gap. Also
$\iota a^{-s_m}/|C_*|\ll a^{-2\mathsf M}$, so
$(\iota/|C_*|+\tau_m)a^{-s_m}\ll a^{\Theta_*L_0-k}$.
This verifies (T1) and (T3) of Lemma~\ref{lem:tower}.

For hidden cards $(q,z),(q',z')$ in the current cell,
$|q-q'|\le(3+2L_0)H_{\rm cell}$ and $|n_u-n_v|\le H_{\rm cell}+2$.
The last assertion of Lemma~\ref{lem:card-local} keeps all factorial
arguments above $\mu_1/2$. Thus the transposition ratio is at most
\[
 \exp\left(2|q-q'|\,|n_u-n_v|/\mu_1\right)\le e^{5L_0}.
\]
Lemma~\ref{lem:exchange} bounds the chance of any set $S$ of free
sites by $e^{5L_0}|S|/f_m$, where the hidden reserve ensures
$f_m\ge c_*\varrho H_{\rm cell}$.

An interval of admissible $Y_m$ of length at most
$\iota/|C_*|+\tau_m$ restricts $\log_a\rho_{t_m}$ to an interval of
length $O(a^{2\Theta_*L_0-k})=O(\delta a^{-3L_0})$.
For fixed $(\varepsilon_{t,i})_{i\ne1}$, reduction modulo one leaves
$\xi_j+\sum_{i\ne1}\theta_i\varepsilon_{t,i}$; the pivot remainder
is integral. Lemma~\ref{lem:cells}, on the whole window, permits
$O(H_{\rm cell}\delta)$ sites, uniformly under this translation.
There are at most $(2L_0+1)^{R-1}$ remainder vectors. Consequently
(T2) holds with
\begin{equation}\label{X:atom}
 \begin{gathered}
 \P\bigl(U_d(Z^*;w)\in\mathcal T_d\ \forall d\mid\eta(Z^*;w)=\eta\bigr)
 \le\vartheta^{\sum_dP_d(\eta)},\\
 \vartheta=C e^{5L_0}(2L_0+1)^{R-1}\delta/\varrho.
 \end{gathered}
\end{equation}
Indeed the tower lemma gives the bound in each row, and conditional
independence multiplies it over rows; finally remove the outer
conditioning. The same proof holds for targets depending on fixed
outer counts, with constants uniform in those counts. Since
$L_0=o(k)$ and $\log(1/\varrho)=O(\log\nu)$,
\begin{equation}\label{X:gain}
 \log_a(1/\vartheta)=(k+L_0)(1-o(1)).
\end{equation}

\begin{lemma}[Coverage]\label{lem:coverage}
With $\eta^*=\eta(Z^*;W)$ under any coupling in Lemma~\ref{lem:model},
\[
 \frac1{L^*}\sum_s\E_{N,s}\sum_{d\in\cD}P_d(\eta^*)\,(k+L_0)
 \ge(1-o(1))M\ell\alpha_0.
\]
\end{lemma}
\begin{proof}
There are $(1-o(1))\alpha_0\ell/H_{\rm cell}$ cells and
$I=(1-o(1))\alpha_0\ell/(k+L_0)$ bottoms per row.
Except for the $O((\varrho H_{\rm cell})^{-1})$ proportion in
\eqref{X:full}, a cell has at least $\varrho K_b/2$ base sites.
Independence and \eqref{X:local} make a bottom empty of typical base
cards with probability at most $e^{-c'\varrho L_0}=o(1)$.
Chebyshev bounds the probability of fewer than
$2c_*\varrho H_{\rm cell}$ typical base cards in the reserve band by
$O((\varrho H_{\rm cell})^{-1})$.

A base site fails the membership test with probability at most
\[
 p_{\rm out}:=2/D+R(10\nu+C)/L_0^2=O(\nu^{-4/5}),
\]
by Lemmas~\ref{lem:Q} and~\ref{lem:var}. If $F_b$ sites are removed,
$\E_{s,n}F_b\le p_{\rm out}\varrho K_b$, so the probability of
losing $c_*\varrho H_{\rm cell}$ reserve cards is $O(p_{\rm out})$.
Otherwise removal empties at most $F_b$ bottoms. Since
$\sum_bK_b\le\ell$, the expected surviving count is at least
$I(1-o(1))-p_{\rm out}\varrho\ell$.
We have added model and remainder exceptions, requiring no
independence between $W$ and $Z^*$.
Finally $p_{\rm out}\varrho(k+L_0)=O(\nu^{-3/10})\to0$;
multiply by $k+L_0$ and sum over rows.
\end{proof}

\input{sections/integer_word_rates}

\subsection{The resonant block estimate}\label{app:zero-blocks}
\begin{proof}[Proof of Lemma~\ref{lem:zero:support}]
Put $A_p=(1-1/p)\sum_{F_p(v)\ne0}p^{-v}$.
Outside $S_0$, valuations $0$ and $1$ are allowed, so
$1-p^{-2}\le A_p\le1$; on $S_0$, $A_p\ge1-1/p>0$.
The Euler product therefore converges to a positive number with tail
error at most $\sum_{p>w}p^{-2}\le1/w$.
For finitely many primes, CRT and truncation of the geometric
valuation tails give the product of the $A_p$ as the natural density.
A discarded prime $p>w$ can exclude an integer only if $p^2\mid n$,
and counting multiples bounds their union by $X/w$ among $n\le X$.
Let $X\to\infty$ and then $w\to\infty$.
Finally couple $v'_q$ to a geometric valuation $V_q$ by
$v'_q=\min(V_q,e_q-1)$. Local support can differ only for
$V_q\ge e_q$, of probability $q^{-e_q}<w^{-2}$.
The sum over $q\le w$ is at most $1/w$; adding the product-tail
error proves $|D_w-\delta(g)|\le2/w$.
\end{proof}

The notation of this subsection is local; in particular $w$, $Q$, $S$, $z$,
$u$, $k$ are not the quantities of Appendix~\ref{app:normality-frame}.
Write $R$ for the number of active classes. Later in this proof $Z$ counts hits and $W$ is a nonnegative weighted tail.

Put $t_*:=\max_i\mathsf t_i$, where $a_i=c^{\mathsf t_i}$. Fix $\epsilon$, then $L$. Until the final comparison, let $N\to\infty$
with $L$, $k$, $u$ and $\Delta$ fixed. We first construct a constant-block
event, compare its core probabilities by the relative sieve, and then
average over the small-prime residue classes. The final comparison lets
$L$ grow.

\emph{Fixed parameters.} It suffices to prove the assertion for
$0<\epsilon<1$. Put $C_0=\prod_{p\in S_0}C_p\ge1$ and
$\eta_0=\log(3/2)/\log K_*$. Thus
$|g(m)|^{\eta_0}\le C_0^{\eta_0}2^{\Omega(m)}$ and $g$ has polynomial
growth, as in \eqref{tail:eta}. Set
\[
 H=\log_cC_0+\left(3+\sum_{q\in S_0}\frac1{q-1}\right)\log_cK_*.
\]
The auxiliary $\delta=\epsilon/8$ below is distinct from the support
density $\delta(g)$.
Let $L$ be a sufficiently large integer and
\begin{gather*}
 \delta=\frac\epsilon8,\quad L_0=\Bigl\lceil\log_B\frac{40}\delta\Bigr\rceil,
 \quad L'=L+L_0,\quad M_0=\tfrac14B^{L_0},\quad
 \Delta=\Bigl\lfloor\frac{\epsilon \mathsf rL}{8t_*}\Bigr\rfloor,\\
 k=L^2,\quad \theta=\frac1{4k},\quad u=k^2.
\end{gather*}
For large $L$ we have $u\ge480k+16$. The relative sieve error with
even degree $60k$ is bounded, for $m\le2k$, by
$\varepsilon_1:=4e^{4k}(e/30)^{60k}\le e^{-100k}$.

\emph{Scale parameters.} For large $N$ let $\lambda=A(N)\le\log\log N+O(1)$,
$w=\lfloor e^{\sqrt\lambda}\rfloor$, and for a prime $q\le w$ let $e_q$ be least
with $q^{e_q}>w^2$. Take $N$ large enough that every prime in $S_0$
is at most $w$. Put
\[
 Q=\prod_{q\le w}q^{e_q},\qquad
 S=\Bigl\lceil\frac{4\lambda}{\eta_0\log B}\Bigr\rceil,\qquad
 z=N^{1/u},\qquad\mathcal P=\{p\in\mathcal P_0:w<p\le z\}.
\]
Indeed $q^{e_q}\le qw^2\le w^3$ and there are at most $w$ factors, so
$Q\le\exp(3w\log w)=N^{o(1)}$. Here $\eta_0$ is the tail exponent of $g$.
For an integer $m\ge1$ let
$d(m)=\prod_{p\in\mathcal P,\,p\mid m}p$ be its \emph{core},
$K_i(m)$ the number of class-$i$ primes in its core,
$K(m)=\sum_i\mathsf t_iK_i(m)$, and $\omega^+(m)$ the number of active primes
$p\in\mathcal P_0$, $p>z$, dividing $m$. Let $\omega_i^+(m)$ count those of class $i$. Put
\[
 \hat h(m)=\log_cC_0+(\log_cK_*)
 \left(\sum_{q\in S_0}\sum_{v\ge1}\ind_{q^v\mid m}
 +\sum_{\substack{q\le w\\q\notin S_0}}\sum_{v\ge2}v\ind_{q^v\mid m}\right).
\]
The bound $\sum_q\sum_{v\ge2}vq^{-v}<3$ follows by majorizing the primes
by all integers $q\ge2$: the inner sum is
$1/(q(q-1))+1/(q-1)^2$. Also
$\sum_{v\ge1}q^{-v}=1/(q-1)$. Hence
$x^{-1}\sum_{m\le x}\hat h(m)\le H$ for every $x\ge1$.
These weighted counts remain valid on multiples of any integer whose
prime factors exceed $w$, by coprimality with every prime in the weight.
For every fixed $a$ we have $\lambda^a/w\to0$; this absorbs the finitely
many Bonferroni comparison errors below. For $s\bmod Q$ let $\mathcal A_s=\{n\in(N,2N]:n\equiv s\ (Q)\}$, with uniform
law $\P_s$ and expectation $\E_s$; $|\mathcal A_s|=N/Q+O(1)$.

\emph{Step 1: the terms on a residue class.} Call $n$ \emph{regular} if for
every $1\le j\le S$: $v_q(n+j)<e_q$ for all $q\le w$, and $p^2\nmid n+j$
for all primes $p>w$. For a residue $b\bmod Q$ let
$v'_q(b)=\sum_{1\le v<e_q}\ind_{q^v\mid b}$, which is defined
also at the zero residue. Let $\gamma_i(b)$ count the class-$i$ primes $q\le w$ with
$v'_q(b)=1$. Put $\Gamma(b)=\sum_i\mathsf t_i\gamma_i(b)$ and
\[
 \upsilon(b)=\prod_{q\in S_0}H_q(v'_q(b))
 \prod_{\substack{q\le w,\ q\notin S_0\\v'_q(b)\ge2}}G_q(v'_q(b)),
 \qquad
 h(b)=\begin{cases}\lceil\log_c|\upsilon(b)|\rceil,&\upsilon(b)\ne0,\\
 0,&\upsilon(b)=0.\end{cases}
\]
Fix $s$ and write $\gamma_{j,i},\Gamma_j,\upsilon_j,h_j$ for the values at $b=s+j$. If
$n\in\mathcal A_s$ is regular and $1\le j\le S$, then
\begin{equation}\label{zero:height}
 \upsilon(n+j)=\upsilon_j,\qquad
 \omega_i^*(n+j)=\gamma_{j,i}+K_i(n+j)+\omega_i^+(n+j),
\end{equation}
because the valuations at the primes $q\le w$ are fixed by $s$, the
primes $p>w$ divide $n+j$ at most once, and inactive simple prime factors
contribute $1$. Let $\upsilon_j\ne0$. With height $x=\mathsf rj-\sum_i\mathsf t_i\omega_i^*(n+j)$, the
absolute value of the site term is $|\upsilon_j|c^{-x}\le c^{h_j-x}$,
and the site is
\[
 \text{\emph{integral} if }x\le0,\qquad
 \text{a \emph{hit} if }1\le x\le \mathsf rL'+h_j,\qquad
 \text{\emph{small} if }x>\mathsf rL'+h_j ;
\]
a small site contributes less than $B^{-L'}$ in absolute value.
We also use the height
without the large primes, $x'=\mathsf rj-\Gamma_j-K(n+j)=x+\sum_i\mathsf t_i\omega_i^+(n+j)$.
Figure~\ref{fig:height-buffer} shows the buffer for the omitted primes.
Define, for integers $\kappa\ge0$,
\begin{gather*}
 \mathcal I_j=\bigl\{\kappa:\ 1\le \mathsf rj-(\Gamma_j+\kappa)\le \mathsf rL'+h_j+t_*\Delta\bigr\},
 \\
 \phi_j(\kappa)=c^{-y}\ind_{y\ge1},\qquad
 y=\mathsf rj-(\Gamma_j+\kappa)-\mathsf rL'-h_j-t_*\Delta .
\end{gather*}
If $\upsilon_j=0$ the term vanishes, and we put $\mathcal I_j=\emptyset$,
$\phi_j=0$. For $n\in\mathcal A_s$ let, with $K_j=K(n+j)$ and $d_j=d(n+j)$,
\[
 Z(n)=\#\{j\le S:\ K_j\in\mathcal I_j,\ d_j\le N^\theta\},\qquad
 W(n)=\sum_{j\le S}\phi_j(K_j)\ind_{d_j\le N^\theta}.
\]
Let
$\mathcal X$ be the set of $n\in(N,2N]$ with one of the properties:
\begin{enumerate}[label=\textup{(x\arabic*)},leftmargin=*]
\item $n$ is not regular, or $\sum_{j>S}|g(n+j)|B^{-j}\ge\frac14B^{-L}$;
\item $n$ is regular and some site $j\le S$ is a hit with
$\omega^+(n+j)>\Delta$;
\item $n$ is regular and some site $j\le S$ has $K_j\in\mathcal I_j$ and
$d_j>N^\theta$;
\item $n$ is regular and the sum of absolute values of the small-site
terms $j\le S$ with $\omega^+(n+j)>\Delta$ or $d_j>N^\theta$ is at least
$\frac14B^{-L}$.
\end{enumerate}

\begin{lemma}\label{lem:zero:det}
If $n\in\mathcal A_s\setminus\mathcal X$, $Z(n)=0$ and $W(n)<M_0$, then
$\|B^n\alpha\|<B^{-L}$. If all coefficients are nonnegative, then also
$\{B^n\alpha\}<B^{-L}$.
\end{lemma}

\begin{proof}
Suppose a site $j\le S$ is a hit. By (x2), $\omega^+(n+j)\le\Delta$, so
$1\le x'\le \mathsf rL'+h_j+t_*\Delta$, that is $K_j\in\mathcal I_j$; by (x3),
$d_j\le N^\theta$; this contradicts $Z(n)=0$. Every nonzero site
$j\le S$ is therefore integral or small. Let $j$ be small with $\omega^+(n+j)\le\Delta$ and
$d_j\le N^\theta$. Then $x'\ge x>\mathsf rL'+h_j$ and, as $Z(n)=0$,
$K_j\notin\mathcal I_j$; hence $y\ge1$, and the absolute value of the term
is at most
$c^{h_j-x}\le c^{h_j-x'+t_*\Delta}=B^{-L'}\phi_j(K_j)$. The sum of their
absolute values is at most $B^{-L'}W(n)<B^{-L'}M_0=\frac14B^{-L}$.
The other small sites have total absolute value less than $\frac14B^{-L}$
by (x4), and the tail has total absolute value less than $\frac14B^{-L}$
by (x1). After removal of the integral sites the absolute value of the
remainder is therefore less than $\frac34B^{-L}$. This proves the
distance assertion. For nonnegative coefficients the remainder is
nonnegative as well, giving the one-sided assertion.
\end{proof}

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=12mm,y=9mm,font=\small,
 axis/.style={-{Stealth[length=1.8mm]}},
 heightarrow/.style={-{Stealth[length=2mm]},thick}]
\fill[black!12] (0,1.96) rectangle (5.5,2.24);
\fill[black!12] (0,-.14) rectangle (7,.14);
\fill[black!28] (5.5,-.14) rectangle (7,.14);
\draw[axis] (-1.8,2.1)--(8.5,2.1) node[right] {$x$};
\draw[axis] (-1.8,0)--(8.5,0) node[right] {$x'$};
\foreach \y in {0,2.1} {
 \draw (0,\y-.12)--(0,\y+.12);
 \node[below=3pt] at (0,\y-.12) {$0$};
}
\draw[densely dashed] (5.5,.18)--(5.5,1.92);
\draw (5.5,1.96)--(5.5,2.24);
\node[below=3pt] at (5.5,1.96) {$A_j$};
\draw (7,-.14)--(7,.14);
\node[below=3pt] at (7,-.14) {$A_j+t_*\Delta$};
\node at (-.9,2.65) {integer};
\node at (2.75,2.65) {hit};
\node at (7,2.65) {small};
\node at (2.6,-.65) {enlarged hit window};
\fill (4.3,2.1) circle (1.7pt);
\fill (6.1,0) circle (1.7pt);
\draw[heightarrow] (4.3,2.04)--(6.1,.08);
\node[fill=white,inner sep=2pt] at (4.45,1.06) {$+\sum_i\mathsf t_i\omega_i^+$};
\draw[<->] (5.5,-.85)--(7,-.85);
\node[below=2pt] at (6.25,-.85) {buffer $t_*\Delta$};
\end{tikzpicture}
\caption{Heights at a regular nonzero site, with $A_j=\mathsf rL'+h_j$ and
$0\le\omega^+\le\Delta$. Every hit $0<x\le A_j$ lies in the enlarged
core window $0<x'\le A_j+t_*\Delta$. Excluding that window removes hits;
the weighted quantity $W$ and the exceptional-set bounds still control
the sum of the small terms.}
\label{fig:height-buffer}
\end{figure}

\emph{Step 2: the exceptional set.} We claim
\begin{equation}\label{zero:exc}
\begin{gathered}
 \limsup_{N\to\infty}\frac{|\mathcal X|}N\le\beta_L:=
 3\Bigl(L'+\frac{t_*}{\mathsf r}\Delta+6\Bigr)(1+H)(\rho_1+\rho_2),\\
 \rho_1=\Bigl(\frac{e(1+\log u)}{\Delta+1}\Bigr)^{\Delta+1},\qquad
 \rho_2=e^{14-k/2}.
\end{gathered}
\end{equation}

\emph{One-point bounds.} For all large $N$,
\begin{equation}\label{zero:onepoint}
\begin{aligned}
 \sum_{m\le3N}(1+\hat h(m))\ind_{\omega^+(m)>\Delta}&\le3N(1+H)\rho_1,\\
 \sum_{m\le3N}(1+\hat h(m))\ind_{d(m)>N^\theta}&\le3N(1+H)\rho_2 .
\end{aligned}
\end{equation}
For the first, a number $m\le3N$ with $\omega^+(m)>\Delta$ is divisible by a
product $P$ of $\Delta+1$ distinct primes in $(z,3N]$; the number of
$m\le3N$ divisible by $P$, respectively by $Pq^v$ with $q\le w$, is at most
$3N/P$, respectively $3N/(Pq^v)$; and
$\sum_P1/P\le(\sum_{z<p\le3N}1/p)^{\Delta+1}/(\Delta+1)!$ with
$\sum_{z<p\le3N}1/p\le1+\log u$ and $(\Delta+1)!\ge((\Delta+1)/e)^{\Delta+1}$.
For the second use $\eta=2/\log z$. Then
$\ind_{d(m)>N^\theta}\le e^{-k/2}d(m)^\eta$, since
$N^{\eta\theta}=e^{2\theta u}=e^{k/2}$.
Expand $d(m)^\eta=\sum_{e\mid d(m)}\prod_{p\mid e}(p^\eta-1)$.
The primes of $e$ exceed $w$, so counting multiples of $e$ and $eq^v$
as above gives
\[
 \sum_{m\le3N}(1+\hat h(m))d(m)^\eta
 \le3N(1+H)\exp\Bigl(\sum_{p\le z}\frac{p^\eta-1}p\Bigr)
 \le3N(1+H)e^{14}.
\]
Here convexity gives $p^\eta-1\le(e^2-1)(\log p)/\log z$, and the
prime-sum calculation at the start of Appendix~\ref{app:imports} gives
$\sum_{p\le z}(\log p)/p\le2\log z$ for large $z$, bounding the
exponent by $2(e^2-1)<14$.
The same counting with weight $1$ proves both bounds in
\eqref{zero:onepoint} with the factors $1+\hat h(m)$ and $1+H$ omitted.

\emph{Proof of \eqref{zero:exc}.} \emph{(x1).} The number of $n$ with
$q^{e_q}\mid n+j$ for some $q\le w$, or $p^2\mid n+j$ for some $p>w$, is at
most $N(\pi(w)w^{-2}+w^{-1})+w+\sqrt{3N}$; with $S=O(\lambda)$ sites and
$\lambda/w\to0$ the proportion of the non-regular $n$ tends to $0$. For uniform $n\in(N,2N]$ and $|j|\le N$, zero extension and
Lemma~\ref{lem:active-mean} give
$\E|g(n+j)|^{\eta_0}\ll N^{-1}\sum_{m\le3N}|g(m)|^{\eta_0}
\ll e^{\lambda/2}$, since $A(3N)=A(N)+o(1)$.
Apply Lemma~\ref{transfer:geometric-tails} with $r=0$, $H=S$ and
$b=B$ to obtain
\[
 \E\left(\sum_{j>S}|g(n+j)|B^{-j}\right)^{\eta_0}
 \ll e^{\lambda/2}B^{-\eta_0S}+o(1)
 \ll e^{-7\lambda/2}+o(1).
\]
Markov at the fixed level $(\tfrac14B^{-L})^{\eta_0}$ makes the
exceptional proportion tend to zero.

\emph{(x2) to (x4).} Exchange the roles of $n$ and $m=n+j$. For regular
$n\in\mathcal A_s$, by \eqref{zero:height} the quantities $x$, $x'$, $h_j$ and $y$
depend on $m$ only up to the term $\mathsf rj$, and $h_j\le1+\hat h(m)$, since
for $\upsilon_j\ne0$,
\[
 \log_c|\upsilon_j|\le\log_cC_0+(\log_cK_*)
 \left(\sum_{q\in S_0}v_q(m)
 +\sum_{\substack{q\le w,\ q\notin S_0\\v_q(m)\ge2}}v_q(m)\right)
 \le\hat h(m);
\]
if $\upsilon_j=0$, then $h_j=0$. For a
fixed $m$, the site is a hit for at most $L'+h_j/\mathsf r+1$ values of $j$, and
$K\in\mathcal I_j$ holds for at most $L'+(t_*/\mathsf r)\Delta+h_j/\mathsf r+1$ values of $j$,
because $\mathsf rj$ runs through an interval. So by \eqref{zero:onepoint} the
proportions of (x2) and (x3) are at most $3(L'+2)(1+H)\rho_1$ and
$3(L'+\frac{t_*}{\mathsf r}\Delta+2)(1+H)\rho_2$. For fixed $m$ the absolute values of
the terms at all small sites form a geometric progression with ratio
$B^{-1}$ and first term at most $c^{-\mathsf rL'-1}$, so their sum is at most
$B^{-L'}c^{-1}/(1-B^{-1})\le B^{-L'}$. Hence the mean over $n$ of the
contribution in (x4) is at most $3B^{-L'}(\rho_1+\rho_2)$, and by Markov's
inequality the proportion of (x4) is at most
$12B^{-L_0}(\rho_1+\rho_2)\le12(\rho_1+\rho_2)$.

\emph{Step 3: comparison with independent cores.} Under $\P_*$ the
indicators $\xi_{p,j}$, $p\in\mathcal P$, $1\le j\le S$, are independent
with mean $1/p$. Define $d_j=\prod_{p:\xi_{p,j}=1}p$,
$K_{j,i}=\sum_{p\in\mathcal P_i}\xi_{p,j}$ and
$K_j=\sum_i\mathsf t_iK_{j,i}$, and then $Z,W$ as before.
The sites are independent. In one site the largest class mass is at least
$(\lambda-\tfrac12\log\lambda-\log u-O(1))/R$ by
\eqref{prime:mertens}. Let $K_i$ be that class count and
$\sigma_i^2=\sum_{p\in\mathcal P\cap\mathcal P_i}(1/p-1/p^2)$,
so $\sigma_i^2\gg\lambda/R$. Fixing the other class counts, a value
of $K=\sum_i\mathsf t_iK_i$ requires at most one value of $K_i$.
Since $|\E e^{i\vartheta K_i}|\le e^{-2\sigma_i^2\vartheta^2/\pi^2}$
for $|\vartheta|\le\pi$, Fourier inversion gives
\begin{equation}\label{zero:local}
 \sup_\kappa\P_*(K=\kappa)\le\sup_v\P_*(K_i=v)
 \le\frac1{2\pi}\int_{-\pi}^{\pi}e^{-2\sigma_i^2\vartheta^2/\pi^2}\,d\vartheta
 \le\frac1{\sigma_i}\ll\sqrt{R/\lambda}.
\end{equation}

\begin{lemma}\label{lem:zero:laws}
Let $N$ be large, $s\bmod Q$, $1\le m\le2k$, $1\le j_1<\dots<j_m\le S$, and
let $F$ be a function of $(d_{j_1},\dots,d_{j_m})$ with values in $[0,1]$
that vanishes unless every $d_{j_i}\le N^\theta$. Then, uniformly in $s$,
\[
 |\E_sF-\E_*F|\le\varepsilon_1\E_*F+r_N,\qquad
 r_N=\frac{8k^2}w+N^{-1/5},\qquad S^{2k+1}r_N\longrightarrow0.
\]
\end{lemma}

\begin{proof}
We first compare exact core probabilities with independent residue
classes. We then replace each prime's mutually exclusive incidence
vector by independent Bernoulli entries.

For this proof let $\P_\circ$ use independent uniform residues $V_p$ modulo
$p$, with $\xi_{p,j}=\ind_{p\mid V_p+j}$. Fix squarefree cores
$\mathbf d=(d_1,\dots,d_m)$ from $\mathcal P$, each at most $N^\theta$.
Since $p>w>S$, a prime divides at most one of the $n+j_i$; non-coprime
tuples are impossible under $\P_s$ and $\P_\circ$. Otherwise
$D^*=\prod_i d_i\le N^{m\theta}\le N^{1/2}$, and the event of these exact
cores specifies one residue class modulo $D^*$ and avoids the $m$ offsets
for every prime in $\mathcal Q=\{p\in\mathcal P:p\nmid D^*\}$. On the
progression modulo $QD^*$, Lemma~\ref{lem:sieve} with even degree $60k$ gives its count as
\[
 \left(\frac{N}{QD^*}+\vartheta\right)V
 (1+\tfrac12\vartheta'\varepsilon_1)
 +\vartheta''N^{1/4}(\log N)^{2k+1},\qquad
 V=\prod_{p\in\mathcal Q}(1-m/p).
\]
Here the error factors $\vartheta$, $\vartheta'$ and $\vartheta''$
have absolute value at most $1$ and may change at each occurrence.
The $\P_\circ$-probability is $V/D^*$. Divide by
$|\mathcal A_s|=N/Q+O(1)$ and use $Q=N^{o(1)}$; the probability
under $\P_s$ is $(1+\vartheta\varepsilon_1)V/D^*+O(N^{-0.71})$.
There are at most $N^{m\theta}\le N^{1/2}$ core tuples, so
$|\E_sF-\E_\circ F|\le\varepsilon_1\E_\circ F+N^{-1/5}$ for large $N$.
For a single prime, the row at the $m$ selected sites is zero or a unit
vector under $\P_\circ$; its total variation distance from $m$ independent
Bernoulli indicators is at most $m^2/p^2$. Independent coupling over primes
gives $\TV(\P_\circ,\P_*)\le m^2/w$. Thus
\[
 |\E_sF-\E_*F|\le\varepsilon_1\E_*F+(1+\varepsilon_1)m^2/w+N^{-1/5}.
\]
Use $\varepsilon_1\le1$, $m\le2k$, and $\lambda^a/w\to0$ for every fixed
$a$, with $S=O(\lambda)$ and fixed $k$.
\end{proof}

\emph{Step 4: no hit on a residue class.} For $s\bmod Q$ put
\begin{gather*}
 p_j=\P_*(K\in\mathcal I_j),\qquad
 \tilde p_j=\P_*(K_j\in\mathcal I_j,\ d_j\le N^\theta)\le p_j,\\
 \Upsilon(s)=\sum_{j\le S}p_j,\qquad
 \Phi(s)=\sum_{j\le S}\E_*\phi_j(K),\qquad\Pi(s)=\prod_{j\le S}(1-\tilde p_j).
\end{gather*}

\begin{lemma}\label{lem:zero:class}
Let $\Upsilon(s)\le k/10$ and $\tilde p_j\le\frac14$ for all $j$.
Then, with an $o(1)$ that tends to $0$ as $N\to\infty$ uniformly in $s$,
\begin{multline*}
 \P_s\bigl(Z=0,\ W<M_0\bigr)\ge\Pi(s)\Bigl(1-\frac{4\Phi(s)}{3M_0}\Bigr)\\
 -\Bigl(1+\frac{\Phi(s)}{M_0}\Bigr)\bigl(2e^{-(2k-2)}+2\varepsilon_1e^{k/10}\bigr)
 -o(1).
\end{multline*}
\end{lemma}

\begin{proof}
Bonferroni bounds control the no-hit event; the same expansion with
one inserted weight controls the remaining tail.

Let $H_j=\{K_j\in\mathcal I_j,\ d_j\le N^\theta\}$ and
$V_j=\phi_j(K_j)\ind_{d_j\le N^\theta}$. Then $Z=\sum_j\ind_{H_j}$,
$W=\sum_jV_j$, and $V_j>0$ implies $H_j^c$. Under $\P_*$ the sites are
independent. Write
$S_m^*=\sum_{j_1<\dots<j_m}\P_*(H_{j_1}\cap\dots\cap H_{j_m})$; then
$S_m^*\le\Upsilon(s)^m/m!$. Apply the lower Bonferroni bound through
order $2k-1$ and Lemma~\ref{lem:zero:laws} to each term. All additive
errors total $O(S^{2k}r_N)=o(1)$, while the relative errors total at most
$\varepsilon_1e^{k/10}$. Since
$S_{2k}^*\le(e/20)^{2k}\le e^{-2k}$, this gives
\begin{equation}\label{zero:nohit}
 \P_s(Z=0)\ge\Pi(s)-2e^{-2k}-2\varepsilon_1e^{k/10}-o(1).
\end{equation}
For the weights put $q=2k-2$ and $Z_{(j)}=\sum_{i\ne j}\ind_{H_i}$.
The upper Bonferroni bound gives
\[
 V_j\ind_{Z=0}\le V_j\sum_{m=0}^{q}(-1)^m\binom{Z_{(j)}}m.
\]
Every term depends on at most $q+1\le2k$ cores and satisfies the support
condition of Lemma~\ref{lem:zero:laws}. Under $\P_*$ its expectation
factors into $\hat\phi_j=\E_*V_j$ and the corresponding event probability
at the other sites. The upper Bonferroni remainder is at most the
$q$-th elementary symmetric sum, bounded by
$(ek/(10q))^q\le e^{-q}$,
since $q=2k-2\ge k$ and $e^2<10$. Consequently
\[
 \E_s[V_j\ind_{Z=0}]\le
 \hat\phi_j\prod_{i\ne j}(1-\tilde p_i)
 +\hat\phi_j\bigl(2e^{-q}+2\varepsilon_1e^{k/10}\bigr)
 +O(S^{2k}r_N).
\]
Sum over $j$, use $1-\tilde p_j\ge3/4$,
$\sum_j\hat\phi_j\le\Phi(s)$ and $S^{2k+1}r_N=o(1)$, to obtain
\[
 \E_s[W\ind_{Z=0}]\le\Phi(s)\bigl(\tfrac43\Pi(s)+2e^{-(2k-2)}
 +2\varepsilon_1e^{k/10}\bigr)+o(1).
\]
Finally $\P_s(Z=0,W<M_0)\ge\P_s(Z=0)-\E_s[W\ind_{Z=0}]/M_0$.
\end{proof}

\emph{Step 5: averages over the residue classes.} Let $s$ be uniform
modulo $Q$, and write $\P_{\rm res},\E_{\rm res}$ for this outer law
and expectation. The notation $\P_s,\E_s$ continues to refer to
$n$ uniform on the fixed class $\mathcal A_s$.
For each fixed $j$ the residue $b=s+j$ has the same uniform law, and the
valuations $v'_q(b)$, $q\le w$, are independent with
$\P_{\rm res}(v'_q(b)\ge v)\le q^{-v}$.

\emph{(a)} Let $D_w=\P_{\rm res}(\upsilon(b)\ne0)$. The omitted local
factors at valuations $0$ and $1$ outside $S_0$ are nonzero, so this is
exactly $D_w$ of Lemma~\ref{lem:zero:support}. Hence
$D_w=\delta(g)+O(1/w)$. We have
$\E_{\rm res}\Upsilon(s)\le\bar\Upsilon_N$, where
\[
 \bar\Upsilon_N:=D_w\left(L'+\frac{t_*}{\mathsf r}\Delta\right)
                   +\frac{1+H}{\mathsf r}+1=O(L).
\]
Indeed, rename $b=s+j$ separately in each summand of the average.
The empty-set convention at a zero coefficient then gives the exact identity
\[
 \E_{\rm res}\Upsilon(s)=\E_{\rm res}\E_K\,\ind_{\upsilon(b)\ne0}
 \#\bigl\{j\le S:\ 1\le \mathsf rj-(\Gamma(b)+K)
                    \le \mathsf rL'+h(b)+t_*\Delta\bigr\}.
\]
The interval count is at most
$L'+(t_*/\mathsf r)\Delta+h(b)/\mathsf r+1$. Retain the support indicator on its first two
terms and use $\E_{\rm res}h(b)\le1+H$ for the remainder. No independence of the
support indicator and $h(b)$ or $\Gamma(b)$ is required. For fixed $L$,
\[
 \bar\Upsilon_N\longrightarrow
 \bar\Upsilon:=\delta(g)\left(L'+\frac{t_*}{\mathsf r}\Delta\right)
                         +\frac{1+H}{\mathsf r}+1.
\]

\emph{(b)} $\E_{\rm res}\Phi(s)\le1$: for fixed $b$ and $K$ the positive values of
$y$ form part of a progression with difference $\mathsf r$, so
$\sum_jc^{-y}\ind_{y\ge1}\le c^{-1}/(1-B^{-1})\le1$.

\emph{(c)} $\P_{\rm res}(\max_{j\le S}h_j>\lambda^{1/4})\to0$.
Since $K_*^{\eta_0/2}=\sqrt{3/2}\le\sqrt2$, the local growth bounds give
\[
 \begin{aligned}
 \E_{\rm res}c^{\eta_0h(b)/2}
 &\le cC_0^{\eta_0/2}
   \prod_{q\in S_0}(1-\sqrt2/q)^{-1}
   \prod_{q\notin S_0}\left(1+\sum_{v\ge2}(\sqrt2/q)^v\right)\\
 &\le cC_0^{\eta_0/2}e^4
        \prod_{q\in S_0}(1-\sqrt2/q)^{-1}=:C_h<\infty.
 \end{aligned}
\]
For the last product over nonexceptional primes, the $q=2$ geometric
sum is less than $2$, while the sum over integers $q\ge3$ is at most
$4\sum_{q\ge3}q^{-2}<2$. The exceptional product is finite and every
$q\ge2$ exceeds $\sqrt2$. Markov and a union bound over $S=O(\lambda)$
sites prove the claim. The constants and the required scale may depend
on the fixed coefficient sequence.

Let $\cG$ be the set of $s$ with $\Upsilon(s)\le k/10$,
$\Phi(s)\le5/\delta$ and $\max_jh_j\le\lambda^{1/4}$.
For all sufficiently large $L$, (a), $D_w\le1$, and Markov give
$\P_{\rm res}(\Upsilon(s)>k/10)\le10\bar\Upsilon_N/k\le\delta/5$.
Together with (b) and (c), this gives
$\P_{\rm res}(s\notin\cG)\le\delta/2$ for large $N$. For
$s\in\cG$, $|\mathcal I_j|\le \mathsf rL'+t_*\Delta+\lambda^{1/4}+1$, so by
\eqref{zero:local}
$\max_j\tilde p_j\le\max_jp_j\ll_R\lambda^{-1/4}\to0$, and
$\Pi(s)\ge\exp(-(1+o(1))\Upsilon(s))$. Moreover
$\Phi(s)/M_0\le20B^{-L_0}/\delta\le\frac12$. Lemma~\ref{lem:zero:class}
therefore gives, uniformly for $s\in\cG$,
\[
 \P_s(Z=0,\ W<M_0)\ge\tfrac13e^{-(1+o(1))\Upsilon(s)}-\eta_L-o(1),\qquad
 \eta_L=3e^{-(2k-2)}+3\varepsilon_1e^{k/10} .
\]

\emph{Step 6: conclusion.} By Lemma~\ref{lem:zero:det},
$|\mathcal A_s|=(1+o(1))N/Q$, Jensen's inequality for the convex function
$e^{-x}$ under the law of $s$ conditioned on $\cG$, and
$\E_{\rm res}[\Upsilon\mid\cG]\le\bar\Upsilon_N/(1-\delta/2)
\le(1+\delta)\bar\Upsilon_N$,
\begin{multline*}
 \frac1N\#\{N<n\le2N:\|B^n\alpha\|<B^{-L}\}\\ \ge
 (1-o(1))\,\tfrac13\bigl(1-\tfrac\delta2\bigr)
 e^{-(1+o(1))(1+\delta)\bar\Upsilon_N}-\eta_L-\frac{|\mathcal X|}N-o(1).
\end{multline*}
Let $N\to\infty$, use \eqref{zero:exc} and
$\bar\Upsilon_N\to\bar\Upsilon$: the lower limit is at least
$\frac14e^{-(1+\delta)\bar\Upsilon}-\eta_L-\beta_L$. Now
\[
 (1+\delta)\bar\Upsilon
 \le\delta(g)(1+\epsilon/8)^2L+C
 \le(\delta(g)+\epsilon/3)L+C,
\]
where $C$ is independent of $L$. The last inequality uses only
$\delta(g)\le1$ and $0<\epsilon<1$. Since $k=L^2$ and
$\varepsilon_1\le e^{-100k}$, we have $\eta_L\le6e^{-7L}$ for large $L$.
Also $\rho_2=e^{14-L^2/2}\le e^{-125L}$ for $L\ge251$.
Finally, $u=L^4$ and $\Delta+1\ge\epsilon \mathsf rL/(8t_*)$ give
$\rho_1\le\exp\bigl(-\frac{\epsilon \mathsf rL}{8t_*}
\log\frac{\epsilon \mathsf rL}{40et_*\log L}\bigr)\le e^{-3L}$ for large $L$. Hence
the lower limit is at least $e^{-(\delta(g)+\epsilon)L}$ for all
$L\ge L_\epsilon$: the errors are $O(L)e^{-3L}$, whereas the main term
is a fixed positive multiple of $e^{-(\delta(g)+\epsilon/3)L}$.
For nonnegative coefficients Lemma~\ref{lem:zero:det} gives the same
calculation for the one-sided zero-block event. Finally, the assertion
for any $\epsilon\ge1$ follows from the assertion for a smaller positive
$\epsilon$. \qed

\begin{remark}\label{rem:zero}
The support density enters through the averaged interval count in
Step~5.
\end{remark}

\subsection{The Pisot orbit verification}\label{app:pisot-verification}
The targets have one expanding direction and a uniformly contracting
past. We first specify their geometry and then verify the common frame.
Use the matrix and projections of Section~\ref{sec:pisot}.

Choose an integer $J$ with $(1+\|\Phi\|_\infty)/J<1/4$, using the maximum
norm and its induced matrix norm. For $\theta\in\Theta=[0,1/J)^q$ let
$\mathcal P_\theta$ be the translated partition into half-open cubes of
side $1/J$ and $\mathcal P_\theta^{(r)}=\bigvee_{0\le k<r}T_\Phi^{-k}\mathcal
P_\theta$. Integrate over $\Theta$ with normalized Lebesgue measure.
Lemmas~\ref{lem:bilateral} and \ref{lem:cubes} give (M1)--(M3).
\begin{enumerate}[label=\textup{(M\arabic*)},leftmargin=*]
\item the bilateral identity, for every $m\ge0$,
\[
 \Phi^mx_u\equiv\sum_{j\ge1}u(m+j)\beta^{-j}e_u
 -\sum_{j=0}^{m-1}u(m-j)\Phi^jP_sv\pmod{\Z^q};
\]
\item $|\mathcal P_\theta^{(r)}|\le K_r:=C_A(qr+1)^q2^{rh}$ for all $r\ge1$
and $\theta$;
\item the perturbation inequality: if $X_d$ and $\Delta_d$, $d\in\cD$,
are random points of $\mathbb R^q$ and $0\le e\le1/(2J)$ satisfies
$\E\|\Phi^k\Delta_d\|_1\le e$ for every $d$ and $k<\ell$, put
\[
 A_\theta=(\mathcal P_\theta^{(\ell)}(X_d))_d,\qquad
 B_\theta=(\mathcal P_\theta^{(\ell)}(X_d+\Delta_d))_d.
\]
Then, in both directions,
\[
 \int_\Theta H(A_\theta\mid B_\theta)\,d\theta
 \le M\ell\{h_2(Je)+qJe\log_2J\},
\]
and the same bound holds with $A_\theta,B_\theta$ interchanged.
\end{enumerate}

\begin{lemma}[Targets]\label{lem:targets}
There are $C_T,\gp_\Phi>0$, depending on $\Phi,v,J$ only, such that
for all $\theta$, all integers $\ell\ge1$, all atoms $A$ of
$\mathcal P_\theta^{(\ell)}$ and all $\Sigma\in\mathbb R^q$ the set
\[
 \{T\in\mathbb R:\ \Sigma+Te_u\in A+\mathbb Z^q\}
\]
is contained in a countable union of closed intervals of length at most
$C_T\beta^{-\ell}$, any two at distance at least $\gp_\Phi$.
\end{lemma}

\begin{proof}
Let $C_k\subset\mathbb R^q$, $0\le k<\ell$, be half-open cube lifts of
the successive cube labels of $A$. For $z\in\mathbb Z^q$ put
$I_z=\{T:\Sigma+Te_u\in C_0+z\}$ and let $E_z$ be the part of the target
set in $I_z$. Each $I_z$ is a possibly empty bounded interval. If
$T\in I_z$, $T'\in I_{z'}$ and $z\ne z'$, then
$|T-T'|\,\|e_u\|_\infty>1-1/J$. Thus their closures have mutual distance at least
$\gp_\Phi:=(1-1/J)/\|e_u\|_\infty$.

For $T,T'\in E_z$, choose $n_k\in\mathbb Z^q$ such that
$r_k=\Phi^k((T-T')e_u)-n_k$ is the difference of lifts into $C_k$.
Then $\|r_k\|_\infty<1/J$ and $n_0=0$. The integer vector
$n_{k+1}-\Phi n_k=\Phi r_k-r_{k+1}$ has norm less than
$(1+\|\Phi\|_\infty)/J<1$, so every $n_k=0$. Hence
$|T-T'|\le\beta^{1-\ell}/(J\|e_u\|_\infty)$.
For each nonempty $E_z$ take its closed interval hull. It is contained
in the closure of $I_z$, so these hulls retain the displayed separation,
and their lengths are at most $C_T\beta^{-\ell}$ with
$C_T=\beta/(J\|e_u\|_\infty)$. The index set is countable.
\end{proof}

Lemma~\ref{lem:mme} turns full itinerary entropy into uniform distribution.

Greedy digits are generated by $T_\beta(x)=\{\beta x\}$ on $[0,1)$.
This orbit differs from the powers in part~\textup{(ii)}: for nonintegral
$\beta$, $T_\beta^2(\beta^{-1})=0$, whereas
$\{\beta^2\beta^{-1}\}=\{\beta\}\ne0$.

\begin{proof}[Proof of Theorem~\ref{thm:J}]
The contracting past is an outer shift; all entropy comes from the
forward exchange construction. Put $\lambda=A(Y)$, use the common
sample with $\eta_0=\log(3/2)/\log K_*$, and set
\[
 c_\Phi=\min(\log\beta,-\log\rho_\Phi),\quad
 H=\left\lceil\frac{4\lambda}{\eta_0c_\Phi}\right\rceil,\quad
 L'=\ell+H,\quad
 \mathcal T=\Z\cap[-(H+1)D,D(\ell+H+1)].
\]
Here $H=O_{\Phi,u}(\lambda)=o(\ell)$, $|\mathcal T|\le\lambda^3$,
$\operatorname{diam}\mathcal T<\lambda^{12}$ and
$\mathcal T\subset[-\sqrt N,\sqrt N]$ for large $Y$.
Also $|\mathcal T|\le D(\ell+2H+2)+1=O(M\ell)$, which is the
size bound needed for the remainder entropy.
The active window still has mean $\mu=\lambda+O(\nu)$.
Lemma~\ref{lem:active-mean}, the at most $d$ preimages of $m_d$, and
$\mu_N(\{n\})\le2/N$ give
\[
 \E_{\mu_N}|u(m_d+j)|^{\eta_0}\ll_u De^{\lambda/2}
 \qquad(|j|\le N),\qquad
 De^{\lambda/2}(\beta^{-\eta_0H}+\rho_\Phi^{\eta_0H})
 \ll De^{-7\lambda/2}=o(1).
\]
Thus Lemma~\ref{lem:truncation} gives recovery cost $o(M\ell)$.
Lemmas~\ref{lem:active-structure}, \ref{lem:Frest} and \ref{lem:model},
applied to $\mathcal T$, give the same coefficient decomposition,
remainder entropy $o(M\ell)$ and coupling error $4\lambda^{-4}$ as
in the forward model. All retained backward arguments are positive.
At a rough site satisfying (Q), the multiplier is
$C_*\prod_i a_i^{V_{t,i}}$.
Choose a class of largest window mass as pivot, so $\mu_1\ge\mu/R$.
Every $\alpha_0=\log_{a_1}\beta$ is irrational: a relation
$\beta^v=a_1^u$, $u,v\ge1$, would give $z^v=a_1^u$ at a conjugate
$|z|<1$. It has finite type by \eqref{X:type}; the finitely many
choices have uniform constants.

Define the model point by replacing all class counts in both sums
of the bilateral truncation by their Poisson counterparts. Condition
on the cell multisets and every outer count, including all backward
counts and forward nonmembers. The remaining point has the form
$\Sigma_d+U_d^{\rm c}e_u$, where $U_d^{\rm c}$ is the sum of the forward
member contributions and $\Sigma_d$ is now fixed.
Lemma~\ref{lem:targets} gives scalar targets for $U_d^{\rm c}$;
division by $C_*$ scales their lengths and gaps by $1/|C_*|$ and
reflects them if necessary. The conditional assignment proof of
\eqref{X:atom} applies to these targets, uniformly in $\Sigma_d$,
$\theta$ and the outer counts. Multiplication over rows and removal
of the outer conditioning give (i) with
$G_s(w,e)=\sum_dP_d(e)\log_2(1/\vartheta)$.
By \eqref{X:gain} and Lemma~\ref{lem:coverage},
\[
 \frac1{L^*}\sum_s\E_{N,s}G_s(W,\eta^*)
 \ge(1-o(1))M\ell\alpha_0\log_2a
 =(1-o(1))M\ell\log_2\beta.
\]
This is condition (ii). The alphabet bound (M2) has
$\log_2K_r=r\log_2\beta+O_{\Phi,v}(\log(r+1))$.
Proposition~\ref{prop:frame} and Lemma~\ref{lem:mme}(i) now prove
uniform distribution. Only forward iterates of $T_\Phi$ were used,
so unimodularity is unnecessary.
\end{proof}

\input{sections/pisot_word_rates}

\subsection{The active-prime converse}\label{app:active-prime-converse}
We prove the assertion of Paragraph~\ref{par:active-prime-sharpness}.
Indeed, put $h=\mu_{\rm Mob}*g$ and
$\eta=\log(3/2)/\log K_*$. The function $h/C_*$ is multiplicative.
Outside $S_0$ its local values are $G_p(j)-G_p(j-1)$; the value at
$p$ is $\sum_i(a_i-1)\ind_{p\in\mathcal P_i}$. For $j\ge2$ the
$\eta$-power of the local difference is $O((3/2)^j)$.
The finitely many exceptional Euler factors are finite because
$3/2<2$, and the non-exceptional factors of degree at least two are
$1+O(p^{-2})$. Hence
\[
 \sum_{d\ge1}\frac{|h(d)|^\eta}{d}<\infty.
\]
The integer-valued functions
$g_R(n)=\sum_{d\mid n,\,d\le R}h(d)$ are periodic and satisfy
\[
 \frac1X\sum_{n\le X}|g(n)-g_R(n)|^\eta
 \le t_R:=\sum_{d>R}\frac{|h(d)|^\eta}{d}\longrightarrow0.
\]
Lemma~\ref{transfer:periodic-approximation} excludes a Haar-generic
orbit. Lemma~\ref{lem:mme}(ii), or the power-orbit criterion in an
integer base, excludes the corresponding scalar normality.

\subsection{Additive coefficients}\label{app:additive-pisot}
\begin{proof}[Proof of Theorem~\ref{thm:addpisot}]
After identifying the torus orbit, we remove prime-power increments by
periodic approximation; this also proves necessity. For sufficiency,
we scale the model by the active-prime sum and retain a class of primes
with one fixed nonzero value of $f(p)$.

Let $\Phi$ be the companion matrix of the minimal polynomial of $\beta$,
with ones on its superdiagonal. For $w(z)=(1,z,\ldots,z^{q-1})^T$ we have
$\Phi w(z)=zw(z)$ at every conjugate $z$. The trace vector
$v=\sum_z w(z)$ is integral and $P_uv=w(\beta)$. Thus the vector in (ii)
is the orbit of $x_f$. Lemma~\ref{lem:mme}(ii) gives
(ii)$\Leftrightarrow$(iii). If $\alpha\in\mathbb Q(\beta)$, take
$a\ge1$ integral with $a\alpha$ an algebraic integer. The integer
$\operatorname{Tr}(a\alpha\beta^m)$ differs from $a\alpha\beta^m$ by
$o(1)$, contradicting (ii). The example follows on expanding the geometric
series, with $f(n)=\sum_{p\in\mathcal A,\ p\mid n}1$.

\emph{Removing prime powers.} For
$e(n)=\sum_{a\mid n}c_a$ with $c_a\in\Z$ and
$\sum_a|c_a|/a<\infty$, the truncation
$e_Q(n)=\sum_{a\mid n,\,a\le Q}c_a$ is periodic and
\[
 \frac1X\sum_{n\le X}|e(n)-e_Q(n)|
 \le\eta_Q:=\sum_{a>Q}\frac{|c_a|}{a}\longrightarrow0.
\]
Lemma~\ref{transfer:periodic-approximation} shows that addition of
$x_e$ preserves Haar genericity in both directions and that its own
orbit is not Haar-generic. Put $F(n)=\sum_{p\mid n}f(p)$.
For $e=f-F$, the only nonzero increments are
$c_{p^j}=f(p^j)-f(p^{j-1})$, $j\ge2$, whose reciprocal-weighted
absolute sum is $O_C(\sum_p p^{-2})<\infty$.
If (i) fails, the prime increments also have finite sum, because
$|f(p)|\le C$; the same lemma then excludes (ii) for $f$ itself.
For sufficiency it remains to treat $F$.

\emph{Scaling by the active primes.} Let $Y\to\infty$ and put
\[
 A=2+\sum_{p\le Y:\, f(p)\ne0}p^{-1},\qquad \nu=\log A,\qquad
 D=\lfloor e^{\sqrt\nu}\rfloor,\qquad \ell=\lceil\nu^2\rceil .
\]
Use the sample $N=DY$, $s\bmod L^*$, $d\in\cD$ of Appendix~\ref{app:normality-frame}.
Use Lemma~\ref{lem:truncation} with $\eta_0=1$ and
\[
 H=\left\lceil\frac{3\nu}{\min(\log\beta,-\log\rho_\Phi)}\right\rceil.
\]
For $|j|\le N$ the $\mu_N$-mean of $|F(m_d+j)|$, with $F=0$ at
nonpositive arguments, is $O_C(DA)$: each argument has probability at
most $2D/N$, and
\[
 \sum_{n\le4N}|F(n)|
 \le4CN\sum_{p\le4N:\,f(p)\ne0}p^{-1}=O_C(NA)
\]
by \eqref{prime:mertens}. The function $F$ has polynomial growth, and
$DA(\beta^{-H}+\rho_\Phi^H)\ll\exp(-2\nu+\sqrt\nu)\to0$.
Thus the common truncation has recovery cost $o(M\ell)$.

Use the integer offsets
$\mathcal T=\Z\cap[-(H+1)D,D(\ell+H+1)]$.
They number $O(D\ell)\le A^3$ and have diameter less than $A^{12}$
for large $Y$. For every nonzero value $b$ of $f$ on primes put
\[
 \mathcal P'_b=\{p\in\mathcal P(A,N):f(p)=b\},\qquad
 Z_{t,b}=\sum_{p\in\mathcal P'_b}\ind_{p\mid n+t},\qquad
 \mu_b=\sum_{p\in\mathcal P'_b}\frac1p.
\]
Since $A\le2\log\log N$, $L^*\le N^{1/8}$ and the modelled primes
exceed $D$, Lemma~\ref{lem:model} with $\xi=A$ and $Q=L^*$ couples
these counts to independent $Z^*_{t,b}\sim\mathrm{Pois}(\mu_b)$ with
mismatch at most $4A^{-4}$, uniformly in $s$.
For large $Y$ the prime window lies below $Y$. The omitted primes up to
$Y$ have reciprocal sum at most
$4\nu+\log(12\nu)+C=O(1+\nu)$, so
$\sum_b\mu_b=A-O(1+\nu)$. Hence a value $b\ne0$ with largest $\mu_b$
has $\mu:=\mu_b\asymp_C A$, even for arbitrarily slow divergence,
since there are at most $2\lfloor C\rfloor$ values.

At $t=t_d+dj$ the contribution of $p\le D$ to $F(m_d+j)$ is fixed by
$s$, since $p\mid m_d+j$ exactly when $p^{v_p(d)+1}\mid s+t$.
For $p>D$ the divisibility test is $p\mid n+t$, independently of $d$.
Thus the coefficient is a known integer plus $\sum_{b'}b'Z_{t,b'}+W_t$,
where $W_t$ sums $f(p)$ over primes $p>D$ outside $\mathcal P(A,N)$ dividing $n+t$.
Uniformly in $s,t$, $\E_{N,s}|W_t|\ll_C1+\nu$: sum $1/p+2L^*/N$
up to $\sqrt{3N}$ over the two omitted ranges, using Mertens, and allow
one prime above $\sqrt{3N}$. By (E1) and \eqref{read:average}, the joint
remainder $W$ at the read offsets has average entropy over $s$ at most
$O_C(|\mathcal T|\rho_{\rm div}(D)\log(2+\nu))=o(M\ell)$.

\emph{One count per pivot.} Put
\[
 T=\lceil\nu\sqrt\mu\rceil,\qquad L_0=\lceil\nu^{9/10}\rceil,
 \qquad k=\lceil\log_\beta T\rceil+L_0.
\]
For each $d$ partition $[k,\ell-k]\cap\Z$ into full blocks of $k+L_0$
consecutive positions and a leftover. In the last $L_0$ positions of each
full block choose the first rough site among
\S\ref{ssec:unshared}, when it exists. By Lemmas~\ref{lem:unshared}
and \ref{lem:chain} this site is unshared, and the probability over $s$
of missing a block is $o(1)$, since $\varrho L_0\to\infty$.
Keep it when $|Z^*_{t,b}-\mu|\le T$, an event of probability
$1-O(\nu^{-2})$ by Chebyshev. If $P$ is the total number kept, then
\[
 \E_{s,Z^*}P\ge(1-o(1))\frac{M\ell}{k+L_0},
\]
since $k=O(\nu)=o(\ell)$ and $L_0=o(k)$.

For a fixed remainder pattern reveal the central-event indicators at
these candidates and every model count except the retained ones; call
this information $\eta$. Given $\eta$, the retained counts are independent
Poisson variables conditioned on the central event. Each has maximum
atom at most $\vartheta=C_0/\sqrt\mu$ by
Lemma~\ref{lem:poissonmass}. At position $j$ its contribution along $e_u$
is $bZ^*_{t,b}\beta^{-j}$. Move its smallest possible value into the fixed
shift. The remaining contribution is nonnegative, has range width at most
$2CT\beta^{-j}$, and has lattice spacing at least $\beta^{-j}$.

Successive pivots of the same dilation are more than $k$ positions apart.
The width of all later pivots, divided by the current lattice spacing, is
at most
\[
 \frac{2CT\beta^{-k}}{1-\beta^{-1}}
 \le\frac{2C\beta^{-L_0}}{1-\beta^{-1}}\longrightarrow0.
\]
The current width is at most $2CT\beta^{-k}\to0$, since $j\ge k$.
Also, because $j\le\ell-k$, the target interval width divided by the
current spacing is at most $C_T\beta^{-k}\to0$.
Thus, for large $Y$, the current range is at most $\gp_\Phi/2$, the later
width at most $\gp_\Phi/4$, and a one-step test interval of
Lemma~\ref{lem:tower} contains at most one lattice value.
Lemma~\ref{lem:targets} supplies its target intervals. Unshared sites
belong to just one dilation, so the conditional joint itinerary atom has
probability at most $\vartheta^P$.

With $h=\log_2\beta$,
\[
 \log_2(1/\vartheta)=\tfrac12\log_2\mu-O(1)
 =(1-o(1))(k+L_0)h.
\]
Hence conditions (i) and (ii) of Proposition~\ref{prop:frame} hold with
$G_s(w,e)=P(e)\log_2(1/\vartheta)$. The model and remainder bounds above,
and Lemma~\ref{lem:truncation}, give the other hypotheses and imply (ii)
of the theorem.
\end{proof}
\subsection{Periodic factors}\label{app:addpisot-twist}
\begin{proof}[Proof of Theorem~\ref{thm:addpisot-twist}]
Lemma~\ref{lem:mme}(ii) gives (ii)$\Leftrightarrow$(iii), and the
trace argument in the proof of Theorem~\ref{thm:addpisot} excludes
$\alpha\in\mathbb Q(\beta)$ under (ii). Write
$F(n)=\sum_{p\mid n}f(p)$ and $\|\chi\|=\max|\chi|$.

\emph{Periodic approximation.} Let $(c'_a)$ be thin and
$e'(n)=\sum_{a\mid n}c'_a$. The part of $\chi e'$ with $a\le Q$ is an
integer-valued periodic sequence, and
$\sum_{n\le X}|\chi(n)e'_{>Q}(n)|\le\|\chi\|X\sum_{a>Q}|c'_a|/a$;
the periodic sequence $\pi$ approximates itself. By
Lemma~\ref{transfer:periodic-approximation}, adding $x_{\chi e'}$,
$x_e$ or $x_\pi$ preserves Haar genericity in both directions.
With $e'=f-F$, which is thin as in the step ``Removing prime powers''
of the proof of Theorem~\ref{thm:addpisot}, the orbit of
$x_{\chi f+e+\pi}$ is Haar-generic if and only if that of
$x_{\chi F}$ is. If (i) fails, then $F$ itself is thin, with
$c'_p=f(p)$; the sum of the periodic approximants of
$\chi(f-F)$, $\chi F$, $e$ and $\pi$ approximates the whole
coefficient sequence, and the same lemma excludes (ii), for every
periodic $\chi$.

\emph{Sufficiency.} Assume (i), and follow the proof of
Theorem~\ref{thm:addpisot} for $u=\chi F$, with the same parameters,
sample, offsets, classes $\mathcal P'_b$, model and candidates;
$|u|\le\|\chi\|\,|F|$ gives the common truncation. Two points change.

\emph{The factor is part of the remainder.} For $n\in I_{N,s}$ put
$s'=n\bmod k_0L^*$. If $t=t_d+dj$ is an offset of $d$, at a forward
or a backward position $j$, then $d\mid s'+t$ and
$m_d+j\equiv(s'+t)/d\pmod{k_0}$, because $d\mid L^*$. Given $s$, the
lift $s'$ takes at most $k_0$ values. Hence
$H_{N,s}(W,s')\le H_{N,s}(W)+\log_2k_0$, and the average entropy of
the remainder $W'=(W,s')$ is still $o(M\ell)$. For a fixed pattern
$w'=((w_t)_t,s')$ put
\[
 C_{d,j}(\zeta,w')=\chi\Bigl(\frac{s'+t}{d}\Bigr)
 \Bigl(a_{d,t}+\sum_{b'}b'\zeta_{t,b'}+w_t\Bigr),
\]
where $a_{d,t}$ is the known integer of that proof, the contribution
of the primes $p\le D$, which is fixed by $s$. Define
the model point by inserting $C_{d,j}(\zeta,w')$ for $u(m_d+j)$ in
both sums of $\widetilde X_d$ in Lemma~\ref{lem:truncation}. At
$(\zeta,w')=(Z,W')$ this is the truncated point of that lemma for
$u=\chi F$; its itineraries define $\widetilde A_{\theta,w'}$. For
each fixed admissible pattern, apply
Proposition~\ref{prop:frame}\textup{(i)} under the model law on the
original class $s$. Part \textup{(ii)} uses the gain under the actual
coupling.

\emph{The factor does not vanish at a pivot.} Let $Y$ be so large
that $D$ exceeds every prime factor of $k_0$. If the site is rough
at $(d,j)$, then for every admissible pattern the integer
$(s'+t)/d\equiv x_0+j\pmod{L^*/d}$ has no prime factor at most $D$,
as in Lemma~\ref{lem:unshared}. So it is coprime to $k_0$, and
$c_{d,j}=\chi((s'+t)/d)$ is a nonzero integer with
$|c_{d,j}|\le\|\chi\|$. An unshared site is read by one dilation
only, at one position, so its retained count $Z^*_{t,b}$ enters
$C_{d,j}$ and no other coefficient. After the revelation used in
Theorem~\ref{thm:addpisot}, the fixed shift contains all backward
terms and all forward terms except the contributions
$c_{d,j}\,bZ^*_{t,b}\beta^{-j}$ of the retained counts along $e_u$.
After its smallest possible value is moved into the fixed shift,
such a contribution is nonnegative, with range width at most
$2C\|\chi\|T\beta^{-j}$ and lattice spacing at least $\beta^{-j}$.
The remaining estimates hold with $C\|\chi\|$ in place of $C$ and
give condition (i) of Proposition~\ref{prop:frame} with the same
gain. The candidates and the number $P$ of retained pivots depend on
$s$ and $Z^*$ only, so the lower bound for $\E_{s,Z^*}P$ holds under
the actual coupling; this is condition (ii).
Lemma~\ref{lem:truncation} gives (ii) of the theorem for $\chi F$.
\end{proof}

\subsection{The profile criterion}\label{app:profile}
This subsection proves Theorem~\ref{thm:K}: diverging spread gives
normality by the entropy frame with one central Poisson count per
pivot (Proposition~\ref{prop:positive}), bounded spread a nonzero Weyl
average (Proposition~\ref{prop:bounded}).

\subsubsection{Comparison of windows}\label{app:profile-comparison}
This subsection records the comparison argument needed when several
windows of \eqref{K:slope} are traversed. Put $Q=2\Gamma^2$ and $H=\lceil c\sqrt V/3\rceil$ for a
large integer $V$. If integers $a,b\in[3V/4-1,5V/4+1]$ satisfy
$|a-b|\le H$, their forward windows overlap in an interval with integer
endpoints of distance at least $c\sqrt V/2$. Comparing the lower
bound from one window with the upper bound from the other gives,
in both directions,
\[
 s_b\le\Gamma^2s_a+\frac{4\Gamma}{c\sqrt V}.
\]
If $s_v\sqrt v\to\infty$, the additive term is absorbed by
$\Gamma^2s_a$, uniformly in this range. Thus, whenever
$[V-rH,V+rH]\subset[3V/4-1,5V/4+1]$, every integer $u$ in that
interval satisfies $Q^{-r}s_V\le s_u\le Q^rs_V$. Splitting an interval
with integer endpoints in this range into at most $2r+1$ pieces of
length at most $H$, and using monotonicity, gives the two bounds in
\eqref{K:slope} with effective factor $\Gamma Q^r$ and additive error
$2r+1$. If an interval fits in the window at its own left endpoint,
that application still has error $1$.

If instead $s_V\sqrt V\le C_0$, the same comparison gives, along
successive steps, the recurrence
$b_{j+1}\le\Gamma^2b_j+4\Gamma/c$ for $b_j=\sqrt V\,s_{u_j}$.
Consequently $b_j\ll Q^j$ and the profile increment in that step is
$O(Q^{j+1})$. Reaching $V+\lfloor x\sqrt V\rfloor$ takes at most
$3|x|/c+2$ steps, including the final shorter step. Hence, with constants
$C_1<\infty$ and $M_0=Q^{3/c}>1$ depending only on $c,\Gamma,C_0$,
\[
 \bigl|\psi(V+\lfloor x\sqrt V\rfloor)-\psi(V)\bigr|
 \le C_1M_0^{|x|}\qquad(|x|\le\sqrt V/4).
\]
These comparisons also prove the equivalence in Theorem~\ref{thm:K}. If
$s_v\sqrt v\to\infty$, apply the lower bound in \eqref{K:slope} on
$[v,v+\lfloor\min(c,1)\sqrt v\rfloor]$ and use monotonicity. Conversely,
a subsequence with bounded $s_v\sqrt v$ has bounded root-length
increments by the last display at $x=1$.

The growth bound of class $\mathcal A$ follows from \eqref{K:slope}.
After reflection suppose that $\psi$ is non-decreasing for integers
$n\ge N$, and put $F_n=\psi(n)-\psi(N)\ge0$ and
$h=\lceil\Gamma^2\rceil$. For all large $n$, the interval
$[n-h,n+1]$ lies in the window at $v=n-h$. Its lower bound on $[v,n]$
and upper bound on $[n,n+1]$ give
\[
 s_v\le\frac{\Gamma(F_n+1)}h,\qquad
 F_{n+1}-F_n\le\Gamma s_v+1\le F_n+2.
\]
Thus $F_{n+1}+2\le2(F_n+2)$, and induction, followed by enlarging the
constant to include the finitely many earlier values, gives
$|\psi(n)|\le C_\psi2^n$ for every $n\ge0$.

\subsubsection{A common window}\label{ssec:window}
In the following lemma and in the proof of Proposition~\ref{prop:bounded},
the letters $K$, $\mu$, $Z_j$ and $R_j$ have the local
meaning specified here. Proposition~\ref{prop:positive} uses the parameters
of the frame with its stated adaptive choice of $D$.

\begin{lemma}[Window]\label{lem:window}
Let $f=\omega$ or $f=\Omega$ and $B\ge2$. For large real $Y$ let $m$ be
uniform on $P_Y$, $\lambda=\log\log Y$, $\nu=\log\lambda$,
\[
 K=\lceil5\lambda/\log B\rceil,
\]
$Z_j=\sum_{p\in\mathcal P(\lambda,Y)}\ind_{p\mid m+j}$ and
$R_j=f(m+j)-Z_j\ge0$ for $1\le j\le K$, and
$\mu=\sum_{p\in\mathcal P(\lambda,Y)}1/p$. Then, with constants $C$
independent of $Y$ and $j$:
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=*]
\item the law of $(Z_j)_{j\le K}$ is within total variation
$\delta'_Y\le4\lambda^{-4}$ of the law of $K$ independent Poisson
variables of mean $\mu$, and
$0\le\lambda-\mu\le C\nu$;
\item $\E R_j^2\le C\nu^2$ for $j\le K$;
\item for every fixed $\varepsilon>0$, put
$a_Y=\varepsilon\sqrt\lambda\log\lambda$. The common event
\[
 \mathcal C_Y=\left\{\max_{j\le K}|Z_j-\mu|\le a_Y/3,\quad
                    \max_{j\le K}R_j\le a_Y/3\right\}
\]
has probability tending to $1$ and is contained, for large $Y$, in
$\mathcal A'_Y=\{\max_{j\le K}|f(m+j)-\lambda|\le a_Y\}$.
In particular the event
$\mathcal A_Y=\{|f(m+j)-\lambda|\le\lambda^{2/3}/4\text{ for all }j\le K\}$
has probability tending to $1$;
\item if $|\psi(x)|\le C_\psi2^{x}$, then
$\E\bigl|\sum_{j>K}\psi(f(m+j))B^{-j}\bigr|\to0$ and
$B^{-K}\max\{|\psi(h)|:\ |h-\lambda|\le\lambda^{2/3}\}\to0$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Apply Lemma~\ref{lem:model} with scale $N=Y$, control $\xi=\lambda$,
modulus $Q=1$ and offsets $1,\ldots,K$. Since $K=O_B(\lambda)\le\lambda^3$
for large $Y$, the coupling error is at most
$\delta'_Y=4\lambda^{-4}$. Mertens' theorem gives
$\mu=\lambda-4\nu-\log(12\nu)+o(1)$, proving the remaining bounds.

(b) Let $A_j$ count the primes $p\le Y^{1/3}$ outside
$\mathcal P(\lambda,Y)$ dividing $m+j$, and let $\sigma'$ be their
reciprocal sum. Mertens' theorem gives
$\sigma'\le4\nu+\log(12\nu)+C\le C\nu$. Counting multiples,
$\E A_j\le\sigma'+o(1)$ and $\E A_j(A_j-1)\le\sigma'^2+o(1)$, so
$\E A_j^2\le C\nu^2$. At most three prime factors of $m+j\le3Y$ exceed
$Y^{1/3}$. For $f=\Omega$ the excess $E_j=\Omega(m+j)-\omega(m+j)$ has
bounded second moment: $(\sqrt2)^{\Omega-\omega}=1*h$ with $h\ge0$
multiplicative, $h(p)=0$ and $h(p^e)\le(\sqrt2)^{e-1}$, so its mean over
$n\le3Y$ is at most $\prod_p(1+\sum_{e\ge2}(\sqrt2)^{e-1}p^{-e})<\infty$.
As $R_j\le A_j+3+E_j$, (b) follows.

(c) Put $d=a_Y/3$. The Poisson tail estimate in
Lemma~\ref{lem:poissonmass}, the coupling in (a), and a union bound give
\[
 \P\bigl(\max_{j\le K}|Z_j-\mu|>d\bigr)
 \le4\lambda^{-4}+2K\exp(-d^2/(4\mu))=o(1).
\]
With $A_j,E_j$ as in (b), \eqref{eq:arith-prime-moment} at $z=3/2$
gives $\E(3/2)^{A_j}\ll e^{O(\nu)}$ on the shifted interval;
for $f=\omega$ take $E_j=0$, and otherwise (b) gives
$\E(\sqrt2)^{E_j}\ll1$. Since $R_j\le A_j+3+E_j$, Markov's inequality
and a union bound, without any independence assumption, yield
\[
 \P\bigl(\max_{j\le K}R_j>d\bigr)
 \ll K\exp(O(\nu)-c_1d)=o(1)
\]
for an absolute $c_1>0$. Finally $0\le\lambda-\mu\le C\nu\le d$,
so $\mathcal C_Y\subset\mathcal A'_Y\subset\mathcal A_Y$ for large $Y$.
(d) The coefficient $u=\psi\circ f$ has polynomial growth, since
$|\psi(f(n))|\le C_\psi2^{\Omega(n)}\le C_\psi n$. For $|j|\le Y$,
$m+j\in(0,3Y]$ takes each value with probability at most $2/Y$, so by
\eqref{tail:mean} $\E|u(m+j)|\le C(\log3Y)^2$.
Lemma~\ref{transfer:geometric-tails}, with $\eta=1$, $N=Y$, $C_0=2$,
$A_Y=C(\log3Y)^2$, $r=0$, $H=K$ and $b=B$, bounds the mean of the tail
by $O((\log Y)^2B^{-K})+o(1)$, and $B^{-K}\le e^{-5\lambda}=(\log Y)^{-5}$.
Finally
$|\psi(h)|\le C_\psi2^{\lambda+\lambda^{2/3}}=(\log Y)^{\log2+o(1)}$.

\end{proof}

\subsubsection{Diverging spread}\label{ssec:positive}
Put $\lambda=\log\log Y$, $\nu=\log\lambda$ and
$v_0=\lfloor\lambda\rfloor$.

\begin{proposition}[Diverging spread]\label{prop:positive}
Assume the hypotheses of Theorem~\ref{thm:K} and suppose that
$s_v\sqrt v\to\infty$. Then $\delta_r(Y)\to0$ for every fixed $r\ge1$;
in particular $\sum_n\psi(f(n))B^{-n}$ is normal in base $B$.
\end{proposition}

\begin{proof}
We choose the dilation scale from the available spread, encode the
remainder in one of two ways, and apply the single-site instance of
the local lemma (Lemma~\ref{lem:tower} and
Remark~\ref{rem:instances}(a)).

The estimates are unchanged on reflecting $\psi$ and the interval targets,
so assume that $\psi$ is non-decreasing on $[x_\psi,\infty)$.
First choose $v_0=\lfloor\lambda\rfloor$ and $s_0=s_{v_0}$, then set
\[
 A_0=\sqrt\lambda\min(s_0,1),\quad \chi=\log A_0,\quad
 u=\sqrt\chi,\quad D=\lfloor e^{\sqrt u}\rfloor,\quad
 L_0=\lceil u^{9/10}\rceil.
\]
Here $A_0\to\infty$ and $\chi\le\nu/2$. Only after choosing $D$ define
the other parameters of \S\ref{ssec:parameters}, including
$\ell=\lfloor\lambda^2\rfloor$ and the prime sum $\mu$. Thus no parameter
is defined in terms of a later one, and $|v_0-\mu|=O(\nu)$. Then
\[
 D(L'+1)+1\le\lambda^3,\qquad
 \mu=\lambda-4\nu-\log(12\nu)+o(1),\qquad L'/\ell\to1.
\]
The proofs of Lemmas~\ref{lem:model}, \ref{lem:rest}, \ref{lem:Q} and
\ref{lem:tail} apply unchanged: $D\le e^{\sqrt\nu}$, $D\to\infty$,
and the displayed orders give the same sieve and moment bounds.
In particular the model coupling has error $\delta_Y\le4\lambda^{-4}$, while
\[
 \varrho=\prod_{p\le D}(1-1/p)\asymp u^{-1/2},\qquad
 L_0\varrho\asymp u^{2/5}\to\infty.
\]
We apply Proposition~\ref{prop:frame} to the true digit names $\Xi_r$,
with $\Theta$ a point, $K_r=B^r$ and $h=\log_2B$.

\emph{The model and its remainder.} Write $t=t_d+dj$, with $1\le j\le L'$.
If $s_0\ge\lambda^{-1/4}$, use the original remainder $W$, put
$c_{d,j}=0$, and use the structure
$f(m_d+j)=Z_t+b_{d,j}(W)$, where $b_{d,j}=V_t+\gamma_t$ for $f=\omega$
and $b_{d,j}=V_t+\gamma_t+e_t$ for $f=\Omega$.
If $s_0<\lambda^{-1/4}$, put
\[
 \Delta_{d,j}=\psi(f(m_d+j))-\psi(Z_{t_d+dj}),\qquad
 W=(\Delta_{d,j})_{d\in\cD,\,1\le j\le L'},\qquad b_{d,j}=0,\quad c_{d,j}(W)=\Delta_{d,j}.
\]
In both cases the model map is
\[
 U_d(\zeta;w)=\sum_{j=1}^{L'}
       \bigl(\psi(\zeta_{t_d+dj}+b_{d,j}(w))+c_{d,j}(w)\bigr)B^{-j},
 \qquad
 \widetilde A_w(\zeta)=
 \bigl(\lfloor B^\ell\{U_d(\zeta;w)\}\rfloor\bigr)_d.
\]
Evaluated at $Z$, this is the true truncated series in both cases.
Lemma~\ref{lem:tail} therefore gives the recovery cost
$1+2M+\nu^{-1}M\ell\log_2B=o(M\ell)$ as in the digit application of
the frame. It remains to pay for $W$; no independence of $W$ and $Z^*$
is assumed.

On the steep scales $\nu/4\le\chi\le\nu/2$, so the proof of
Lemma~\ref{lem:Frest} still gives
\[
 \frac1{L^*}\sum_sH_{N,s}(W)
 \ll M\ell\left(\rho_{\rm div}(D)\log\nu+\frac1{\log D}\right)=o(M\ell),
\]
since $\rho_{\rm div}(D)\ll u^{-1/32}=\chi^{-1/64}$ and
$\chi\ge\nu/4$ on these scales.

On the flat scales write, for $t=t_d+dj$ and $j\le L'$,
\[
 r_{d,j}=f(m_d+j)-Z_t\ge0.
\]
Uniformly in $d,j$, under $\mu_N$,
\begin{equation}\label{positive:moments}
 \E r_{d,j}^2\ll\nu^2,\qquad
 \E\bigl(f(m_d+j)+Z_t\bigr)\ll\lambda.
\end{equation}
Indeed every value of $m_d+j$ has probability at most $2d/N\le2/Y$ and
lies below $5Y$ for large $Y$. The omitted primes up to $Y^{1/3}$ have
reciprocal sum
\[
 \sum_{\substack{p\le Y^{1/3}\\p\notin\mathcal P}}\frac1p=O(\nu).
\]
For their counting function $A(n)$, counting multiples gives
$\sum_{n\le5Y}A(n)^2\le5Y(\sigma^2+\sigma)$, where $\sigma$ is this sum.
At most three larger distinct primes divide $n\le5Y$; the excess
$\Omega-\omega$ has bounded second mean by the exponential-moment argument
in Lemma~\ref{lem:window}(b). This proves the first bound. For the second,
$Z_t\le f(m_d+j)$ and
$\sum_{n\le5Y}\Omega(n)=\sum_{p^a\le5Y}\lfloor5Y/p^a\rfloor\ll Y\lambda$.

Put $d_0=\lceil\nu^3\rceil$ and $t_0=4\sqrt{\lambda\log\nu}$,
and let $E$ be the event $r_{d,j}\le d_0$, $|Z_t-\mu|\le t_0$.
The coupling, the Poisson tail bound and \eqref{positive:moments} give
\[
 p:=\P(E^c)\ll\nu^2/d_0^2+4\lambda^{-4}+2\nu^{-4}=O(\nu^{-4}).
\]
The comparison argument of Appendix~\ref{app:profile-comparison} covers
$[\mu-t_0-1,\mu+t_0+d_0+1]$ from $v_0$ in
$r_f=O_c(1+\sqrt{\log\nu})$ steps. Put $F_f=\Gamma Q^{r_f}=\nu^{o(1)}$.
On $E$, $d_0\le c\sqrt{Z_t}$, so \eqref{K:slope} applied once at
$Z_t$ gives
$0\le\Delta_{d,j}\le F_fs_0d_0+1<2$. Thus
$\Delta_{d,j}\in\{0,1\}$ there. The same comparison bounds the number
of jumps of $\psi$ in this interval by
$F_fs_0(2t_0+d_0+2)+2r_f+1$.
If $E$ holds and $\Delta_{d,j}=1$, then $Z_t$ lies within $d_0$
integers before one of these jumps. The coupling and
Lemma~\ref{lem:poissonmass} therefore give
\[
 q:=\P(E,\Delta_{d,j}=1)
 \ll\delta_Y+\nu^{3+o(1)}s_0+
       \frac{\nu^3(1+\sqrt{\log\nu})}{\sqrt\lambda}=o(1).
\]
On $E^c$, $\Delta_{d,j}$ is a function of the two nonnegative integers
$f(m_d+j),Z_t$. By (E1) and \eqref{positive:moments},
\[
 pH(\Delta_{d,j}\mid E^c)
 \le p\left[2\log_2(1+C\lambda/p)+6\right]=o(1).
\]
The expression is read as $0$ when $p=0$; its last bound follows from
$p=O(\nu^{-2})$ and $\log\lambda=\nu$. Splitting according to $E$ gives
\[
 H(\Delta_{d,j})
 \le h_2(p)+(1-p)h_2\bigl(q/(1-p)\bigr)
       +pH(\Delta_{d,j}\mid E^c)=o(1)
\]
uniformly in $d,j$. No independence between the omitted factors and the
model count was used.

The vector $W$ is finite-valued on the arithmetic sample. By entropy
concavity for the residue-class mixture and then subadditivity,
\[
 \frac1{L^*}\sum_sH_{N,s}(W)
 \le H_{\mu_N}(W)
 \le\sum_{d,j\le L'}H_{\mu_N}(\Delta_{d,j})=o(M\ell).
\]
Thus the frame's remainder condition holds on flat scales as well.

\emph{One central count at each pivot.}
The interval $\mathcal I=\Z\cap[\mu-u\sqrt\mu,\mu+u\sqrt\mu]$,
including every translate by an integer $0\le b\le\sqrt\mu$, is covered
from $v_0$ in $r=O_c(u+1)$ comparison steps. Put
\[
 \begin{gathered}
 F=\Gamma Q^r,\qquad e_r=2r+1,\qquad
 A=\sqrt\mu\min(s_0,1),\qquad q_0=\max(1,s_0),\\
 R_0=4Fu s_0\sqrt\mu+e_r.
 \end{gathered}
\]
Here $\log A=\chi+o(1)$. With $z_-=\min\mathcal I$, the comparison gives
\[
 F_{j,b}(z)=\bigl(\psi(z+b)-\psi(z_-+b)\bigr)B^{-j}
 \in[0,R_0B^{-j}].
\]
An interval of length $q_0B^{-j}$ contains these values for at most
$1+F(q_0+e_r)/s_0\le3e_rF/\min(s_0,1)$ integers $z$.
Chebyshev gives $\P(Z_t^*\notin\mathcal I)\le u^{-2}$; by
Lemma~\ref{lem:poissonmass}, each atom conditional on $\mathcal I$ is
at most $6/\sqrt\mu$. Thus the conditional interval mass is at most
\[
 \vartheta=18e_rF/A=\exp(O_{c,\Gamma}(u))/A<1
\]
for large $Y$.

Choose
\[
 k=\lceil\log_B(FuA)\rceil+L_0+C_B
\]
with a fixed sufficiently large positive integer $C_B$.
Use the existing tail length $H_0=\lceil4\lambda/\log B\rceil$ also
as the initial cutoff. Partition $[H_0,\ell-L_0]\cap\Z$ into full
consecutive blocks of $k+L_0$ positions and a leftover. For each dilation designate the first rough site
in the last $L_0$ positions of each full block,
if there is one. These sites depend on $s$ only and are unshared. Retain
a designated site when $Z_t^*\in\mathcal I$ and $b_{d,j}\le\sqrt\mu$.
For fixed $w$, reveal the central indicators and all counts not retained;
call this information $\eta_w$. The retained counts are independent
Poisson variables conditioned on $\mathcal I$. Distinct pivots of one
dilation are more than $k$ positions apart. The growth bound and
\eqref{K:slope} with one increment at $v_0$ give
$s_0\le\Gamma(3C_\psi2^{v_0}+1)\le C2^\lambda$. Hence
\[
 \begin{gathered}
 R_0/q_0\le4FuA+e_r,\qquad
 (R_0/q_0)B^{-k}=O(B^{-L_0}),\\
 R_0B^{-H_0}\ll e^{O_{c,\Gamma}(\sqrt\nu)}\sqrt\lambda\,
 e^{-(4-\log2)\lambda}=o(B^{-L_0}).
 \end{gathered}
\]
The sum of the ranges of all later pivots at a pivot $j$ is
\[
 \tau_j\le2R_0B^{-j-k}=o(q_0B^{-j}),\qquad \tau_j=o(1).
\]
Also $B^{-\ell}\le B^{-L_0}B^{-j}=o(q_0B^{-j})$.
The current range is $o(1)$, so Lemma~\ref{lem:tower} with target gap $1/2$
and the preceding interval-mass bound applies. Conditional on $\eta_w$,
all joint digit atoms have probability at most
$\vartheta^{\sum_dP_d}$, where $P_d$ counts the retained pivots of $d$.
Here the pivot families are disjoint across dilations, and all other
contributions, including every $c_{d,j}(w)$, are fixed. This is (i) of
Proposition~\ref{prop:frame} with
$G_s(w,e)=\sum_dP_d(e;s,w)\log_2(1/\vartheta)$.

\emph{Coverage.}
A full block fails only if it has no designated site, its designated
count is noncentral, or $b_{d,j}$ is too large. The first two
probabilities are at most
$1/(L_0\varrho)+o(1)$ and $u^{-2}$. The third is zero on flat scales;
on steep scales, since roughness gives $\gamma_t=0$, it is at most
$(5\nu+C)/\sqrt\mu+2/D$ by Lemmas~\ref{lem:rest} and \ref{lem:Q}.
All tend to zero, and their sum is valid under any coupling of $W$ and
$Z^*$. Furthermore
\[
 k+L_0=\log_B A+o(\log A),\qquad
 \log_B(1/\vartheta)=\log_B A-O_{c,\Gamma}(u)=\log_B A+o(\log A).
\]
Since $H_0+L_0=o(\ell)$ and $k+L_0=o(\ell)$, the number of full blocks
per dilation is $(1-o(1))\ell/(k+L_0)$. Therefore
\[
 \frac1{L^*}\sum_s\E_{N,s}\sum_dP_d\log_B(1/\vartheta)
 \ge(1-o(1))M\ell.
\]
Multiplying by $\log_2B$ gives (ii) of the itinerary frame. Its conclusion and
Lemma~\ref{lem:deficit} prove the proposition.
\end{proof}

\subsubsection{Bounded spread}\label{ssec:bounded}

\begin{proposition}[Bounded spread]\label{prop:bounded}
Assume the hypotheses of Theorem~\ref{thm:K} and suppose that
$s_{v_i}\sqrt{v_i}\le C_0$ for integers $v_i\to\infty$. Then
$\sum_n\psi(f(n))B^{-n}$ is not normal in base $B$, for every $B\ge2$.
\end{proposition}

\begin{proof}
We extract a limiting step profile, identify the law seen at shifted
scales, and control the tail. The shift is chosen last so that the
limiting Fourier coefficient does not vanish.

Put $\alpha=\sum_{n\ge1}\psi(f(n))B^{-n}$. We may assume that $\psi$ is non-decreasing on $[x_\psi,\infty)$.

\emph{Step 1: a limit profile.} Put $h_i=v_i$ and, for real $x$ with
$|x|\le\sqrt{h_i}/4$, set
\[
 g_i(x)=\psi\bigl(h_i+\lfloor x\sqrt{h_i}\rfloor\bigr)-\psi(h_i).
\]
The function $g_i$ is non-decreasing and integer-valued. The bounded-slope
comparison after Theorem~\ref{thm:K} gives
\[
 |g_i(x)|\le C_1M_0^{|x|}
\]
for large $i$. Enumerate the rationals. At each rational $q$, the integers $g_i(q)$
are defined for all large $i$ and take only finitely many values by the
last bound. Successively choose subsequences on which they are constant,
and take a diagonal subsequence. Write $h(q)$ for their eventual values;
$h$ is non-decreasing on $\mathbb Q$. Put
\[
 g(x)=\inf_{q\in\mathbb Q,\ q>x}h(q).
\]
This is a finite, right-continuous, non-decreasing integer-valued function
with
\[
 |g(x)|\le C_1M_0^{|x|}.
\]
At a continuity point $x$, the
integer-valued function $g$ is constant near $x$; choose rational
$a<x<b$ in this interval. Then $h(a)=h(b)=g(x)$, so monotonicity gives
$g_i(x)=g(x)$ for all large $i$. More generally, if $x'<x''$ are
continuity points with $g(x')=g(x'')$, then $g_i=g$ on $[x',x'']$ for
all large $i$.

\emph{Step 2: the coefficients at shifted scales.} Fix a real $t$, to be
chosen in Step~4, and let $Y_i$ be defined by
$\lambda_i:=\log\log Y_i=h_i+t\sqrt{h_i}$. Let $m$ be uniform on $P_{Y_i}$
and $x_{i,j}=(f(m+j)-h_i)/\sqrt{h_i}$, so that
$\psi(f(m+j))-\psi(h_i)=g_i(x_{i,j})$ whenever $g_i$ is defined at
$x_{i,j}$. For each fixed $r$, Lemma~\ref{lem:window}(a) couples the first $r$
counts to independent Poisson variables of mean
$\mu_i=\lambda_i-O(\nu_i)$, where $\nu_i=\log\lambda_i$, with an error
tending to zero. The Gaussian limit in Lemma~\ref{lem:poissonmass} applies to these
model variables. Part (b) gives
$\E R_j^2/h_i=O(\nu_i^2/h_i)\to0$, uniformly for $j\le r$; also
\[
 x_{i,j}=\sqrt{\mu_i/h_i}\,
       \frac{Z_j-\mu_i}{\sqrt{\mu_i}}
       +t+\frac{\mu_i-\lambda_i+R_j}{\sqrt{h_i}},
 \qquad \sqrt{\mu_i/h_i}\to1.
\]
The last error tends to zero in probability, jointly in the fixed $r$
coordinates. The rescaling error does too, since the centered model
variables have second moment $1$. Enlarging and shrinking each rectangle
by an arbitrary $\varepsilon>0$, then using that the Gaussian density
gives its boundary measure zero, shows that $(x_{i,j})_{j\le r}$
converges in law to $(t+G_j)_{j\le r}$ for independent standard normal variables $G_j$.
Let
$\varepsilon>0$. As $g$ is a step function, there is a finite union $F$ of
closed intervals with continuity points as endpoints, on each of which $g$
is constant, such that $\P(t+G\in F)\ge1-\varepsilon$ for a standard
normal $G$. By Step~1, $g_i=g$ on $F$ for large $i$. Hence, up to an event
of probability at most $r\varepsilon+o(1)$,
$\psi(f(m+j))-\psi(h_i)=g(x_{i,j})$ for all $j\le r$, and $g$ is
continuous on $F$. As $\varepsilon$ is arbitrary,
$(\psi(f(m+j))-\psi(h_i))_{j\le r}$ converges in law to $r$ independent
copies of
\[
 \xi_t=g(t+G).
\]
The exponential bound on $g$ and the Gaussian density give
$\E|\xi_t|<\infty$.

\emph{Step 3: the tail.} Apply Lemma~\ref{lem:window} at the scale
$Y_i$ with $\varepsilon=1/(2\log(2M_0))$, and write
$h=h_i$, $\lambda=\lambda_i$, $\mu=\mu_i$, $a=\varepsilon\sqrt\lambda\log\lambda$.
On the common event $\mathcal C_{Y_i}$, all $j\le K$ satisfy
$|Z_j-\mu|\le a/3$, $R_j\le a/3$ and
$|f(m+j)-h|\le2a<h/4$. The comparison from Step~1 and
$|\mu-h|/\sqrt h=O_t(1)$ give by Cauchy--Schwarz
\begin{align*}
 \E\bigl[\ind_{\mathcal C_{Y_i}}
       |\psi(f(m+j))-\psi(h)|\bigr]
 &\le C_t\left(\E\left[\ind_{\{|Z_j-\mu|\le2a\}}
             M_0^{2|Z_j-\mu|/\sqrt h}\right]\right)^{1/2}
          \left(\E M_0^{2R_j/\sqrt h}\right)^{1/2}
 \ll_t1.
\end{align*}
Indeed the first expectation changes under the Poisson coupling by at
most $4\lambda^{-4}M_0^{4a/\sqrt h}\le4\lambda^{-3/2}$ for large $i$.
In the model it is bounded by the two centered exponential moments
at $\pm2\log M_0/\sqrt h$, which are $O(1)$ by the proof of
Lemma~\ref{lem:poissonmass}. For the second expectation use
$R_j\le A_j+3+E_j$ from Lemma~\ref{lem:window}(b), put
$z=M_0^{2/\sqrt h}$ and apply Cauchy--Schwarz again. With
$p=2\log z/\log(3/2)\le1$, concavity gives
\[
 \E z^{2A_j}\le\bigl(\E(3/2)^{A_j}\bigr)^p
 \le e^{O(\nu_i p)}=O(1),\qquad
 \E z^{2E_j}\le\E(\sqrt2)^{E_j}=O(1).
\]
All bounds are uniform for $j\le K$ and require no independence of
$Z_j$ and $R_j$.
The uniform bound on the centered profile increments and the triangle
inequality give
\[
 \E\left[\ind_{\mathcal C_{Y_i}}
 \left|\sum_{r<j\le K}
   \bigl(\psi(f(m+j))-\psi(h_i)\bigr)B^{-j}\right|\right]
 \le C'_tB^{-r}.
\]
The part with $j>K$ has expected absolute value $o(1)$ by
Lemma~\ref{lem:window}(d), which applies to $\psi(h_i)$ because
$|h_i-\lambda_i|\le\lambda_i^{2/3}$. Since $\P(\mathcal C_{Y_i})\to1$,
the full tail tends to zero in probability, uniformly in the limit
$i\to\infty$ as $r\to\infty$.
Centering $X_m$ by $\psi(h_i)/(B-1)$ changes its Weyl average only by a
factor of modulus $1$. For fixed $r$, Step~2 gives convergence of the
truncated expectation to $\prod_{j\le r}\E e(\xi_tB^{-j})$.
The tail estimate and $|e(x)-e(y)|\le\min(2,2\pi|x-y|)$ now give,
for every $B\ge2$,
\begin{equation}\label{bounded:limit}
 \lim_{i\to\infty}\Bigl|\frac1{|P_{Y_i}|}\sum_{m\in P_{Y_i}}e(B^m\alpha)\Bigr|
 =\prod_{j\ge1}\bigl|F_{2\pi/B^{j}}(t)\bigr|,\qquad
 F_\theta(t)=\E e^{i\theta g(t+G)} .
\end{equation}

\emph{Step 4: the choice of $t$.} Put $c_{\rm G}=(2\pi)^{-1/2}$.
For real $\theta$,
\[
 F_\theta(t)=c_{\rm G}\int_{\mathbb R}e^{i\theta g(x)}\,e^{-(x-t)^2/2}\,dx
\]
extends to an entire function of $t$, the integral converging locally
uniformly for complex $t$. It does not vanish identically: otherwise, with
$k(x)=e^{i\theta g(x)-x^2/2}\in L^1(\mathbb R)$, the identity
\[
 e^{z^2/2}F_\theta(z)=c_{\rm G}\int_{\mathbb R}k(x)e^{zx}\,dx
\]
at $z=-iy$ would give $\widehat k(y)=0$ for every real $y$.
The uniqueness theorem for the Fourier transform
\cite[Theorem~9.12, p.~185]{Rudin87} would then imply $k=0$ almost everywhere.
This contradicts $|k(x)|=e^{-x^2/2}>0$.
So the real zeros of
$F_\theta$ form a countable set, and so does their union over
$\theta=2\pi/B^{j}$ with $B\ge2$, $j\ge1$. Choose $t$ outside this union.
Then for every $B$ no factor in \eqref{bounded:limit} vanishes, and the
product is positive because
$\sum_j|1-F_{2\pi/B^{j}}(t)|\le\sum_j2\pi B^{-j}\E|\xi_t|<\infty$. If $\alpha$ were normal in base $B$, replacing $e(B^m\alpha)$ by
$e(\Xi_r(m)B^{-r})$ would change a dyadic average by at most
$2\pi B^{-r}$. For fixed $r$, equal word frequencies make the latter
average tend to
$B^{-r}\sum_{c=0}^{B^r-1}e(cB^{-r})=0$. First let the scale tend to
infinity and then $r\to\infty$. The original dyadic average would tend
to zero, contradicting the positive limit in \eqref{bounded:limit}.
\end{proof}

The proof uses the freedom to choose the scale: moving $\log\log Y$ by $t$
standard deviations translates the limit profile, and one translation
avoids the zeros of all factors for all bases. No value of the coefficient
has to be dominant.

\subsubsection{Proof of Theorem~\ref{thm:K}}
If $s_v\sqrt v\to\infty$, Proposition~\ref{prop:positive} gives normality
in every base. Otherwise there are integers $v_i\to\infty$ and a constant
$C_0$ with $s_{v_i}\sqrt{v_i}\le C_0$; Proposition~\ref{prop:bounded}
excludes normality in every base. The equivalence with the profile
increments follows from the comparison argument in
Appendix~\ref{app:profile-comparison}.
\qed

\begin{remark}[Sharpness of the window]\label{rem:profile-window-sharpness}
For each prescribed positive function $W(x)=o(\sqrt x)$ and each $G>1$
there is a smooth increasing $\varphi=O(x)$, depending on $W$ and $G$,
with $\varphi'>0$ and
$G^{-1}\le\varphi'(x')/\varphi'(x)\le G$ whenever $x,x'$ are sufficiently
large and $|x'-x|\le W(x)$. Its increments over $[x,x+\sqrt x]$ tend to
infinity, but, for both $f=\omega,\Omega$, the number
$\sum_n\lfloor\varphi(f(n))\rfloor B^{-n}$ is nonnormal in each respective
integer base $B\ge2$.

Here is a construction. Put $p(h)=\lfloor4\sqrt h+1/2\rfloor$.
Lemma~\ref{lem:floors} gives nonnormality for $p\circ f$ in every base,
since the scaled derivative is $2$. For each pair $(B,f)$ some fixed
nonzero integer frequency therefore has dyadic Weyl means of modulus
bounded below along arbitrarily large scales. Indeed, vanishing of all
dyadic means would imply vanishing of the initial means by successive
dyadic halving, and normality by Weyl's criterion.

Repeat every pair infinitely often as $(B_k,f_k)$ and set $A_k=B_k^k$.
Write $y=4\sqrt x$, $\varphi(x)=F(y)$. On a stage $n_k\le y<n_{k+1}$
with integer endpoints, prescribe mass $A_k$ on each unit cell by
\[
 F'(y)=\tfrac14\cos^2(\pi y)+(A_k-1/8)h_k(y),
\]
where $h_k$ is the translate in that cell of a smooth unit-mass bump
supported within $\delta_k=1/(10k^4)$ of its midpoint and positive there.
Start $F$ at a half-integer. The endpoint values remain half-integers,
$F'>0$, and the derivatives match smoothly across stage boundaries.
Outside the midpoint intervals,
$\lfloor F(4\sqrt h)\rfloor=C_k+A_kp(h)$ for an integer $C_k$ constant
on the stage; the error is at most $A_k$ everywhere on that stage.

Choose $n_k\ge A_k$ so large that the finite bound for
$|(\log F')'|$ on all stages through $k$, multiplied by
$(W(x)+1)/\sqrt x$, is sufficiently small whenever $4\sqrt x\ge n_k-2$.
The required derivative comparison then follows by integration,
including windows crossing stage boundaries. The cell masses imply
$F(y)=O(y^2)$. A root-length interval in $x$ has length $2+o(1)$ in $y$
and contains a whole midpoint bump. Its mass is at least
$\min(A_k,A_{k+1})-1/8$ when it starts in stage $k$, so the increments
diverge, also at integer endpoints with $\lfloor\sqrt x\rfloor$.

After $n_k$ is chosen, choose an exceptional reference scale $Y_k$ with
$\lambda=\log\log Y_k$ and $4\sqrt\lambda>2n_k$; subsequently choose
$n_{k+1}>8\sqrt\lambda$. Lemma~\ref{lem:window}(c) places all $K$
sampled arguments in stage $k$ with probability $1-o(1)$. For fixed $k$
and $j\le2k$, Lemma~\ref{lem:window}(a,b) and the Gaussian limit give
$4\sqrt{f_k(m+j)}-4\sqrt\lambda\Rightarrow2G_0$, with $G_0$ standard normal.
The periodized Gaussian density is bounded. Passing to convergent
subsequences of the central phase proves, uniformly in that phase,
an $O(\delta_k)$ limiting probability of a midpoint interval. Choose
$Y_k$ large enough that their union over $j\le2k$ has probability at
most $O(k\delta_k)+1/k$.

On the resulting event the coefficients, after subtracting $C_k$,
agree with $A_kp$ through $2k$; the weighted error through $K$ is
$O(A_kB_k^{-2k})$. The tails after $K$ tend to zero in mean by
Lemma~\ref{lem:window}(d), including $|C_k|B_k^{-K}$; choose $Y_k$ so
that the reference tail multiplied by the already fixed $A_k$ is
less than $1/k$. The uniform majorant $\varphi(h)=O(1+h)$ controls
the constructed tail independently of future stages. For each fixed
pair the centered Weyl means thus differ by $o(1)$ from those of
$B_k^k\sum_np(f_k(n))B_k^{-n}$ at its chosen frequency. Multiplication
by $B_k^k$ shifts the sample by $k$ indices, changing the mean by at
most $2k/|P_{Y_k}|$. The reference lower bound survives, and removing
the centering does not change its modulus.
\end{remark}

\subsection{Thin Lambert series}\label{app:thin}
We prove Proposition~\ref{prop:badic}(i) and the right-return assertion
under \eqref{eq:pisot-large-moment}; thin coefficients have
$\alpha=1$ and $t_k\le\eta_k$. The trace argument below proves part (ii).
\begin{proof}[Proof of Proposition~\ref{prop:badic}]
For $N\ge0$ put
$u_a(N)=(B^{N\bmod a}-1)/(B^a-1)$. Geometric summation gives
$u_a(N)=\sum_{i\ge1}B^{-i}\ind_{a\mid N+i}-(B^a-1)^{-1}\ge0$
and $(B^N-1)/(B^a-1)\equiv u_a(N)\pmod1$, with $u_a(N)=0$ if $a\mid N$.
Adding finitely many divisors gives $t_0<\infty$; then
$|c_a|^\alpha\le at_0$ ensures absolute convergence, hence
\begin{equation}\label{eq:thin-displacement}
 (B^N-1)x-D_N\in\Z,\qquad
 D_N:=\sum_ac_au_a(N)=\sum_{i\ge1}e(N+i)B^{-i}-x.
\end{equation}
Write $V_N=\sum_a|c_a|u_a(N)\ge|D_N|$ and $M=\lcm(1,\ldots,k)$.
For intervals $\mathcal J_T$ of $T$ positive integers with
$\max\mathcal J_T\le AT$, where $A$ is fixed, subadditivity gives
\[
 \limsup_{T\to\infty}\frac1T\sum_{t\in\mathcal J_T}V_{Mt}^{\alpha}
 \le C_{B,\alpha}t_k,\qquad C_{B,\alpha}=\sum_{i\ge1}iB^{-\alpha i}.
\]
Indeed $V_{Mt}^{\alpha}\le\sum_iB^{-\alpha i}g_k(Mt+i)^\alpha$.
For the finite divisor range $k<a\le H$, its period mean is at most
$it_k$: the valuation coupling used in \eqref{eq:pisot-residue-moment}
dominates the law on $M\widehat\Z+i$ by that on $i\widehat\Z$.
The discarded tail has mean at most $(MA+i)t_H$, by comparison with
the full sum up to $MAT+i$. The majorant $(MA+i)t_0B^{-\alpha i}$
is summable, so first $T\to\infty$ and then $H\to\infty$ prove the bound.
For thin coefficients the sharper original estimate is
\begin{equation}\label{eq:thin-mean}
 \frac1T\sum_{t\in\mathcal J_T}\sum_{a>k}|c_a|u_a(Mt)
 \le\eta_k+o(1).
\end{equation}
To see this, the period mean of $u_a(Mt)$, with $g=(a,M)$, is
$g/[a(B^g-1)]-(B^a-1)^{-1}\le1/a$; the same tail argument applies.

For $x\notin\Z$, choose $k$ with
$C_{B,\alpha}t_k<(\|x\|/2)^\alpha$ and take
$\mathcal J_T=\{t:h\le Mt\le(1+\delta/2)h\}$, for fixed $\delta>0$.
Its length tends to infinity and $\max\mathcal J_T=O(T)$, so for all large
$h$ some $N=Mt$ in this interval has $V_N<\|x\|/2$ and
$\|B^Nx\|>\|x\|/2$. Since $B^NpB^{-h}\in\Z$,
\[
 |x-pB^{-h}|\ge B^{-N}\|B^Nx\|
 >\tfrac12\|x\|B^{-(1+\delta/2)h}>B^{-(1+\delta)h}.
\]
If $x=r/(b_1b_2)$ is reduced, every prime of $b_1$ divides $B$ and
$(b_2,B)=1$, then $b_1>1$ would make $b_2x$ a nonintegral $B$-adic
rational. Its coefficients $b_2c_a$ satisfy the same condition,
contradicting the estimate. This proves part (i), including its
extension under \eqref{eq:pisot-large-moment}.
For an infinite $A$ and $c=\ind_A$, we have $D_N=V_N>0$ for every
$N\ge1$, since each $a\in A$ with $a>N$ contributes positively.
The upper-mean bound tends to zero with $k$, so arbitrarily large $N$
have $0<D_N<\epsilon$ for each $\epsilon>0$. These are the asserted
right returns. Part (ii) follows from the theorem proved next.
\end{proof}

\subsubsection{The base field and large divisors}\label{ssec:pisot-divisor-proof}\label{ssec:thin-proof}
\begin{proof}[Proof of Theorem~\ref{thm:pisot-large-divisors}]
Write \(S=\{a:c_a\ne0\}\), \(u(n)=\chi(n)\sum_{a\mid n}c_a\), taking
\(d=1,\ \chi=1\) for the untwisted assertion. We have \(t_0<\infty\)
by adding finitely many divisors to a tail. In particular
\(g_0(n)^\alpha\le nt_0\), so all the real series and their
geometric rearrangements converge absolutely. Truncation at \(a\le R\) gives a periodic
sequence \(u_R\) with mean error in the \(\alpha\)-moment at most
\(\|\chi\|_\infty^\alpha t_R\). Lemmas~\ref{transfer:periodic-approximation}
and~\ref{lem:mme}(ii) give nonnormality. A periodic coefficient
sequence has its sum in the base field by geometric summation.
Suppose henceforth that \(S\) is infinite and \(x\in\mathbb Q(\beta)\),
where \(x=\sum_n u(n)\beta^{-n}\). Choose an integer \(q\ge1\)
with \(qx\) an algebraic integer.

\emph{The trace relation.}
Take the first coordinate in Lemma~\ref{lem:bilateral} with the
companion matrix and the trace vector. For the conjugates \(\lambda\ne\beta\) put
\[
 K(i)=\begin{cases}
 \beta^{-i},&i>0,\\
 -\sum_{\lambda\ne\beta}\lambda^{-i},&i\le0 .
 \end{cases}
 \qquad |K(i)|\le C\rho^{|i|}\quad(0<\rho<1).
\]
The kernel is real by conjugate pairing. Use the empty sum in degree one. Let \(Z\) be uniform in
\(\widehat{\Z}=\prod_\ell\Z_\ell\), so its reductions modulo finite
moduli are uniform. Interpret \(a\mid Z\) as \(Z=0\bmod a\).
Finite periodic means and monotone convergence give
\(\E g_R(Z)^\alpha\le t_R\). Thus the divisor sums are finite
almost surely. We claim that, almost surely,
\begin{equation}\label{eq:pisot-trace-filter}
 q\sum_{h\in\Z}K(h+j)u(Z+h)\in\Z\qquad(j\in\Z).
\end{equation}
The sums converge absolutely since the sums of the expected
\(\alpha\)-powers of their terms converge.
For \(j=0\), extend \(u\) by zero at nonpositive arguments. At an
integer time \(m\ge1\), subtracting
\(\sum_{n\le m}u(n)\operatorname{Tr}(\beta^{m-n})\) from \(\beta^m x\)
gives \(\sum_i K(i)u(m+i)\). Its \(q\)-multiple tends to zero modulo
one, by \(\operatorname{Tr}(\beta^m qx)\in\Z\).
Replacing \(u\) by its truncation costs at most
\[
 q^\alpha\|\chi\|_\infty^\alpha t_R
 \sum_i |K(i)|^\alpha(1+|i|)
\]
in mean \(\alpha\)-power over \(1\le m\le X\), since a shifted mean
costs at most \(1+|i|/X\). For fixed \(R\), extending \(u_R\)
periodically to the past changes its filtered value by \(O_R(\rho^m)\).
Its limiting mean distance to the integers, raised to \(\alpha\),
is therefore \(O(t_R)\), and is exactly its mean over \(Z\).
Let \(R\to\infty\), using \(\E g_R(Z)^\alpha\le t_R\) in the filter.
Translation gives all \(j\).

We shall also use \eqref{eq:pisot-trace-filter} at a fixed
\(r\in\widehat\Z\) if every positive integer divisor of \(r+h\)
divides some \(D_h\in\mathbb N\) of polynomial growth in \(|h|\).
To see this, condition \(Z\) to equal \(r\bmod M\), with
\(M=\lcm(d,1,\ldots,R)\). For every \(h\) and every cutoff \(H\),
\begin{equation}\label{eq:pisot-residue-moment}
 \E\bigl(g_H(Z+h)^\alpha\mid Z=r\bmod M\bigr)\le D_h t_H .
\end{equation}
Indeed, couple the valuations of \(Z+h\) from above by those of
\(D_h V\) with \(V\) uniform in \(\widehat\Z\). At \(\ell^k\Vert M\)
a valuation below \(k\) is fixed and is at most \(v_\ell(D_h)\).
Otherwise it has law \(k+v_\ell(V)\), and \(\ell^k\mid D_h\).
Use the same free coordinates outside \(M\). Independence at distinct
primes gives the coupling. For a finite truncation the mean on the
multiples \(D_h V\) is at most \(D_h t_H\), by bounding the sum over
\(D_h,2D_h,\ldots,LD_h\) by the full sum up to \(LD_h\) over a
period \(L\). Increase the truncation to obtain
\eqref{eq:pisot-residue-moment}.
At each fixed \(h\), the conditional \(u(Z+h)\) thus tends to
\(u(r+h)\) in \(\alpha\)-moment: their truncations agree and the
deterministic tail vanishes when \(R\ge D_h\).
The case \(H=0\) and \(g_0(D_h)^\alpha\le D_h t_0\) give polynomial
domination against the exponential filter. Each conditioning class
has positive measure. Hence the limit of its filtered values satisfies
\eqref{eq:pisot-trace-filter} at \(r\).

\emph{Changing one prime power.}
For \(p^v\Vert m\) and \((m,d)=1\) write
\(\Delta_p(m)=\sum_{a\mid m,\,v_p(a)=v}c_a\).
We prove that \(\Delta_p(m)=0\) if \(p^v>C_0\log(2m)\), for a
constant independent of \(m,p,v\). Take \(D=m+1,\ E=2m+1\).
At primes \(\ell\nmid D\) use the local coordinate \(r_\ell=m/D\),
and at \(\ell\mid D\) use \(r_\ell=m/E\). Both denominators are
units where used. The divisors of \(r\) are exactly those of \(m\).
Change only \(r_p\), adding \(t=p^{v-1}\lfloor p/2\rfloor\), to
obtain \(r'\). Its divisors at the centre are exactly those of \(m/p\).
Both points agree modulo \(d\), since \(p\nmid d\).
For \(0<|h|<p^v/3\), the \(p\)-valuations at \(r+h,r'+h\) agree.
Below valuation \(v-1\) this is immediate. At valuation \(v-1\)
the sole new class modulo \(p^v\) in which the valuation could rise
is \(-t\bmod p^v\), at distance at least \(p^v/3\) from zero.
There are no other cases in the stated window.

Since \(p\mid m\), its denominator is \(D\). Every divisor at either
point shifted by \(h\) divides
\[
 D_h=\big|(m+Dh)(m+Eh)(m+D(h+t))\big| .
\]
This is a positive integer for every integer \(h\), since both
denominators exceed \(m\). It is bounded by \(C(2+m+|h|)^6\), as
\(t\le m\). The trace relation therefore holds at both points,
and \(\delta_h=u(r+h)-u(r'+h)\) has a uniform bound
\(C(2+m+|h|)^{6/\alpha}\).
At the centre \(\delta_0=\chi(r)\Delta_p(m)\), with \(\chi(r)\ne0\).
If this is nonzero, take the least \(j\ge1\) such that
\(q|\delta_0|\beta^{-j}\le1/4\). Then \(j=O(\log(2m))\) and
\[
 1/(4\beta)<q|\delta_0|\beta^{-j}\le1/4 .
\]
By increasing \(C_0\), the rest of the difference of the two trace
relations has absolute value less than \(1/(4\beta)\). Indeed, only
\(|h|\ge p^v/3\) contribute, and there \(|h+j|\ge |h|/2\).
The sum is at most \(C'(2+m)^{6/\alpha}\rho^{p^v/12}\), absorbing
the polynomial in \(|h|\) into the exponential. This contradicts
integrality and proves the assertion.

If \(a=p^v a'\in S\), \(p\nmid a'\), and \(p^v>C_0\log(2a)\),
apply the assertion to \(m=p^v d'\) for every \(d'\mid a'\).
M\"obius inversion gives \(c_a=0\). Thus every prime dividing an
element of \(S\cap[1,X]\) is at most \(C_0\log(2X)\). In particular
\begin{equation}\label{eq:pisot-support-count}
 \#(S\cap[1,X])\ll X^{1/10}.
\end{equation}
Indeed Rankin's bound with exponent \(1/20\) is \(X^{1/20}\)
times \(\prod_{p\le C_0\log(2X)}(1-p^{-1/20})^{-1}\), whose
logarithm after removing the factor \(X^{1/20}\) is
\(O((\log(2X))^{19/20})=o(\log X)\).

\emph{Isolating a coefficient on the sparse support.}
Let \(U\) have independent uniform unit coordinates in \(\Z_\ell^\times\).
For any positive integer \(l\), the divisors of \(lU\) are exactly
those of \(l\). For \(h\ne0\), put \(v=(a,l)\) and
\(\psi(a)=\prod_{\ell\mid a}(1-1/\ell)^{-1}\). Then
\begin{equation}\label{eq:pisot-unit-bound}
 \P(a\mid lU+h)\le\ind_{v\mid h}\,(v/a)\psi(a)
 \le |h|\psi(a)/a .
\end{equation}
The congruence requires \(v\mid h\) and fixes one residue of \(U\)
modulo \(a/v\). The same first bound holds if the unit restriction is
imposed at only finitely many primes. At \(h=0\) use \(l\psi(a)/a\).
With \(\eta=\alpha/4\), the inequalities
\(|c_a|^\eta\ll a^{1/4}\) and \(\psi(a)\le1+\log_2 a\)
give, by dyadic summation in \eqref{eq:pisot-support-count},
\begin{equation}\label{eq:pisot-unit-tail}
 \sum_{a\in S,\,a\ge b}|c_a|^\eta\psi(a)/a\ll b^{-1/2}.
\end{equation}
Here the \(i\)-th distinct prime factor is at least \(i+1\), which
gives the bound on \(\psi\) by telescoping.

Relation \eqref{eq:pisot-trace-filter} holds almost surely at \(lU\)
for fixed \(l\). Impose the unit restriction first at primes up to \(R\),
using unrestricted independent Haar coordinates at the other primes.
Multiplication by \(l\) gives a law absolutely continuous with respect
to Haar measure, since \(l\widehat\Z\) has index \(l\).
The finite divisor sums at every fixed shift agree with their limits
once their primes and those of \(d\) are included, using the same unit
coordinates. By \eqref{eq:pisot-unit-bound}--\eqref{eq:pisot-unit-tail}
the discarded divisors beyond \(H\) cost \(O((l+|h|)H^{-1/2})\)
in \(\eta\)-moment, uniformly in \(R\). Summing against
\(|K(h+j)|^\eta\) proves convergence of the filtered values in
\(\eta\)-moment and hence the asserted integrality.

Choose \(M=\lcm(d,\{a\in S:a\le H\})\), let \(b\) be the first member
of \(S\) not dividing \(M\), and put \(l=(b,M)\). Couple \(r=bU\)
and a point \(r'\) of law \(lU\) so that \(r=r'\bmod M\).
Explicitly, multiply each coordinate \(r_p\) by
\(p^{v_p(l)-v_p(b)}\). Its new valuation is \(v_p(l)\) and the unit
part is still uniform. Where a valuation decreases, both coordinates
are zero modulo \(p^{v_p(M)}\). At the centre the only contributing
divisor lost is \(b\), by its minimality. Thus
\(\delta_0=\chi(r)c_b\) and \(1\le|\chi(r)|\le J=\|\chi\|_\infty\).
At every shift the two periodic factors agree and the contributions
from divisors of \(M\) cancel.
For \(h\ne0\), subadditivity and
\eqref{eq:pisot-unit-bound}--\eqref{eq:pisot-unit-tail} give
\(\E|\delta_h|^\eta\ll |h| b^{-1/2}\).
Take the least \(j\ge1\) with \(qJ|c_b|\beta^{-j}\le1/4\).
The central term in the difference of the \(q\)-relations has distance
at least \(1/(4\beta J)\) from the integers. The remaining terms have
\(\eta\)-moment
\[
 \E\left|q\sum_{h\ne0}K(h+j)\delta_h\right|^\eta
 \ll b^{-1/2}\sum_h |h|\,|K(h+j)|^\eta
 \ll b^{-1/2}(1+j).
\]
Since \(j=O(\log(2b))\) and \(b>H\), this tends to zero.
Both filtered values satisfy the integral relation almost surely,
so the remaining terms must have absolute value at least
\(1/(4\beta J)\) almost surely. This contradiction proves the theorem.
\end{proof}

\paragraph{Fibonacci subsums.}
Write \(\phi=(1+\sqrt5)/2\) and let \(\chi_4\) be the nonprincipal
character modulo four. Let \(A\) be infinite, with odd part \(O\) and
even part \(E\), and suppose its indicator satisfies \eqref{eq:pisot-large-moment}.
Since \(1/(\sqrt5 F_a)=\phi^{-a}/(1-(-1)^a\phi^{-2a})\),
the coefficient of \(\phi^{-n}\) in the normalized sum is
\[
 u(n)=\chi_4(n)\sum_{a\mid n,\,a\in O}\chi_4(a)
      +\sum_{a\mid n}(\ind_E(a)-\ind_{2E}(a)).
\]
Indeed \(\chi_4(n/a)=\chi_4(n)\chi_4(a)\) for odd \(a\), and
\(z/(1-z^2)=z/(1-z)-z^2/(1-z^2)\).
The tail for \(2E\) is bounded by the tail for \(A\) at half the cutoff.
Thus the periodic approximations and the trace test apply to the sum
of the two terms, by subadditivity. Multiplication by
\(\sqrt5=2\phi-1\) sends its periodic orbit approximants to periodic
approximants by the integer matrix \(2\Phi-I\), as in
Appendix~\ref{app:quadratic}. This proves nonnormality.

Suppose the value lies in \(\mathbb Q(\sqrt5)\). At an odd centre
\(m\), changing \(p^v\Vert m\) in the prime-power comparison preserves
the class modulo four and both centres are odd. Thus the even
divisors vanish at the centre, and there the difference is
\(\chi_4(r)\Delta_p(m)\) for \(c_a=\chi_4(a)\ind_O(a)\).
Off the centre all terms still agree for \(0<|h|<p^v/3\).
Here every coefficient at either point is \(O(\tau(D_h))\).
The divisor bound therefore gives
\(|\delta_h|\ll_\kappa(2+m+|h|)^\kappa\) for every \(\kappa>0\).
For any fixed \(\epsilon>0\), take \(\kappa\) small enough that
\(j\le\epsilon\log m/6\) for large \(m\) and
\(m^\kappa\rho^{\epsilon\log m/12}=o(1)\).
The same comparison now gives \(\Delta_p(m)=0\) whenever
\(p^v>\epsilon\log m\) and \(m\) is large. Inverting as before, any
large \(a\in O\) has all its prime powers at most \(\epsilon\log a\),
since all the centres in the inversion for a larger power are at least
that power. This would give
\(\log a\le\Psi(\epsilon\log a)\le(\log4)\epsilon\log a\),
by the lcm of the integers up to \(\epsilon\log a\). Choose
\(\epsilon<1/\log4\). Hence \(O\) is finite.

The finitely many odd terms are rational. Apply the untwisted theorem
to \(c=\ind_E-\ind_{2E}\) to obtain the stated field criterion.
When \(E\triangle2E\) is finite, membership in \(E\) is unchanged
by doubling beyond the largest exception, and any member above that
bound is even with its half in \(E\). Up to finite changes, \(E\) is
therefore a disjoint union of finitely many chains
\(b,2b,4b,\ldots\) with \(b\) even. Each chain telescopes to
\(y_b=\sqrt5/(\phi^b-1)\) in the original Fibonacci sum. Under the
nontrivial conjugation \(\sigma\), \(\sigma(y_b)-y_b=\sqrt5\).
At least one chain is present when \(A\) is infinite and \(O\) finite.
The conjugate difference is then a positive multiple of \(\sqrt5\),
as finite changes add rationals. This proves irrationality also in the
field cases.

\subsubsection{The multiples of shifted primes}
Write \(S(X)=\#(S\cap[1,X])\) and
\(N_S(x,y)=\#\{n\le x:\exists a\in S,\ a>y,\ a\mid n\}\).
The latter count is zero for \(x<y\).

\begin{lemma}\label{lem:rate-to-moment}
If \(N_S(x,y)\ll x(\log y)^{-c}\) for \(x\ge y\ge3\), then
\eqref{eq:pisot-large-moment} holds for \(c_a=\ind_S(a)\) and every
\(0<\alpha<\min(c,1)/2\).
\end{lemma}
\begin{proof}
Set \(\gamma=\min(c,1)/2\). The proportion with \(g_k>u\) is at most
\(N_S(x,k)/x\). It is also at most
\(N_S(x,y)/x+(1+\log y)/u\), for \(y\ge k\), by counting the divisors
at most \(y\). Use the first bound until \(U=(\log k)^2\) and thereafter
the second with \(y=\exp(\sqrt u)\), giving \(O(u^{-\gamma})\).
Integration against \(\alpha u^{\alpha-1}\,du\) gives
\(t_k\ll U^\alpha(\log k)^{-c}+U^{\alpha-\gamma}\).
\end{proof}

\begin{lemma}\label{lem:ew}
Suppose \(S(X)\ll X/\log X\) and, for \(0<\varepsilon\le1/2\),
\(\sum_{a\in S,\,a>y,\,\Omega(a)\le\varepsilon\log\log a}1/a
\ll(\log y)^{-\varepsilon}\) for \(y\ge3\).
Then \(N_S(x,y)\ll x(\log y)^{-\varepsilon^2/12}\).
\end{lemma}
\begin{proof}
Erd\H{o}s and Wagstaff proved the large-divisor bound for \(p-1\)
\cite[Theorem~2]{EW80}, and Ford determined its sharp order
\cite[Theorem~1]{FordShift}. We split the count into three classes. Write \(n=am,\ a\in S,\ a>y\),
\(L(t)=\log\log t,\ z_\pm=1\pm\varepsilon/2\), and
\(\Omega_t(m)=\sum_{p\le t}v_p(m)\). Since
\(\Omega_a(n)=\Omega(a)+\Omega_a(m)\), we may cover the count by the three conditions
\[
 \Omega(a)\le\varepsilon L(a),\qquad \Omega_a(m)\le z_- L(a),
 \qquad \Omega_a(n)>z_+ L(a).
\]
The first class costs \(O(x(\log y)^{-\varepsilon})\).
Put \(I(z)=z\log z-z+1\). With the products in
Lemma~\ref{lem:divisor-effective}, Mertens' estimate gives
\(G_z(t)\asymp_z(\log t)^{z-1}\), \(0<z<2\).
For \(1\le z<2\), the nonnegative convolution gives
\(\sum_{n\le X}z^{\Omega_t(n)}\le XG_z(t)\).
For \(0<z\le1,\ t\le X\), the logarithmic weighting in that lemma
applies to \(f(n)=z^{\Omega_t(n)}\), since \(f(p^jm)\le f(m)\).
It gives \(\sum_{n\le X}f(n)\ll (X/\log X)\Pi(X)G_z(t)\).

In the second class, for \(a\le\sqrt x\) this last estimate at
\(t=a,\ X=x/a,\ z=z_-\) bounds the count by
\(O((x/a)(\log a)^{-I(z_-)})\).
The reciprocal sum of \(S\) in \((u,u^2]\) is \(O(1)\) by partial
summation. Sum over \(u=y^{2^i}\). For \(a>\sqrt x\), count \(a\)
first by \(O(x/(m\log x))\). Now \(m<\sqrt x<a\), hence
\(\Omega(m)\le z_-L(x)\), giving a reciprocal sum over such \(m\) of
\(\ll z_-^{-z_-L(x)}\Pi(\sqrt x)G_{z_-}(\sqrt x)\).
Together these bounds give \(O(x(\log y)^{-I(z_-)})\).
In the third class take \(t_i=\exp(2^i)\) and \(t_{i-1}<a\le t_i\).
Then \(\Omega_{t_i}(n)>z_+(L(t_i)-\log2)\). The upper moment estimate
costs \(O(x\,2^{-iI(z_+)})\) on this scale. Sum over \(t_i>y\).
Finally \(I(1-u)\ge u^2/2\) and \(I(1+u)\ge u^2/2-u^3/6\)
for \(0\le u<1\). The claimed exponent follows.
\end{proof}

\begin{lemma}\label{lem:shifted-omega}
For fixed \(s\ne0\), \(0<w\le1,\ k\ge0\), and \(X\) sufficiently
large in terms of \(s\),
\[
 \#\{p\le X:p+s\ge1,\ \Omega(p+s)\le k\}
 \ll_s w^{-k}X(\log X)^{w-2}(\log\log X)^4.
\]
Here \(\Omega(1)=0\). The positive shifted primes satisfy Lemma~\ref{lem:ew} with
\(\varepsilon=1/4\).
\end{lemma}
\begin{proof}
Take \(z=X^{1/(\log\log X)^2}\), omit \(p\le z\) at cost \(O(z)\),
and let \(b\) be the \(z\)-smooth part of \(p+s\).
For \(b>\sqrt X\) a progression contributes at most \(3X/b\).
With \(\sigma=1/\log z\), Rankin's bound for the sum is
\[
 3X^{1-\sigma/2}\prod_{\ell\le z}(1-\ell^{\sigma-1})^{-1}
 \ll X\exp(-(\log\log X)^2/2)(\log z)^e .
\]
Here and below products over \(\ell\) run over primes.
The terms beyond first order in the logarithm cost \(O(1)\) for
\(\sigma\le1/4\), and \(\ell^\sigma\le e\).

For \(b\le\sqrt X\), sieve \(n\equiv-s\bmod b\) in \([1,X]\) by
the two shifts \(0,s\) at the primes \(\max(4,w_1)<\ell\le z\)
not dividing \(bs\). Each \(p\) in question survives.
In Lemma~\ref{lem:sieve} take \(N=X,k_0=20,m=2\). We have
\(\varepsilon_{2,20}<1\), \(z\le X^{1/176}\) for large \(X\),
and the progression has at most \(2X/b\) terms.
The bound, with Mertens' estimate, is
\[
 \ll_s \frac{X}{b(\log z)^2}\prod_{\ell\mid b}(1+4/\ell)
       +X^{1/4}(\log X)^3 .
\]
Sum the absolute errors over \(b\le\sqrt X,\ \Omega(b)\le k\).
In the main term use \(\ind_{\Omega(b)\le k}\le w^{\Omega(b)-k}\).
The Euler factors are \(1+w/\ell+O(\ell^{-2})\) uniformly in \(w\),
giving \(O_s(w^{-k}X(\log z)^{w-2})\), which absorbs all the errors.
Substitution of \(z\) proves the estimate.

The counting hypothesis of Lemma~\ref{lem:ew} is Chebyshev's bound.
For \(a=p+s\in(Y,2Y]\), use \(X=2Y+|s|\), \(w=1/4\),
\(k=(\log\log(2Y))/4\). The exceptional reciprocal mass on this
interval is \(\ll(\log Y)^{-1-I(1/4)}(\log\log Y)^4\).
Summing over \(Y=2^iy\) and using \(I(1/4)>0.4\) gives
\(O((\log y)^{-1/4})\).
\end{proof}

\subsection{Reciprocal quadratic sums}\label{app:quadratic}
This subsection proves Corollaries~\ref{cor:quadratic-reciprocals}
and~\ref{cor:prime-index}.
\begin{proof}[Proof of Corollary~\ref{cor:quadratic-reciprocals}]
We first express the reciprocal sums as Lambert series. In the
normal cases the main coefficients satisfy Theorem~\ref{thm:J},
and an integral torus map removes the normalization of the $U$ sums.
The correction coefficients have support of density zero and bounded
mean. For the $V$ sum with $\varepsilon=1$ only the coefficient $h$
defined below occurs.
Write $\beta'=\varepsilon/\beta$ and
$\gamma=\beta-\beta'=\sqrt\Delta$.
The initial conditions and recurrence give
\[
 U_n=\frac{\beta^n-\beta'^n}{\gamma},\qquad
 V_n=\beta^n+\beta'^n.
\]
The permitted ranges make $\beta>1$, $|\beta'|<1$ and $\Delta$ a
nonsquare, so $\beta$ is a quadratic Pisot unit. Moreover,
$\beta=(\beta^2+\varepsilon)/k$, hence
$\mathbb Q(\beta^2)=\mathbb Q(\beta)$.
All denominators used below are positive for $n\ge1$.
Let
\[
 \Phi=\begin{pmatrix}0&1\\-\varepsilon&k\end{pmatrix},
 \qquad
 v=(2,k)^T,\qquad e_u=(1,\beta)^T.
\]
Then $P_uv=e_u$.

Put
$d_{\rm odd}(N)=\sum_{d\mid N,\ d\ {\rm odd}}1$ and
$h(N)=\sum_{d\mid N,\ d\ {\rm odd}}\chi_4(d)$,
where $\chi_4$ is the nonprincipal Dirichlet character modulo $4$.
Geometric expansion, grouped by the exponent $N$, gives for
$\varepsilon=-1$
\begin{align*}
 \frac1\gamma\sum_{n\ge1}\frac1{U_n}
 &=
 \sum_{N\ge1}d_{\rm odd}(N)(\beta^2)^{-N}
 +\sum_{N\ {\rm odd}}h(N)\beta^{-N},\\
 \sum_{n\ge1}\frac1{V_n}
 &=
 \sum_{N\ {\rm odd}}\tau(N)\beta^{-N}
 +\sum_{N\ {\rm even}}h(N)\beta^{-N}.
\end{align*}
In the first line the main series is exactly $A_{\rm even}$:
\[
 \frac1{\gamma U_{2n}}
 =\frac{\beta^{-2n}}{1-\beta^{-4n}}
 =\sum_{j\ge0}(\beta^2)^{-(2j+1)n}.
\]
Summing over $n$ gives its $d_{\rm odd}$ coefficients.
For $\varepsilon=1$, the corresponding identity is
\[
 \frac1\gamma\sum_{n\ge1}\frac1{U_n}
 =\sum_{N\ge1}d_{\rm odd}(N)\beta^{-N}.
\]
Indeed
$1/(\gamma U_n)=\beta^{-n}/(1-\varepsilon^n\beta^{-2n})$ and
$1/V_n=\beta^{-n}/(1+\varepsilon^n\beta^{-2n})$.
In the alternating geometric expansions the odd quotient $d=2j+1$
has sign $(-1)^j=\chi_4(d)$.
All the rearrangements are absolutely convergent, being majorized
by a constant times $\sum_N\tau(N)\beta^{-N}<\infty$.

The two main coefficient functions are in $\mathcal M_2^*$:
outside the exceptional prime $2$ use $G_p(v)=v+1$;
at $2$ use respectively $H_2(v)=1$ for $d_{\rm odd}$, and
$H_2(v)=\ind_{\{v=0\}}$ for $\tau\ind_{\rm odd}$.
For the first main series when $\varepsilon=-1$, apply
Theorem~\ref{thm:J} to $\Phi^2$, the same $v$, and $d_{\rm odd}$.
Its characteristic polynomial $x^2-(k^2+2)x+1$ is irreducible
because $\beta^2$ also has degree two.
The expanding projection is still $P_u$.
Thus the main series has a Haar-generic even-time orbit under $\Phi$.
The odd-time orbit is its image under the Haar-preserving
automorphism $\Phi$, so the full orbit is Haar-generic.
For the stated even-part pair, use the integral matrix
$R_k=\left(\begin{smallmatrix}1&0\\1&k\end{smallmatrix}\right)$:
it has determinant $k\ne0$ and
$R_k(1,\beta)^T=(1,\beta^2)^T$, since $\beta^2=1+k\beta$.
Its torus map is surjective and preserves Haar measure.
The other main series are treated by Theorem~\ref{thm:J} for $\Phi$.

We verify that the two correction series contribute orbits tending
to zero in density. The Euler factors of $h$ are $v+1$ at primes
$p\equiv1\pmod4$, and $1-1+\cdots+(-1)^v$ at primes
$p\equiv3\pmod4$; the factor at $2$ is one.
Thus $h\ge0$, and its support avoids $v_p(N)=1$ for every
$p\equiv3\pmod4$.
Their reciprocal sum diverges by
\eqref{prime:modfour}.
For any finite collection of these primes, CRT bounds the upper
density of the support of $h$ by
$\prod_p(1-1/p+1/p^2)$; these products tend to zero.
Also
\[
 0\le\sum_{N\le X}h(N)
 =\sum_{\substack{d\le X\\d\ {\rm odd}}}
   \chi_4(d)\lfloor X/d\rfloor
 \le X,
\]
because the last sum alternates with nonincreasing nonnegative
magnitudes.
Both $c(N)=h(N)\ind_{\{N\ {\rm odd}\}}$ and
$c(N)=h(N)\ind_{\{N\ {\rm even}\}}$ inherit these two properties.

For either $c$, extend it by zero to nonpositive arguments and
apply Lemma~\ref{lem:bilateral}.
For every fixed $H$, all coefficients $c(m+j)$ with $|j|\le H$
vanish outside a set of $m\le X$ of size $o_H(X)$.
The remaining two kernels have norms $O(\beta^{-|j|})$, since
$\rho_\Phi=\beta^{-1}$. For $m$ uniform on $[1,X]$ and $|j|\le X$,
$\E c(m+j)\le X^{-1}\sum_{n\le2X}c(n)\le2$, and $0\le c\le\tau$.
Lemma~\ref{transfer:geometric-tails}, with $\eta=1$, $N=X$, $A_X=2$,
$r=0$, $b=\beta$ and $\rho=\beta^{-1}$, therefore bounds the mean norm
of both tails beyond $H$ by $O(\beta^{-H})+o(1)$.
Markov's inequality, first with $X\to\infty$ and then $H\to\infty$,
shows that the correction orbit tends to zero in density.
Adding it to a Haar-generic orbit preserves continuous averages by
uniform continuity.
This proves Haar genericity for the normalized $U$ series for both
signs and for the $V$ series with $\varepsilon=-1$.

Finally the integral matrix
\[
 S=2\Phi-kI
  =\begin{pmatrix}-k&2\\-2\varepsilon&k\end{pmatrix}
 \quad\text{satisfies}\quad
 Se_u=\gamma e_u,\qquad \det S=-\Delta\ne0.
\]
It commutes with $\Phi$ and induces a surjective,
Haar-preserving torus endomorphism.
Applying it removes the factor $1/\gamma$ from the $U$ series.
Lemma~\ref{lem:mme}(ii) gives the asserted normality in these cases.

For $\varepsilon=1$, put $q=\beta^{-1}$ and extend $h$ by zero
to nonpositive indices. Expanding $1/V_n=q^n/(1+q^{2n})$ as above
gives $\xi=\sum_{N\ge1}h(N)q^N<q/(1-q)<1$. The same truncation
and tail estimate, now with $c=h$, give
$W_m=\sum_{j\in\mathbb Z}h(m+j)q^{|j|}\to0$ in density.
Lemma~\ref{lem:bilateral} bounds the distance of the pair orbit
from zero by $O_\beta(W_m)$. Hence the orbit tends to zero in
density, and Lemma~\ref{lem:mme}(ii) excludes normality.

Let $y_m=\sum_{N=1}^m h(N)q^N$, with $m\ge1$. A $\beta$-integer
is a number whose greedy expansion uses only nonnegative powers of $\beta$.
Since $q=k-\beta$, we have $\beta^{m-1}y_m\in\mathbb Z[\beta]$.
Whenever $W_m<1$,
the conjugate of $\beta^{m-1}y_m$ lies in $[0,\beta)$, since it is
$\beta\sum_{j\ge0}h(m-j)q^j$. Thus $\beta^{m-1}y_m$ is a
$\beta$-integer by \cite[Proposition~2.3]{MV14}, so the greedy
expansion of $y_m$ is zero from place $m$ onwards. Follow its first
$m$ digits by the greedy expansion of $\beta^m(\xi-y_m)\le W_m<1$.
This represents $\xi$. Write $d_\beta(y)$ for the greedy fractional
digit string of $0\le y<1$ and $d_\beta^*(1)$ for its digitwise
limit as $y\uparrow1$. By \cite{Par60}, a digit string is greedy
if and only if every suffix is lexicographically smaller than $d_\beta^*(1)$.
Here the endpoint algorithm has first digit $k-1$ and fixed
remainder $1-q$, so $d_\beta^*(1)=(k-1)(k-2)^\omega$,
where $\omega$ denotes infinite repetition. Since $k\ge3$, we have
$k-2\ge1$, so the digit $0$ does not occur in $d_\beta^*(1)$.
Each suffix starting in the prefix agrees
with a suffix of $d_\beta(y_m)$ through the final zero of the prefix,
by which point the strict comparison is decided. Every later suffix
is admissible. Thus digit $m$ is zero on the density-one set
$\{m:W_m<1\}$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:prime-index}]
Keep $\gamma$, $\Phi$, $v$, $e_u$ and $S$ from the proof of
Corollary~\ref{cor:quadratic-reciprocals}. Let
$\mathcal A'=\mathcal A\setminus\{2\}$,
$\omega_{\mathcal A'}(N)=\#\{p\in\mathcal A':p\mid N\}$ and
$f_{\mathcal A'}(N)=\sum_{p\in\mathcal A',\,p\mid N}\chi_4(p)$.
Both are additive, with values $0,\pm1$ at prime powers, and nonzero
at a prime $p$ exactly for $p\in\mathcal A'$. Let $p$ be an odd prime.
As in that proof,
$1/(\gamma U_p)=\beta^{-p}/(1-\varepsilon\beta^{-2p})$ and
$1/V_p=\beta^{-p}/(1+\varepsilon\beta^{-2p})$. If $p\mid N$, then
$N/p$ is odd exactly when $N$ is, and then
$\chi_4(N/p)=\chi_4(N)\chi_4(p)$. Geometric expansion, grouped by the
exponent, therefore gives
\begin{align*}
 \sum_{p\in\mathcal A'}\frac{\beta^{-p}}{1-\beta^{-2p}}
 &=\sum_{N\ge1}\ind_{\{N\ \mathrm{odd}\}}\,
    \omega_{\mathcal A'}(N)\beta^{-N},\\
 \sum_{p\in\mathcal A'}\frac{\beta^{-p}}{1+\beta^{-2p}}
 &=\sum_{N\ge1}\chi_4(N)f_{\mathcal A'}(N)\beta^{-N}.
\end{align*}
For $\varepsilon=-1$ the first series is
$\sum_{p\in\mathcal A'}1/V_p$ and the second is
$\gamma^{-1}\sum_{p\in\mathcal A'}1/U_p$; for $\varepsilon=1$ the
roles are interchanged. By Theorem~\ref{thm:addpisot-twist} with
$e=\pi=0$ and $\chi=\ind_{\rm odd}$, respectively $\chi=\chi_4$, each
is normal in base $\beta$ exactly when $\sum_{p\in\mathcal A}1/p$
diverges; by the proof of that theorem its orbit is otherwise a
Ces\`aro limit of periodic sequences.

Apply $S$ to the normalized odd-prime $U$-sum. Its torus map
preserves Haar measure and sends periodic sequences to periodic
sequences, so it preserves the conclusion in each case, including
Ces\`aro approximation in the convergent case. If $2\in\mathcal A$,
add the rational terms $1/k$ and $1/(k^2-2\varepsilon)$ to the
respective sums. The orbit of $re_u$ for rational $r$ differs from
the eventually periodic orbit of $rv$ by $O(\rho_\Phi^m)$, so this
addition changes neither conclusion. In the divergent case the trace
argument excludes $\mathbb Q(\beta)$.

Finally, for every Pisot number $\beta$,
\[
 \sum_{p\in\mathcal A}\frac1{\beta^p+1}
 =\sum_{N\ge1}\bigl((-1)^{N-1}\omega_{\mathcal A'}(N)+\pi(N)\bigr)
   \beta^{-N},
 \qquad
 \pi(N)=\ind_{\{2\in\mathcal A\}}
 \bigl(\ind_{\{4\mid N-2\}}-\ind_{\{4\mid N\}}\bigr),
\]
since $(-1)^{N/p-1}=(-1)^{N-1}$ for odd $p\mid N$. The factor
$\chi(N)=(-1)^{N-1}$ never vanishes, and
Theorem~\ref{thm:addpisot-twist} applies with period $4$.
For a thin change of indices put $c_a=\ind_A(a)-\ind_{\mathcal A}(a)$.
The geometric expansions of $(\gamma U_a)^{-1}$, $V_a^{-1}$ and
$(\beta^a+1)^{-1}$ have coefficients of absolute value at most one,
supported on multiples of $a$ and periodic with period dividing $4a$.
Truncated to $a\le H$, the coefficients of the change are therefore an
integer-valued periodic sequence, and the remainder has mean absolute
value at most $\eta_H=\sum_{a>H}|c_a|/a$.
Lemma~\ref{transfer:periodic-approximation}, followed by the same map
$S$ for the $U$-sum,
preserves Haar genericity in the divergent case and approximation by
periodic sequences in the convergent case; the trace argument again
excludes $\mathbb Q(\beta)$ in the normal case.
\end{proof}

\subsection{Profiles on the resonant lattice}\label{app:lattice-profile}
We extend the exchange construction of \S\ref{ssec:construction} to the
resonant lattice. For a set $\mathcal Q$ of primes let
$\omega_{\mathcal Q}(n)$ and $\Omega_{\mathcal Q}(n)$ count the prime
factors of $n$ in $\mathcal Q$ without and with multiplicity, respectively,
and put $A_{\mathcal Q}(x)=\sum_{p\le x,\,p\in\mathcal Q}1/p$.

\begin{proposition}[Profiles on the resonant lattice]\label{prop:lattice-profile}
Let $c\ge2$ and $\mathsf r,\mathsf t\ge1$ be integers and put
$B=c^{\mathsf r}$, $a=c^{\mathsf t}$. Let $g\in\mathcal M_a^*$
have active primes $\mathcal P_0$, and let $\delta>0$.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=*]
\item Let $f=\omega_{\mathcal P_0}$ or $f=\Omega_{\mathcal P_0}$, and let
$\psi$ satisfy the profile hypotheses of Theorem~\ref{thm:K} with
$s_v\ge v^{-1/2+\delta}$ for all large $v$. Then
$\sum_{n\ge1}\psi(f(n))g(n)B^{-n}$ is normal in base $B$.
\item Let $\mathcal Q\subseteq\mathcal P_0$ with
$A_{\mathcal Q}(x)\ge A(x)^\delta$ and
$A_{\mathcal P_0\setminus\mathcal Q}(x)\ge A(x)^\delta$ for all large
$x$, and let $f=\omega_{\mathcal Q}$ or $f=\Omega_{\mathcal Q}$. Then
$\sum_{n\ge1}f(n)g(n)B^{-n}$ is normal in base $B$.
\end{enumerate}
For $g\in\mathcal M_a$ with all primes active, the corresponding
series $\sum_{n\ge1}u(n)B^{-n}$ is normal in base $B$ for every
$u:\mathbb N\to\Z$ with $|u(n)|\le CK^{\Omega(n)}$ for some $C>0$, $K\ge2$,
that agrees with
$\psi(f(n))g(n)$, respectively $f(n)g(n)$, at squarefree $n$ and
depends only on the multisets of the exponents $v_p(n)\ge1$ at the
primes in $\mathcal Q$ and at the other primes. In \textup{(i)} take
$\mathcal Q=\mathcal P_0$.
\end{proposition}

\begin{proof}
We use the exact height of a site as its card in the exchange of
\S\ref{ssec:construction}. At fixed height the argument of the profile
varies with the site, and the lower slope bound limits how many
arguments can give values in a short interval. In
\textup{(ii)} the split of the total count supplies the scatter instead.

\emph{The frame.} Write $u$ for the coefficient. We may decrease $\delta$
to at most $1/4$ and, by reflection, assume $\psi$ non-decreasing on
$[x_\psi,\infty)$. By Appendix~\ref{app:profile-comparison},
$|\psi(v)|\le C_\psi2^v$. Since $f(n)\le\Omega_{\mathcal P_0}(n)$
and simple inactive primes outside $S_0$ contribute a factor one to $g$,
we have $|u|^{\eta_0}\le CM$ for the majorant $M$ in the proof of
Lemma~\ref{lem:active-mean}, with $\eta_0=\log(3/2)/\log(2K_*)$.
In the extension use $\eta_0=\log(3/2)/\log K$ and all primes active.
Thus the proof of Lemma~\ref{lem:tail} applies.

Use \S\ref{ssec:parameters} with $\lambda=A(Y)$ and the classes
$\mathcal P_0$ in \textup{(i)}, $\mathcal Q$ and
$\mathcal P_0\setminus\mathcal Q$ in \textup{(ii)}, all of value $a$.
In \textup{(ii)} keep $\mathcal Q$ as class~$1$ regardless of its mass.
At $t=t_d+dj$ the exponents at $p\le D$ are fixed by $s$ and
$E_t^{\rm cap}$, and $Q_t$ records the repeated large primes with
their classes. Subtracting their numbers in each class from
$Z_{t,i}+V_{t,i}$ gives the simple large counts there. These data
determine $u(m_d+j)$ by Lemma~\ref{lem:structure} and the multiset
hypothesis in the extension. At each site use this rule with the
model counts $\zeta_{t,i}$. Use the member formula below whenever
$Q_t=\varnothing$ and $v_p(n+t)\le v_p(d)$ for $p\le D$, even for
unrealizable model counts. Set the term to zero for all other
impossible local data.
The coupling, remainder and recovery estimates for
Theorem~\ref{thm:I} apply unchanged. In Proposition~\ref{prop:frame}
let $\eta_w$ record the number $P_d$ of selected cards in each row
and take $G_s(w,e)=\sum_dP_d\log_2(1/\vartheta)$.
For the atom bound fix $s,w$ and use the marginal product law of
$Z^*$ without conditioning on $W=w$. We work on finer records
and sum over them.

\emph{Cells.} Take $L_0=\lceil\nu^{9/10}\rceil$ and the centers
$\bar v_i$ of Lemma~\ref{lem:var}. Put $\bar v=\sum_i\bar v_i$,
$V_t=\sum_iV_{t,i}$ and $\zeta_t=\sum_i\zeta_{t,i}$. The height $h_t$
and its model counterpart are specified by
\[
 y_t=-h_t=\mathsf t(\zeta_t+V_t)-\mathsf r j,\qquad
 y_t^\circ=\mathsf t(\zeta_t+\bar v)-\mathsf r j.
\]
In both cases $H\asymp\sqrt\mu$, $k\asymp\nu$ and
$G\asymp\lambda$ will be chosen below with
$G\ge\mathsf t(\mu+\bar v)$. Take consecutive full cells $[b,b+H)$,
$b\in H\Z$, in $[-\mathsf r\ell+2G,-4H-G)$, losing only $O(G+H)$
at the ends. The sites with
$b\le\mathsf t(\mu+\bar v)-\mathsf r j<b+H$ form a window of
$K_b=H/\mathsf r+O(1)$ consecutive integers in $[1,\ell]$.
Among its rough sites take a most numerous residue class of $j$
modulo $\mathsf t$, breaking ties by least residue. These \emph{base
sites} are chosen before $W$ is read.

A base site is a \emph{member} if $Q_t=\varnothing$ and
$|V_{t,i}-\bar v_i|\le L_0$ for every $i$. We require also that the
recorded exponents of $n+t$ at $p\le D$ be at most $v_p(d)$,
automatic at actual rough sites. Then the actual $m_d+j$ is squarefree.
By Lemma~\ref{lem:structure}(a),(d) the model term including
$B^{-j}$, divided by $C_*$, is
$\psi(\zeta_t+V_t)c^{y_t}$ in \textup{(i)} and
$(\zeta_{t,1}+V_{t,1})c^{y_t}$ in \textup{(ii)}.
For actual data set $\zeta_{t,i}=Z_{t,i}$.
The target intervals now have length $\iota=c^{-\mathsf r\ell}/|C_*|$
and gaps at least $1/(2|C_*|)$.
Use left-closed, right-open bands throughout.
From the left of each cell take full blocks of length $k+L_1$,
$L_1=(4\mathsf t+1)L_0$, calling their first $L_1$ units the bottoms.
Since $|y_t-y_t^\circ|\le2\mathsf tL_0$ at members, a model hit
in the middle $L_0$ units gives an actual hit in the bottom.
Each cell uses only the members of its own window. Values of $y_t$
in distinct bottoms differ by more than $k$, also across cells.

\emph{(i) Height cards.} Writing $c_\psi$ for the width constant
in \eqref{K:slope}, take
\[
 H=\lfloor\min(1,c_\psi/10)\sqrt\mu\rfloor,\quad
 k=\delta\nu/(2\log c),\quad G=(8\mathsf t+7)\lambda,\quad
 v_*=\lfloor\mu+\bar v-3H\rfloor .
\]
Put $s_*=s_{v_*}$ and $R_\psi=5\Gamma s_*H+1$. Since
$\mu\sim\lambda$, $\bar v=O(\nu)$ and $5H\le c_\psi\sqrt{v_*}$,
we have $H\min(1,s_*)\gg\lambda^\delta$.
Also $R_\psi\ll 2^{v_*+5H}$ by the lower bound in \eqref{K:slope}
at $v_*,v_*+5H$ and the exponential bound on $\psi$.

Record the multiset of member heights in each cell and all counts
outside the members. Given this record, assign labels uniformly to
equal copies. By Lemma~\ref{lem:unshared} the cells use disjoint
offsets. The assignments are therefore independent across cells,
with product weights as in \S\ref{ssec:construction}. The weight
of height $h$ at site $j$ is
$\pi((\mathsf r j-h)/\mathsf t-V_t)$, where
$\pi(z)=\P(\mathrm{Pois}(\mu)=z)$, zero for $z<0$.
The common residue makes the argument integral.

A cell is active if at least $T=c_*\varrho H$ member cards have
$y_t$ in the reserve $[b-2H,b-H)$, with $c_*>0$ small and fixed.
In each occupied bottom of an active cell select a card of least
$y_t$, breaking ties by label. Reveal all placements except those
of selected cards and the reserves of cells with selections.
Open the selections in decreasing order of $y_t$, releasing each
reserve immediately after its cell's last selection. Every hidden
reserve is at least $H$ below the current $y_t$ in its row.

Apply Lemma~\ref{lem:tower} in each row. For every hidden card of
height $h$ and every free site $j$ of its cell,
\[
 (\mathsf r j-h)/\mathsf t\in
 \mu+\bar v+[-3H/\mathsf t,H/\mathsf t]\subset[v_*,v_*+5H].
\]
Before opening selection $m$, put all open contributions and
$\psi(v_*)c^{-h}$ for each hidden card in $K_m$. The excess lies in $[0,R_\psi c^{-h}]$ by
\eqref{K:slope}. For selection $m$ of height $h_m$, the current
excess $Y_m$ and the remaining hidden excess $T_m$ satisfy
\[
 0\le Y_m\le R_\psi c^{-h_m},\qquad
 0\le T_m\le\tau_m:=R_\psi c^{-h_m}
 \left(\frac{c^{-k}}{1-c^{-k}}+L'c^{-H}\right)
 \le3R_\psi c^{-h_m-k}.
\]
Both bounds are $o(1)$ since $h_m\ge G$. This gives (T1), and
the earlier contributions are known as required in (T3).

For (T2), each free Poisson index is at least
$\mu-3H-L_0\ge\mu/2$. Changing cards in the cell changes it by
at most $3H$. Changing sites changes it by at most $H+2L_0$. The factorial
comparison of \S\ref{ssec:construction} thus bounds the
transposition ratio by $\exp(6H(H+2L_0)/\mu)\le e^7$.
For a fixed card the profile arguments are distinct integers.
If their values after scaling and subtraction lie in an interval
of length $\iota+\tau_m$, their diameter in the argument is at most
\[
 \frac{\Gamma}{s_*}\bigl(1+\iota c^{h_m}+3R_\psi c^{-k}\bigr)
\]
by \eqref{K:slope}. As $\iota c^{h_m}\le c^{-2G}/|C_*|$, at most
$C(1+1/s_*+Hc^{-k})$ sites qualify. There are at least $T$
free places, so Lemma~\ref{lem:exchange} gives (T2) with
\[
 \vartheta\ll\varrho^{-1}\bigl(H^{-1}+(s_*H)^{-1}+c^{-k}\bigr)
 \ll c^{-k}/\varrho .
\]
Take a sufficiently large constant times the last bound.
The tower estimate and independence between rows give the first
gain condition.

\emph{(ii) Splitting the total.} Write $\mu_1,\mu_2$ for the two
window masses, $m=\min(\mu_1,\mu_2)$ and $p=\mu_1/\mu$.
Omitting $O(\nu)$ from each reciprocal sum leaves
$m\ge\lambda^\delta/2$ by \eqref{par:orders}. Take
\[
 H=\lfloor\sqrt\mu\rfloor,\quad G=8\mathsf t\lambda,\quad
 W_0=L_0\sqrt{2m},\qquad k=\log_c(16L_0\sqrt m).
\]
There is no reserve. A member is eligible if
$|\zeta_t-\mu|\le4\sqrt\mu$ and $|\zeta_{t,1}-p\zeta_t|\le W_0$.
In each bottom containing eligible members select one of least
$y_t$, breaking ties by least $j$. Record the totals, the tests and
the counts at all unselected sites.

Given the total $z$, the first count is binomial with parameters
$z,p$. In the central range $zp(1-p)\le2m$, so the second test
retains probability at least $1-L_0^{-2}$. On each record the
selected counts are independent with these truncated laws, since
any replacements within their windows preserve both heights and
selection. By Lemma~\ref{lem:poissonmass}, with lower-bound constant
$c_{\rm P}$, the product of the two Poisson masses divided by that
of the total is at most $9\sqrt\mu/(c_{\rm P}\sqrt{\mu_1\mu_2})$.
Thus each retained atom is at most
$\vartheta=13/(c_{\rm P}\sqrt m)$ for large $Y$, since $9\sqrt2<13$.

The step at a selected site is $c^{y_t}$ and the range has length at
most $2W_0c^{y_t}$. In decreasing order the steps fall by factors
at least $c^k\ge8W_0$. The whole row therefore varies by at most
$4W_0c^{-G}=o(1)$, and after a step $w'$ the remaining variation is
at most $4W_0w'c^{-k}\le w'/2$. Two assignments giving the same
word must lie in the same target interval. At their first differing
count the sums would differ by at least $w'/2>\iota$, since
$\iota/w'\le c^{-2G}/|C_*|$. Thus on each record a joint word determines every
selected split. By Lemma~\ref{lem:unshared} the selected sites
are distinct across rows as well. Multiplication of the atom
bounds gives the first gain condition.

\emph{Coverage.} We adapt Lemma~\ref{lem:coverage} to both cases.
Fix $d,b$ and let $I_b=\lfloor H/(k+L_1)\rfloor$. By Lemma~\ref{lem:chain},
except on a proportion $O((\varrho H)^{-1})$ of residues, at
least $\varrho K_b/2$ sites are rough, leaving at least
$\varrho H/(4\mathsf r\mathsf t)$ base sites. At each such site,
placing $y_t^\circ$ in a strip of width $w'\ge2\mathsf t$ in
$[b-2H,b+H)$ allows at least $w'/(2\mathsf t)$ integer totals,
all within $3H/\mathsf t$ of $\mu$. By Lemma~\ref{lem:poissonmass}
and $H\asymp\sqrt\mu$, the middle of each bottom is thus hit with
probability at least $c_{\rm hit}L_0/H$ for some fixed $c_{\rm hit}>0$, including
the two tests in \textup{(ii)} by the conditional bound above.
In \textup{(i)} the reserve trimmed by $2\mathsf tL_0$ at either
end has width at least $H/2$ and hit probability at least $c_{\rm hit}$,
decreasing $c_{\rm hit}$ if necessary. For fixed $s,d$ these model tests
are independent over the base sites. Thus the probability of
missing a given middle is at most $e^{-c'\varrho L_0}=o(1)$.
For $c_*\le c_{\rm hit}/(16\mathsf r\mathsf t)$ the expected reserve count
is at least $4T$, so the probability of fewer than $2T$ hits
is $O(T^{-1})$ by Chebyshev.

Let $F_b$ count base sites failing membership. As in
Lemma~\ref{lem:coverage}, $\E_{s,n}F_b\le p_{\rm out}\varrho K_b$.
Outside the reserve exception deletions cost at most
$F_b+I_bF_b/T$ bottoms in \textup{(i)}, since each deletion loses
at most one middle and deactivation requires more than $T$
deletions. In \textup{(ii)} the cost is at most $F_b$.
Surviving hits give actual cards in the required bands.
Since $\sum_b K_b\le\ell$, $\sum_b I_b\sim\mathsf r\ell/(k+L_1)$,
$p_{\rm out}=O(\nu^{-4/5})$ and $\varrho\asymp\nu^{-1/2}$, the
expected count per row is at least
$(1-o(1))\mathsf r\ell/(k+L_1)$, with no independence assumption
on $W$ and $Z^*$. In both cases
$\log_c(1/\vartheta)=k+O(\log\nu)\sim k+L_1$.
Multiplying by $\log_2(1/\vartheta)$ and summing over rows
gives the second gain condition with $h=\mathsf r\log_2c=\log_2B$.
Lemma~\ref{lem:deficit} completes the proof.
\end{proof}

\begin{corollary}[Lambert series with additive weights]\label{cor:lattice-lambert}
Let $B\ge2$ be an integer.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=*]
\item The numbers $\sum_{n\ge1}\Omega(n)/(B^n-1)$ and
$\sum_{n\ge1}\omega(n)/(B^n-1)=\sum_pE(B^p)$ are normal in base $B$.
\item Let $\mathcal Q$ be a set of primes. Suppose that
$\liminf_{x\to\infty}A_{\mathcal Q}(x)/\log\log x>0$ or that, for
some $\delta>0$ and all large $x$, both $A_{\mathcal Q}(x)$ and the
reciprocal sum of the primes $p\le x$ outside $\mathcal Q$ are at
least $(\log\log x)^\delta$. Then $\sum_{p\in\mathcal Q}E(B^p)$ is
normal in base $B$, in particular for the primes $p\equiv1\pmod4$.
\end{enumerate}
If $B$ is a power of two, no single $E(B^p)$ is normal in base $B$.
\end{corollary}

\begin{proof}
For $w=\Omega$ or $\omega_{\mathcal Q}$ we have $0\le w(n)\le n$,
so geometric summation gives
$\sum_nw(n)(B^n-1)^{-1}=\sum_N\bigl(\sum_{d\mid N}w(d)\bigr)B^{-N}$.
Pairing $d$ with $N/d$ gives
$\sum_{d\mid N}\Omega(d)=\frac12\Omega(N)\tau(N)$, and
\[
 \sum_{d\mid N}\omega_{\mathcal Q}(d)
 =\sum_{p\mid N,\,p\in\mathcal Q}\tau(N/p)
 =\tau(N)\sum_{p^e\,\|\,N,\ p\in\mathcal Q}\frac e{e+1}
\]
is the coefficient of $B^{-N}$ in $\sum_{p\in\mathcal Q}E(B^p)$,
since $E(B^p)=\sum_{k\ge1}\tau(k)B^{-pk}$. Take all primes in (a).
Twice either coefficient is at most $\Omega(N)\tau(N)\le4^{\Omega(N)}$,
since $\omega_{\mathcal Q}(d)\le\Omega(d)$ and $\tau(N)\le2^{\Omega(N)}$.
The doubled coefficients
depend only on the exponents in and outside $\mathcal Q$, and equal
$\Omega(N)\tau(N)$, respectively $\omega_{\mathcal Q}(N)\tau(N)$, at
squarefree $N$. The example follows from \eqref{prime:modfour}.

First suppose that $B$ is a power of two. Apply Proposition~\ref{prop:lattice-profile} with
$\tau\in\mathcal M_2$, $c=2$, $\mathsf t=1$, $\psi(v)=v$ and $s_v=1$,
using $\delta=1/2$ in (a). This also proves the two-sided case of
(b) with $\delta/2$, since $A(x)=\log\log x+O(1)$ by
\eqref{prime:mertens}.

Suppose now that the lower limit in (b) is positive.
Use the frame and cells of Proposition~\ref{prop:lattice-profile}\textup{(ii)}
with $B=2^{\mathsf r}$.
By \eqref{par:orders} we have $\mu_1\ge\kappa\mu$ for some fixed
$0<\kappa\le1$ at all large scales. Take
$H=\lfloor\kappa\sqrt\mu/100\rfloor$, $k=\nu/(8\log2)$ and $G=15\lambda$.
Use the exchange of part~\textup{(i)} with cards
$(y,z)=(y_t,\zeta_{t,2})$, allowing only cards with
$|z-\mu_2|\le2\sqrt\mu$ for selections and reserves.
Record the multiset of member pairs in each cell and all outside
counts. Label the copies distinctly, uniformly permuting labels among
identical pairs, and break ties by label.
At site $j$ the weight and term are
\[
 \pi_{\mu_1}(\mathsf r j+y-V_t-z)\pi_{\mu_2}(z),
 \qquad (\mathsf r j+y-V_{t,2}-z)2^y,
\]
where $\pi_m$ denotes Poisson mass of mean $m$.
The second mass cancels in exchanges, also when $\mu_2=0$ and $z=0$.
At any free site the first index is $\mu_1+O(\sqrt\mu)\ge\mu_1/2$.
Changing cards varies it by at most $3H+4\sqrt\mu$, changing sites
by at most $H+4L_0\le2H$. The same factorial comparison bounds
the transposition ratio by $\exp(4H(3H+4\sqrt\mu)/\mu_1)\le e^7$.

Put $R_0=\mu+\bar v-b-H-\bar v_2-L_0$ in this cell.
Subtracting $(y-z+R_0)2^y$ leaves
$(\mathsf r j-V_{t,2}-R_0)2^y\in[0,(H+2L_0)2^y]$
by the window and membership conditions. Apply the same tower bound
with $R_\psi=H+2L_0$. For a fixed card, sites meeting the interval
in \textup{(T2)} have $\mathsf r j$ in an interval of length at most
$2L_0+\iota2^{-y}+3R_\psi2^{-k}$, since $|V_{t,2}-\bar v_2|\le L_0$.
As $L_0=o(H2^{-k})$, Lemma~\ref{lem:exchange} again gives
$\vartheta\ll2^{-k}/\varrho$.

For coverage, given a model total $n$ hitting a middle or trimmed
reserve, $|n-\mu|\le3H$. The conditional binomial count $z$ has
mean within $3H$ of $\mu_2$ and variance at most $n/4\le\mu/2$.
Thus the restriction on $z$ retains at least half the mass by
Chebyshev. Apply this test before deleting nonmembers. The coverage
and gain estimates of \textup{(i)} follow with $c_{\rm hit}$ and
$c_*$ reduced accordingly.

Suppose instead that $B$ is not a power of two. The mantissas now
supply the scatter, and the linear factor varies little on the
hidden cards. Use the frame of Proposition~\ref{prop:lattice-profile}
with two classes of value $2$, allowing the complement of $\mathcal Q$
to be empty. In \S\ref{ssec:construction} take $\beta=B$ and a class
of largest window mass as pivot, relabelled $1$. Write $i$ for the index
of $\mathcal Q$ after relabelling. By \eqref{par:orders}, removing
$O(\nu)$ from the reciprocal sum leaves $\mu_i\ge\lambda^\gamma/2$,
with $\gamma=1/2$ under the positive lower limit and $\gamma=\delta/2$
under the other hypothesis. Increase $\kappa$ in \eqref{X:type}
for $\alpha_0=\log_2 B$ to at least $2/\gamma$.

Use the cards and windows of \S\ref{ssec:construction}, writing
$H=H_{\rm cell}$. If $i\ne1$, require also
$|z_i-\mu_i|\le L_0\sqrt{\mu_i}$ for eligibility in both selection
and reserve. This test depends only on the card, leaving the
conditional exchange weights unchanged. In Lemma~\ref{lem:coverage}
count typical base cards first, then delete failures of the extra
test along with nonmembers. By Chebyshev under the Poisson marginal
this adds at most $L_0^{-2}$ to $p_{\rm out}$, so coverage is unchanged.

At a member the doubled coefficient gives the term in
\eqref{eq:card-factor} multiplied by $F_t=\zeta_{t,i}+V_{t,i}$.
Put $F_0=\mu_i+\bar v_i\asymp\mu_i$, since $\bar v_i=O(\nu)$.
For any hidden card at any free site in its cell,
Lemma~\ref{lem:card-local} if $i=1$, and the extra test otherwise, give
\[
 \left|F_t/F_0-1\right|\le
 e:=\frac{(L_0+4)\sqrt{\mu_i}+L_0}{\mu_i}\le 2^{-k}.
\]
Indeed $k\log 2=(1/(2\kappa)+o(1))\log H$ and
$H\asymp\sqrt\lambda$, whereas $e\ll L_0\lambda^{-\gamma/2}$.

In Lemma~\ref{lem:tower} take $Y_m=F_{t_m}\rho_{t_m}2^{s_m}$.
Since $0\le F_t\le2F_0$ on hidden cards, multiply the tail bound
of \S\ref{ssec:construction} by $2F_0$. Both bounds are
$O(F_0\rho_+2^{-4H})=o(1)$, giving (T1) and (T3) with the same
revelations. For (T2), divide the interval by $F_0 2^{s_m}$ and
enlarge it at each end by $\rho_+e$ to contain every possible
$\rho_{t_m}$. Its length is $O(2^{-2\mathsf M}+\rho_+2^{-k})$
since $F_0\ge1$ and $\iota 2^{-s_m}\le2^{-2\mathsf M}$.
As $\rho_t\ge2^{-2L_0}$, the admissible $\log_2\rho_{t_m}$
span $O(2^{4L_0-k})=o(H^{-1/(2\kappa)})$.
Thus Lemmas~\ref{lem:cells} and~\ref{lem:exchange} give
\eqref{X:atom} as before. Now \eqref{X:gain} and coverage give normality
by Proposition~\ref{prop:frame}, as in Theorem~\ref{thm:I}.

In both cases Lemma~\ref{lem:normal-transfers}(a) removes the factor two.
Finally, if $B$ is a power of two, $E(B^p)$ is not normal in base $B^p$
(Corollary~\ref{cor:EB}), hence not in base $B$
(Lemma~\ref{lem:normal-transfers}(b)).
\end{proof}

%% file: sections/integer_word_rates.tex
\subsection{A rate for integer normality}\label{app:normality-rate}
For the one-value class $\mathcal M_a^*$ the preceding construction gives
an effective entropy bound at each scale. Balancing the remainder cost
against the spacing between selected heights gives the exponent below.
A short-word estimate then controls every longer word by its prefix.
Throughout this subsection $a$ and the integer $B\ge2$ are multiplicatively
independent, $g\in\mathcal M_a^*$, and
$\alpha=\sum_{n\ge1}g(n)B^{-n}$. Write
\[
 \lambda=A(Y),\quad \nu=\log\lambda,\quad \ell=\lfloor\lambda^2\rfloor,
 \qquad \pi_{Y,r}(w)=\P_{m\in P_Y}(\Xi_r(m)=w),
\]
and $N_w(N)=\#\{0\le m<N:\Xi_r(m)=w\}$. Put
\begin{equation}\label{eq:normality-exponent}
 \delta_F=1-\frac{1+\log\log2}{\log2},\qquad
 p=\frac{\delta_F}{1+\delta_F},\qquad
 \gamma=\frac p3=0.02641672\ldots .
\end{equation}

\begin{theorem}[Rate of normality]\label{thm:rate}
Let $g\in\mathcal M_a^*$, let the integer $B\ge2$ be multiplicatively
independent of $a$, and put $\alpha=\sum_{n\ge1}g(n)B^{-n}$.
There are constants $C,Y_0$, depending on $g,B$, such that for every
$Y\ge Y_0$,
\begin{align}
 \sup_{r\ge1}\max_{0\le w<B^r}|\pi_{Y,r}(w)-B^{-r}|
 &\le C\nu^{-\gamma}(\log\nu)^{1/3},\label{eq:rate-dyadic}\\
 \delta_r(Y)&\le C\nu^{-p/2}(\log\nu)^{1/2}
 \qquad(1\le r\le\ell/2).\label{eq:rate-deficit}
\end{align}
For every integer $N\ge Y_0^2$, with $v=\log(A(N)-1)$,
\begin{equation}\label{eq:rate-initial}
 \sup_{r\ge1}\max_{0\le w<B^r}
 \left|\frac{N_w(N)}N-B^{-r}\right|
 \le C v^{-\gamma}(\log v)^{1/3}+5N^{-1/2}.
\end{equation}
The constants and a sufficient lower threshold for $A(Y)$ are
computable from the local growth data, $a,B$, and the constants in
\eqref{X:type}. A scale threshold $Y_0$ is effective relative to a
supplied bound for where $A$ reaches that mass, or to an enumeration
of the active primes. The same bounds hold for the digits of
$|\alpha|$.
\end{theorem}

\begin{corollary}\label{cor:rate-loglog}
Under the hypotheses of Theorem~\ref{thm:rate}, if $g\in\mathcal M_a$, or if \eqref{class:active-mertens} holds, then
\[
 \sup_{r\ge1}\max_{0\le w<B^r}
 \left|\frac{N_w(N)}N-B^{-r}\right|
 \ll_{g,B}(\log\log\log N)^{-\gamma}
              (\log\log\log\log N)^{1/3}.
\]
For an effective threshold in the second case, the input must include
a lower bound for $A(x)$ with specified constants and starting point.
\end{corollary}

We first make the divisor estimate effective. This argument also avoids
any dependence on an unspecified constant in Ford's stronger estimate.

\begin{lemma}[An explicit divisor bound]\label{lem:divisor-effective}
For every real $D\ge3$,
$\rho_{\rm div}(D)\le10.2(\log D)^{-\delta_F}$.
\end{lemma}

\begin{proof}
Put $l=\log D$, $z=1/\log2$, $y=z/2$, and $k=z\log l$.
Let $\Omega_D(n)=\sum_{p\le D}v_p(n)$ and
$\Pi(D)=\prod_{p\le D}(1-1/p)^{-1}$.
For $u=y,z$, the identity $u^{\Omega_D}=1*h_u$, with
$h_u(p^j)=(u-1)u^{j-1}$ for $p\le D$ and zero otherwise, gives
\[
 \lim_{X\to\infty}\frac1X\sum_{n\le X}u^{\Omega_D(n)}
 =G_u(D):=\prod_{p\le D}\frac{1-1/p}{1-u/p}.
\]
Indeed $\sum_n|h_u(n)|/n<\infty$ since $u<2$, so dominated
convergence applies to the divisor sum. Splitting at $\Omega_D(n)>k$
and writing $n=dm$ for a divisor $D/2<d\le D$, Rankin's inequality gives
\begin{equation}\label{eq:divisor-rankin}
 \rho_{\rm div}(D)\le z^{-k}G_z(D)
 +y^{-k}G_y(D)\sum_{D/2<d\le D}\frac{y^{\Omega(d)}}d.
\end{equation}

Here are elementary bounds for the products. The binomial coefficients
$\binom{2m}{m}$ and $\binom{2m+1}{m}$ give, by induction,
$\Psi(x)\le x\log4$. Factorial valuations, with $n=\lfloor D\rfloor$,
then give
\[
 \sum_{p\le D}\frac{\log p}{p-1}
 \le\frac{\log(n!)+\Psi(n)}n+\frac{2\Psi(n)}n
 \le l+3\log4.
\]
Compare the Euler products at $1$ and $1+1/l$, using
$1-e^{-t}\le t$ and $\zeta(1+1/l)\le1+l$.
It follows that $\Pi(D)\le e(1+l)\exp(3\log4/l)<3l$ for $l\ge100$.
Convexity gives $G_y\le\Pi^{y-1}$. Also
\[
 G_z\le\Pi^{z-1}\frac{1.77\,2^{1-z}}{2-z},
\]
since the logarithm of the correction product over odd primes is at most
\[
 \frac{1.45^2}{2(1-1.45/3)}
 \left(\frac19+\int_1^\infty\frac{dt}{(2t+1)^2}\right)<\log1.77.
\]
For $f(n)=y^{\Omega(n)}$, the identity
$\log n=\sum_{p^j\mid n}\log p$ and $\log t\le t/e$ yield
\[
 \sum_{n\le D}f(n)\log D
 \le(\log4+e^{-1})D\sum_{n\le D}\frac{f(n)}n
 \le(\log4+e^{-1})D\Pi(D)^y.
\]
Since $2y=z$ and $2^k=l$, \eqref{eq:divisor-rankin} is therefore at most
\[
 z^{-k}\Pi(D)^{z-1}
 \left(\frac{1.77\,2^{1-z}}{2-z}+2(\log4+e^{-1})\right).
\]
For $l\ge100$ its coefficient of $l^{-\delta_F}$ is less than
$1.64(1.77\cdot0.74/0.55+3.51)<9.67$.
For $\log3\le l<100$, use $\rho_{\rm div}(D)\le1$ and
$l^{\delta_F}\le100^{0.1}<2$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:rate}]
\emph{The entropy budget.}
Put $b=(1+\delta_F)^{-1}$, so $p=1-b=b\delta_F$, and in the preceding
one-value construction replace only the two auxiliary choices by
\[
 D=\lfloor\exp(\nu^b)\rfloor,\qquad
 L_0=\lceil K\nu^b\log\nu\rceil,
 \qquad K\ge\max(1,16\alpha_0/c).
\]
Here $\alpha_0=\log_aB$ and $c$ is the lower constant in
\eqref{X:local}. Keep the other definitions, including $k$, from the
construction. Then
\[
 \mu=\lambda+O(\nu),\quad H_{\rm cell}\asymp e^{\nu/2},\quad
 \varrho\asymp\nu^{-b},\quad k+L_0\asymp\nu,
 \quad D=e^{o(\nu)}.
\]
All sampling conditions still hold: in particular
$|\mathcal T|\le\lambda^3$, $L^*\le N^{1/8}$ and $L_0=o(k)$.
The omitted prime mass is at most
$4\nu+(1-b)\log\nu+O(1)$, so the variance bound in
Lemma~\ref{lem:rest} remains valid. Thus a base site fails the membership
test with probability at most
\[
 q_{\rm out}=2/D+(10\nu+C_V)/L_0^2
 \ll\nu^{1-2b}(\log\nu)^{-2}.
\]
In the one-value case the Poisson transposition ratio is still at most
$e^7$: the extra coordinates of a card are absent. The logarithmic
loss per selected height is consequently $O(L_0+\log(1/\varrho))$.
The proof of Lemma~\ref{lem:coverage}, retaining its six losses, gives
a relative loss bounded by a fixed constant times
\begin{equation}\label{eq:rate-cover-cost}
 \frac\mu\ell+\frac{k+L_0}{H_{\rm cell}}
 +\frac1{\varrho H_{\rm cell}}+q_{\rm out}
 +e^{-c\varrho L_0/(4\alpha_0)}
 +q_{\rm out}\varrho(k+L_0).
\end{equation}
The first three terms account for end cells, end blocks and the
small-reserve exceptions. The fourth removes cells with too many
failed members; the last term counts bottoms emptied by those members.
These are bounds on the marginal laws of the model and of the
remainder; no independence between them is used.

For large $\nu$, $\varrho\ge(2\nu^b)^{-1}$, so the exponential in
\eqref{eq:rate-cover-cost} is at most $\nu^{-2}$.
The other nongeometric losses have orders
\[
 \frac{L_0+\log(1/\varrho)}{k+L_0}\ll\nu^{b-1}\log\nu,
 \qquad q_{\rm out}\varrho(k+L_0)
       \ll\nu^{2-3b}(\log\nu)^{-2}.
\]
Both $1-2b$ and $2-3b$ are less than $-p$.
Lemma~\ref{lem:Frest} and Lemma~\ref{lem:divisor-effective} give the
normalized remainder cost
\[
 \frac{\E_sH_{N,s}(W)}{M\ell}
 \ll\rho_{\rm div}(D)\log\nu+\frac1{\log D}
 \ll\nu^{-b\delta_F}\log\nu+\nu^{-b}.
\]
The model, reconstruction and position costs in the proof of
Proposition~\ref{prop:frame} are, respectively,
$4\lambda^{-4}h$, $3/\ell+h/\nu$, and
$4(L^*+D)h/N+1/\ell$, where $h=\log_2B$.
Retaining also the one bit in the joint entropy comparison proves
\begin{equation}\label{eq:rate-budget}
 \frac1M\sum_{d\in\cD}
 \left(h-\frac{H_\ell(N/d)}\ell\right)\le E,
 \qquad \frac2\ell\le E\ll_{g,B}\nu^{-p}\log\nu .
\end{equation}
More precisely, let $\varepsilon_g,\varepsilon_c,\varepsilon_W$ be
the upper bounds for the logarithmic loss, coverage loss and normalized
remainder entropy, and put $\eta_N=4(L^*+D)/N$. One may take
$E=h(\varepsilon_g+\varepsilon_c+4\lambda^{-4}+\eta_N)
+\varepsilon_W+h/\nu+5/\ell$.
Every summand on the left of \eqref{eq:rate-budget} is nonnegative.

\emph{From entropy to words.}
If $0<\theta\le1/6$ and $Y\ge2/\theta$, the last
$[D/(1+\theta),D]$ dilations contain more than $\theta M/3$ integers.
By \eqref{eq:rate-budget}, one has $Y'=N/d\in[Y,(1+\theta)Y]$ and
$\ell h-H_\ell(Y')\le3\ell E/\theta$.
The uniform position laws on $P_Y,P_{Y'}$ differ by at most
$3\theta$ in total variation.
For $r\le\ell/2$, let $q=\lfloor\ell/r\rfloor$ and let $\bar\pi$
be the mixture of the $q$ complete consecutive $r$-block laws inside
$\Xi_\ell(m)$ at scale $Y'$. Charge the remaining $\ell-qr$ letters
at their exact alphabet entropy. Subadditivity and convexity give
\begin{equation}\label{eq:rate-block-divergence}
 qD_2(\bar\pi\Vert U_r)
 \le\ell h-H_\ell(Y')\le3\ell E/\theta,
 \qquad \|\bar\pi-\pi_{Y,r}\|_{\rm TV}
       \le3\theta+2\ell/Y,
\end{equation}
where $U_r$ is the uniform law. This also gives
$\|\pi_{Y,r}-U_r\|_{\rm TV}\le6(rE)^{1/3}+2\ell/Y$
by Pinsker and $\theta=(rE)^{1/3}$; if $\theta>1/6$ the bound is trivial.

For a bound independent of $r$, put $u=E^{-1/3}\ge6$,
$\theta=1/u$, and $s=\lceil\log_Bu\rceil\le u$.
By $E\ge2/\ell$, $s\le\ell/2$.
For $r\le s$, project the first inequality of
\eqref{eq:rate-block-divergence} onto a single word $w$. With
$v_w=\bar\pi(w)$ and $t=B^{-r}$, its binary divergence in nats satisfies
\[
 \mathcal K(v_w,t)\le6(\log2)r/u^2,
 \qquad
 |v_w-t|\le2\mathcal K(v_w,t)+\sqrt{2t\mathcal K(v_w,t)}.
\]
The second inequality follows by integrating the second derivative
$1/[x(1-x)]\ge1/\max(v_w,t)$ between $t$ and $v_w$.
Since $r\le u$ and $rB^{-r}\le1/2$, adding the position cost gives
\[
 |\pi_{Y,r}(w)-B^{-r}|
 \le\frac{12\log2+\sqrt{6\log2}+3}{u}+\frac{2\ell}Y.
\]
For $r>s$, a word has no larger probability than its prefix of length
$s$, whose reference mass is at most $1/u$. Hence
\begin{equation}\label{eq:rate-uniform-words}
 \sup_{r\ge1}\max_w|\pi_{Y,r}(w)-B^{-r}|
 \le15E^{1/3}+2\ell/Y.
\end{equation}
This proves \eqref{eq:rate-dyadic}.
For \eqref{eq:rate-deficit}, use $\theta=(E/h)^{1/2}$ in the same
scale selection, apply (E2) to the long word, and split it into
$r$-blocks, again charging the exact remainder length. This gives
\[
 \delta_r(Y)\le12(E/h)^{1/2}+\frac2{\ell h}
       +\frac{h_2(2\ell/Y)}{rh}+\frac{2\ell}Y,
\]
whose last three terms are absorbed in \eqref{eq:rate-deficit}.

\emph{Initial intervals and effectiveness.}
Use the disjoint intervals $P_{N/2^{j+1}}$ down to scale $\sqrt N$.
The omitted start positions and endpoints cost at most $5N^{-1/2}$.
By \eqref{prime:mertens}, $A(\sqrt N)\ge A(N)-1$ for large $N$.
The function $v^{-\gamma}(\log v)^{1/3}$ is decreasing when
$\log v\ge1/(3\gamma)$; choose the mass threshold with one unit
of reserve. Summing \eqref{eq:rate-dyadic} proves
\eqref{eq:rate-initial}. Normality already implies irrationality, so
reflection of a negative $\alpha$ simply complements every finite
circle word; the asserted digit bound follows.

For completeness, all constants in the entropy budget can be made
effective. Use \cite[Theorems~6.9, 6.10 and~6.12]{Du10} for the prime
count, reciprocal sums and products. In particular
$\lambda\le\log\log Y+3$ and
$\lambda-5\nu-4\le\mu\le\lambda$ at large scales.
The proof of Lemma~\ref{lem:active-mean} permits
\[
 C_{\rm mean}=C_0^{\eta_0}
  \exp\left(9+\tfrac12\sum_{p\in S_0}p^{-1}\right)
\]
in $\sum_{n\le x}|g(n)|^{\eta_0}\le C_{\rm mean}xe^{A(x)/2}$.
Counting the first two moments of the omitted primes permits
$C_V=25$ once the errors
$N^{2/3}/J_{N,s}+(1+2\sigma)N^{1/3}/J_{N,s}$ are at most one.
Robbins' bounds permit $c=2\cdot10^{-5}$ in the one-value
specialization of \eqref{X:local} for $\mu\ge10^4$, including
the factor $1/2$ for the number of integers in a half-open interval. The mantissa count has an effective threshold by
\eqref{X:type}; the sieve and geometric tails have explicit errors.
The tower also requires
$L'a^{k+1-H_{\rm cell}}\le1$ and
$(C_T/|C_*|)a^{-2\mu}\le a^{L_0-k}$; both hold effectively.
Every remaining comparison is between powers and exponentials of
$\nu$ or $\lambda=e^\nu$, using
$\log Y\ge e^{\lambda-3}$. They therefore admit a computable common
lower threshold valid at all later masses: for example,
$(\log t)^j\le j!\epsilon^{-j}t^\epsilon$ and
$e^{-ct^a}\le m!c^{-m}t^{-am}$ reduce the required comparisons to
power bounds valid beyond a computable threshold. Finally, enumerate
active primes until their reciprocal sum reaches this threshold, or
use the supplied crossing bound for $A$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:rate-loglog}]
In the full-prime case $A(N)=\log\log N+O(1)$; under
\eqref{class:active-mertens},
$A(N)=\kappa_0\log\log N+O(1)$. Substitute in
\eqref{eq:rate-initial}. The effective version needs the stated
lower bound to make this substitution quantitative.
\end{proof}

For an arbitrary active set the rate is in $\log A(Y)$; its mass may
grow arbitrarily slowly. We claim no such rate for several active
values or for the binary resonant law. Appendix~\ref{app:pisot-rate}
gives the counterpart in nonintegral Pisot bases.

%% file: sections/pisot_word_rates.tex
\subsection{A rate in Pisot bases}\label{app:pisot-rate}
Theorem~\ref{thm:rate} has a counterpart for Parry word frequencies in
nonintegral Pisot bases. Its entropy budget transfers to the torus
sample of the proof of Theorem~\ref{thm:J}. Two lemmas take the place of
Lemma~\ref{lem:mme}: digit words carry the entropy of torus itineraries
up to a logarithm (Lemma~\ref{lem:itinerary-digits}), and the Parry
measure is the image of a primitive finite Markov chain, hence Gibbs
and $\psi$-mixing (Lemma~\ref{lem:parry-mixing}). The word step of
Theorem~\ref{thm:rate} then runs with gapped blocks; the gaps cost a
factor $(\log\nu)^{1/3}$.

Throughout this subsection $\beta>1$ is a nonintegral Pisot number of
degree $q\ge2$ with conjugates $\gamma_2,\ldots,\gamma_q$,
$\rho_\Phi=\max_i|\gamma_i|$ and $h=\log_2\beta$. Let $\Phi$ be the
companion matrix of its minimal polynomial and $v=\sum_zw(z)$ the
integral trace vector, so that $e_u=w(\beta)$ as in the proof of
Corollary~\ref{cor:pisot-lambert}; use $J,\Theta,\mathcal P_\theta^{(r)}$
and $K_r$ of Appendix~\ref{app:pisot-verification}. Let $a\ge2$ be an
integer and $g\in\mathcal M_a^*$. No independence hypothesis is needed:
a relation $\beta^l=a^k$ with $k,l\ge1$ fails at a conjugate of modulus
less than one. Put $\alpha=\sum_{n\ge1}g(n)\beta^{-n}$ and
$x=\alpha w(\beta)$, and keep $\lambda,\nu,\ell$ and the exponents
\eqref{eq:normality-exponent} of Theorem~\ref{thm:rate}.
Fix $M_0\ge0$ with $t_0=\beta^{-M_0}|\alpha|\in[0,1)$, let
$t_0=\sum_{k\ge1}d_k\beta^{-k}$ be its greedy expansion and
$\tau_n=T_\beta^nt_0$. For $m\ge0$ the word
$\mathbf d_r(m)=(d_{M_0+m+1},\ldots,d_{M_0+m+r})$ consists of the digits
of $|\alpha|$ at the positions $m+1,\ldots,m+r$ after the radix point.
Write $\pi^\beta_{Y,r}$ for its law when $m$ is uniform on $P_Y$, put
$N^\beta_w(N)=\#\{0\le m<N:\mathbf d_r(m)=w\}$, let $\mu_{\beta,r}$ be the
law of the first $r$ digits under $\mu_\beta$, and $\mu_\beta[w]=\mu_{\beta,r}(w)$.

\begin{theorem}[Rate in Pisot bases]\label{thm:rate-pisot}
There are constants $C,Y_0$, depending on $g$ and $\beta$, such that
for every $Y\ge Y_0$
\begin{equation}\label{eq:rate-pisot-dyadic}
 \sup_{r\ge1}\max_w|\pi^\beta_{Y,r}(w)-\mu_\beta[w]|
 \le C\nu^{-\gamma}(\log\nu)^{2/3},
\end{equation}
the maximum being over all words of length $r$ in the digits
$0,\ldots,\lfloor\beta\rfloor$. For every integer $N\ge Y_0^2$, with
$\nu_N=\log(A(N)-1)$,
\begin{equation}\label{eq:rate-pisot-initial}
 \sup_{r\ge1}\max_w\left|\frac{N^\beta_w(N)}N-\mu_\beta[w]\right|
 \le C\nu_N^{-\gamma}(\log\nu_N)^{2/3}+5N^{-1/2}.
\end{equation}
The constants and the mass threshold are computable from the data of
Theorem~\ref{thm:rate}, with $\beta$ in place of $B$, and from the
minimal polynomial of $\beta$; $Y_0$ is effective in the same relative
sense. If $g\in\mathcal M_a$, or if \eqref{class:active-mertens} holds,
the error is
\[
 O_{g,\beta}\bigl((\log\log\log N)^{-\gamma}
                    (\log\log\log\log N)^{2/3}\bigr).
\]
This applies to $E(\beta)=\sum_{n\ge1}\tau(n)\beta^{-n}$.
\end{theorem}

\begin{lemma}[Itineraries and digits]\label{lem:itinerary-digits}
Put $C'_\beta=\beta^q/(\beta-1)^2+2(q-1)\beta/(1-\rho_\Phi)^3$. For every
$\theta\in\Theta$, every $\ell\ge1$ and every law of $m\ge0$,
\[
 H\bigl(\mathcal P_\theta^{(\ell)}(\Phi^mx)\bigr)
 \le H(\mathbf d_\ell(m))+q\log_2\bigl(2(q\ell+JC'_\beta+1)\bigr).
\]
\end{lemma}

\begin{proof}
Put $n=M_0+m$, $N_n=\sum_{k\le n}d_k\beta^{n-k}$ and
$S_i(n)=\sum_{k\le n}d_k\gamma_i^{n-k}$, so that $\beta^nt_0=N_n+\tau_n$.
For $k\ge0$ the trace $\beta^k+\sum_i\gamma_i^k$ is a rational integer,
hence
\[
 \beta^{n+j}t_0\equiv\beta^j\tau_n-\sum_{i=2}^q\gamma_i^jS_i(n)\pmod1
 \qquad(0\le j<q).
\]
As $\Phi w(\beta)=\beta w(\beta)$, the point $\Phi^{m+i}x$ has the
coordinates $\pm\beta^{n+i+j}t_0$, $j<q$, with the sign of $\alpha$. Condition on $\mathbf d_\ell(m)=w$. For $0\le i<\ell$,
\[
 \tau_{n+i}=\sum_{k=1}^{\ell-i}w_{i+k}\beta^{-k}+\beta^{i-\ell}\tau_{n+\ell},
 \qquad
 S_{i'}(n+i)=\gamma_{i'}^iS_{i'}(n)+\sum_{k\le i}w_k\gamma_{i'}^{i-k}.
\]
So each coordinate $x_{ij}$ of $\Phi^{m+i}x$ is, modulo one, a number
fixed by $w$ plus an affine function of
$p=(\tau_{n+\ell},(S_{i'}(n))_{i'})$. This parameter ranges over the convex
set $[0,1)\times\Omega\subset\mathbb R^q$, where $\Omega$ consists of the
conjugate-symmetric vectors with $|S_{i'}|\le\beta/(1-|\gamma_{i'}|)$,
since digits are less than $\beta$. There $x_{ij}$ varies by at most
$\beta^{i+j-\ell}+2(q-1)\beta\rho_\Phi^{i+j}/(1-\rho_\Phi)$, so it meets at
most $J$ times this plus one of the hyperplanes
$\{x_{ij}\in\theta_j+J^{-1}\Z\}$. Summing over $i<\ell$ and $j<q$ gives at
most $N'\le q\ell+JC'_\beta$ hyperplanes. Ignore constant coordinate functions, which create no cuts.
The itinerary is constant on each relatively open face of the remaining
hyperplane arrangement within the convex set.
The recursion in the proof of Lemma~\ref{lem:cubes} bounds the number of
faces by $\sum_{k\le q}2^k\binom{N'}k\le2^q(N'+1)^q$. Thus, given
$\mathbf d_\ell(m)$, the itinerary takes at most this many values, and
the chain rule proves the lemma.
\end{proof}

\begin{lemma}[The Parry measure as a Markov image]\label{lem:parry-mixing}
There are effectively computable $c_\beta>0$, $C_\beta\ge1$ and
$0<\vartheta_\beta<1$ with the following property. For every word $u$
with $\mu_\beta[u]>0$, every integer $\mathsf g\ge0$ and every event
$\mathcal C$ determined by the digits with indices at least
$|u|+\mathsf g+1$,
\[
 c_\beta\beta^{-|u|}\le\mu_\beta[u]\le\frac{\beta^{-|u|}}{1-\beta^{-1}},
 \qquad
 \mu_\beta([u]\cap\mathcal C)
 \le(1+C_\beta\vartheta_\beta^{\mathsf g})\,\mu_\beta[u]\,\mu_\beta(\mathcal C).
\]
Every word occurring in the greedy expansion of a point in $[0,1)$ has positive Parry measure.
\end{lemma}

\begin{proof}
\emph{The orbit of $1$.} Let $s_k=T_\beta^k(1)$, $s_0=1$. Then
$s_k=\beta^k-\sum_{i\le k}\varepsilon_i\beta^{k-i}\in\Z[\beta]\cap[0,1]$,
where $\varepsilon_i\le\lfloor\beta\rfloor$ are the greedy digits of
$1$, and its other conjugates have modulus at most
$1+\beta/(1-\rho_\Phi)$. As $\Z[\beta]$ is a lattice under the
embeddings, $\{s_k\}$ is finite; it is found by exact arithmetic in
$\Z[\beta]$ up to the first repetition. This is the classical fact that
Pisot numbers are Parry numbers \cite{Bert77,Sch80}.

\emph{A Markov chain.} The points $0,1$, the $s_k$ and $c/\beta$,
$1\le c\le\lfloor\beta\rfloor$, cut $[0,1)$ into half-open intervals
$I_1,\ldots,I_{n_\beta}$. Each lies in one digit interval, and
$T_\beta$ maps it affinely with slope $\beta$ onto an interval with
endpoints in $\{0,1\}\cup\{s_k\}$, hence onto a union of intervals $I_j$.
The density of Lemma~\ref{lem:parrymarkov} is constant on each $I_k$,
say equal to $\varphi_k$. By induction, for an admissible index sequence
the set $\{y\in I_{k_0}:T_\beta^iy\in I_{k_i},\ i\le n\}$ is an interval
that $T_\beta^n$ maps affinely onto $I_{k_n}$; its measure is
$\varphi_{k_0}\beta^{-n}|I_{k_n}|$. Hence, under $\mu_\beta$, the indices
$X_i$ of the intervals containing $T_\beta^iy$ form a stationary Markov
chain with $P_{kj}=|I_j|/(\beta|I_k|)$ for $I_j\subset T_\beta I_k$ and
stationary law $\pi_k=\varphi_k|I_k|$, and the digit with index $i+1$ is
a function of $X_i$.

\emph{Gibbs bounds.} By induction on $|u|$, $T_\beta^{|u|}$ maps the
cylinder of $u$ in $[0,1)$ affinely onto $[0,s)$ with
$s\in\{1\}\cup\{s_k\}$; if the cylinder is nonempty, in particular if
$u$ occurs in a greedy expansion, then $s>0$. The cylinder has length
$\beta^{-|u|}s$, and the density bounds after
Lemma~\ref{lem:parrymarkov} give both inequalities with
$c_\beta=(1-\beta^{-1})\min(\{1\}\cup\{s_k:s_k>0\})$.

\emph{Mixing.} Every $\pi_k$ is positive, so ergodicity in
Lemma~\ref{lem:parrymarkov} makes the finite chain irreducible.
The interval at $0$ maps onto a superset of itself, giving a self-loop;
hence the chain is aperiodic. We give the finite-state Doeblin argument
explicitly (compare \cite[Proposition~2]{Ros95}). Choose $m'$ with
$P^{m'}>0$ entrywise, put
$\epsilon=\frac12\min_{k,j}P^{m'}(k,j)/\pi_j$ and $\Pi(k,j)=\pi_j$. Then
$R=(P^{m'}-\epsilon\Pi)/(1-\epsilon)$ is stochastic,
$R\Pi=\Pi R=\Pi$, and for $n=m'l+n'$ with $0\le n'<m'$
\[
 P^n=\bigl(1-(1-\epsilon)^l\bigr)\Pi+(1-\epsilon)^lR^lP^{n'} .
\]
Hence $|P^n(k,j)/\pi_j-1|\le C_\beta\vartheta_\beta^n$ with
$\vartheta_\beta=(1-\epsilon)^{1/m'}$ and
$C_\beta=((1-\epsilon)\min_j\pi_j)^{-1}\ge1$. Given $X_0,\ldots,X_{|u|-1}$,
the event $\mathcal C$ depends on the chain from time $|u|+\mathsf g$ on,
so its conditional probability is
$\sum_jP^{\mathsf g+1}(X_{|u|-1},j)\,\P(\mathcal C\mid X_{|u|+\mathsf g}=j)
\le(1+C_\beta\vartheta_\beta^{\mathsf g})\mu_\beta(\mathcal C)$ by
stationarity. Summing over the state paths that produce $u$ proves the
mixing bound.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:rate-pisot}]
\emph{The entropy budget.}
Use the sample of the proof of Theorem~\ref{thm:J} for $(\Phi,v)$ and
the coefficient $g$, with the two auxiliary choices of $D$ and $L_0$ of
the proof of Theorem~\ref{thm:rate}, and with $\alpha_0=\log_a\beta$,
which has finite type by \eqref{X:type}. In particular, put
$H=\lceil4\lambda/(\eta_0c_\Phi)\rceil$ with
$c_\Phi=\min(\log\beta,-\log\rho_\Phi)$. As $D=e^{o(\nu)}$ and the
bilateral cut is $H=O_{\Phi,g}(\lambda)$, the offset set satisfies
$|\mathcal T|\le D(\ell+2H+3)\le\min(\lambda^3,4M\ell)$,
$\operatorname{diam}\mathcal T<\lambda^{12}$ and
$\mathcal T\subset[-\sqrt N,\sqrt N]$ at large scales. Thus
Lemmas~\ref{lem:model} and~\ref{lem:Frest} give the coupling error
$4\lambda^{-4}$ and the normalized remainder cost $\varepsilon_W$ of
the proof of Theorem~\ref{thm:rate}. The targets of
Lemma~\ref{lem:targets} have lengths at most
$C_T\beta^{-\ell}=C_Ta^{-\alpha_0\ell}$ and gaps at least $\gp_\Phi$,
which is all that \eqref{X:atom} and Lemma~\ref{lem:coverage} use; so the
logarithmic and coverage losses $\varepsilon_g,\varepsilon_c$ have the
orders found there. By Lemma~\ref{lem:truncation}, the moment bound of
Lemma~\ref{lem:active-mean} and the choice of $H$, the maximum $e_Y$ in
\eqref{X:trunc}, including the geometric terms with $|j|>N$, is at most
$e^{-3\lambda}$ at large scales. Hence the integrated recovery cost is
at most $\varepsilon_RM\ell$ with
$\varepsilon_R=h_2(J^{\eta_0}e_Y)+qJ^{\eta_0}e_Y\log_2J\le e^{-\lambda}$.
Finally, the definition of $K_\ell$ in
Appendix~\ref{app:pisot-verification}, with $C_A\ge1$, gives
$h\le b_\ell=\ell^{-1}\log_2K_\ell=h+O_\Phi(\ell^{-1}\log\ell)$. Inserting these costs into the
proof of Proposition~\ref{prop:frame}, as for \eqref{eq:rate-budget},
gives
\begin{equation}\label{eq:rate-pisot-budget}
 \frac1M\sum_{d\in\cD}\left(b_\ell-\frac{\mathsf H_\ell(N/d)}\ell\right)
 \le E_P\ll_{g,\beta}\nu^{-p}\log\nu,
\end{equation}
where $E_P=h(\varepsilon_g+\varepsilon_c)+b_\ell(4\lambda^{-4}+\eta_N)
+\varepsilon_W+\varepsilon_R+(b_\ell-h)+h/\nu+5/\ell$, as in the proof
of Theorem~\ref{thm:rate}, plus the recovery and alphabet terms. Every summand on the left
is nonnegative, since $\mathsf H_\ell\le\log_2K_\ell$.

\emph{From itineraries to digits.}
Let $0<\theta_1\le1/6$ and $Y\ge2/\theta_1$ ($\theta_1$ plays the role of
$\theta$ there, which here denotes the torus parameter). As in the proof of
Theorem~\ref{thm:rate}, \eqref{eq:rate-pisot-budget} gives $d\in\cD$
with $Y'=N/d\in[Y,(1+\theta_1)Y]$ and
$\mathsf H_\ell(Y')\ge\ell b_\ell-3\ell E_P/\theta_1\ge\ell h-3\ell E_P/\theta_1$.
Let $\pi'$ be the law of $\mathbf d_\ell(m)$ for $m$ uniform on $P_{Y'}$.
Lemma~\ref{lem:itinerary-digits}, integrated over $\theta$, and the
Gibbs bound of Lemma~\ref{lem:parry-mixing} give
\begin{align*}
 D_2(\pi'\Vert\mu_{\beta,\ell})
 &=-H(\pi')+\sum_w\pi'(w)\log_2\frac1{\mu_\beta[w]}
 \le\frac{3\ell E_*}{\theta_1},\\
 E_*&=E_P+\frac{q\log_2(2(q\ell+JC'_\beta+1))+\log_2(1/c_\beta)}\ell ,
\end{align*}
and still $E_*\ll\nu^{-p}\log\nu$, because $\ell\ge e^{2\nu}/2$.

\emph{Gapped blocks.}
Let $s,\mathsf g\ge1$ with $s+\mathsf g\le\ell/2$, put
$\mathsf n=\lfloor\ell/(s+\mathsf g)\rfloor$, let $\pi^{(j)}$ be the law of
the letters $j(s+\mathsf g)+1,\ldots,j(s+\mathsf g)+s$ of $\mathbf d_\ell(m)$
under $\pi'$, and $\bar\pi=\mathsf n^{-1}\sum_{j<\mathsf n}\pi^{(j)}$.
Summing the mixing bound over prefix completions permits conditioning
on earlier gapped blocks. Iteration and shift invariance show that their
joint law under $\mu_\beta$ is
at most $K=(1+C_\beta\vartheta_\beta^{\mathsf g})^{\mathsf n-1}$ times
$\mu_{\beta,s}^{\otimes\mathsf n}$. Relative entropy decreases under
projection; $D(\pi\Vert\lambda)\le D(\pi\Vert\mu)+\log K$ whenever
$\mu\le K\lambda$; and the divergence from a product law is at least
the sum of the marginal divergences. With convexity and
$1/\mathsf n\le2(s+\mathsf g)/\ell$ this gives
\[
 D_2(\bar\pi\Vert\mu_{\beta,s})
 \le\frac1{\mathsf n}\sum_{j<\mathsf n}D_2(\pi^{(j)}\Vert\mu_{\beta,s})
 \le\frac{6(s+\mathsf g)E_*}{\theta_1}
 +\log_2(1+C_\beta\vartheta_\beta^{\mathsf g}).
\]

\emph{Words.}
The law $\bar\pi$ is that of $\mathbf d_s(m+j(s+\mathsf g))$ for $m$
uniform on $P_{Y'}$ and $j$ uniform below $\mathsf n$. The shifts are less
than $\ell$, so $\bar\pi$ is within total variation $2\ell/Y$ of
$\pi^\beta_{Y',s}$, which is within $3\theta_1$ of $\pi^\beta_{Y,s}$.
Pinsker's inequality, $(\ln2/2)\log_2(1+z)\le z/2$ and
$\theta_1=((s+\mathsf g)E_*)^{1/3}$ give
\begin{equation}\label{eq:rate-pisot-tv}
 \|\pi^\beta_{Y,s}-\mu_{\beta,s}\|_{\rm TV}
 \le6\bigl((s+\mathsf g)E_*\bigr)^{1/3}+\frac{2\ell}Y
 +\Bigl(\frac{C_\beta\vartheta_\beta^{\mathsf g}}2\Bigr)^{1/2};
\end{equation}
if $\theta_1>1/6$ the bound exceeds one. At large scales
$Y\ge2/\theta_1$, since $E_*\ge1/\ell$ gives $\theta_1\ge\ell^{-1/3}\ge\lambda^{-2/3}$. Now take
$\mathsf g=\lceil\log(C_\beta\nu)/\log(1/\vartheta_\beta)\rceil$ and
$s=\lceil\log(\nu/(1-\beta^{-1}))/\log\beta\rceil$, both $O_\beta(\log\nu)$.
Then the last term is at most $\nu^{-1/2}$, and every word of length $s$
has Parry measure at most $1/\nu$. For $r\le s$ the laws
$\pi^\beta_{Y,r}$ and $\mu_{\beta,r}$ are marginals of the two laws in
\eqref{eq:rate-pisot-tv}, which therefore bounds
$|\pi^\beta_{Y,r}(w)-\mu_\beta[w]|$. For $r>s$, both
$\pi^\beta_{Y,r}(w)$ and $\mu_\beta[w]$ are at most the corresponding
masses of the prefix of length $s$, hence at most $1/\nu$ plus the right
side of \eqref{eq:rate-pisot-tv}. As $E_*\ll\nu^{-p}\log\nu$ and
$\ell\le\lambda^2\le(\log\log Y+3)^2$, this proves
\eqref{eq:rate-pisot-dyadic}.

\emph{Initial intervals and effectiveness.}
The dyadic decomposition in the proof of Theorem~\ref{thm:rate} applies
verbatim, since $\nu^{-\gamma}(\log\nu)^{2/3}$ decreases once
$\log\nu\ge2/(3\gamma)$; this gives \eqref{eq:rate-pisot-initial}, and
the iterated logarithms follow as in Corollary~\ref{cor:rate-loglog}.
Besides the inputs of Theorem~\ref{thm:rate}, the constants use
$J,C_A,C_T,\gp_\Phi$ and $\sup_j\rho_\Phi^{-j}\|\Phi^jP_s\|$, all
computable from $\Phi$; the constants of Lemma~\ref{lem:parry-mixing},
computed from the finite orbit of $1$; and the constants in
\eqref{X:type} for $\log_a\beta$, which are effective by \cite{BW}.
\end{proof}

\begin{remark}\label{rem:rate-pisot}
The proof uses neither part of Lemma~\ref{lem:mme}. For
$g\in\mathcal M_a^*$ it therefore gives the digit statement of
Corollary~\ref{cor:pisot-lambert} directly from the frame, without the
results of \cite{BM86,Mih12}. The factor $(\log\nu)^{1/3}$ beyond
Theorem~\ref{thm:rate} comes from the gap $\mathsf g$ and the prefix
length $s$, both of order $\log\nu$; for the uniform measure of an
integer base no gap is needed. For a Galois field $K$ of degree $d$,
$g_K\in\mathcal M_{d+1}^*$, and \eqref{eq:fields-prime-mass} gives
\eqref{class:active-mertens} with $\kappa_0=1/d$; so the iterated
logarithms in Theorem~\ref{thm:rate-pisot} also hold for $E_K(\beta)$.
We claim no rate for several active values, and no rate for
Theorem~\ref{thm:J} on the torus.
\end{remark}

%% file: sections/partial_primes_and_ideals.tex
\section{Partially active primes and ideal Lambert series}\label{app:partial-ideal}

This appendix treats resonant coefficients whose active primes have
Mertens density less than one. It proves Theorem~\ref{thm:res-partial}
and Theorem~\ref{thm:fields}, and gives digit laws for ideal Lambert
series in dependent bases, including the binary non-Galois case. Theorems~\ref{thm:main-binary}--\ref{thm:main-profile}
do not depend on it.

\subsection{Proof of Theorem~\ref{thm:res-partial}}\label{app:partial-proof}

\begin{proof}
The common arithmetic verification in Appendix~\ref{app:counting}
uses the active set from the outset; its Poisson mean is
$\kappa_0\lambda+O(\log\lambda)$, while the periodic source labels
and target square sums are unchanged. This proves (i).
The common collision proof in Appendix~\ref{app:correlations}
uses Theorem~\ref{thm:AS} or Proposition~\ref{prop:half-import}(i)
exactly at its high-frequency step. Its $O(\lambda^2)$ gaps cost
$O(\lambda^2)o(\lambda^{-2})=o(1)$; the kernel lattice sum remains
$\mathsf t/(\mathsf r q)$. This proves (ii) by the same circle
transfer, with no exceptional scales.
\end{proof}

\subsection{Ideal factors and prime values}\label{app:galois-proof}

\begin{proof}[Proof of Theorem~\ref{thm:fields}]
The local factors give finitely many active values. To find their
reciprocal-prime masses, take moments of the Frobenius fixed-point
count on $X^j$ and read each moment from Dedekind zeta poles.
The multiplicative criterion then leaves only the binary case.
Put $d=[K:\mathbb Q]$ and let $r_K(n)$ count integral ideals of norm $n$. Unique ideal factorization
and multiplicativity of the ideal norm
\cite[Chapter~I, Theorem~3.3 and Proposition~6.1; Chapter~VII, Proposition~5.2]{Neuk} give a multiplicative function
$r_K$ and the Euler product
\[
 \zeta_K(s)=\sum_{n\ge1}\frac{r_K(n)}{n^s}
   =\prod_p\prod_{\mathfrak p\mid p}(1-p^{-f(\mathfrak p)s})^{-1}
       \qquad(s>1),
\]
where $N\mathfrak p=p^{f(\mathfrak p)}$.
Write $g_K=1*r_K$. At a rational prime $p$ there are at most $d$ prime
ideals over $p$, and all their residue degrees are positive, by
\cite[Chapter~I, Proposition~8.2]{Neuk}.
Thus $g_K(p^v)$ counts nonnegative exponent vectors whose weighted sum
is at most $v$, and
\begin{equation}\label{galois:localbound}
 1\le g_K(p^v)\le\binom{v+d}{d}\le\min\{(d+1)^v,2^{v+d}\}
       \qquad(v\ge0).
\end{equation}
The first exponential bound follows by induction from
$\binom{v+d+1}{d}/\binom{v+d}{d}=(v+d+1)/(v+1)\le d+1$;
the second follows from the binomial theorem. These bounds include
ramified primes.
They also give $g_K(n)\le n^{\log_2(d+1)}$, so geometric expansion and
absolute convergence justify
\begin{equation}\label{galois:lambert}
 E_K(x)=\sum_{n\ge1}\frac{r_K(n)}{x^n-1}
       =\sum_{n\ge1}\frac{g_K(n)}{x^n}.
\end{equation}

Let $S_K$ be the ramified rational primes and put
$S_0=S_K$, $H_p(v)=g_K(p^v)$ there. At every $p\notin S_K$,
Frobenius on $X$ has cycle lengths equal to the residue degrees, hence
\[
 g_K(p)=1+r_K(p)=1+\#X^{\operatorname{Frob}_p}.
\]
For a primitive integral generator this is the usual factorization
rule \cite[Theorem~3.41, Remark~3.43, Corollary~8.22 and the proof of
Theorem~8.23]{MilneANT}. It also holds at index primes: each local
factor of $K\otimes\mathbb Q_p$ is unramified, its embeddings lie in
the maximal unramified extension, and Frobenius cycles through them.
Their compositum is unramified as well. This argument uses the field
discriminant, not the discriminant of a chosen polynomial.

Put $f_p=\#X^{\operatorname{Frob}_p}$ and
$\kappa_f=|G|^{-1}\#\{\sigma:\#X^\sigma=f\}$. We claim
\begin{equation}\label{eq:fields-prime-mass}
 \sum_{\substack{p\le x,\ p\notin S_K\\f_p=f}}\frac1p
 =\kappa_f\log\log x+O_K(1)\qquad(0\le f\le d).
\end{equation}
For $0\le j\le d$, decompose the diagonal $G$-set $X^j$ into
orbits $G/H$, retaining repetitions; $X^0$ is a singleton.
At an unramified prime,
$f_p^j=\sum_H r_{L^H}(p)$. For every fixed number field $F$, its
Euler product and simple zeta pole give
\[
 \sum_p r_F(p)p^{-s}=\log\zeta_F(s)+O_F(1)
 =\log\frac1{s-1}+O_F(1)\qquad(s\downarrow1)
\]
\cite[Corollary~VI.2.12]{MilneCFT}.
For $s=1+1/\log x$, the mass removed below $x$ and the tail above $x$
are bounded over all primes:
\[
 \sum_{p\le x}\frac{1-p^{-1/\log x}}p
 \le\frac1{\log x}\sum_{p\le x}\frac{\log p}p=O(1),\qquad
 \sum_{p>x}p^{-1-1/\log x}
 \ll\int_1^\infty\frac{e^{-u}}u\,du=O(1).
\]
These bounds also hold with bounded weights. Thus the $j$th moment
of $f_p$, weighted by $1/p$, equals
$b_j\log\log x+O_K(1)$, where orbit counting gives
$b_j=|G|^{-1}\sum_{\sigma\in G}(\#X^\sigma)^j$.
Apply this identity to
$\prod_{0\le i\le d,\ i\ne f}(t-i)/(f-i)$, which is the indicator
of $f$ on $\{0,\ldots,d\}$, to obtain
\eqref{eq:fields-prime-mass}.

The nonempty classes with $f>0$ now place $g_K$ in
$\mathcal M^\sharp((f+1)_f)$ with $K_*=d+1$, and each has a
positive limiting share of the active mass. Also $g_K(n)\ge1$, so
$\delta(g_K)=1$. Theorem~\ref{thm:I} proves (i),
Theorem~\ref{thm:zero} proves (ii) for $B\ge3$, and
Corollary~\ref{cor:pisot-lambert} proves (iii).
In the remaining case $B=2$, all active values are powers of two,
and the identity element gives $d+1=2^m$. For a non-Galois field use
Theorem~\ref{thm:fields-binary}; for a Galois field use
Corollary~\ref{cor:galois-binary-degree-one} if $d=1$ and
Corollary~\ref{cor:galois-binary} otherwise.
\end{proof}

For later use we record the Galois specialization.
At an unramified prime $p$, the Galois property gives a common residue
degree $f_p$ and a number $h_p$ of prime ideals satisfying $f_ph_p=d$
\cite[Chapter~I, Propositions~8.4 and~9.1, pp.~49 and~54--55]{Neuk}.
The local generating function for $r_K$ is $(1-X^{f_p})^{-h_p}$.
Summing its coefficients through degree $v$ gives
\[
 g_K(p^v)=\binom{\lfloor v/f_p\rfloor+h_p}{h_p}.
\]
In particular, $g_K(p)=d+1$ if $p$ splits completely and $g_K(p)=1$
otherwise. Let $\mathcal P_K$ consist of the unramified completely split
primes.

The same pole computation, now with only the split first-order terms,
and the bounded comparison just proved give
\begin{equation}\label{galois:abel}
 \sum_{p\in\mathcal P_K}p^{-s}
 =\frac1d\log\frac1{s-1}+O_K(1),
\end{equation}
\begin{equation}\label{galois:mertens}
 \sum_{\substack{p\le x\\p\in\mathcal P_K}}\frac1p
 =\frac1d\log\log x+O_K(1).
\end{equation}
\begin{remark}[Non-Galois fields]
Theorem~\ref{thm:fields} gives the complete base classification for
non-Galois fields as well; their binary case with only powers of two
as active values is proved in Appendix~\ref{app:fields-binary}.
\end{remark}

\subsection{Binary laws}\label{app:galois-binary-laws}

For the ideal Lambert series $E_K$ and its coefficients $g_K$,
use the definitions in \eqref{galois:lambert}.

\begin{corollary}[The degree-one Galois Lambert series in base two]
\label{cor:galois-binary-degree-one}
If $K/\mathbb Q$ is a Galois extension of degree one, then
$K=\mathbb Q$ and
\[
 E_K(2)=E(2).
\]
It is not normal in base two. Its binary words have the positive
natural frequencies and the zero-digit enclosure of
Corollary~\ref{cor:bindigits}.
\end{corollary}

\begin{proof}
The nonzero integral ideals of $\mathbb Z$ are $n\mathbb Z$,
of norm $n$, including the unit ideal for $n=1$.
Consequently $r_{\mathbb Q}(n)=1$ and
$g_{\mathbb Q}=1*r_{\mathbb Q}=\tau$ in
\eqref{galois:lambert}.  The defining ideal series is the
Lambert series $E(2)$, and Corollary~\ref{cor:bindigits} applies.
\end{proof}

\begin{remark}[Galois series in base two]\label{rem:galois-binary-scope}
For $d+1=2^s$, $s\ge2$, the active primes of the Galois series
have harmonic density $1/d<1/2$ by \eqref{galois:mertens}.
Corollary~\ref{cor:galois-binary} gives its binary digit law.
\end{remark}

\begin{corollary}[Binary Galois Lambert series]\label{cor:galois-binary}
Let $K/\mathbb Q$ be Galois of degree $d=2^s-1$, $s\ge2$.
Then $E_K(2)$ is not normal in base two. The scale and circle laws
of Theorem~\ref{thm:res-digits} hold with $\varkappa=v_2(g_K)$, $U$ the odd
part of $g_K$, and Poisson means
$s\pi^\infty_{u,-(\psi+j)\bmod s}$. For each $\psi\bmod s$,
every binary word $w$ has positive conditional natural frequency
$\mu_\psi(I_w)$ at positions $m+1$ with $m\equiv\psi\pmod s$.
Its overall natural frequency is $s^{-1}\sum_\psi\mu_\psi(I_w)$. Each $\mu_\psi$ is atomless and $\widehat\mu_\psi(1)\ne0$.

On every scale at least $(e^{-1}-o(1))Y$ integers in $(Y,2Y]$ are
missed by $n-v_2(g_K(n))$, independently of the two-point estimate.
The circle and natural-frequency conclusions of
Theorem~\ref{thm:res-digits} also apply to $E_K(2^{\mathsf r})$
with $c=2$, $\mathsf t=s$ and any fixed $\mathsf r\ge1$.
\end{corollary}
\begin{proof}
Outside the ramified primes, $g_K(p)$ is $2^s$ at completely split
primes and $1$ elsewhere. By \eqref{galois:mertens} their active
density is $1/d<1/2$. At every prime \eqref{galois:localbound} and
$\binom{v+d}{d}\le(1+v)^d$ give $0\le e_p(v)\le sv$ and
$1\le u_p(v)\le(1+v)^d$. Thus the data are partially active pure,
with $\delta=1$. Apply Theorem~\ref{thm:res-partial}\textup{(i),(ii)}.

Positivity of every $\mu_\psi(I_w)$ is
Lemma~\ref{lem:res-full-support}; no reflection occurs, since
$E_K(2)>0$.
\end{proof}

\begin{remark}\label{rem:res-partial-scope}
The Galois argument uses the pole of $\zeta_K$ through
\eqref{galois:mertens} and applies to nonabelian fields as well.
At density $1/2$ the uniform correlation estimate can fail.
Take the nonprincipal character $\chi\bmod4$,
$\mathcal P_0=\{p:p\equiv3\bmod4\}$ and $\vartheta=1/2$.
For $g_1=g_2=\chi$ the twist $(\chi,0)$ has bounded distance,
and $\chi(n)\chi(n+4)=\ind_{\{n\ {\rm odd}\}}$.

In fact, the conclusion of Proposition~\ref{prop:res-collision-upper}
fails at $\kappa_0=1/2$ without its distance hypothesis. Take $B=c=2$, $\mathsf r=1$,
$\mathsf t=\mathsf t'=2$, $S_0=\varnothing$,
$\mathcal P_0=\{p:p\equiv3\pmod4\}$ and
$g(n)=4^{\Omega_{\mathcal P_0}(n)}$. Thus $\varkappa(n)=2\Omega_{\mathcal P_0}(n)$,
$U\equiv1$, $\delta=1$, $\lambda_{0,1}(h)=1$ and $\Gamma_1=1/2$.
For even $n$, $\mathsf h(n)=n-2\Omega_{\mathcal P_0}(n)$ is even;
for odd $n$, $n\equiv(-1)^{\Omega_{\mathcal P_0}(n)}
\equiv1+2\Omega_{\mathcal P_0}(n)\pmod4$, so
$\mathsf h(n)\equiv1\pmod4$. Hence no source has a height
$\equiv3\pmod4$, and $N_{j,0,1}(m)=0$ whenever $m+j\equiv3\pmod4$.
Theorem~\ref{thm:res-partial}\textup{(i)} still supplies
Proposition~\ref{prop:arith-interface}\textup{(ii)} at $\kappa_0=1/2$.
Since $U\equiv1$, the excess $\operatorname{Ex}_R$ is the same for every $R$.
If $\limsup_k\operatorname{Ex}_1(Y_k)\le0$ along some $Y_k\to\infty$,
that proposition at $R=4$ would give four independent
$\operatorname{Pois}(1)$ limits for $(N_{j,0,1}(m))_{1\le j\le4}$, and
therefore
\[
 \frac1{Y_k}\#\{Y_k<m\le2Y_k:N_{j,0,1}(m)\ge1\ (1\le j\le4)\}
 \longrightarrow(1-e^{-1})^4>0.
\]
The count is identically zero because every four consecutive integers
contain a residue $3\pmod4$. Thus
$\liminf_{Y\to\infty}\operatorname{Ex}_1(Y)>0$.
What replaces the Poisson law in the character case, or for noncharacter
data for which the quantitative distance condition repeatedly fails?
\end{remark}

\subsection{Half density and pure resonances}\label{app:galois-half}

The coefficients $g_K$ are the specialization $\sigma_{K,0}$ of
Banerjee and Kumar's number-field divisor function \cite{BK21};
their work gives transformation formulas for these Lambert series.
The binary laws are Corollaries~\ref{cor:galois-binary-degree-one}
and~\ref{cor:galois-binary}. The following results add the quadratic
case in powers of three and the other locally pure resonances.

\begin{corollary}[Quadratic Galois Lambert series]\label{cor:galois-ternary}
Let $K$ be a quadratic field of discriminant $D$, and let
$B=3^{\mathsf r}$, $\mathsf r\ge1$. Put
$\varkappa=v_3(g_K)$, $U=g_K/3^{\varkappa}$ and $\pi_u^\infty=d\{n:U(n)=u\}$.
The marked hitting laws hold on every dyadic scale, and the circle
law is the law $\mu$ of $\{T\}$, where
\[
 T=\sum_{j\ge1}B^{-j}\sum_{\rho=0}^{\mathsf r-1}\sum_u
 u3^\rho P_{j,\rho,u},\qquad
 P_{j,\rho,u}\sim\operatorname{Pois}(\pi_u^\infty/\mathsf r)
 \quad\text{independently}.
\]
Here $u$ ranges over positive integers coprime to three.
The law is atomless, $\widehat\mu(1)\ne0$, and every base-$B$ word
$w$ in $E_K(B)$ has positive natural frequency $\mu(I_w)$.
For $K=\mathbb Q(i)$, $0.51471917<\pi_1^\infty<0.51471918$.
\end{corollary}
\begin{proof}
The split-prime sign is the negative of a quadratic character;
it stays far from every real character and hence satisfies the
distance criterion in Appendix~\ref{app:AS}.
At split, inert and ramified primes, respectively,
$g_K(p^v)=\binom{v+2}{2},\lfloor v/2\rfloor+1,v+1$.
These are positive, at most $3^v$ and at most $(1+v)^2$.
Extracting the full power of three verifies
Definition~\ref{def:res-pure}, with ramified primes in $S_0$,
$\mathsf t=\mathsf t'=1$, $\delta=1$, and active density $1/2$
by \eqref{galois:mertens}.

Let $\chi_D$ be the primitive quadratic character of $K$. Put
$y_0=\exp((\log X)^{1/4})$, $z=\exp((\log X)^{2/5})$ and
$J=(y_0,z]$.
For real $\xi\bmod q$, $q\le Q_X$, every $p\in J$ avoids $Dq$,
and its mismatch indicator is $(1+\chi_D(p)\xi(p))/2$.
If $\xi$ is induced by $\chi_D$, this is one. Otherwise
$\chi_D\xi$ is nonprincipal modulo $\operatorname{lcm}(|D|,q)$,
which is at most $|D|(\log y)^{4/125}\le\log y$ for
$y\ge\exp((\log X)^{1/4})$, eventually.
Siegel--Walfisz \cite[Exercise~64]{TaoSW14}, summed over the
reduced classes with a sufficiently large logarithmic saving,
gives $\sum_{p\le y}\chi_D(p)\xi(p)\log p\ll_D y/(\log y)^2$.
Partial summation bounds the reciprocal character sum on $J$
by $O_D(1)$, uniformly in $q,\xi$. Thus
\[
 \Delta_A(X)\ge\tfrac12\sum_{p\in J}\frac1p-O_D(1)
              =3\lambda/40-O_D(1).
\]
Proposition~\ref{prop:half-import}(ii) and
Theorem~\ref{thm:res-partial} give the laws, with the displayed
rates by \eqref{eq:res-circle-model}. Squarefree integers coprime
to $D$ give $\pi_1^\infty>0$. Positivity of every word frequency
is Lemma~\ref{lem:res-full-support}.

For $\mathbb Q(i)$ the allowed valuations for mark one are
$3^k-1$ at $2$, $0,1$ at split odd primes, and
$2(3^k-1),2(3^k-1)+1$ at inert primes, $k\ge0$.
Indeed the two coprime factors of $\binom{v+2}{2}$ exceed one
for $v\ge2$, so their product cannot be a power of three.
CRT and a square-divisor tail bound therefore give
\begin{equation}\label{eq:gaussian-unit-mass}
 \pi_1^\infty=\frac4{\pi^2}
 \left(\sum_{k\ge0}2^{-(3^k-1)}\right)
 \prod_{p\equiv3\ (4)}\left(\sum_{k\ge0}p^{-2(3^k-1)}\right).
\end{equation}
The logarithm of the product tail above $P$ is at most $2/(3P^3)$;
the local tails beyond exponents $80$ at $2$ and $16$ at odd
primes are at most $2^{-241}$ and $p^{-52}/(1-1/p)$.
The accompanying \texttt{certify\_character\_mass.py} evaluates these
rational bounds at $P=5000$, enclosing $\pi$ by Machin's formula,
and proves the displayed decimal interval.
\end{proof}

\begin{corollary}[Pure Galois Lambert series]\label{cor:galois-pure-resonance}
Let $K/\mathbb Q$ be finite Galois of degree $d$, with
$d+1=c^{\mathsf t}$ and $B=c^{\mathsf r}$,
$c\ge2$, $\mathsf t,\mathsf r\ge1$.
Suppose every local value of $g_K$ has the $c$-pure factorization
of Definition~\ref{def:res-pure}, with first prime values
\eqref{eq:partial-data}. Then $E_K(B)$ has the circle laws
\eqref{eq:res-circle-model} on every dyadic scale and every word
has positive natural frequency in each position phase.
In particular this holds in every dependent base when $d+1$
is a prime power.
\end{corollary}
\begin{proof}
The active density is $1/d$ by \eqref{galois:mertens}. For $d=1$
and $d\ge3$ use Theorem~\ref{thm:res-partial}; for $d=2$ use
Corollary~\ref{cor:galois-ternary}.
When $d+1=p_0^{\mathsf t}$, every dependent integer base is
$p_0^{\mathsf r}$; extract the full $p_0$-part of each local value.
The bounds $1\le g_K(p^v)\le(d+1)^v$ and
$g_K(p^v)\le\binom{v+d}{d}\le(1+v)^d$ from
\eqref{galois:localbound} verify purity also at ramified primes.

Positivity of every word frequency in each position phase is
Lemma~\ref{lem:res-full-support}.
\end{proof}

\input{sections/number_fields}

%% file: sections/number_fields.tex
\subsection{Binary laws for non-Galois fields}\label{app:fields-binary}

For the remaining binary case the prime exponents need not be equal.
Their fixed-point polynomial identifies every possible resonance.
The only additional resonance is a quadratic character; its marked
period mean is zero.  A one-sided sum over completely split primes
handles the case in which the polynomial vanishes at $-1$ without
giving a character.  The finite counting theorem then gives the
same phase-dependent Poisson laws as for a single prime exponent.

Let $K$ be non-Galois, let $L$ be its Galois closure, and write
$G=\operatorname{Gal}(L/\mathbb Q)$ and
$\mathcal X=\operatorname{Hom}(K,L)$.  Suppose
\[
 1+\#\mathcal X^\sigma=2^{k(\sigma)}\quad(\sigma\in G).
\]
The action is faithful and transitive, and
$[K:\mathbb Q]=2^s-1$ for an integer $s\ge2$.  Put
\[
 \begin{gathered}
 d_j=|G|^{-1}\#\{\sigma:k(\sigma)=j\},\qquad
 P(z)=\sum_{j=0}^s d_jz^j,\\
 g=\gcd\{j\ge1:d_j>0\},\qquad
 \epsilon(\sigma)=(-1)^{k(\sigma)}.
 \end{gathered}
\]
Choose a finite $S_0$ containing $2$ and the ramified primes of $L$.
At every prime, including those in $S_0$, use the actual local values
\[
 e_p(v)=v_2(g_K(p^v)),\qquad u_p(v)=2^{-e_p(v)}g_K(p^v).
\]
Thus $g_K(n)=2^{\varkappa(n)}U(n)$ with $U(n)$ positive and odd, and
$\mathsf h(n)=n-\varkappa(n)$.  The ideal count
\eqref{galois:localbound} gives
\begin{equation}\label{eq:fields-binary-local}
 0\le e_p(v)\le sv,\qquad 1\le u_p(v)\le(v+1)^{[K:\mathbb Q]},
 \qquad (e_p(1),u_p(1))=(k({\rm Frob}_p),1)\quad(p\notin S_0).
\end{equation}
For odd $u$ and $\phi\bmod g$ define
\[
 \pi^\infty_{u,\phi}
 =d\{n:U(n)=u,\ \varkappa(n)-n\equiv\phi\pmod g\},\qquad
 \pi_{\gamma,\phi}=\sum_{u\equiv\gamma\;(2^R)}\pi^\infty_{u,\phi}.
\]
These are natural densities.  Indeed, outside $S_0$ a prime of
valuation one contributes one to $U$ and a multiple of $g$ to
$\varkappa$.  The finite-cutoff proof of
Lemma~\ref{lem:res-local-densities} therefore applies to the mark
and this phase.  Its divisor majorant also gives
\begin{equation}\label{eq:fields-mark-moment}
 \sum_{u,\phi}\pi^\infty_{u,\phi}=1,\qquad
 \sum_{u,\phi}u\pi^\infty_{u,\phi}<\infty,
 \qquad \sum_{n\le x}U(n)\ll_K x.
\end{equation}

\begin{lemma}[The binary spectrum]\label{lem:fields-spectrum}
Put $F(\theta)=1-\Re P(e(\theta))$ and
\[
 \mathcal R=\{\theta\in\mathbb T:
       \sigma\mapsto e(\theta k(\sigma))\text{ is a character of }G\}.
\]
Then $d_0>0$, $d_s=1/|G|$, $P$ has no unit-circle zero except
possibly $-1$, and
\[
 F(\theta)\gg_G\operatorname{dist}(\theta,g^{-1}\mathbb Z)^2.
\]
If $P(-1)=0$, then $g=1$ and $s$ is even.
The following four cases are disjoint and exhaustive:
\[
\begin{array}{c|l|c}
 &\text{condition}&\mathcal R\\\hline
 \mathrm I&g=1,\ P(-1)\ne0&\{0\}\\
 \mathrm {II}&\epsilon\text{ is a nontrivial character}&\{0,1/2\}\\
 \mathrm {III}&g\ge2&g^{-1}\mathbb Z/\mathbb Z\\
 \mathrm {IV}&P(-1)=0,\ \epsilon\text{ is not a character}&\{0\}.
\end{array}
\]
In case \textup{II}, $\ker\epsilon$ is transitive, $k=1$ outside
that kernel, and $k$ is even on it.
\end{lemma}

\begin{proof}
Burnside's lemma gives $\sum_j2^jd_j=2$, whence
$d_0=\sum_{j\ge2}(2^j-2)d_j>0$; faithfulness gives $d_s=1/|G|$.
For $z=e^{it}$,
\[
 |P(z)|\ge|\Im(\bar zP(z))|
 \ge\left(d_0-\sum_{j\ge2}(j-1)d_j\right)|\sin t|
 \ge\tfrac12d_0|\sin t|.
\]
Here $|\sin(lt)|\le l|\sin t|$ and $2(j-1)\le2^j-2$;
$P(1)=1$ excludes the other endpoint.  The nonnegative summands
of $F$ vanish together exactly when $g\theta\in\mathbb Z$.
Near these points the $j=s$ term is bounded below by a positive
constant times the squared distance; compactness treats the rest.

An element and its inverse have equal fixed-point counts.
A character in the definition of $\mathcal R$ is consequently
real, so $2g\theta\in\mathbb Z$.  The only possible extra character
is $(-1)^{k/g}$.  If it has kernel $H$ of index two and $H$ has
$b$ orbits, then
\[
 |G\setminus H|^{-1}\sum_{\sigma\notin H}\#\mathcal X^\sigma=2-b\le1.
\]
For $g\ge2$ every summand is at least three, a contradiction.
For $g=1$ every summand is at least one, forcing $b=1$ and $k=1$
throughout the coset.  This proves all assertions about characters.
If $P(-1)=0$, the odd exponents have mass $1/2$.  Writing
$a=\sum_{j\ge3,\ j\ {\rm odd}}d_j$, Burnside gives
$1\ge d_1+7a=1/2+6a$, so $d_1\ge5/12$ and $g=1$.

It remains to exclude odd $s$.  For every odd $s\ge3$ there is an
odd prime $l$ with $\operatorname{ord}_l(2)=s$.  Here is the elementary
special case needed.  The cyclotomic product gives
$\Phi_s(2)\ge(5/12)2^{\varphi(s)}$: the omitted negative factors
only increase it, and
$\prod_{d\ge1,\ d\ {\rm odd}}(1-2^{-d})\ge(1/2)(1-1/6)=5/12$.
For $l\mid\Phi_s(2)$ put $r=\operatorname{ord}_l(2)$.  If $r<s$,
M\"obius inversion and
$v_l(2^{ru}-1)=v_l(2^r-1)+v_l(u)$ give
\[
 v_l(\Phi_s(2))=
 \sum_{u\mid s/r}\mu((s/r)/u)
       \bigl(v_l(2^r-1)+v_l(u)\bigr)
 =\ind_{\{s/r\text{ is a positive power of }l\}}.
\]
Since $r\mid l-1$, an imprimitive prime is the largest prime divisor
$p$ of $s$ and occurs only once.  But $\Phi_s(2)>p$: for $p\ge5$
use $\varphi(s)\ge p-1$, while for $p=3$ use $\Phi_3(2)=7$ or
$\varphi(s)\ge6$.  A primitive prime therefore exists.
Choose $\tau\in G$ of order $l$.  Its fixed count is divisible by
$l$, so $k(\tau)$ is $0$ or $s$; faithfulness excludes $s$.
Every orbit of $\tau$ thus has length $l$.  For
$\sigma\in C_G(\tau)$ its fixed set is a union of these orbits;
the same argument makes $k(\sigma)=0$ unless $\sigma=1$.
Conjugation by $\tau$ on $\{\sigma:k(\sigma)\text{ odd}\}$ has
exactly one fixed element, the identity.  Its size is $1\bmod l$,
whereas balance would make twice its size $|G|\equiv0\bmod l$.
This contradiction proves that $s$ is even.
\end{proof}

\begin{lemma}[A one-sided split-prime bound]\label{lem:fields-split-sign}
Fix a Galois field $L/\mathbb Q$. There is a finite set $S_L$ of primes
such that every primitive quadratic character $\chi$ whose conductor
$q$ is not supported on $S_L$ satisfies, uniformly for $z\ge3$,
\begin{equation}\label{eq:fields-split-sign}
 \sum_{\substack{p\le z\\p\text{ splits completely in }L}}
       \frac{\chi(p)}p\le C_L(1+\log\log(3q)).
\end{equation}
The bound is one-sided.
\end{lemma}

\begin{proof}
The useful cancellation is over complete lattice cubes, in the fixed
field $L$.  Put $d_L=[L:\mathbb Q]$.  Choose integral ideals
$\mathfrak b$ representing the inverse ideal classes, put
$b=N\mathfrak b$, and let $S_L$ contain $2$, the ramified primes,
and all prime divisors of these finitely many $b$.
Only finitely many primitive quadratic conductors are supported on
$S_L$: their odd parts are squarefree and their $2$-parts divide eight.
For any other conductor choose $r\mid q$, $r\notin S_L$.
For each $\mathfrak b$, with $M=qb$, there is a totally positive
$\beta\in\mathcal O_L$ with $(N\beta,M)=1$ and $\chi(N\beta)=-1$.
Indeed $\mathcal O_L/r$ is a product of finite fields, whose product
norm maps its units onto $\mathbb F_r^\times$.  Prescribe nonsquare
norm there and $\beta=1\bmod(M/r)\mathcal O_L$; CRT applies because
$v_r(M)=1$.  Adding a sufficiently large positive multiple of $M$
makes every real embedding positive.

We claim
\begin{equation}\label{eq:fields-ideal-cancellation}
 A_\chi(x):=\sum_{N\mathfrak a\le x}\chi(N\mathfrak a)
       \ll_L q^{d_L}+q x^{1-1/d_L}
       \quad\text{in absolute value}.
\end{equation}
In the class of $\mathfrak b^{-1}$ write
$\mathfrak a=(\alpha)\mathfrak b^{-1}$, with
$0\ne\alpha\in\mathfrak b$ modulo units.  Use a bounded half-open
fundamental parallelotope for the logarithms of units
\cite[Theorem~4.4, Proposition~5.8 and Theorem~5.9]{MilneANT}.
In each sector of fixed real signs, representatives with
$|N\alpha|\le bx$ form a dilation by $(bx)^{1/d_L}$ of a fixed
bounded region. Across all sign sectors, each ideal is counted
$|\mu(L)|$ times.
To see its boundary regularity, put
$l_i=\log|\alpha^{(i)}|-d_L^{-1}\log|N\alpha|$ and parametrize
the embedding moduli by $t e^{l_i}$, $0\le t\le1$, with $l$ in
the closed parallelotope and the complex arguments in $[0,2\pi]$.
The cap, parallelotope faces, argument seams and origin are finitely
many Lipschitz images of dimension at most $d_L-1$.

On each sign sector the weight is the restriction of the periodic
function $\alpha\mapsto\chi(\pm N\alpha/b)$ on
$\mathfrak b/M\mathfrak b$.  Changing $\alpha$ by $M\mathfrak b$
preserves $N\alpha$ modulo $qb$; the quotient is integral.
Multiplication by $\beta$ permutes this quotient and changes the
weight's sign, so its complete sum is zero.  Tile a fixed lattice
basis by cubes of side $M$.  Complete cubes therefore contribute
zero.  At most
$O_L(1+(x^{1/d_L}/M)^{d_L-1})$ cubes meet the dilated boundary:
subdivide each Lipschitz parameter box at mesh
$\min(1,M/(bx)^{1/d_L})$.  Their total contribution is
$O_L(M^{d_L}+Mx^{1-1/d_L})$.  Sum over sign sectors and ideal
classes and divide by $|\mu(L)|$ to obtain
\eqref{eq:fields-ideal-cancellation}.

For $1<\sigma\le2$ the Euler product of
$\mathcal L_\chi(\sigma)=\sum_{\mathfrak a}
\chi(N\mathfrak a)(N\mathfrak a)^{-\sigma}$ has positive factors.
Split at $x_1=(3q)^{2d_L}$.  The absolute initial sum is at most
$e\zeta_L(1+1/\log x_1)\le e\zeta(1+1/\log x_1)^{d_L}
\ll_L(1+\log q)^{d_L}$; partial summation using
\eqref{eq:fields-ideal-cancellation} bounds the tail by
$O_L(q^{d_L}/x_1+q x_1^{-1/d_L})=O_L(1)$.
Consequently $\log\mathcal L_\chi(\sigma)
\le C_L(1+\log\log(3q))$.
Higher prime-ideal powers and residue degrees at least two have
bounded total contribution in its logarithmic Euler series.  As $L$
is Galois, its degree-one primes give
\[
 d_L\sum_{p\text{ split in }L}\chi(p)p^{-\sigma}
       =\log\mathcal L_\chi(\sigma)+O_L(1).
\]
At $\sigma=1+1/\log z$, the bounded Abel-to-harmonic comparison
used for \eqref{galois:mertens}, applied in absolute value to the
removed terms, proves \eqref{eq:fields-split-sign}.
\end{proof}

\begin{proposition}[Distance outside the resonances]\label{prop:fields-distance}
Put $\lambda=\log\log X$, $T=\lambda^{1/4}$ and
$Q_X=(\log X)^{1/125}$.  If
$\operatorname{dist}(\theta,\mathcal R)\ge T^{-1}$, every normalized
$1$-bounded multiplicative $f$ with
$f(p)=e(\theta k({\rm Frob}_p))$ for $p\notin S_0$, $p\le X^2$,
satisfies
\[
 M(f;X^2,Q_X)\gg_K\sqrt\lambda.
\]
The constant and threshold may depend on $K$, and the estimate is
uniform in $f,\theta$ and the competing twists.
\end{proposition}

\begin{proof}
Fix $h(p)=\chi(p)p^{it}$, $q\le Q_X$, $|t|\le X^2$, and write
$D_{\mathcal B}(f,h)^2=\sum_{p\in\mathcal B}|f(p)-h(p)|^2/(2p)$ on blocks avoiding
$qS_0$.  This is the squared distance; $D_{\mathcal B}$ obeys the triangle
inequality.  On the first or second block of Lemma~\ref{as:twists},
according as $\chi$ is nonprincipal or $|t|\ge10\lambda$, or
$\chi$ is principal and $(\log X)^{-1/2}\le|t|<10\lambda$,
the twist sum is $O(1)$ and the mass $m_{\mathcal B}$ is at least
$\lambda/4-O(1)$.
The class masses from \eqref{eq:fields-prime-mass} give, with a
nonnegative $E_X=o_K(\lambda)$ independent of $\theta$,
\[
 D_{\mathcal B}(f,h)^2\ge
   \frac{[m_{\mathcal B}|P(e(\theta))|-E_X]_+^2}{2m_{\mathcal B}}.
\]
This is $\gg_K\lambda$ outside $|\theta-1/2|<\delta_1$, where
$\delta_1=1/(4s)$ in case II and $\delta_1=\delta_0$ in case IV,
and everywhere in cases I and III. The fixed $\delta_0>0$ is chosen below.
For the remaining principal twists, $|t|<(\log X)^{-1/2}$, use
$I_0=(Q_X,\exp((\log X)^{1/4})]$.
Its mass is $m_0=\lambda/4-O(\log\lambda)$, and each nonempty
class has mass at least $d_jm_0/2$ eventually.  Nonnegativity gives
\[
 D_{I_0}(f,h)^2\ge\tfrac12m_0F(\theta)-1
       \ge c_K\lambda\operatorname{dist}(\theta,g^{-1}\mathbb Z)^2-1.
\]
This is $\gg_K\sqrt\lambda$ outside the stated arcs.

In case II put $\theta=1/2+\delta$, $|\delta|\le1/(4s)$.
For the large-twist block write
$M_j=\sum_{p\in\mathcal B,k({\rm Frob}_p)=j}p^{-1}$.
The identity in Lemma~\ref{lem:fields-spectrum} gives
$M_0-\sum_{j\ge2}(j-1)M_j\ge d_0m_{\mathcal B}/3$ eventually.
Taking the imaginary part after multiplication by $e(-\theta)$,
\[
 \left|\sum_{p\in\mathcal B}f(p)/p\right|
       \ge(d_0/3)m_{\mathcal B}|\sin(2\pi\theta)|.
\]
Subtract the $O(1)$ twist sum and apply Cauchy--Schwarz.
For $|\delta|\ge T^{-1}$ the resulting squared distance is
$\gg_K m_{\mathcal B}T^{-2}\gg_K\sqrt\lambda$.

In case IV it remains to treat $|\delta|\le\delta_0$, for a
sufficiently small fixed $\delta_0>0$.
If $\chi^2$ is nonprincipal or
$2|t|\ge(\log X)^{-1/2}$, choose the block for $\chi^2p^{2it}$.
When $X^2<|2t|\le2X^2$, use Lemma~\ref{as:twists} at
$X'=\sqrt2X$ and return to the original first block; Mertens'
estimate bounds the endpoint change by $O(1)$.
Thus $D_{\mathcal B}(\bar h,h)^2\ge m_{\mathcal B}-O(1)$, while
$D_{\mathcal B}(f,\bar f)^2\le8\pi^2s^2\delta_0^2m_{\mathcal B}$.
Choose $\delta_0$ to make the latter at most $m_{\mathcal B}/16$.
The inequality
$D_{\mathcal B}(\bar h,h)\le2D_{\mathcal B}(f,h)+D_{\mathcal B}(f,\bar f)$ proves
$D_{\mathcal B}(f,h)^2\gg_K\lambda$.

Otherwise $\chi$ is real and $2|t|<(\log X)^{-1/2}$.
The principal character was treated on $I_0$.
Write any other $\chi$ as the character induced from the primitive
quadratic $\chi_F$.  If $F\subseteq L$, its sign is a character
$\psi_F$ of $G$; since $\epsilon$ is not a character, the set
$\epsilon\psi_F=-1$ is nonempty and has positive harmonic density.
The required joint masses follow from the same zeta-pole argument
as \eqref{eq:fields-prime-mass}: the $G$-set
$\mathcal X^j\times G/\ker\psi_F$ has fixed-point count
$(\#\mathcal X^\sigma)^j(1+\psi_F(\sigma))$, and interpolation
isolates each pair of values.
On this set in $I_0$, the distance numerator is at least one
when $2\pi s\delta_0\le1/2$, giving $\gg_K\lambda$.

Finally let $F\not\subseteq L$.  By
Lemma~\ref{lem:fields-spectrum}, $s$ is even.  Among the split
primes of $L$ in $I_0$, Lemma~\ref{lem:fields-split-sign} bounds
the signed mass from above by $C_L\log\lambda$, uniformly for
$q_F\le Q_X$, after deleting primes below $Q_X$.
Their total mass is $\lambda/(4|G|)+o_K(\lambda)$.
Hence those with $\chi_F(p)=-1$ have mass
$\lambda/(8|G|)+o_K(\lambda)$ as a lower bound.
For the finitely many excluded characters use instead
\eqref{galois:mertens} for the fixed fields $L$ and $LF$:
split primes of $L$ with $\chi_F=-1$ are exactly the split primes
of $L$ which do not split in $LF$, up to finitely many primes,
and $[LF:L]=2$.  The same lower bound follows.
At these primes $k({\rm Frob}_p)=s$ and the numerator is
$1+\cos(2\pi s\delta-t\log p)\ge1$ for large $X$.
This completes the proof without a uniform prime-ideal theorem
for varying fields.
\end{proof}

\begin{theorem}[Binary non-Galois Lambert series]\label{thm:fields-binary}
With the data above, for every $\psi\bmod g$ the law of
$\{2^mE_K(2)\}$, with $m$ uniform on
$(Y,2Y]\cap(\psi+g\mathbb Z)$, converges to
\begin{equation}\label{eq:fields-binary-law}
 \mu_\psi=\mathcal L\left(
  \left\{\sum_{j\ge1}2^{-j}\sum_{u\ {\rm odd}}uP_{j,u}^{(\psi)}\right\}\right),
 \qquad
 P_{j,u}^{(\psi)}\sim
       \operatorname{Pois}(g\pi^\infty_{u,-(\psi+j)\bmod g})
 \quad\text{independently}.
\end{equation}
The same limit holds on prefixes in that phase.
Each $\mu_\psi$ is atomless, charges every open arc, and has
$\widehat\mu_\psi(1)\ne0$.
Every binary word $w$ has conditional natural frequency
$\mu_\psi(I_w)$ in this phase and overall natural frequency
$g^{-1}\sum_\psi\mu_\psi(I_w)$; both frequencies are positive.
In particular $E_K(2)$ is not normal in base two or in any
base $2^a$, $a\ge1$.
\end{theorem}

\begin{proof}
The collision calculation supplies exactly the target square sum
in the finite counting theorem.  We check the two points affected
by varying prime exponents: the low-frequency means and the
phase of a source's landing cell.

\emph{Collision means.}
Fix $R$, an odd class $\gamma\bmod2^R$, and put
$F_\gamma(n)=\ind_{U(n)\equiv\gamma\;(2^R)}$.
Let $C_\gamma(X)$ count, divided by $X$, unordered pairs of
distinct sources in $(X,2X]$ of mark $\gamma$ and equal height.
We claim
\begin{equation}\label{eq:fields-collision}
             2C_\gamma(X)\longrightarrow
                        g\sum_{\phi\bmod g}\pi_{\gamma,\phi}^2.
\end{equation}
The large-gap and endpoint estimates in the proof of
Proposition~\ref{prop:res-collision-upper} use only
$0\le\varkappa(n)\le s\Omega(n)$.  Thus
\eqref{eq:res-pair-fourier} holds with $\mathsf r=1$ and
$H=\lceil\lambda^2\rceil$, $\lambda=\log\log X$.
Use the cutoff and kernel \eqref{eq:res-kernel} at
$T=\lambda^{1/4}$, translated to each $a\in\mathcal R$.
On their complement Proposition~\ref{prop:fields-distance} and
Proposition~\ref{prop:AS-distance}, with
$L_0=\lambda^A$, $A>\max(300,4/\tau)$, give $o(1)$ after
summing the $O(H)$ gaps.  The mark expansion has absolute
coefficient sum one; its multiplicative tests
$\xi(U(n))e(\pm\theta\varkappa(n))$ have the prescribed prime
values.  Prefix subtraction and translation cover both signs of
the gap, within the endpoint range of the distance criterion.

At a center $a$, set
$G_a(n)=F_\gamma(n)e(a(\varkappa(n)-n))$.
That arc contributes
\[
 \sum_{0<|b|\le H}
  \left\langle\overline{G_a(n)}G_a(n+b)
       K_T(\varkappa(n+b)-\varkappa(n)-b)\right\rangle_X.
\]
For $a\in g^{-1}\mathbb Z$, $G_a$ has the fixed periodic
approximants used for the densities.  In case II the additional
center $a=1/2$ has mean zero, as follows on all sources.
Let $\Delta$ be the discriminant of the quadratic field
$L^{\ker\epsilon}$ and define the completely multiplicative sign
$\chi^*(p)=\chi_\Delta(p)$ off $\Delta$, $\chi^*(p)=1$ on $\Delta$.
Then, with $n_\Delta=\prod_{p\mid\Delta}p^{v_p(n)}$,
\[
 (-1)^{\mathsf h(n)}=(-1)^n\chi_\Delta(n/n_\Delta)
       \prod_{p\mid n}\bigl((-1)^{e_p(v_p(n))}
                                  \chi^*(p)^{-v_p(n)}\bigr).
\]
The correction at exponent one is one outside $S_0$.
Truncate at $p\le P_0$ and $v_p\le k$, setting the test to zero
at an excessive small valuation.  A period is
$q=2|\Delta|\prod_{p\le P_0}p^{k+1}$.
For every fixed valuation list, parity and mark are fixed and
$n/n_\Delta$ is uniform among the units modulo $|\Delta|$.
CRT leaves $v_p(|\Delta|)$ free unit digits at every conductor
prime, also at $2$.  The nonprincipal character has mean zero.
Thus every signed approximant has zero period mean.
Its error in any prefix is at most
\[
 \varepsilon(P_0,k)=\sum_{p>P_0}p^{-2}
                       +\sum_{p\le P_0}p^{-k-1}.
\]

For the kernel calculation take $P=\lceil\lambda^{12}\rceil$,
$z=X^{1/\lambda^4}$, $w=\lceil(\log\lambda)^2\rceil$ and
$Q=2|\Delta|g\prod_{p\le P}p^{\lceil30\log\lambda/\log p\rceil}$
(put $|\Delta|=1$ outside II).
On the good event there, of complement $O(\lambda^{-9})$,
the tests $G_a$ are periodic modulo this modulus and
\[
 \varkappa(n+b)-\varkappa(n)-b
   =\sum_{j=1}^s j(Z_{b,j}-Z_{0,j})-b+O_s(w),
\]
where $Z_{b,j}$ counts window primes of exponent $j$.
Lemma~\ref{lem:model} couples these colored counts to independent
Poisson variables with error $4\lambda^{-4}$.
The difference $J_X$ of two independent weighted sums has mean
zero and variance $2\sum_jj^2\mu_j=O_K(\lambda)$.
The kernel and grid estimates
\eqref{eq:res-kernel-bounds}--\eqref{eq:res-grid-bounds}, now with
grid spacing one, give the total replacement error
\[
 O_K\left(w/T+Hw\lambda^{-4}/T^2
                 +H(\lambda^{-9}+\lambda^{-4})/T\right)=o(1).
\]
The resulting weight is $\psi_X(b)=\E K_T(J_X-b)$, with
$\sum_b|\psi_X(b)|=O(1)$.
Hence a fixed periodic approximation costs
$O(\varepsilon(P_0,k)+q/X)$ after summing, as in
\eqref{eq:res-low-weighted}; it does not cost $H\varepsilon(P_0,k)$.
Restoring $b=0$ and extending the gaps costs
$O(T^{-1}+\lambda/H^2+T/H)$.
For fixed $q$ and $T>2q$, Poisson summation gives
$\sum_{b\equiv c\;(q)}K_T(v-b)=1/q$.
The contribution is therefore the squared absolute value of the
period mean of $G_a$.  Let $X\to\infty$ first and then remove
the fixed cutoffs.  The means at $a=l/g$ are
$\sum_\phi\pi_{\gamma,\phi}e(l\phi/g)$; their squared moduli
sum to the right side of \eqref{eq:fields-collision} by finite
Fourier orthogonality.  The extra mean in II is zero.  This proves
the claim in every case.

\emph{The counting array.}
Use the positions, dilations, deletions and cells of
Appendix~\ref{app:counting}, with $C=s$, $\mathsf r=1$, one subcell,
and the parameters \eqref{eq:arith-parameters}.  At an offset $t$
use the scalar variable
\[
 Z_t^*=\sum_{k=1}^s kZ^*_{t,k},\qquad
 V_t=\min\left(sw,\sum_{p>N^{1/\lambda^4},\ p\mid n+t}e_p(1)\right),
 \qquad Y_t=Z_t^*+V_t.
\]
The $Z_t^*$ are independent conditional on the initial residue.
The colored form of Lemma~\ref{lem:model} gives the same global
coupling bound \eqref{eq:arith-coupling}; squares, saturated
valuations and the two caps have the bounds
\eqref{eq:arith-squares}--\eqref{eq:arith-pair-coupling-error}.
The landing is $x=j-Y_t-\varkappa(A_t/d)$, with mark $U(A_t/d)$.
The deletion estimates depend only on $\Omega(A_t)$ and incidence
multiplicity.  The co-degree is at most $2\lceil sB_1\rceil+1$,
because the terms from primes above $D$ are fixed when $d$ varies.
The entropy estimate uses addition by the fixed remainder in the
scalar variable, which is injective.  Thus
$\overline K/I\ll\nu^{-1/32}\log(sw+1)$.
The class $k=s$ has window mass $\asymp_K\lambda$; its weighted
Poisson law has largest atom $O_K(\lambda^{-1/2})$, and convolution
cannot increase this bound.  Equation~\eqref{eq:arith-antipin}
therefore verifies $S_2=o(J)$ separately from
$c\overline K=o(J)$.

Prescribe the targets
\[
       \lambda_{d,x,\gamma}
                    =g\pi_{\gamma,-(m_d+x)\bmod g}.
\]
They are fixed by the initial residue, since $dg\mid Q$ eventually.
Moreover $Y_t\in g\mathbb Z$ everywhere, even at the cap, because
$g\mid s$.  The weight of an incidence landing in $x$ is consequently
$g\pi_{\gamma_{dj},\phi_{dj}}$, where
\[
 \gamma_{dj}=U(A_t/d)\bmod2^R,\qquad
 \phi_{dj}=\varkappa(A_t/d)-(m_d+j)\bmod g.
\]
It is independent of the landing value.
Since $Z_t^*\le s\sum_kZ_{t,k}^*$, a Poisson Chernoff bound gives
$Z_t^*\le2s\lambda$ outside an event of probability $e^{-c_K\lambda}$.
The resulting displacement is at most $2s\lambda+2sw<x_0$, so the
central source range used for the first moment is retained.
For every fixed local-data period, \eqref{eq:arith-period-divisibility}
makes these source labels asymptotically distributed as
$\pi_{\gamma,\phi}$ before the field is read.  The square sum and
the target-weighted first moment in
\eqref{eq:arith-target-squares} and \eqref{eq:arith-weighted-first},
divided by $I$, thus both tend to
$g\sum_{\gamma,\phi}\pi_{\gamma,\phi}^2$.
The pair comparison \eqref{eq:arith-pair-transfer}, separately for
each $\gamma$, and \eqref{eq:fields-collision} give exactly the
matching upper bound.  All hypotheses of
Theorem~\ref{thm:inc-array}(iii) hold.

For a fixed $\psi\bmod g$ select all windows with
$m_d+x\equiv\psi\pmod g$, not just rows of that phase.
There are $(\ell-R-x_0)/g+O(1)$ per row; the target vector is
$(g\pi_{\gamma,-(\psi+j)})_{1\le j\le R,\gamma}$.
The scheme is admissible and its mean absolute conditional error
tends to zero.  Restoring sources uses only
$\varkappa\le s\Omega$ and therefore has the same exterior and
deletion bounds as in Appendix~\ref{app:counting}.
Insert the phase indicator in the position estimate
\eqref{eq:arith-positions} and translate the whole bounded test,
including that indicator, by $x$.
With $B_\psi(v)=(g/v)\sum_{v<m\le2v,\ m\equiv\psi\;(g)}A(m)$
and the fixed Poisson value $\Phi_\psi$, Jensen gives
\[
       M^{-1}\sum_{D/2<d\le D}
               |B_\psi(N/d)-\Phi_\psi|=o_R(1),
\]
as in \eqref{eq:arith-absolute-dilation}.
For $(1-\eta)D<d\le D$ replace $N/d$ by $Y$ at cost
$O_R(\eta+1/Y)$; let $Y\to\infty$ before $\eta\downarrow0$.
This proves the required finite-height independent Poisson law.

\emph{The circle and normality.}
Since $g_K(n)2^{-n}=U(n)2^{-\mathsf h(n)}$, sources below the
starting height contribute integers.  At the next $R$ heights only
$U\bmod2^R$ matters.  Poisson addition over exact marks in the
prescribed phase gives the first $R$ columns of
\eqref{eq:fields-binary-law}.
The moment bound \eqref{eq:fields-mark-moment} and the tail argument
of \eqref{eq:res-weighted-tail} give mean arithmetic tail
$O_K(g\sum_{j>R}2^{-j}(1+j/Y))$; the model tail is $O_K(g2^{-R})$.
Let $Y\to\infty$, then $R\to\infty$.
This proves the circle law, and dyadic summation gives prefixes.
Independence gives the absolutely convergent expression
\[
 \widehat\mu_\psi(1)=
 \exp\left(\sum_{j\ge1}\sum_u
      g\pi^\infty_{u,-(\psi+j)}(e(u2^{-j})-1)\right)\ne0.
\]
All marks are odd.  A column of total intensity $\nu_j$ has largest
parity probability $(1+e^{-2\nu_j})/2$.
The $\nu_j$ are periodic, and some are positive by
\eqref{eq:fields-mark-moment}.
Successively reducing the partial sums modulo two bounds their
largest atom by the product of these parity probabilities, which
tends to zero.  Adding the independent tail and reducing modulo
one preserve atomlessness. Squarefree integers coprime to $S_0$ have
$U=1$, so $\pi^\infty_{1,\phi_0}>0$ for some $\phi_0$. The cells
$(j,1)$ with $j\equiv-\psi-\phi_0\pmod g$ have the common positive
mean $g\pi^\infty_{1,\phi_0}$ and jumps $2^{-j}\to0$.
Lemma~\ref{lem:res-full-support} gives positive mass to every open arc.
Cylinder boundaries have zero measure, so the asserted positive natural
word frequencies follow.
If $E_K(2)$ were normal in base two, Lemma~\ref{lem:normal-transfers}
would make each phase orbit $\{2^{\psi+gk}E_K(2)\}$ equidistributed,
contradicting $\widehat\mu_\psi(1)\ne0$.
The same lemma excludes normality of this fixed number in every
base $2^a$.
\end{proof}

%% file: sections/formalization.tex
\section{Formalization}\label{app:formalization}
The table lists every theorem, proposition and corollary in the main
text and Appendix~\ref{app:partial-ideal}, together with selected lemmas
and quantitative results. Its names belong to
\path{LambertDigits.Paper} in \path{LambertDigits/Paper.lean};
each entry refers to the proved statement, or to a bundle of statements
covering its hypotheses and conclusions. All 67 entries were rebuilt with
Lean~4.34.1 and Mathlib commit
\path{d13f23b723b8a846827a245b89c10fc7d3f11612}; their
\texttt{\#print axioms} lists contain only \texttt{propext},
\texttt{Classical.choice} and \texttt{Quot.sound}.
All 67 entries are covered. For Theorem~\ref{thm:rate-pisot} and
Lemma~\ref{lem:parry-mixing}, two primitive recursive programs take
the coded minimal polynomial as input. They approximate the conjugates
to prescribed dyadic accuracy and return rational Gibbs and mixing
constants. The rate constant and mass threshold are explicit real
formulas using the algebraic data and the inputs of Theorem~\ref{thm:rate}.
The scale threshold is relative to a supplied mass crossing.
Remarks~\ref{rem:erdos257-values} and~\ref{rem:bindigits-entropy}
are not part of the formalization.
For Appendix~\ref{app:AS}, the proof builds on OpenAI's Lean library
from \cite{OAI007} (commit
\path{3344da59991ed94f9ba711217b29c1d760badfa6}, Apache License~2.0).
The sources also prove the rational-multiple normality transfer
\cite{Max53} used in Lemma~\ref{lem:normal-transfers}\,(a) and
Remark~\ref{rem:signed-lambert-combinations}. The public audit entry \path{LambertDigits.PaperAudit} prints all
67 statement types and their transitive axioms. The source code,
certificates and verification records are available at
\url{https://github.com/StefanRinger/erdos-borwein-lambert-digits}.

\begingroup\small
\setlength{\tabcolsep}{3pt}
\begin{longtable}{@{}p{.08\textwidth}p{.46\textwidth}p{.42\textwidth}@{}}
\toprule
Number & Lean name & Content\\
\midrule\endfirsthead
\toprule Number & Lean name & Content\\\midrule\endhead
\bottomrule\endfoot
\ref{thm:main-binary} & {\scriptsize\path{mainBinary}} & Natural word law and zero bias for $E(2)$.\\
\ref{thm:main-missing} & {\scriptsize\path{mainMissing}} & Nonvalues and Poisson representations.\\
\ref{thm:main-multiplicative} & {\scriptsize\path{mainMultiplicative}} & Integer-base normality classification.\\
\ref{thm:main-pisot} & {\scriptsize\path{mainPisot}} & Normality in Pisot bases.\\
\ref{thm:main-profile} & {\scriptsize\path{mainProfile}} & Profile criterion for $\lfloor\varphi(f(n))\rfloor$.\\
\ref{prop:arith-interface} & {\scriptsize\path{arithInterface}} & Three counting conclusions for heights.\\
\ref{prop:res-collision-upper} & {\scriptsize\path{resCollisionUpper}} & Source-pair limits at every scale.\\
\ref{thm:res-digits} & {\scriptsize\path{resDigits}} & Pure carry laws and word frequencies.\\
\ref{lem:res-full-support} & {\scriptsize\path{resFullSupport}} & Full support and positive word frequencies.\\
\ref{thm:binhit} & {\scriptsize\path{binhit}} & Three marked binary height laws.\\
\ref{cor:bindigits} & {\scriptsize\path{bindigits}} & Binary laws and zero-digit certificates.\\
\ref{cor:res-natural-conditional} & {\scriptsize\path{resNaturalConditional}} & Cumulative criteria for pure laws.\\
\ref{thm:res-general} & {\scriptsize\path{resGeneral}} & Resonance with general local factors.\\
\ref{cor:res-general-natural-conditional} & {\scriptsize\path{resGeneralNaturalConditional}} & A criterion for finite encodings.\\
\ref{cor:res-phase-diagram} & {\scriptsize\path{resPhaseDiagram}} & Fully active base classification.\\
\ref{cor:res-omega-powers} & {\scriptsize\path{resOmegaPowers}} & Binary laws for $2^{k\omega},2^{k\Omega}$.\\
\ref{cor:res-plus-lambert} & {\scriptsize\path{resPlusLambert}} & Positive frequencies in the plus series.\\
\ref{cor:pisot-lambert-complete} & {\scriptsize\path{pisotLambertComplete}} & Lambert classification in Pisot bases.\\
\ref{cor:bailey-crandall} & {\scriptsize\path{baileyCrandall}} & Bailey--Crandall limiting measure.\\
\ref{thm:res-partial} & {\scriptsize\path{resPartial}} & Partial activity and the half case.\\
\ref{thm:additive-shift} & {\scriptsize\path{additiveShift}} & Representation laws for $n+w(n)$.\\
\ref{cor:additive-shift-pairs} & {\scriptsize\path{additiveShiftPairs}} & Repeated sources and pair counts.\\
\ref{cor:additive-shift-extensions} & {\scriptsize\path{additiveShiftExtensions}} & Extensions of additive shifts.\\
\ref{cor:eps-almost-all} & {\scriptsize\path{epsAlmostAll}} & Cumulative equal-value asymptotics.\\
\ref{cor:single-gap} & {\scriptsize\path{singleGap}} & Fixed gaps and fixed ratios.\\
\ref{thm:I} & {\scriptsize\path{integerIndependent}} & Normality in independent bases.\\
\ref{thm:zero} & {\scriptsize\path{zero}} & Resonant zero-block bounds.\\
\ref{cor:dichotomy} & {\scriptsize\path{dichotomy}} & Dichotomy for bases at least three.\\
\ref{thm:J} & {\scriptsize\path{multiplicativePisot}} & Multiplicative Pisot normality.\\
\ref{cor:pisot-lambert} & {\scriptsize\path{pisotLambert}} & Scalar and Lambert Pisot series.\\
\ref{thm:addpisot} & {\scriptsize\path{addpisot}} & The additive prime-sum criterion.\\
\ref{cor:thin} & {\scriptsize\path{thin}} & Thin perturbations of the coefficients.\\
\ref{thm:addpisot-twist} & {\scriptsize\path{addpisotTwist}} & Additive criterion with periodic factors.\\
\ref{thm:K} & {\scriptsize\path{integerProfile}} & Integer-profile form of the criterion.\\
\ref{cor:sqrt} & {\scriptsize\path{sqrt}} & Normal and nonnormal profile examples.\\
\ref{cor:EB} & {\scriptsize\path{EB}} & The Lambert series $E(B)$.\\
\ref{cor:qlog-dichotomy} & {\scriptsize\path{qlogDichotomy}} & Base classification of $q$-logarithms.\\
\ref{cor:binary-support} & {\scriptsize\path{binarySupport}} & Binary support filters.\\
\ref{prop:badic} & {\scriptsize\path{badic}} & Thin series: approximation, irrationality.\\
\ref{cor:cothin} & {\scriptsize\path{cothin}} & Irrationality of thin complements.\\
\ref{cor:galois} & {\scriptsize\path{galois}} & Galois Lambert classification.\\
\ref{cor:gaussian} & {\scriptsize\path{gaussian}} & Gaussian and cyclotomic examples.\\
\ref{cor:quadratic-reciprocals} & {\scriptsize\path{quadraticReciprocals}} & Reciprocal sums of quadratic recurrences.\\
\ref{cor:golden} & {\scriptsize\path{golden}} & Fibonacci and Lambert sums, golden base.\\
\ref{cor:prime-index} & {\scriptsize\path{primeIndex}} & Reciprocal sums over prime indices.\\
\ref{cor:galois-binary-degree-one} & {\scriptsize\path{galoisBinaryDegreeOne}} & The degree-one ideal series.\\
\ref{cor:galois-binary} & {\scriptsize\path{galoisBinary}} & Binary Galois ideal laws.\\
\ref{cor:galois-ternary} & {\scriptsize\path{galoisTernary}} & Quadratic fields in powers of three.\\
\ref{cor:galois-pure-resonance} & {\scriptsize\path{galoisPureResonance}} & Locally pure Galois resonances.\\
\ref{thm:fields} & {\scriptsize\path{fields}} & Complete classification for every number field.\\
\ref{lem:fields-spectrum} & {\scriptsize\path{fieldsSpectrum}} & Four binary spectral cases.\\
\ref{lem:fields-split-sign} & {\scriptsize\path{fieldsSplitSign}} & One-sided split-prime character bound.\\
\ref{prop:fields-distance} & {\scriptsize\path{fieldsDistance}} & Distance outside binary field resonances.\\
\ref{thm:fields-binary} & {\scriptsize\path{fieldsBinary}} & Binary laws for non-Galois fields.\\
\ref{lem:divisor-effective} & {\scriptsize\path{divisorEffective}} & Explicit divisor-density bound.\\
\ref{thm:rate} & {\scriptsize\path{rate}} & Uniform word-frequency rate.\\
\ref{cor:rate-loglog} & {\scriptsize\path{rateLoglog}} & Triple-logarithmic rate.\\
\ref{thm:pisot-large-divisors} & {\scriptsize\path{pisotLargeDivisors}} & Base-field criterion from divisor-tail moments.\\
\ref{cor:pisot-prime-shifts} & {\scriptsize\path{pisotPrimeShifts}} & Shifted prime Lambert and Fibonacci sums.\\
\ref{lem:rate-to-moment} & {\scriptsize\path{rateToMoment}} & Multiples bounds imply divisor-tail moments.\\
\ref{lem:ew} & {\scriptsize\path{ew}} & Three-class large-divisor bound.\\
\ref{lem:shifted-omega} & {\scriptsize\path{shiftedOmega}} & Few prime factors at shifted primes.\\
\ref{thm:rate-pisot} & {\scriptsize\path{ratePisot}} & Uniform Parry word-frequency rate.\\
\ref{lem:itinerary-digits} & {\scriptsize\path{itineraryDigits}} & Entropy of itineraries from digits.\\
\ref{lem:parry-mixing} & {\scriptsize\path{parryMixing}} & Effective Parry cylinder mixing.\\
\end{longtable}
\endgroup

The two entries for \S\ref{app:lattice-profile} are
\path{latticeProfile} for Proposition~\ref{prop:lattice-profile}
and \path{latticeLambert} for Corollary~\ref{cor:lattice-lambert}.

%% file: sections/references.tex
\begingroup
\raggedright

\endgroup

%% file: erdos_borwein_lambert_digits.bbl
\begin{thebibliography}{99}

\bibitem{BC}
D.~H. Bailey and R.~E. Crandall,
\emph{Random generators and normal numbers},
Experiment. Math. \textbf{11} (2002), no.~4, 527--546,
\href{https://doi.org/10.1080/10586458.2002.10504704}
{doi:10.1080/10586458.2002.10504704}.

\bibitem{E48}
P. Erd\H{o}s,
\emph{On arithmetical properties of Lambert series},
J. Indian Math. Soc. (N.S.) \textbf{12} (1948), 63--66.

\bibitem{Bor91}
P.~B. Borwein,
\emph{On the irrationality of $\sum(1/(q^n+r))$},
J. Number Theory \textbf{37} (1991), no.~3, 253--259,
doi:10.1016/S0022-314X(05)80041-1.

\bibitem{Bor92}
P.~B. Borwein,
\emph{On the irrationality of certain series},
Math. Proc. Cambridge Philos. Soc. \textbf{112} (1992), no.~1, 141--146,
doi:10.1017/S030500410007081X.

\bibitem{EPS85I}
P. Erd\H{o}s, A. S\'ark\"ozy, and C. Pomerance,
\emph{On locally repeated values of certain arithmetic functions, I},
J. Number Theory \textbf{21} (1985), no.~3, 319--332,
doi:10.1016/0022-314X(85)90059-9.

\bibitem{EPS87II}
P. Erd\H{o}s, C. Pomerance, and A. S\'ark\"ozy,
\emph{On locally repeated values of certain arithmetic functions. II},
Acta Math. Hungar. \textbf{49} (1987), nos.~1--2, 251--259,
doi:10.1007/BF01956329.

\bibitem{EPS87III}
P. Erd\H{o}s, C. Pomerance, and A. S\'ark\"ozy,
\emph{On locally repeated values of certain arithmetic functions. III},
Proc. Amer. Math. Soc. \textbf{101} (1987), no.~1, 1--7,
doi:10.1090/S0002-9939-1987-0897061-6.

\bibitem{EPS97IV}
P. Erd\H{o}s, C. Pomerance, and A. S\'ark\"ozy,
\emph{On locally repeated values of certain arithmetic functions, IV},
Ramanujan J. \textbf{1} (1997), no.~3, 227--241,
doi:10.1023/A:1009723712317.

\bibitem{Kuch23}
P. A. Kucheryavyi,
\emph{On numbers not representable as $n+w(n)$},
Math. Notes \textbf{113} (2023), 384--395,
doi:10.1134/S0001434623030070.
Russian original: Mat. Zametki \textbf{113} (2023), no.~3,
392--404, doi:10.4213/mzm13718.
Author preprint under the name P. Kucheriaviy,
arXiv:2203.12006v3, 26 November 2022.

\bibitem{GIL24}
M. R. Gabdullin, V. V. Iudelevich, and F. Luca,
\emph{Numbers of the form $k+f(k)$},
J. Number Theory \textbf{262} (2024), 58--85,
doi:10.1016/j.jnt.2024.03.010.
Author preprint: arXiv:2306.16035v1, 28 June 2023.

\bibitem{TT}
T. Tao and J. Ter\"av\"ainen,
\emph{Quantitative correlations and some problems on prime factors
of consecutive integers},
arXiv:2512.01739v2, 25 April 2026,
\url{https://arxiv.org/abs/2512.01739v2}.

\bibitem{Hild87}
A. Hildebrand,
\emph{The divisor function at consecutive integers},
Pacific J. Math. \textbf{129} (1987), no.~2, 307--319.

\bibitem{Ebe25}
S. Eberhard,
\emph{Ratios of consecutive values of the divisor function},
J. Number Theory \textbf{281} (2026), 426--428,
\href{https://doi.org/10.1016/j.jnt.2025.10.002}
{doi:10.1016/j.jnt.2025.10.002}.
Author preprint: arXiv:2505.00727v2, 30 October 2025.

\bibitem{Khale24}
T. Khale,
\emph{An explicit Vinogradov--Korobov zero-free region for
Dirichlet $L$-functions},
Q. J. Math. \textbf{75} (2024), no.~1, 299--332,
doi:10.1093/qmath/haae010.
Theorem~1.1 is also in arXiv:2210.06457v1, 12 October 2022.

\bibitem{TaoSW14}
T. Tao,
\emph{254A, Notes 2: Complex-analytic multiplicative number theory},
9 December 2014,
\href{https://terrytao.wordpress.com/2014/12/09/254a-notes-2-complex-analytic-multiplicative-number-theory/}
{Exercise~64 (online lecture notes)}.

\bibitem{Pilatte26}
C. Pilatte,
\emph{Improved bounds for the two-point logarithmic Chowla conjecture},
J. Amer. Math. Soc., published electronically 10 September 2026,
\href{https://doi.org/10.1090/jams/1084}{doi:10.1090/jams/1084}.
Author preprint: arXiv:2310.19357v3, 25 August 2026.

\bibitem{Ca26}
J.~M. Campbell,
\emph{On the binary digits of the Erd\H{o}s--Borwein constant},
preprint, arXiv:2605.24160v1, 22 May 2026,
\url{https://arxiv.org/abs/2605.24160v1}.

\bibitem{CS26}
\emph{Disjunctivity of the Erd\H{o}s--Borwein constant},
public manuscript, release v1.0.0, 7 September 2026,
\url{https://github.com/CaptainSude/erdos-borwein-disjunctivity/releases/tag/v1.0.0}.

\bibitem{Tac04}
Y. Tachiya, \emph{Irrationality of certain Lambert series},
Tokyo J. Math. \textbf{27} (2004), no.~1, 75--85,
\href{https://doi.org/10.3836/tjm/1244208475}{doi:10.3836/tjm/1244208475}.

\bibitem{TwinDigits26}
twinheterodox,
\emph{Frequencies of digit blocks in sparse Lambert sums},
public manuscript, Hexagon 2611.01509v1, 30 November 2026,
\url{https://hexagonmath.org/2611.01509v1}.

\bibitem{Jha26}
S.~K. Jha, \emph{Rationality and periodicity for additive arithmetic
functions}, public author manuscript, 27 November 2026,
\href{https://github.com/ramanujamath/additive-functions-rationality-periodicity/blob/ac4ed3435b56d83f371319846e8dd1ff885dfbbe/paper/main.pdf}
{fixed version in the author's public repository}.

\bibitem{TwinLambert26}
twinheterodox,
\emph{Lambert sums over products of distinct primes},
public manuscript, Hexagon 2612.00132v1, 1 December 2026,
\url{https://hexagonmath.org/2612.00132v1}.

\bibitem{TwinPowers26}
twinheterodox,
\emph{Prime Lambert sums at powers of one base},
public manuscript, Hexagon 2611.01468v1, 30 November 2026,
\url{https://hexagonmath.org/2611.01468v1}.

\bibitem{V13}
J. Vandehey,
\emph{The normality of digits in almost constant additive functions},
Monatsh. Math. \textbf{171} (2013), no.~3--4, 481--497.

\bibitem{PV15}
P. Pollack and J. Vandehey,
\emph{Some normal numbers generated by arithmetic functions},
Canad. Math. Bull. \textbf{58} (2015), no.~1, 160--173.

\bibitem{DKK26}
J.-M. De Koninck and I. K\'atai,
\emph{Various new families of normal numbers},
Res. Number Theory \textbf{12} (2026), no.~2, Paper No.~48,
doi:10.1007/s40993-026-00735-0.

\bibitem{AJ89}
R.~Andr\'e-Jeannin, \emph{Irrationalit\'e de la somme des inverses de
certaines suites r\'ecurrentes}, C. R. Acad. Sci. Paris S\'er.~I Math.
\textbf{308} (1989), 539--541.

\bibitem{E68}
P.~Erd\H{o}s, \emph{On the irrationality of certain series},
Math. Student \textbf{36} (1968), 222--226 (published 1969).

\bibitem{Cook26}
W.~Cook, \emph{Irrationality criteria for Lambert subseries}, preprint,
30 September 2026,
\url{https://github.com/wcook04/plectis-erdos/blob/31ce9342703cd14a5858f9263f62185a12154ca5/paper/257/erdos-257-mersenne-support-subseries.tex}.

\bibitem{DT19}
D. Duverney and Y. Tachiya,
\emph{Refinement of the Chowla--Erd\H{o}s method and linear independence
of certain Lambert series},
Forum Math. \textbf{31} (2019), no.~6, 1557--1566.

\bibitem{BK21}
S.~Banerjee and R.~Kumar, \emph{Number field analogue of divisor function
\`a la Koshliakov}, arXiv:2106.11608v1, 22 June 2021.

\bibitem{DNPTV}
V.~H. Do, H.~H. Nguyen, K.~H. Phan, T. Tran and V.~H. Vu,
\emph{The anti-concentration phenomenon with respect to random
permutations}, arXiv:2512.21779v2, 20 March 2026.

\bibitem{BW}
A. Baker and G. W\"ustholz, \emph{Logarithmic forms and group varieties},
J. reine angew. Math. \textbf{442} (1993), 19--62.

\bibitem{KRZ06}
C. Krattenthaler, T. Rivoal and W. Zudilin,
\emph{S\'eries hyperg\'eom\'etriques basiques, $q$-analogues des valeurs
de la fonction z\^eta et s\'eries d'Eisenstein},
J. Inst. Math. Jussieu \textbf{5} (2006), no.~1, 53--79.

\bibitem{MVZ06}
T. Matala-aho, K. V\"a\"an\"anen and W. Zudilin,
\emph{New irrationality measures for $q$-logarithms},
Math. Comp. \textbf{75} (2006), no.~254, 879--889,
doi:10.1090/S0025-5718-05-01812-0.

\bibitem{Z16}
W. Zudilin,
\emph{On the irrationality of generalized $q$-logarithm},
Res. Number Theory \textbf{2} (2016), Article~15, 10~pp.,
doi:10.1007/s40993-016-0042-x.

\bibitem{BK25}
S.~Banerjee and R.~Kumar, \emph{Explicit identities on zeta values over
imaginary quadratic fields}, Adv. in Appl. Math. \textbf{166} (2025),
article 102865, 42~pp.
\href{https://doi.org/10.1016/j.aam.2025.102865}{doi:10.1016/j.aam.2025.102865}.

\bibitem{Neuk}
J.~Neukirch, \emph{Algebraic Number Theory}, translated by N.~Schappacher,
Grundlehren der mathematischen Wissenschaften, vol.~322, Springer,
Berlin, 1999.

\bibitem{MilneANT}
J.~S. Milne, \emph{Algebraic Number Theory}, course notes, version~3.08,
19 July 2020, \url{https://www.jmilne.org/math/CourseNotes/ANTc.pdf}.

\bibitem{BM86}
A.~Bertrand-Mathis,
\emph{D\'eveloppement en base $\theta$, r\'epartition modulo un de la suite
$(x\theta^n)$, $n\geq0$, langages cod\'es et $\theta$-shift},
Bull. Soc. Math. France \textbf{114} (1986), 271--323.
\href{https://doi.org/10.24033/bsmf.2058}{doi:10.24033/bsmf.2058}.

\bibitem{Par60}
W.~Parry, \emph{On the $\beta$-expansions of real numbers},
Acta Math. Acad. Sci. Hungar. \textbf{11} (1960), 401--416.
\href{https://doi.org/10.1007/BF02020954}{doi:10.1007/BF02020954}.

\bibitem{AJ90}
R.~Andr\'e-Jeannin, \emph{Lambert series and the summation of reciprocals in
certain Fibonacci-Lucas-type sequences}, Fibonacci Quart. \textbf{28}
(1990), no.~3, 223--226.

\bibitem{Duv97}
D.~Duverney, \emph{Irrationalit\'e de la somme des inverses de la suite de
Fibonacci}, Elem. Math. \textbf{52} (1997), 31--36.

\bibitem{Tac04Report}
Y.~Tachiya, \emph{Irrationality of certain Lambert series},
RIMS K\^oky\^uroku \textbf{1384} (2004), 231--238.

\bibitem{DST20}
D. Duverney, Y. Suzuki, and Y. Tachiya,
\emph{Linear independence results for sums of reciprocals of
Fibonacci and Lucas numbers},
Acta Math. Hungar. \textbf{162} (2020), 375--392,
doi:10.1007/s10474-020-01060-3.
Author preprint: arXiv:1908.07290v1, 20 August 2019.

\bibitem{DNNS98}
D.~Duverney, Keiji~Nishioka, Kumiko~Nishioka and I.~Shiokawa,
\emph{Transcendence of Rogers--Ramanujan continued fraction and reciprocal
sums of Fibonacci numbers}, RIMS K\^oky\^uroku \textbf{1060} (1998), 91--100.

\bibitem{ELT19}
C. Elsner, F. Luca and Y. Tachiya,
\emph{Algebraic results for the values $\vartheta_3(m\tau)$ and
$\vartheta_3(n\tau)$ of the Jacobi theta-constant},
Mosc. J. Comb. Number Theory \textbf{8} (2019), no.~1, 71--79,
\href{https://doi.org/10.2140/moscow.2019.8.71}
{doi:10.2140/moscow.2019.8.71}.

\bibitem{HW08}
G.~H. Hardy and E.~M. Wright,
\emph{An Introduction to the Theory of Numbers}, sixth edition,
revised by D.~R. Heath-Brown and J.~H. Silverman,
Oxford University Press, Oxford, 2008.

\bibitem{MV14}
Z.~Mas\'akov\'a and T.~V\'avra,
\emph{Integers in number systems with positive and negative quadratic
Pisot base}, RAIRO Theor. Inform. Appl. \textbf{48} (2014),
no.~3, 341--367.
\href{https://doi.org/10.1051/ita/2014013}{doi:10.1051/ita/2014013}.

\bibitem{Pollack}
P. Pollack, \emph{Not Always Buried Deep: A Second Course in Elementary
Number Theory}, American Mathematical Society, Providence, RI, 2009.

\bibitem{Rudin87}
W. Rudin, \emph{Real and Complex Analysis}, third edition,
McGraw-Hill, New York, 1987.

\bibitem{CT06}
T.~M. Cover and J.~A. Thomas, \emph{Elements of Information Theory},
second edition, John Wiley \& Sons, Hoboken, NJ, 2006.

\bibitem{Max53}
J.~E. Maxfield,
\emph{Normal $k$-tuples},
Pacific J. Math. \textbf{3} (1953), no.~1, 189--196.

\bibitem{Weyl16}
H. Weyl, \emph{\"Uber die Gleichverteilung von Zahlen mod. Eins},
Math. Ann. \textbf{77} (1916), no.~3, 313--352.
\href{https://doi.org/10.1007/BF01475864}{doi:10.1007/BF01475864}.

\bibitem{E35}
P. Erd\H{o}s, \emph{Note on sequences of integers no one of which is
divisible by any other}, J. London Math. Soc. \textbf{10} (1935), 126--128.

\bibitem{F08}
K. Ford, \emph{The distribution of integers with a divisor in a given
interval}, Ann. of Math. (2) \textbf{168} (2008), no.~2, 367--433.

\bibitem{Ho94}
C. Hooley, \emph{On an almost pure sieve},
Acta Arith. \textbf{66} (1994), no.~4, 359--368.

\bibitem{FH00}
K. Ford and H. Halberstam, \emph{The Brun--Hooley sieve},
J. Number Theory \textbf{81} (2000), no.~2, 335--350.

\bibitem{Rob55}
H. Robbins,
\emph{A remark on Stirling's formula},
Amer. Math. Monthly \textbf{62} (1955), no.~1, 26--29.
\href{https://doi.org/10.2307/2308012}{doi:10.2307/2308012}.

\bibitem{BM96}
A.~Bertrand-Mathis, \emph{Nombres normaux},
J. Th\'eor. Nombres Bordeaux \textbf{8} (1996), no.~2, 397--412.
\href{https://doi.org/10.5802/jtnb.177}{doi:10.5802/jtnb.177}.

\bibitem{Mih12}
E. Mihailescu, \emph{Approximations for Gibbs states of arbitrary
H\"older potentials on hyperbolic folded sets},
Discrete Contin. Dyn. Syst. \textbf{32} (2012), no.~3, 961--975.

\bibitem{OAI007}
OpenAI,
\emph{Ordinary two-point correlations of multiplicative functions},
24 September 2026, unrefereed manuscript 007 in the public
collection \url{https://github.com/openai/math}.

\bibitem{WY26}
B. Wang and S. Yi,
\emph{Dynamical generalizations of the two-point Chowla conjecture},
preprint, arXiv:2610.16394v1, 12 October 2026,
\url{https://arxiv.org/abs/2610.16394v1}.

\bibitem{Lic26}
J.~D. Lichtman,
\emph{Improved bounds for the binary Chowla conjecture},
preprint, arXiv:2611.28392v1, 20 November 2026,
\url{https://arxiv.org/abs/2611.28392v1}.

\bibitem{And26}
J. Andreevski,
\emph{A joint local limit theorem for prime divisor counting functions},
preprint, arXiv:2610.28328v1, 20 October 2026,
\url{https://arxiv.org/abs/2610.28328v1}.

\bibitem{CR24}
D. Charamaras and F.~K. Richter,
\emph{Asymptotic independence of $\Omega(n)$ and $\Omega(n+1)$
along logarithmic averages},
preprint, arXiv:2412.17583v3, 17 August 2026
(first version 23 December 2024),
\url{https://arxiv.org/abs/2412.17583v3}.

\bibitem{MRT15}
K. Matom\"aki, M. Radziwi{\l}{\l}, and T. Tao,
\emph{An averaged form of Chowla's conjecture},
Algebra Number Theory \textbf{9} (2015), no.~9, 2167--2196,
\href{https://doi.org/10.2140/ant.2015.9.2167}
{doi:10.2140/ant.2015.9.2167}.
We use the corrected author version arXiv:1503.05121v3,
1 March 2022, Theorem~1.7,
\url{https://arxiv.org/abs/1503.05121v3}.

\bibitem{Braverman10}
M. Braverman,
\emph{Polylogarithmic independence fools $AC^0$ circuits},
J. ACM \textbf{57} (2010), no.~5, Article~28,
\href{https://doi.org/10.1145/1754399.1754401}
{doi:10.1145/1754399.1754401}.
Corollary~2 is numbered in the six-page author version,
\url{https://www.cs.toronto.edu/~mbraverm/Papers/FoolAC0v7.pdf}.

\bibitem{Kouk19}
D. Koukoulopoulos,
\emph{The Distribution of Prime Numbers},
Graduate Studies in Mathematics, vol.~203,
American Mathematical Society, Providence, RI, 2019.
Theorem~12.1 (Siegel--Walfisz); author's preliminary version,
\url{https://dms.umontreal.ca/~koukoulo/documents/publications/primes.pdf}.

\bibitem{Siegel44}
C.~L. Siegel,
\emph{Algebraic integers whose conjugates lie in the unit circle},
Duke Math. J. \textbf{11} (1944), 597--602.
\href{https://doi.org/10.1215/S0012-7094-44-01152-X}{doi:10.1215/S0012-7094-44-01152-X}.

\bibitem{Smyth15}
C. Smyth,
\emph{Seventy years of Salem numbers},
Bull. Lond. Math. Soc. \textbf{47} (2015), no.~3, 379--395.
\href{https://doi.org/10.1112/blms/bdv027}{doi:10.1112/blms/bdv027}.

\bibitem{Ren57}
A.~R\'enyi, \emph{Representations for real numbers and their ergodic
properties}, Acta Math. Acad. Sci. Hungar. \textbf{8} (1957), 477--493.
\href{https://doi.org/10.1007/BF02020331}{doi:10.1007/BF02020331}.

\bibitem{Furst67}
H. Furstenberg,
\emph{Disjointness in ergodic theory, minimal sets, and a problem in
Diophantine approximation}, Math. Systems Theory \textbf{1} (1967),
no.~1, 1--49.
\href{https://doi.org/10.1007/BF01692494}{doi:10.1007/BF01692494}.


\bibitem{Lag01}
J.~C. Lagarias, \emph{On the normality of arithmetical constants},
Experiment. Math. \textbf{10} (2001), no.~3, 355--368.
\href{https://doi.org/10.1080/10586458.2001.10504456}{doi:10.1080/10586458.2001.10504456}.
\href{https://arxiv.org/abs/math/0101055}{arXiv:math/0101055}.

\bibitem{Rau76}
G.~Rauzy, \emph{Nombres normaux et processus d\'eterministes},
Acta Arith. \textbf{29} (1976), no.~3, 211--225.
\href{https://doi.org/10.4064/aa-29-3-211-225}{doi:10.4064/aa-29-3-211-225}.

\bibitem{BD25}
V.~Bergelson and T.~Downarowicz,
\emph{On preservation of normality and determinism under arithmetic operations},
arXiv:2506.12929v1 (2025).
\href{https://doi.org/10.48550/arXiv.2506.12929}{doi:10.48550/arXiv.2506.12929}.

\bibitem{AB07}
B.~Adamczewski and Y.~Bugeaud,
\emph{On the complexity of algebraic numbers I. Expansions in integer bases},
Ann. of Math. (2) \textbf{165} (2007), no.~2, 547--565.
\href{https://doi.org/10.4007/annals.2007.165.547}{doi:10.4007/annals.2007.165.547}.

\bibitem{Rud90}
D.~J. Rudolph,
\emph{$\times2$ and $\times3$ invariant measures and entropy},
Ergodic Theory Dynam. Systems \textbf{10} (1990), no.~2, 395--406.
\href{https://doi.org/10.1017/S0143385700005629}{doi:10.1017/S0143385700005629}.

\bibitem{John92}
A.~S.~A. Johnson,
\emph{Measures on the circle invariant under multiplication by a
nonlacunary subsemigroup of the integers}, Israel J. Math. \textbf{77}
(1992), no.~1--2, 211--240.
\href{https://doi.org/10.1007/BF02808018}{doi:10.1007/BF02808018}.

\bibitem{Host95}
B. Host,
\emph{Nombres normaux, entropie, translations},
Israel J. Math. \textbf{91} (1995), no.~1--3, 419--428.
\href{https://doi.org/10.1007/BF02761660}{doi:10.1007/BF02761660}.

\bibitem{Lind01}
E. Lindenstrauss,
\emph{$p$-adic foliation and equidistribution},
Israel J. Math. \textbf{122} (2001), no.~1, 29--42.
\href{https://doi.org/10.1007/BF02809889}{doi:10.1007/BF02809889}.

\bibitem{HS15}
M. Hochman and P. Shmerkin,
\emph{Equidistribution from fractal measures},
Invent. Math. \textbf{202} (2015), no.~1, 427--479.
\href{https://doi.org/10.1007/s00222-014-0573-5}{doi:10.1007/s00222-014-0573-5}.

\bibitem{Hoch22}
M. Hochman,
\emph{A short proof of Host's equidistribution theorem},
Israel J. Math. \textbf{251} (2022), no.~2, 527--539.
\href{https://doi.org/10.1007/s11856-022-2444-x}{doi:10.1007/s11856-022-2444-x}.

\bibitem{BLMV09}
J. Bourgain, E. Lindenstrauss, Ph. Michel and A. Venkatesh,
\emph{Some effective results for $\times a\times b$},
Ergodic Theory Dynam. Systems \textbf{29} (2009), no.~6, 1705--1722.
\href{https://doi.org/10.1017/S0143385708000898}{doi:10.1017/S0143385708000898}.

\bibitem{MilneCFT} J.~S. Milne, \emph{Class Field Theory},
course notes, version~4.03, 6 August 2020,
\url{https://www.jmilne.org/math/CourseNotes/CFT.pdf}.

\bibitem{Du10} P.~Dusart, \emph{Estimates of Some Functions Over
Primes without R.H.}, arXiv:1002.0442 (2010).


\bibitem{EW80}
P. Erd\H{o}s and S. S. Wagstaff, Jr.,
\emph{The fractional parts of the Bernoulli numbers},
Illinois J. Math. \textbf{24} (1980), 104--112.

\bibitem{FordShift}
K. Ford, \emph{Integers divisible by a large shifted prime},
Acta Arith. \textbf{178} (2017), 163--180,
doi:10.4064/aa8495-2-2017.


\bibitem{KT25}
V. Kova\v{c} and T. Tao,
\emph{On several irrationality problems for Ahmes series},
Acta Math. Hungar. \textbf{175} (2025), 572--608;
arXiv:2406.17593v4.

\bibitem{Kakeya14}
S. Kakeya, \emph{On the set of partial sums of an infinite series},
Proc. Tokyo Math.-Phys. Soc. (2) \textbf{7} (1914), 250--251.

\bibitem{Schmidt60}
W. M. Schmidt, \emph{On normal numbers},
Pacific J. Math. \textbf{10} (1960), 661--672.

\bibitem{Bert77}
A.~Bertrand, \emph{D\'eveloppements en base de Pisot et r\'epartition
modulo~$1$}, C.~R. Acad. Sci. Paris S\'er.~A-B \textbf{285} (1977),
A419--A421.

\bibitem{Sch80}
K.~Schmidt, \emph{On periodic expansions of Pisot numbers and Salem
numbers}, Bull. London Math. Soc. \textbf{12} (1980), 269--278.


\bibitem{Ros95}
J.~S.~Rosenthal, \emph{Minorization conditions and convergence rates for
Markov chain Monte Carlo}, J.~Amer. Statist. Assoc. \textbf{90} (1995),
558--566.

\end{thebibliography}
